\documentclass[10pt]{amsart}
\usepackage{amssymb,amsmath,booktabs,array}
\usepackage[margin=0.95in]{geometry}
\usepackage{enumitem,needspace}
\setlist{itemsep=1.5pt, topsep=3pt, parsep=0pt}

\usepackage{tikz}
\usetikzlibrary{positioning,shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{
  pdftitle={Expanded Version of "Bresinsky's problem (1975) has an affirmative answer for three equal-step pairs"},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\kk}{\Bbbk}
\newcommand{\edim}{\operatorname{edim}}

\newcommand{\Betti}{\operatorname{Betti}}

\newcommand{\SUP}{S_{\mathrm{UP}}}
\newcommand{\SDN}{S_{\mathrm{DN}}}
\newcommand{\IUP}{\mathcal{I}_{\mathrm{UP}}}
\newcommand{\DUP}{\mathcal{D}_{\mathrm{UP}}}
\newcommand{\IDN}{\mathcal{I}_{\mathrm{DN}}}
\newcommand{\DDN}{\mathcal{D}_{\mathrm{DN}}}
\newcommand{\ZUP}{Z_{\mathrm{UP}}}
\newcommand{\ZDN}{Z_{\mathrm{DN}}}

\title[Expanded Version: Bresinsky's problem (1975) for three equal-step pairs]{Expanded Version of ``Bresinsky's problem (1975) has an affirmative answer for three equal-step pairs''}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle
\thispagestyle{empty}
\vspace{-26pt}
\begin{center}
\footnotesize \href{https://doi.org/10.5281/zenodo.24633639}{November 30, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DTJMF.RSSJK}{mathpreprints.org/DTJMF.RSSJK}
\end{center}
\vspace{-4pt}
\begin{center}
\footnotesize\textbf{NOTE:} This is an expanded version of the more focused article~\cite{GoelBFocused}: \url{https://hexagonmath.org/2611.01489}
\end{center}
\vspace{-12pt}

\begin{abstract}
A numerical semigroup $H = \langle g_0, \dots, g_{e-1} \rangle \subseteq \N$ of embedding dimension $e$ is \emph{symmetric} if its Frobenius number $F = F(H)$ (the largest integer not in $H$) satisfies $z \in H \iff F - z \notin H$ for every integer $z \in \Z$---equivalently, over any field $\kk$, the semigroup ring $\kk[H] = \kk[t^{g_0}, \dots, t^{g_{e-1}}]$ is Gorenstein. Bresinsky (1975) proved that the minimal presentation cardinality $\rho(H)$ (the fewest equations between sums of generators from which all other equations follow) is at most $5$ for all symmetric $4$-generated numerical semigroups and asked whether $S(e) := \sup\{\rho(H) : H \text{ symmetric},\; \edim(H) = e\}$ is finite for every $e$. In companion papers, we showed that the answer is affirmative for $e = 5$ ($S(5) \le 60$ proved without a computer; $S(5) \le 41$ with a computer check) and negative for every $e \ge 8$ ($S(e) = \infty$), leaving only $e \in \{6, 7\}$ open.

In $e = 8$, our family with unbounded $\rho$ consists of four generator pairs sharing a common positive difference $\delta$, raising the question of whether three equal-step pairs already produce unbounded presentations in embedding dimension $e = 6$. We prove without computer assistance (here and in the focused version) that they do not: every symmetric $6$-generated numerical semigroup with $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$ satisfies $\rho(H) \le 249$ (whereas the largest value we have found is $22$). Call $h \in H$ a \emph{Betti element} when a new relation is needed there, meaning that the generators usable in factorizations of $h$ split into two or more connected components in its Rosales graph (where two usable generators are joined if they appear together in a factorization of $h$). We prove two sharp bounds: at most $3$ \emph{three-pair Betti elements} have all three matched pairs $\{g_0, g_1\}, \{g_2, g_3\}, \{g_4, g_5\}$ as separate components of their Rosales graph, and every contiguous step-$\delta$ run $h, h + \delta, h + 2\delta, \dots$ of elements whose Rosales graphs each have the same two matched pairs as their only components has \emph{run length} at most $3$.

Beyond the focused version, this expanded version proves four computer-free extensions for symmetric $6$-generated numerical semigroups. First, if two pairs share step $\delta > 0$ and the third satisfies $q g_5 - p g_4 = \delta$, where $p, q$ are the $5$-generator gcds omitting $g_4, g_5$ respectively, then $\gcd(p, q) = 1$, and dividing $g_0, \dots, g_3$ by $p q$, $g_4$ by $q$, and $g_5$ by $p$ reduces to the equal-step theorem (or embedding dimension $4$--$5$), keeping $\rho(H) \le 249$ independently of $p, q$. Second and third, weighting one lower or upper generator ($g_1 - D g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$ or $g_1 - g_0 = g_3 - g_2 = D g_5 - g_4 = \delta > 0$, $D \ge 1$) yields $\rho(H) \le 37 D + 336$ and $\rho(H) \le 36 D + 333$, respectively, each with $D$-independent caps of at most $8$ three-pair Betti elements and run length at most $4$. Fourth, under symmetry and $g_1 - g_0 = g_3 - g_2 = \delta > 0$ (equivalently $g_0 + g_3 = g_1 + g_2$) with $g_4, g_5$ arbitrary, at most $72$ Betti elements have $\{g_0, g_1\}$ and $\{g_2, g_3\}$ as separate Rosales-graph components (at most $64$ using only $g_0, \dots, g_3$), at most $91$ occur across both equal-difference pairings $(\{g_0, g_1\}, \{g_2, g_3\})$ and $(\{g_0, g_2\}, \{g_1, g_3\})$ (allowing extra components on $\{g_4, g_5\}$), and at most $92$ including the third pairing $(\{g_0, g_3\}, \{g_1, g_2\})$ (which adds at most $g_0 + g_3$); moreover, every straight, pure step-$\delta$ run with unique pair representations has length at most $4$ (versus $5$ without symmetry), while bounding all of $\rho(H)$ remains open.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.5}{6.2}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_bresinsky-1975-problem-e6-equal-step/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-30, 15:57 UTC} --- v1.03: \href{https://doi.org/10.5281/zenodo.24633639}{doi:10.5281/zenodo.24633639} (latest \href{https://doi.org/10.5281/zenodo.24633638}{24633638}) $\cdot$ \href{https://hexagonmath.org/2611.01490}{Hexagon 2611.01490}
\item \textbf{2026-12-02, 00:43 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24734406}{doi:10.5281/zenodo.24734406}
\item \textbf{2026-12-24, 01:05 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25585147}{doi:10.5281/zenodo.25585147} $\cdot$ \href{https://github.com/david44hello/paper_bresinsky-1975-problem-e6-equal-step/tree/expanded-v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_bresinsky-1975-problem-e6-equal-step/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000062} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000062&version=1} registers 5 selected statements, covering presentation-size existence and~Theorem~1.1, on tag \url{https://github.com/david44hello/paper_bresinsky-1975-problem-e6-equal-step/tree/v2.02/lean} ). All 55 checked statements (covering 56 mapped claims: Theorem~1.1, all supporting lemmas, propositions, corollaries, theorems, and explicit semigroup witnesses of~Sections~2--7, and the foundational Rosales and Herzog theorems) are proved unconditionally using only Lean's three standard axioms. All additional expanded-edition results (Sections~8--11 on simultaneous exterior divisor reduction, the lower- and upper-weighted step families, and the general single four-sum bounds) and open~Conjecture~12.1 are not formalized in Lean.}
}
\setcounter{footnote}{2}

\section{Introduction}

\begin{figure}[p]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  scale=0.855, transform shape,
  box/.style={draw=black!65, rounded corners=2.5pt, inner sep=2.5pt, align=center},
  hdr/.style={font=\footnotesize\bfseries, align=center}
]
\definecolor{knownGreen}{RGB}{176,220,178}
\definecolor{newGreen}{RGB}{34,122,68}
\definecolor{midGreen}{RGB}{98,176,118}
\definecolor{partialAmber}{RGB}{246,214,132}
\definecolor{failRed}{RGB}{192,52,46}
\definecolor{openGrey}{RGB}{224,226,230}
\definecolor{accentBlue}{RGB}{44,98,162}

\node[fill=knownGreen, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg1) at (0.0, 20.62) {};
\node[right=4pt of lg1, anchor=west] {Previously known};
\node[fill=newGreen, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg2) at (4.35, 20.62) {};
\node[right=4pt of lg2, anchor=west] {Full bound $\le 249$ (Secs.~\ref*{sec:prelim}--\ref*{sec:divisor_red})};
\node[fill=midGreen, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg3) at (10.10, 20.62) {};
\node[right=4pt of lg3, anchor=west] {Linear in $D$ (Secs.~\ref*{sec:lower_weighted}--\ref*{sec:upper_weighted})};

\node[fill=partialAmber, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg4) at (0.0, 20.08) {};
\node[right=4pt of lg4, anchor=west] {Partial / paired-slot (Sec.~\ref*{sec:general_4sum})};
\node[fill=failRed, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg5) at (5.85, 20.08) {};
\node[right=4pt of lg5, anchor=west] {Fails ($S(e) = \infty$)};
\node[fill=openGrey, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg6) at (10.10, 20.08) {};
\node[right=4pt of lg6, anchor=west] {Open};

\node[hdr, anchor=west] at (-0.25, 19.34) {(a) Before and after on Bresinsky's problem (1975) across embedding dimensions $e$};

\node[font=\footnotesize\bfseries, anchor=east, text=black!75] at (0.95, 18.36) {Before};
\node[box, fill=knownGreen, minimum width=1.36cm, minimum height=1.06cm] at (1.72, 18.36) {\textbf{$e = 3$}\\[-1pt]{\scriptsize $S(3) = 2$}};
\node[box, fill=knownGreen, minimum width=1.36cm, minimum height=1.06cm] at (3.20, 18.36) {\textbf{$e = 4$}\\[-1pt]{\scriptsize $S(4) = 5$}};
\node[box, fill=knownGreen, minimum width=2.12cm, minimum height=1.06cm] at (5.06, 18.36) {\textbf{$e = 5$}\\[-1pt]{\scriptsize $S(5) \le 60$~\cite{GoelFocused}}\\[-1pt]{\scriptsize ($\le 41$~\cite{GoelExp})}};
\node[box, fill=openGrey, draw=black!70, minimum width=4.36cm, minimum height=1.06cm] (b_e6) at (8.42, 18.36) {\textbf{$e = 6$: Open}\\[-1pt]{\scriptsize no uniform bound for}\\[-1pt]{\scriptsize $3$ equal-step pairs}};
\node[box, fill=openGrey, minimum width=1.18cm, minimum height=1.06cm] at (11.31, 18.36) {\textbf{$e = 7$}\\[-1pt]{\scriptsize Open}};
\node[box, fill=failRed, text=white, minimum width=2.24cm, minimum height=1.06cm] at (13.14, 18.36) {\textbf{$e \ge 8$}\\[-1pt]{\scriptsize $S(e) = \infty$~\hypersetup{citecolor=white}\cite{GoelFocused}}};

\node[font=\footnotesize\bfseries, anchor=east, text=newGreen!90!black] at (0.95, 16.78) {After};
\node[box, fill=knownGreen, minimum width=1.36cm, minimum height=1.22cm] at (1.72, 16.78) {\textbf{$e = 3$}\\[-1pt]{\scriptsize $S(3) = 2$}};
\node[box, fill=knownGreen, minimum width=1.36cm, minimum height=1.22cm] at (3.20, 16.78) {\textbf{$e = 4$}\\[-1pt]{\scriptsize $S(4) = 5$}};
\node[box, fill=knownGreen, minimum width=2.12cm, minimum height=1.22cm] at (5.06, 16.78) {\textbf{$e = 5$}\\[-1pt]{\scriptsize $S(5) \le 60$~\cite{GoelFocused}}\\[-1pt]{\scriptsize ($\le 41$~\cite{GoelExp})}};

\begin{scope}
  \clip[rounded corners=2.5pt] (6.24, 16.10) rectangle (10.60, 17.46);
  \fill[openGrey] (6.24, 16.96) rectangle (10.60, 17.46);
  \fill[newGreen] (6.24, 16.10) rectangle (10.60, 16.96);
\end{scope}
\draw[draw=black!85, line width=1.1pt, rounded corners=2.5pt] (6.24, 16.10) rectangle (10.60, 17.46);
\draw[black!55, line width=0.5pt] (6.24, 16.96) -- (10.60, 16.96);
\node[font=\scriptsize\bfseries, text=black!85] at (8.42, 17.21) {$e = 6$: general case open};
\node[font=\scriptsize\bfseries, text=white, align=center] at (8.42, 16.53) {$3$ equal-step pairs: $\rho \le 249$\\[-1pt]{\scriptsize (Theorem~\ref*{thm:main})}};

\node[box, fill=openGrey, minimum width=1.18cm, minimum height=1.22cm] at (11.31, 16.78) {\textbf{$e = 7$}\\[-1pt]{\scriptsize Open}};
\node[box, fill=failRed, text=white, minimum width=2.24cm, minimum height=1.22cm] at (13.14, 16.78) {\textbf{$e \ge 8$}\\[-1pt]{\scriptsize $S(e) = \infty$~\hypersetup{citecolor=white}\cite{GoelFocused}}};

\draw[->, >=stealth, line width=1.2pt, newGreen] (8.42, 17.80) -- (8.42, 17.42);

\node[hdr, anchor=west] at (-0.25, 15.66) {(b) Why three equal-step pairs ($e = 6$) cannot diverge like four pairs ($e = 8$), and where they sit in $e = 6$};

\node[box, fill=openGrey, draw=black!60, minimum width=14.50cm, minimum height=0.56cm, anchor=south west] at (0.05, 14.78) {};
\node[font=\scriptsize, align=center, text=black!85] at (7.30, 15.06) {\textbf{Before:} four pairs ($e = 8$) diverge~\cite{GoelFocused,GoelExp}; no uniform bound on $\rho(H)$ was known for the $e = 6$ families below};
\draw[->, >=stealth, line width=1.1pt, newGreen] (3.575, 14.74) -- (3.575, 14.16);
\draw[->, >=stealth, line width=1.1pt, newGreen] (10.975, 14.74) -- (10.975, 14.16);
\node[font=\scriptsize\bfseries, text=newGreen!90!black, anchor=west] at (3.72, 14.45) {After: why $3$ pairs stop};
\node[font=\scriptsize\bfseries, text=newGreen!90!black, anchor=west] at (11.12, 14.45) {After: nested $e = 6$ map};

\begin{scope}[shift={(0.05, 8.20)}]
  \node[box, fill=failRed!10, draw=failRed!80, line width=0.9pt, minimum width=7.05cm, minimum height=2.76cm, anchor=south west] at (0, 3.12) {};
  \node[font=\footnotesize\bfseries, text=failRed!90!black, anchor=north west] at (0.20, 5.76) {Four equal-step pairs ($e = 8$, $H_8(m)$~\cite{GoelFocused,GoelExp})};
  \node[font=\scriptsize, align=flush left, text width=6.60cm, anchor=north west, text=black!88] at (0.20, 5.22) {
    The four odd-indexed generators $g_1, g_3, g_5, g_7$ admit a balanced two-against-two equation ($g_3 + g_5 = g_1 + g_7$):\\[3pt]
    $\bullet$ Repeating it creates arbitrarily long runs of Betti elements;\\[1.5pt]
    $\bullet$ Result: $\rho(H_8(m)) = 10m + 9 \to \infty$ (so $S(8) = \infty$).
  };

  \node[box, fill=newGreen!12, draw=newGreen, line width=1.1pt, minimum width=7.05cm, minimum height=2.92cm, anchor=south west] at (0, -0.02) {};
  \node[font=\footnotesize\bfseries, text=newGreen!90!black, anchor=north west] at (0.20, 2.78) {Three equal-step pairs ($e = 6$, Secs.~\ref*{sec:prelim}--\ref*{sec:AA})};
  \node[font=\scriptsize, align=flush left, text width=6.60cm, anchor=north west, text=black!88] at (0.20, 2.24) {
    Among three odd-indexed generators $g_1, g_3, g_5$, every minimal equation isolates one generator on one side:\\[3pt]
    $\bullet$ No $2$-vs-$2$ step; runs hit boundary barriers in $\le 3$ terms;\\[1.5pt]
    $\bullet$ Sharp $K_{\max} \le 3$, $M_3 \le 3 \implies \rho(H) \le 249$ (Thm.~\ref*{thm:main}).
  };
\end{scope}

\begin{scope}[shift={(7.40, 8.20)}]
  \node[box, fill=openGrey, minimum width=7.15cm, minimum height=5.90cm, anchor=south west] at (0, -0.02) {};
  \node[font=\footnotesize\bfseries, anchor=north west, text=black!85] at (0.20, 5.76) {All symmetric $e = 6$ (general): \textbf{OPEN}};

  \node[box, fill=partialAmber!85, minimum width=6.75cm, minimum height=4.84cm, anchor=south west] at (0.20, 0.14) {};
  \node[font=\scriptsize\bfseries, anchor=north west, text width=6.35cm, align=flush left, text=black!85] at (0.36, 4.88) {Single four-sum ($g_0{+}g_3 = g_1{+}g_2$, arb.\ $g_4, g_5$; Sec.~\ref*{sec:general_4sum}):\\[-1pt]{\normalfont paired-slot relations bounded; total $\rho$ still open}};

  \node[box, fill=midGreen!75, minimum width=6.35cm, minimum height=3.48cm, anchor=south west] at (0.40, 0.30) {};
  \node[font=\scriptsize\bfseries, anchor=north west, text width=5.95cm, align=flush left, text=black!90] at (0.56, 3.70) {One weighted pair ($D \ge 1$; Secs.~\ref*{sec:lower_weighted}--\ref*{sec:upper_weighted}):\\[2pt]{\normalfont $g_0$ weighted: $\rho \le 37D{+}336$;\; $g_5$: $\rho \le 36D{+}333$}};

  \node[box, fill=newGreen, text=white, draw=black!75, line width=1pt, minimum width=5.95cm, minimum height=2.04cm, anchor=south west] at (0.60, 0.46) {};
  \node[text=white, text width=5.65cm, align=center] at (3.575, 1.48) {
    {\footnotesize\bfseries Three Equal-Step Pairs (Secs.~\ref*{sec:prelim}--\ref*{sec:AA})}\\[2pt]
    {\scriptsize $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$\\(+ divisor lifts, Sec.~\ref*{sec:divisor_red})\\[2pt]
    \textbf{Full $\rho(H) \le 249$}\quad (sharp $K_{\max} \le 3$, $M_3 \le 3$)}
  };
\end{scope}

\node[hdr, anchor=west] at (-0.25, 7.42) {(c) Inside three equal-step pairs ($e = 6$): the four counts adding to $249$, and maximum run length $K$};

\begin{scope}[shift={(0.05, 0.55)}]
  \node[box, fill=openGrey, draw=black!60, minimum width=7.05cm, minimum height=0.64cm, anchor=south west] at (0, 5.75) {};
  \node[font=\scriptsize, align=center, text=black!85] at (3.525, 6.07) {\textbf{Before:} no uniform bound known on $\rho(H)$};

  \draw[->, >=stealth, line width=1.1pt, newGreen] (3.525, 5.72) -- (3.525, 5.28);
  \node[font=\footnotesize\bfseries, anchor=west, text=newGreen!90!black] at (0, 5.00) {After (Thm.~\ref*{thm:main}): four buckets ($\le 249$):};

  \node[anchor=west, font=\scriptsize] at (0, 4.34) {Non-matched types + $3$ special $4$-sums (Sec.~\ref*{sec:nonmatched})};
  \fill[accentBlue!75, rounded corners=1.5pt] (0, 3.80) rectangle (1.98, 4.12);
  \node[right, font=\scriptsize\bfseries] at (2.04, 3.96) {$\le 60$};

  \node[anchor=west, font=\scriptsize] at (0, 3.30) {Two-pair slots $\{2i,2i{+}1\}\mid\{2j,2j{+}1\}$ (Sec.~\ref*{sec:walk_c6})};
  \fill[accentBlue!75, rounded corners=1.5pt] (0, 2.76) rectangle (2.67, 3.08);
  \node[right, font=\scriptsize\bfseries] at (2.73, 2.92) {$\le 27 K_{\max} \le 81$};

  \node[anchor=west, font=\scriptsize] at (0, 2.26) {Pair-quadruple slots $\{2i,2i{+}1\}\mid\text{rest}$ (Sec.~\ref*{sec:walk_c6})};
  \fill[accentBlue!75, rounded corners=1.5pt] (0, 1.72) rectangle (3.37, 2.04);
  \node[right, font=\scriptsize\bfseries] at (3.43, 1.88) {$\le 27 K_{\max} + 21 \le 102$};

  \node[anchor=west, font=\scriptsize] at (0, 1.22) {Three-pair $\{0,1\}\mid\{2,3\}\mid\{4,5\}$ (Sec.~\ref*{sec:three_pair})};
  \fill[accentBlue!75, rounded corners=1.5pt] (0, 0.68) rectangle (0.20, 1.00);
  \node[right, font=\scriptsize\bfseries] at (0.28, 0.84) {$\le 2 M_3 \le 6$ (sharp)};

  \draw[thick, black!60] (0, 0.36) -- (6.5, 0.36);
  \node[anchor=west, font=\footnotesize\bfseries, text=newGreen] at (0, 0.04) {Total: $\rho(H) \le 60 + 81 + 102 + 6 = 249$};
\end{scope}

\begin{scope}[shift={(7.40, 0.55)}]
  \node[box, fill=openGrey, draw=black!60, minimum width=7.15cm, minimum height=0.64cm, anchor=south west] at (0, 5.75) {};
  \node[font=\scriptsize, align=center, text=black!85] at (3.575, 6.07) {\textbf{Before:} no bound on run length $K$};

  \draw[->, >=stealth, line width=1.1pt, newGreen] (3.575, 5.72) -- (3.575, 5.28);
  \node[font=\footnotesize\bfseries, anchor=west, text=newGreen!90!black] at (0, 5.00) {After (Secs.~\ref*{sec:CBA_BB}--\ref*{sec:AA}): max run length ($K_{\max} \le 3$):};

  \node[font=\scriptsize\bfseries, text=black!75] at (4.35, 4.58) {Why the run stops at its upper end};
  \node[font=\scriptsize\bfseries] at (2.55, 4.22) {Type \textup{A}};
  \node[font=\scriptsize\bfseries] at (4.35, 4.22) {Type \textup{B}};
  \node[font=\scriptsize\bfseries] at (6.15, 4.22) {Type \textup{C}};

  \node[font=\scriptsize\bfseries, text=black!75, rotate=90] at (0.18, 2.52) {Lower end stop};
  \node[font=\scriptsize\bfseries, anchor=east] at (1.58, 3.50) {Type \textup{A}};
  \node[font=\scriptsize\bfseries, anchor=east] at (1.58, 2.52) {Type \textup{B}};
  \node[font=\scriptsize\bfseries, anchor=east] at (1.58, 1.54) {Type \textup{C}};

  \node[box, fill=newGreen, text=white, minimum width=1.68cm, minimum height=0.84cm] at (2.55, 3.50) {\textbf{$K \le 3$}\\[-1pt]{\scriptsize sharp (Sec.~\ref*{sec:AA})}};
  \node[box, fill=newGreen, text=white, minimum width=1.68cm, minimum height=0.84cm] at (4.35, 3.50) {\textbf{$K \le 3$}\\[-1pt]{\scriptsize sharp (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (6.15, 3.50) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};

  \node[box, fill=newGreen, text=white, minimum width=1.68cm, minimum height=0.84cm] at (2.55, 2.52) {\textbf{$K \le 3$}\\[-1pt]{\scriptsize sharp (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=midGreen, text=white, minimum width=1.68cm, minimum height=0.84cm] at (4.35, 2.52) {\textbf{$K \le 2$}\\[-1pt]{\scriptsize sharp (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (6.15, 2.52) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};

  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (2.55, 1.54) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (4.35, 1.54) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (6.15, 1.54) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};

  \node[font=\scriptsize, align=left, anchor=west, text=black!85] at (0.0, 0.56) {
    $K$ = number of terms in a run $h, h+\delta, \dots, h+(K-1)\delta$.\\[1pt]
    \textup{A}: missing pair enters;\quad \textup{B}: single-generator multiple;\quad \textup{C}: inter-pair edge.
  };
\end{scope}

\end{tikzpicture}
\caption{Before-and-after landscape of Bresinsky's problem (1975) in embedding dimension $e = 6$ (the color legend applies to Panels~(a)--(b)). (a)~Before and after across embedding dimensions $e$: Theorem~\ref{thm:main} proves $\rho(H) \le 249$ for three equal-step pairs, while the unrestricted problems in $e = 6$ and $e = 7$ remain open; $S(e)$ is finite for $e \le 5$~\cite{H70,B75a,GoelFocused,GoelExp} and infinite for $e \ge 8$~\cite{GoelFocused,GoelExp} (at $e = 8$ through the $4$-pair family $H_8(m)$). (b)~Left: why three equal-step pairs ($e = 6$) lack the balanced two-against-two equation behind divergence at $e = 8$; right: the nested symmetric $e = 6$ families---Sections~\ref{sec:prelim}--\ref{sec:AA} settle three equal-step pairs (and Section~\ref{sec:divisor_red} its divisor lifts); Sections~\ref{sec:lower_weighted}--\ref{sec:upper_weighted} give bounds linear in $D$; Section~\ref{sec:general_4sum} bounds paired slots only; general symmetric $e = 6$ stays open (Figure~\ref{fig:b_extensions}, Remark~\ref{rem:scope}). (c)~Inside constant-step $e = 6$: the four counts (drawn to scale) adding up to $\rho(H) \le 249$, and the run-length limits $K \le 1, 2, 3$ across all $9$ pairs of lower/upper stop types (\textup{A}, \textup{B}, \textup{C}), attained for \textup{AA}, \textup{AB}, \textup{BA}, and \textup{BB}.}
\label{fig:b_survey}
\end{figure}

Let $H = \langle g_0, \dots, g_{e-1} \rangle \subseteq \N$ be the set of all sums $a_0 g_0 + \dots + a_{e-1} g_{e-1}$ with integers $a_i \ge 0$ (for example, $\langle 3, 5 \rangle = \{0, 3, 5, 6, 8, 9, 10, \dots\}$). It is a \emph{numerical semigroup} of \emph{embedding dimension} $\edim(H) = e$ when $g_0, \dots, g_{e-1}$ are distinct positive integers with $\gcd(g_0, \dots, g_{e-1}) = 1$ and no generator is a nonnegative integer combination of the others. A \emph{relation} of $H$ is an equality $\sum a_i g_i = \sum b_i g_i$ with nonnegative integers $a_i, b_i$; let $\rho(H)$ denote the cardinality of a minimal presentation of $H$---the fewest relations from which all other relations follow (equivalently, over any field $\kk$, the minimum number of binomial generators of the defining toric ideal of the affine monomial curve ring $\kk[H] = \kk[t^{g_0}, \dots, t^{g_{e-1}}]$). The semigroup $H$ is \emph{symmetric} if its Frobenius number $F(H) := \max(\Z \setminus H)$ satisfies $z \in H \iff F(H) - z \notin H$ for every $z \in \Z$, which by Kunz's theorem~\cite{K70} holds if and only if $\kk[H]$ is Gorenstein.

In 1975, Henrik Bresinsky~\cite{B75a,B75b} posed \emph{Bresinsky's problem}~\cite{B75a} (highlighted as Problem~17 in Moscariello and Sammartano's open-problems survey~\cite{MS25b}, where it is described as ``arguably the oldest open problem in the theory of numerical semigroups''): is
\[
S(e) := \sup\{\rho(H) : H \text{ symmetric},\; \edim(H) = e\} < \infty
\]
for every $e \ge 2$? Alongside Herzog's classical bound $S(3) = 2$~\cite{H70}, Bresinsky~\cite{B75a,B75b} proved a striking dichotomy in embedding dimension $e = 4$: although $\rho$ is unbounded among arbitrary $4$-generated numerical semigroups, symmetry forces $\rho(H) \in \{3, 5\}$, giving $S(4) = 5$. In the first open dimension $e = 5$, Bresinsky~\cite{B79} proved the sharp partial affirmative bound $\rho(H) \le 13$ whenever four distinct generators satisfy a four-sum relation $g_i + g_j = g_k + g_\ell$ (see also~\cite[Theorem~12]{MS25b}), noting that such a relation appeared in all examples then known to him with arbitrarily large minimal presentations~\cite[p.~161]{B79}. In our posted companion preprints~\cite{GoelFocused,GoelExp}, we settled Bresinsky's problem affirmatively for all symmetric $e = 5$ semigroups, proving $S(5) \le 60$ computer-free~\cite[Theorem~1.5]{GoelFocused} and $S(5) \le 41$ computer-certified~\cite[Theorem~1.7 and Section~8]{GoelExp}, and negatively for all $e \ge 8$, proving $S(e) = \infty$~\cite[Theorem~1.1]{GoelFocused}.

Only two dimensions remain between uniform finiteness and unbounded divergence: $e = 6$ and $e = 7$. The $e = 8$ counterexample family $H_8(m)$ ($m \ge 2$)~\cite[Theorem~1.1]{GoelFocused} splits its eight generators into four pairs sharing a common positive step $g_{2i+1} - g_{2i} = \delta$. Its unbounded minimal presentation cardinality $\rho(H_8(m)) = 10m + 9$~\cite[Theorem~1.6 and Section~7]{GoelExp} arises from arbitrarily long step-$\delta$ runs of Betti elements (the elements of $H$ where new relations are needed). This poses a natural test in dimension $e = 6$: can three equal-step pairs $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$---or three pairs with one generator weighted by an integer $D \ge 1$, or two equal-step pairs alongside two arbitrary generators $g_4, g_5$---already support arbitrarily long runs? The underlying geometric obstruction is clean: with four pairs at $e = 8$, the four odd-indexed generators $g_1, g_3, g_5, g_7$ can satisfy a balanced two-against-two equation $g_3 + g_5 = g_1 + g_7$ (relation vector $(-1, +1, +1, -1)$), and repeating it produces arbitrarily long runs. With three pairs at $e = 6$, every minimal equation among the three odd-indexed generators $g_1, g_3, g_5$ isolates one generator on one side (sign pattern $(-, +, +)$ or $(-, +, 0)$ up to order and sign), so there is no two-against-two step to repeat; in the proof this is what forces every run against the coordinate axes after at most three terms.

Call a $6$-generated numerical semigroup $H$ \emph{constant-step} (or \emph{three-pair equal-step}) if its minimal generating set can be labelled as $\{g_0, g_1, g_2, g_3, g_4, g_5\}$ (not necessarily increasing as a $6$-tuple) so that
\[
g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0.
\]
The family includes the semigroups generated by six integers in arithmetic progression, whose minimal graded free resolutions are known explicitly~\cite{GSS13}; the three pairs in Theorem~\ref{thm:main} need not form a progression. Let $S_{\mathrm{CS}}(6) := \sup\{\rho(H) : H \text{ symmetric, constant-step, } \edim(H) = 6\}$. For each nonzero element (or \emph{degree}) $h \in H \setminus \{0\}$, its \emph{Rosales graph} $G_h$ has vertex set $V_h := \{i \in \{0, \dots, 5\} : h - g_i \in H\}$ with an edge $i \sim j$ ($i \ne j$) whenever $h - g_i - g_j \in H$, and $h$ is a \emph{Betti element} if $G_h$ has $c(h) \ge 2$ connected components (Section~\ref{sec:prelim}). Call $\{0, 1\}, \{2, 3\}, \{4, 5\}$ the \emph{matched pairs}, call one concrete component partition of $G_h$ (such as $\{0, 1\} \mid \{4, 5\}$) a \emph{slot}, and call any edge between two distinct matched pairs an \emph{inter-pair edge} (a \emph{mixed inter-pair edge} when joining an even and an odd index). A \emph{two-pair Betti element} has $G_h$ partitioned as two isolated matched pairs $\{2i, 2i+1\} \mid \{2j, 2j+1\}$, and a \emph{three-pair Betti element} has partition $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$; let $M_3(H)$ be the number of three-pair Betti elements. A \emph{two-pair walk} (a \emph{run} in the abstract and in Figure~\ref{fig:b_survey}) is a maximal contiguous step-$\delta$ run $h_1, h_1 + \delta, \dots, h_1 + (K - 1)\delta$ of two-pair Betti elements in the same slot, and $K_{\max}(H)$ denotes the maximum length $K$ of any such walk (with $K_{\max}(H) = 0$ if none exist).

For a maximal two-pair walk $h_1, \dots, h_K$ in slot $\{0, 1\} \mid \{4, 5\}$ (with absent pair $\{2, 3\}$), put $h_0 := h_1 - \delta$ and $h_{K+1} := h_K + \delta$. In plain words, the walk ends because the missing pair becomes usable there (\textup{A}), because an inter-pair edge joins the two occupied pairs (\textup{C}), or, otherwise, because the boundary element is a multiple of a single generator (\textup{B}). Formally, each endpoint stops for one of three mutually exclusive reasons:
\begin{itemize}
\item \emph{Type~\textup{A} (exterior stop):} $h_0 - g_3 \in H$ at the lower end (called \emph{bottom-\textup{A}-stopped}; note $h_0 - g_2 = h_1 - g_3 \notin H$), respectively $h_{K+1} - g_2 \in H$ at the upper end (called \emph{top-\textup{A}-stopped}; note $h_{K+1} - g_3 = h_K - g_2 \notin H$);
\item \emph{Type~\textup{C} (inter-pair edge stop):} not Type~\textup{A}, and $G_{h_0}$ (resp.\ $G_{h_{K+1}}$) has an inter-pair edge between $\{0, 1\}$ and $\{4, 5\}$;
\item \emph{Type~\textup{B} (pure-power boundary stop):} neither Type~\textup{A} nor Type~\textup{C} (so by maximality one occupied pair hits a multiple of a single generator at $h_0$ or $h_{K+1}$).
\end{itemize}
In the other two-pair slots, the even and odd generators of the absent pair take the places of $g_2$ and $g_3$.

Figure~\ref{fig:b_survey} places our constant-step theorem inside the broader Bresinsky landscape, Table~\ref{tab:b_summary} summarizes the proved bounds behind Theorem~\ref{thm:main} and, for each bound marked sharp, explicit semigroups attaining it, and Figure~\ref{fig:b_extensions} displays the hierarchy of the symmetric $e = 6$ regimes treated in this expanded version.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Component / Walk Type} & \textbf{Proved Bound} & \textbf{Proof or attaining example ($\langle g_0, \dots, g_5 \rangle$, $\delta$, $F$)} & \textbf{Ref.} \\
\midrule
\multicolumn{4}{@{}l}{\emph{(1) Four presentation-budget counts adding up to $249$}} \\
Non-matched + $3$ special $4$-sums & $\Delta\rho \le 60$ & Across all $10$ non-matched partition types & Sec.~\ref{sec:nonmatched} \\
Two-pair ($\{2i,2i{+}1\}\mid\{2j,2j{+}1\}$) & $\Delta\rho \le 27 K_{\max} \le 81$ & $\le 3$ chains/slot, $\le 3$ walks/chain & Prop.~\ref{prop:twopair_budget} \\
Pair-quadruple ($\{2i,2i{+}1\}\mid\text{rest}$) & $\Delta\rho \le 27 K_{\max} + 21 \le 102$ & $3$-way reduction to two-pair walks & Thm.~\ref{thm:c6_sharp} \\
Three-pair $M_3(H)$ & $M_3 \le 3$ ($\Delta\rho \le 6$, sharp) & $\langle 112, 143, 80, 111, 140, 171 \rangle$, $\delta=31$, $F=881$ & Thm.~\ref{thm:o12_sharp} \\
\midrule
\multicolumn{4}{@{}l}{\emph{(2) Maximum length $K$ of a two-pair walk (giving $K_{\max} \le 3$)}} \\
Walk with \textup{C}-stop (5 types) & $K \le 1$ & All \textup{CC}, \textup{CA}, \textup{AC}, \textup{CB}, \textup{BC} & Prop.~\ref{prop:c_kill} \\
\textup{BB} walk (doubly boundary) & $K \le 2$ (sharp) & $\langle 40, 79, 114, 153, 24, 63 \rangle$, $\delta=39$, $F=323$ & Prop.~\ref{prop:bb_sharp} \\
\textup{BA} / \textup{AB} walk (half-stopped) & $K \le 3$ (sharp) & \textup{BA}: $\langle 112,125,132,145,64,77 \rangle$, $\delta=13$, $F=707$ & Prop.~\ref{prop:ba_sharp} \\
 & & \textup{AB}: $\langle 57,64,77,84,73,80 \rangle$, $\delta=7$, $F=407$ & Prop.~\ref{prop:ba_sharp} \\
\textup{AA} walk (doubly exterior) & $K \le 3$ (sharp) & $\langle 80, 91, 88, 99, 100, 111 \rangle$, $\delta=11$, $F=605$ & Thm.~\ref{thm:aa_sharp} \\
\midrule
\textbf{Global constant-step bound} & \textbf{$\rho(H) \le 249$} & \textbf{Unconditional, computer-free ($S_{\mathrm{CS}}(6) \le 249$)} & \textbf{Thm.~\ref{thm:main}} \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Summary of the four presentation-budget counts ($\Delta\rho$ denotes each bucket's contribution to $\rho(H)$), the walk-length and three-pair ceilings, and, for each bound marked sharp, an explicit semigroup attaining it (we do not claim that $249$ is attained).}
\label{tab:b_summary}
\end{table}

\needspace{12\baselineskip}
\begin{theorem}[Uniform finiteness for three equal-step pairs in $e = 6$]\label{thm:main}
Let $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle$ be any symmetric $6$-generated numerical semigroup whose minimal generators satisfy $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$. Then:
\begin{enumerate}
\item \textup{(Sharp three-pair multiplicity)} $M_3(H) \le 3$, and equality is attained.
\item \textup{(Two-pair walk ceiling across all nine stop types)} For ordered endpoint stop types $(\mathrm{lower}, \mathrm{upper})$ in $\{\textup{A}, \textup{B}, \textup{C}\}^2$: every walk with a \textup{C}-stop satisfies $K \le 1$; every \textup{BB} walk satisfies $K \le 2$ (sharp); every \textup{BA} or \textup{AB} walk satisfies $K \le 3$ (sharp); and every \textup{AA} walk satisfies $K \le 3$ (sharp). Hence $K_{\max}(H) \le 3$, and equality is attained.
\item \textup{(Global presentation bound)} The cardinality of a minimal presentation of $H$ satisfies
\begin{align*}
\rho(H) &\le 60 + 27 K_{\max}(H) + \bigl(27 K_{\max}(H) + 21\bigr) + 2 M_3(H) \\
&= 81 + 54 K_{\max}(H) + 2 M_3(H) \le 60 + 81 + 102 + 6 = 249,
\end{align*}
so in particular $S_{\mathrm{CS}}(6) \le 249$.
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  x=1cm, y=1cm,
  >=stealth,
  scale=0.95, transform shape,
  font=\footnotesize,
  box/.style={draw, rounded corners=4pt, line width=0.8pt, align=left, inner sep=6pt}
]
\definecolor{regCS}{RGB}{27,138,74}
\definecolor{regDiv}{RGB}{32,120,150}
\definecolor{regWgt}{RGB}{36,102,168}
\definecolor{regGen}{RGB}{180,115,24}

\node[box, draw=regCS!80!black, fill=regCS!12, text width=6.45cm] (B1) at (0, 3.95) {
  \textbf{\textcolor{regCS!75!black}{Core: Three Equal-Step Pairs (Secs.~\ref{sec:prelim}--\ref{sec:AA})}}\\[2pt]
  $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$\\[1pt]
  \textbf{Bound:} $\rho(H) \le 249$ ($S_{\mathrm{CS}}(6) \le 249$)\\
  \textbf{Sharp bounds:} $M_3 \le 3$, $K_{\max} \le 3$ (\textup{BB} $\le 2$, \textup{BA/AB/AA} $\le 3$)
};

\node[box, draw=regDiv!80!black, fill=regDiv!12, text width=6.55cm] (B2) at (8.40, 3.95) {
  \textbf{\textcolor{regDiv!75!black}{Ext.\ 1: Exterior Divisor Reduction (Sec.~\ref{sec:divisor_red})}}\\[2pt]
  $g_1 - g_0 = g_3 - g_2 = q g_5 - p g_4 = \delta$\\ ($p = \gcd(\text{all but } g_4),\; q = \gcd(\text{all but } g_5)$)\\[1pt]
  \textbf{Bound:} $\rho(H) \le 249$ (independent of $p, q \ge 1$)\\
  \textbf{How:} dividing out $p, q$ yields a constant-step $6$-tuple $\widetilde{T}$ generating $T := \langle \widetilde{T} \rangle$ with $\rho(H) = \rho(\widetilde{T})$ and $\edim(T) \in \{4, 5, 6\}$
};

\node[box, draw=regWgt!80!black, fill=regWgt!12, text width=6.45cm] (B3) at (0, 0.70) {
  \textbf{\textcolor{regWgt!75!black}{Ext.\ 2: Lower-Weighted Step (Sec.~\ref{sec:lower_weighted})}}\\[2pt]
  $g_1 - D g_0 = g_3 - g_2 = g_5 - g_4 = \delta$ ($D \ge 1$)\\[1pt]
  \textbf{Bound:} $\rho(H) \le 37D + 336$ ($M_3 \le 8$, $K_{\max} \le 4$)\\
  \textbf{Witnesses:} Infinitely many $D$ attain \textup{BB} $= 2$, \textup{BA} $= 3$
};

\node[box, draw=regWgt!80!black, fill=regWgt!12, text width=6.55cm] (B4) at (8.40, 0.70) {
  \textbf{\textcolor{regWgt!75!black}{Ext.\ 3: Upper-Weighted Step (Sec.~\ref{sec:upper_weighted})}}\\[2pt]
  $g_1 - g_0 = g_3 - g_2 = D g_5 - g_4 = \delta$ ($D \ge 1$)\\[1pt]
  \textbf{Bound:} $\rho(H) \le 36D + 333$ ($M_3 \le 8$, $K_{\max} \le 4$)\\
  \textbf{Witnesses:} Infinitely many $D$ attain \textup{BB} $= 2$, \textup{BA} $= 3$
};

\node[box, draw=regGen!80!black, fill=regGen!12, text width=14.95cm] (B5) at (4.20, -2.40) {
  \textbf{\textcolor{regGen!75!black}{Ext.\ 4: General Single Four-Sum $g_0 + g_3 = g_1 + g_2$ with Arbitrary Exterior $g_4, g_5$ (Sec.~\ref{sec:general_4sum})}}\\[2pt]
  \textbf{Straight, pure, unwrapped walks:} $K_{\mathrm{AA}} \le 4$ (symmetric; $K = 5$ attained by non-symmetric semigroups); $K_{\mathrm{BA}}, K_{\mathrm{AB}}, K_{\mathrm{BB}} \le 3$\\
  \textbf{Paired-slot degree caps:} $\le 64$ pure ($\{0, 1\} \mid \{2, 3\}$); $\le 72$ full slot (incl.\ triple/singleton); $\le 91$ two pairings; $\le 92$ all three pairings\\
  \textbf{Global presentation bound:} a uniform bound on all of $\rho(H)$ remains open
};

\draw[->, line width=0.9pt, black!70] (B1.east) -- node[above, align=center, font=\scriptsize] {divisor\\[-2pt]lift} (B2.west);
\draw[->, line width=0.9pt, black!70] (B1.south) -- node[left=2pt, font=\scriptsize] {weight $g_0$} (B3.north);
\draw[->, line width=0.9pt, black!70] (B1.south east) -- node[midway, fill=white, inner sep=1.5pt, font=\scriptsize] {weight $g_5$} (B4.north west);
\draw[->, line width=0.9pt, black!70] (B3.south) -- node[right=2pt, font=\scriptsize] {relabel pairs} (B5.north -| B3.south);
\draw[->, line width=0.9pt, black!70] (B4.south) -- node[right=2pt, font=\scriptsize] {drop weighted step} (B5.north -| B4.south);

\end{tikzpicture}
\caption{Hierarchy of the symmetric $e = 6$ families treated in this expanded version. Each arrow goes from a family to a wider family (not to a stronger bound): from the constant-step core (Sections~\ref{sec:prelim}--\ref{sec:AA}) to its divisor lifts (Section~\ref{sec:divisor_red}), the two one-weighted-pair families (Sections~\ref{sec:lower_weighted}--\ref{sec:upper_weighted}), and arbitrary $g_4, g_5$ under a single four-sum relation $g_0 + g_3 = g_1 + g_2$ (Section~\ref{sec:general_4sum}, reached from Extension~2 after relabelling the two unweighted pairs to $\{0, 1\}, \{2, 3\}$; here a \emph{paired slot} consists of Betti elements whose Rosales graph has two disjoint pairs inside $\{g_0, g_1, g_2, g_3\}$ as separate connected components, while a bound on all of $\rho(H)$ remains open).}
\label{fig:b_extensions}
\end{figure}

\begin{remark}[Scope and extensions proved in Sections~\ref{sec:divisor_red}--\ref{sec:general_4sum}]\label{rem:scope}
Theorem~\ref{thm:main} holds across all six relative orderings of $\{g_0, g_2, g_4\}$ and whether or not the $3$-generated subsemigroups $\langle g_1, g_3, g_5 \rangle$ and $\langle g_0, g_2, g_4 \rangle$ are complete intersections. Beyond the focused version~\cite{GoelBFocused}, Sections~\ref{sec:divisor_red}--\ref{sec:general_4sum} of this expanded version prove four computer-free extensions; in each, $H = \langle g_0, \dots, g_5 \rangle$ is a \emph{symmetric} $6$-generated numerical semigroup:
\begin{itemize}
\item \emph{Simultaneous exterior divisor reduction (Section~\ref{sec:divisor_red}, Theorem~\ref{thm:divisor_red} and Corollary~\ref{cor:divisor_family}):} if $g_1 - g_0 = g_3 - g_2 = q g_5 - p g_4 = \delta > 0$ with $\gcd(g_0, g_1, g_2, g_3, g_5) = p$ and $\gcd(g_0, g_1, g_2, g_3, g_4) = q$, then $\rho(H) \le 249$ independently of $p, q \ge 1$.
\item \emph{Lower-weighted step family (Section~\ref{sec:lower_weighted}, Theorem~\ref{thm:lower_weighted}):} for any integer $D \ge 1$ and $g_1 - D g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$ (equivalently $g_1 - g_0 = g_3 - g_2 = g_5 - D g_4 = \delta$), $\rho(H) \le 37 D + 336$ with $D$-independent caps $M_3(H) \le 8$ and $K_{\max}(H) \le 4$.
\item \emph{Mirror upper-weighted step family (Section~\ref{sec:upper_weighted}, Theorem~\ref{thm:upper_weighted}):} for any integer $D \ge 1$ and $g_1 - g_0 = g_3 - g_2 = D g_5 - g_4 = \delta > 0$, $\rho(H) \le 36 D + 333$, likewise with $M_3(H) \le 8$ and $K_{\max}(H) \le 4$.
\item \emph{General single four-sum (Section~\ref{sec:general_4sum}, Theorem~\ref{thm:general_4sum}):} for arbitrary symmetric $6$-generated semigroups with $g_1 - g_0 = g_3 - g_2 = \delta > 0$ (equivalently $g_0 + g_3 = g_1 + g_2$ after ordering) and arbitrary $g_4, g_5$, every step-$\delta$ walk that is straight (each $+\delta$ step replaces one $g_0$ by $g_1$ in the $\{g_0, g_1\}$-representation and one $g_2$ by $g_3$ in the $\{g_2, g_3\}$-representation), pure (using only $g_0, \dots, g_3$), and unwrapped (unique representation on each pair; defined in Theorem~\ref{thm:general_4sum}) obeys $K_{\mathrm{AA}} \le 4$ (versus $K = 5$ in non-symmetric semigroups) and $K \le 3$ for \textup{BA}, \textup{AB}, \textup{BB}, and \textup{C}-stopped walks, and the paired slots satisfy the degree caps $\le 64$ (pure), $\le 72$ (full slot), $\le 91$ (two competing pairings), and $\le 92$ (all three pairings); a uniform bound on all of $\rho(H)$ remains open.
\end{itemize}
\end{remark}

\subsection*{Organization}
Sections~\ref{sec:prelim}--\ref{sec:AA} present the complete constant-step proof of Theorem~\ref{thm:main} verbatim from the focused version~\cite{GoelBFocused}: setup, unique-representation (no-wrap) theorems, and box duality (Section~\ref{sec:prelim}); all $13$ admissible component partitions ($10$ non-matched) and the non-matched bound $\le 60$ (Section~\ref{sec:nonmatched}); counting two-pair and pair-quadruple elements (Section~\ref{sec:walk_c6}); sharp three-pair multiplicity $M_3(H) \le 3$ (Section~\ref{sec:three_pair}); non-\textup{AA} walk bounds (Section~\ref{sec:CBA_BB}); and \textup{AA} walks $K \le 3$ completing Theorem~\ref{thm:main} (Section~\ref{sec:AA}). Sections~\ref{sec:divisor_red}--\ref{sec:general_4sum} then prove the four extensions in order: simultaneous exterior divisor reduction (Section~\ref{sec:divisor_red}), the lower-weighted family $\rho(H) \le 37 D + 336$ (Section~\ref{sec:lower_weighted}), the mirror upper-weighted family $\rho(H) \le 36 D + 333$ (Section~\ref{sec:upper_weighted}), and the general single four-sum walk and paired-slot bounds (Section~\ref{sec:general_4sum}). Section~\ref{sec:discussion} concludes with the geometric contrast between $e = 6$ and $e = 8$, states a conjecture for the one-weighted-pair families, and lists open questions at $e = 6$ and $e = 7$.

\section{Setup: Unique Representations and Box Duality}\label{sec:prelim}

Throughout the paper, unless stated otherwise, $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle \subseteq \N$ is a symmetric $6$-generated numerical semigroup with Frobenius number $F = F(H)$ and constant positive step
\[
g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0.
\]
Note that the generators are minimal, so $\delta \notin H$ (else $g_1 = g_0 + \delta$ would be redundant), and the three four-sum identities
\begin{equation}\label{eq:foursum}
g_0 + g_3 = g_1 + g_2, \qquad g_0 + g_5 = g_1 + g_4, \qquad g_2 + g_5 = g_3 + g_4
\end{equation}
hold identically. The symmetry group $S_3 \times \Z_2$ acts on the indices $\{0, 1, 2, 3, 4, 5\}$ by permuting the three matched pairs $\{0, 1\}, \{2, 3\}, \{4, 5\}$ and by the global \emph{parity (up--down) involution} $2j \leftrightarrow 2j + 1$, which reverses the step sign $\delta \mapsto -\delta$ while preserving every constant-step algebraic relation; in particular, an argument may be mirrored by parity only when it does not rely on $\delta > 0$.

For $h \in H \setminus \{0\}$, let $Z(h) := \{x \in \N^6 : \sum_{i=0}^5 x_i g_i = h\}$ be its set of factorizations, let $\nabla_h$ be the factorization graph on $Z(h)$ (adjacent when supports intersect), and let $G_h$ be the \emph{Rosales} (or \emph{generator}) \emph{graph} with vertex set $V_h := \{i \in \{0, \dots, 5\} : h - g_i \in H\}$ and an edge $i \sim j$ ($i \ne j$) whenever $h - g_i - g_j \in H$. As in~\cite{R96,RGS09}, $\nabla_h$ and $G_h$ have canonically bijective connected components; writing $c(h)$ for their common component count, $h \in \Betti(H) \iff c(h) \ge 2$ and
\begin{equation}\label{eq:rosales_b}
\rho(H) = \sum_{h \in \Betti(H)} \bigl(c(h) - 1\bigr).
\end{equation}
We write a component partition of $G_h$ by listing its vertex sets separated by bars, e.g., $\{0, 1\} \mid \{4, 5\}$ means $V_h = \{0, 1, 4, 5\}$ with exactly two connected components $\{0, 1\}$ and $\{4, 5\}$.

\begin{lemma}[Four-Sum Edge-Collapse]\label{lem:edge_collapse}
Let $h \in H \setminus \{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$. If $G_h$ contains a mixed (opposite-parity) inter-pair edge $(2i, 2j + 1)$ with $i \ne j$, then all four vertices $\{2i, 2i + 1, 2j, 2j + 1\}$ lie in the same connected component of $G_h$.
\end{lemma}

\begin{proof}
Set $x := h - g_{2i} - g_{2j+1} = h - g_{2i+1} - g_{2j} \in H$. Since $h \ne g_{2i} + g_{2j+1}$, we have $x > 0$, so $x - g_k \in H$ for some $k \in \{0, \dots, 5\}$. Then $h - g_{2i} - g_{2j+1} - g_k \in H$ and $h - g_{2i+1} - g_{2j} - g_k \in H$, so each of $2i, 2i+1, 2j, 2j+1$ equals $k$ or is joined to $k$ in $G_h$; hence all four lie in one component.
\end{proof}

For each matched pair $\{2i, 2i+1\}$, set $S_{2i, 2i+1} := \langle g_{2i}, g_{2i+1} \rangle$, $\Gamma_i := \gcd(g_{2i}, \delta) = \gcd(g_{2i}, g_{2i+1})$, and define the primitive binary period coefficients
\[
c_{2i, 2i+1} := \frac{g_{2i+1}}{\Gamma_i}, \qquad c_{2i+1, 2i} := \frac{g_{2i}}{\Gamma_i}, \qquad \text{so } c_{2i, 2i+1}\, g_{2i} = c_{2i+1, 2i}\, g_{2i+1}.
\]
An element $x \in S_{2i, 2i+1}$ is \emph{unwrapped} if it admits a representation $a g_{2i} + b g_{2i+1}$ with $a < c_{2i, 2i+1}$ and $b < c_{2i+1, 2i}$ (which is then unique in $S_{2i, 2i+1}$); otherwise $x$ is \emph{wrapped}, meaning $x = c_{2i, 2i+1} g_{2i} + u$ for some $u \in S_{2i, 2i+1}$. On $\Gamma_i \Z$, the scaled binary semigroup $S_{2i, 2i+1} = \Gamma_i \langle g_{2i}/\Gamma_i, g_{2i+1}/\Gamma_i \rangle$ satisfies Sylvester symmetry with largest gap $\Gamma_i \tilde{F}_i := c_{2i, 2i+1} g_{2i} - g_{2i} - g_{2i+1}$: for every $y \in \Gamma_i \Z$, $y \notin S_{2i, 2i+1} \iff \Gamma_i \tilde{F}_i - y \in S_{2i, 2i+1}$.

\begin{theorem}[Universal No-Wrap for Isolated Matched Pairs]\label{thm:nowrap}
Let $H = \langle g_0, \dots, g_{2k-1} \rangle$ ($k \ge 2$) be any symmetric constant-step numerical semigroup ($g_{2j+1} - g_{2j} = \delta > 0$). Suppose $h \in H$ has no edges in $G_h$ between $\{0, 1\}$ and $\{2, \dots, 2k - 1\}$ and admits at least one factorization using a generator outside $\{0, 1\}$. Then every representation of $h$ in $S_{01} = \langle g_0, g_1 \rangle$ is unwrapped ($a < c_{01}$ and $b < c_{10}$), hence unique.
\end{theorem}

\begin{proof}
Suppose for contradiction that $h = c_{01} g_0 + u$ with $u \in S_{01}$. Write $\Gamma := \Gamma_0 = \gcd(g_0, \delta)$ and $\Gamma \tilde{F} := c_{01} g_0 - g_0 - g_1$, so $h = \Gamma\tilde{F} + g_0 + g_1 + u$.

\emph{Step 1 ($H \cap \Gamma\Z = S_{01}$ and $\Gamma \ge 2$).} Take any $x \in H \cap \Gamma\Z$ and write $x = x_{01} + x_{\mathrm{rest}}$ with $x_{01} \in S_{01}$ and $x_{\mathrm{rest}} \in \langle g_2, \dots, g_{2k-1} \rangle \cap \Gamma\Z$. If $x_{\mathrm{rest}} \notin \{0, h\}$, then $h - x_{\mathrm{rest}} \notin S_{01}$ (otherwise $h - x_{\mathrm{rest}} \in S_{01} \setminus \{0\}$ gives a cross-edge between $\{0, 1\}$ and $\{2, \dots, 2k - 1\}$ in $G_h$). By Sylvester symmetry on $\Gamma\Z$, $v := \Gamma\tilde{F} - (h - x_{\mathrm{rest}}) \in S_{01}$, whence $x_{\mathrm{rest}} = g_0 + g_1 + u + v \in S_{01}$ and $x \in S_{01}$ (and if $x_{\mathrm{rest}} = h$ then $x_{\mathrm{rest}} \in S_{01}$ already). Thus $H \cap \Gamma\Z = S_{01}$; since $\edim(H) = 2k \ge 4$, we must have $\Gamma \ge 2$.

\emph{Step 2a ($\Gamma \mid F$).} Since $F \in \Gamma\Z \setminus H = \Gamma\Z \setminus S_{01}$ and every larger multiple of $\Gamma$ lies in $H \cap \Gamma\Z = S_{01}$, $F$ is the largest gap of $S_{01}$ in $\Gamma\Z$, so $F = \Gamma\tilde{F} = h - g_0 - g_1 - u$. Pick $j \in \{2, \dots, 2k - 1\}$ with $h - g_j \in H$. Because $\{0, 1\}$ has no edges to $j$ in $G_h$, $h - g_0 - g_j \notin H$. Symmetry gives $w := F - (h - g_0 - g_j) = g_j - g_1 - u \in H$, so $g_j = g_1 + u + w$, contradicting minimal generation of $g_j$.

\emph{Step 2b ($\Gamma \nmid F$).} Set $r := F \bmod \Gamma \in \{1, \dots, \Gamma - 1\}$. For every $z \in r + \Gamma\Z$, we have $F - z \in \Gamma\Z$, so symmetry of $H$ and Sylvester symmetry of $S_{01}$ give
\[
z \in H \iff F - z \notin S_{01} \iff \Gamma\tilde{F} - (F - z) \in S_{01} \iff z - y_{\min} \in S_{01},
\]
where $y_{\min} := F - \Gamma\tilde{F} = \min(H \cap (r + \Gamma\Z))$. Since $y_{\min} \equiv r \not\equiv 0 \pmod \Gamma$ while $\Gamma \mid g_0, g_1$, any factorization of $y_{\min}$ uses some $g_j$ with $j \ge 2$. If $j$ is odd, then $y_{\min} - \delta \in H \cap (r + \Gamma\Z)$ (as $\Gamma \mid \delta$), contradicting minimality of $y_{\min}$; if $j$ is even, then $y_{\min} + \delta \in H \cap (r + \Gamma\Z) = y_{\min} + S_{01}$ gives $\delta \in S_{01} \subseteq H$, contradicting minimal generation of $g_1 = g_0 + \delta$.
\end{proof}

\begin{corollary}[Dual No-Wrap and Jump-Free $X$-Shift]\label{cor:nowrap_x}
Let $X \in S_{23}$ satisfy $X - g_j \notin H$ for all $j \notin \{2, 3\}$, and put $f_1 := \Gamma_1 \tilde{F}_1 = c_{23} g_2 - g_2 - g_3$. If $m := X - f_1 \in S_{23} \setminus \{0\}$, then $\Gamma_1 \ge 2$, $H \cap \Gamma_1 \Z = S_{23}$, $\Gamma_1 \mid F$, and $X = F + m$. Consequently, writing $\mathcal{B}_{01;45}$ for the set of two-pair Betti elements with partition $\{0, 1\} \mid \{4, 5\}$ and $\mathcal{B}_{123}$ for the set of three-pair Betti elements with partition $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$:
\begin{enumerate}
\item For every $h \in \mathcal{B}_{01;45}$ (which by Theorem~\ref{thm:nowrap} has unique representations $h = a g_0 + b g_1 = c g_4 + d g_5$ with $a, b, c, d \ge 1$), the exterior dual $X(h) := F - h + g_0 + g_5 \in S_{23}$ has a unique unwrapped representation $X(h) = \gamma g_2 + \eta g_3$ satisfying the strict bounds $\gamma \le c_{23} - 2$ and $\eta \le c_{32} - 2$. Along every contiguous two-pair walk $h_1, \dots, h_K$ ($h_r = h_1 + (r - 1)\delta$), writing $X_r := X(h_r) = \gamma_r g_2 + \eta_r g_3$, no wrap jump ever occurs: $(\gamma_r, \eta_r) = (\gamma_1 + r - 1,\, \eta_1 - (r - 1))$ shifts linearly for all $1 \le r \le K$ (in particular $\eta_1 \ge K - 1$ and $\gamma_K \ge K - 1$).
\item For every $h \in \mathcal{B}_{123}$, all three complements $W_{03}(h) := F - h + g_0 + g_3 \in S_{45}$, $W_{05}(h) := F - h + g_0 + g_5 \in S_{23}$, and $W_{25}(h) := F - h + g_2 + g_5 \in S_{01}$ are unwrapped.
\end{enumerate}
\end{corollary}

\begin{proof}
Suppose $m := X - f_1 \in S_{23} \setminus \{0\}$. Take any $x \in H \cap \Gamma_1 \Z$. If $x \notin S_{23}$, Sylvester symmetry on $\Gamma_1 \Z$ gives $f_1 - x \in S_{23}$, so $X = x + (f_1 - x) + m$ expresses $X$ as $x$ plus an element of $S_{23}$; since $x \notin S_{23}$, any factorization of $x$ uses some $g_j$ with $j \notin \{2, 3\}$, giving $X - g_j \in H$, contradiction. Thus $H \cap \Gamma_1 \Z = S_{23}$, and $\Gamma_1 \ge 2$ since $\edim(H) = 6 > 2$. Step~2b of Theorem~\ref{thm:nowrap} (using only $H \cap \Gamma_1 \Z = S_{23}$, $\Gamma_1 \mid \delta$, and $\delta \notin H$) then forces $\Gamma_1 \mid F$, so $F = f_1$ (as in Step~2a) and $X = F + m$.

For $h \in \mathcal{B}_{01;45}$, since $h - g_0 - g_5 = h - g_1 - g_4 \notin H$, symmetry gives $X(h) := F - h + g_0 + g_5 \in H$, and $X(h) - g_j \notin H$ for all $j \in \{0, 1, 4, 5\}$ (e.g., $X(h) - g_0 = F - (h - g_5) \notin H$), so $X(h) \in S_{23}$; the same check places $W_{03}(h), W_{05}(h), W_{25}(h)$ on $\mathcal{B}_{123}$ in $S_{45}, S_{23}, S_{01}$, respectively. If $m := X(h) - f_1 \in S_{23} \setminus \{0\}$, then $F - h + g_0 + g_5 = X(h) = F + m$, i.e., $g_0 = (h - g_5) + m$, contradicting minimal generation of $g_0$ (as $h - g_5 \in H \setminus \{0\}$ and $m \in H \setminus \{0\}$). Hence $X(h) - f_1 \notin S_{23} \setminus \{0\}$. This rules out wrapping (where $X(h) = c_{23} g_2 + u$ gives $X(h) - f_1 = g_2 + g_3 + u \in S_{23} \setminus \{0\}$), as well as $\gamma = c_{23} - 1$ (giving $X(h) - f_1 = (\eta + 1) g_3 \in S_{23} \setminus \{0\}$) and $\eta = c_{32} - 1$ (giving $X(h) - f_1 = (\gamma + 1) g_2 \in S_{23} \setminus \{0\}$); thus $\gamma \le c_{23} - 2$ and $\eta \le c_{32} - 2$. The same cancellation rules out wrapping in $W_{03}, W_{05}, W_{25}$ on $\mathcal{B}_{123}$.

Finally, let $r \in \{2, \dots, K\}$ along a contiguous walk $h_1, \dots, h_K$. If $\eta_{r-1} = 0$, then $X_r = \gamma_r g_2 + \eta_r g_3 = \gamma_{r-1} g_2 - \delta$ rearranges to $(\gamma_{r-1} + 1 - \gamma_r) g_2 = (\eta_r + 1) g_3$ with $1 \le \eta_r + 1 \le c_{32} - 1 < c_{32}$, contradicting minimality of $c_{32}$. Hence $\eta_{r-1} \ge 1$; then $X_r = X_{r-1} - \delta = (\gamma_{r-1} + 1) g_2 + (\eta_{r-1} - 1) g_3$ is unwrapped (since $\gamma_{r-1} + 1 \le c_{23} - 1 < c_{23}$), so uniqueness forces $(\gamma_r, \eta_r) = (\gamma_{r-1} + 1, \eta_{r-1} - 1)$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  scale=0.92, transform shape,
  vtx/.style={circle, draw=black!75, fill=white, inner sep=1.8pt, minimum size=16pt, font=\footnotesize\bfseries},
  stepnode/.style={draw=black!70, rounded corners=2pt, fill=green!10, inner sep=3.5pt, font=\scriptsize, align=center},
  stopnode/.style={draw=red!65!black, rounded corners=2pt, fill=red!8, inner sep=3.5pt, font=\scriptsize, align=center}
]
\definecolor{pairA}{RGB}{34,122,68}
\definecolor{pairB}{RGB}{44,98,162}
\definecolor{absGray}{RGB}{130,130,136}

\node[font=\footnotesize\bfseries] at (1.85, 4.15) {(a) Two-pair Rosales graph $G_h$};
\node[vtx, draw=pairA, fill=pairA!14] (v0) at (0.45, 2.85) {$0$};
\node[vtx, draw=pairA, fill=pairA!14] (v1) at (0.45, 1.15) {$1$};
\node[vtx, draw=pairB, fill=pairB!14] (v4) at (3.25, 2.85) {$4$};
\node[vtx, draw=pairB, fill=pairB!14] (v5) at (3.25, 1.15) {$5$};
\node[vtx, draw=absGray, dashed, text=absGray] (v2) at (1.85, 3.35) {$2$};
\node[vtx, draw=absGray, dashed, text=absGray] (v3) at (1.85, 0.65) {$3$};

\draw[very thick, pairA] (v0) -- (v1);
\draw[very thick, pairB] (v4) -- (v5);
\draw[dashed, red!70!black] (v0) -- (v5);
\draw[dashed, red!70!black] (v1) -- (v4);
\draw[dotted, red!55!black] (v0) -- (v4);
\draw[dotted, red!55!black] (v1) -- (v5);
\node[font=\scriptsize, align=center, text=black!85] at (1.85, -0.22) {Unused pair $\{2, 3\}$ (grey); all $4$ inter-pair edges absent\\(dashed: mixed parity; dotted: same parity)};

\node[font=\footnotesize\bfseries] at (10.15, 4.15) {(b) Step-$\delta$ walk $h_1, \dots, h_K$ and dual $X_r = F - h_r + g_0 + g_5$};

\node[stopnode, minimum width=1.32cm] (h0) at (5.10, 2.80) {$h_0$\\{\scriptsize lower stop}};
\node[stepnode, minimum width=1.72cm] (h1) at (7.55, 2.80) {$h_1$\\{\scriptsize $(a_1,b_1);(c_1,d_1)$}};
\node[stepnode, minimum width=1.72cm] (h2) at (10.25, 2.80) {$h_2$\\[-1pt]{\scriptsize $(a_1{-}1,b_1{+}1)$}\\[0pt]{\scriptsize $(c_1{-}1,d_1{+}1)$}};
\node[stepnode, minimum width=1.72cm] (hk) at (12.95, 2.80) {$h_K$\\{\scriptsize $(a_K,b_K);(c_K,d_K)$}};
\node[stopnode, minimum width=1.32cm] (hk1) at (15.40, 2.80) {$h_{K+1}$\\{\scriptsize upper stop}};

\draw[->, >=stealth, thick] (h0) -- (h1) node[midway, above=2pt, font=\scriptsize] {$+\delta$};
\draw[->, >=stealth, thick] (h1) -- (h2) node[midway, above=2pt, font=\scriptsize] {$+\delta$};
\draw[->, >=stealth, thick, dotted] (h2) -- (hk) node[midway, above=2pt, font=\scriptsize] {$+\delta$};
\draw[->, >=stealth, thick] (hk) -- (hk1) node[midway, above=2pt, font=\scriptsize] {$+\delta$};

\node[draw=pairB!75, rounded corners=2pt, fill=pairB!10, inner sep=3.5pt, font=\scriptsize, align=center, minimum width=1.72cm] (x1) at (7.55, 1.00) {$X_1 \in S_{23}$\\{\scriptsize $(\gamma_1, \eta_1)$}};
\node[draw=pairB!75, rounded corners=2pt, fill=pairB!10, inner sep=3.5pt, font=\scriptsize, align=center, minimum width=1.72cm] (x2) at (10.25, 1.00) {$X_2 \in S_{23}$\\{\scriptsize $(\gamma_1{+}1, \eta_1{-}1)$}};
\node[draw=pairB!75, rounded corners=2pt, fill=pairB!10, inner sep=3.5pt, font=\scriptsize, align=center, minimum width=1.72cm] (xk) at (12.95, 1.00) {$X_K \in S_{23}$\\{\scriptsize $(\gamma_K, \eta_K)$}};

\draw[->, >=stealth, thick, pairB] (x1) -- (x2) node[midway, below=1.5pt, font=\scriptsize] {$-\delta$};
\draw[->, >=stealth, thick, dotted, pairB] (x2) -- (xk) node[midway, below=1.5pt, font=\scriptsize] {$-\delta$};
\draw[<->, >=stealth, dashed, black!55] (h1) -- (x1);
\draw[<->, >=stealth, dashed, black!55] (hk) -- (xk);

\node[font=\scriptsize, align=flush center, text width=9.4cm, text=black!85] at (10.15, -0.30) {$(a_r, b_r); (c_r, d_r)$ means $h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5$. Each $+\delta$ step shifts $g_0 \to g_1$ and $g_4 \to g_5$, while $X_r = \gamma_r g_2 + \eta_r g_3$ shifts $(\gamma_r, \eta_r)$ by $(+1, -1)$ with no wrap jump (Cor.~\ref{cor:nowrap_x}).};
\end{tikzpicture}
\caption{(a)~A two-pair Betti element $h \in \mathcal{B}_{01;45}$ has isolated matched components $\{0, 1\}$ and $\{4, 5\}$: all four inter-pair edges $(0,4), (1,5), (0,5), (1,4)$ are absent in $G_h$ (dotted: same parity; dashed: mixed parity), and by $g_0 + g_5 = g_1 + g_4$, either mixed inter-pair edge $(0, 5)$ or $(1, 4)$ would merge all four vertices (Lemma~\ref{lem:edge_collapse}). (b)~Along a maximal contiguous step-$\delta$ walk $h_1, \dots, h_K$, the unique representations $h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5$ shift linearly by $(-1, +1)$ while the dual sequence $X_r = F - h_r + g_0 + g_5 = \gamma_r g_2 + \eta_r g_3 \in S_{23} = \langle g_2, g_3 \rangle$ decreases by $\delta$ per step with $(\gamma_r, \eta_r)$ shifting by $(+1, -1)$ and no wrap jump.}
\label{fig:b_walk_dual}
\end{figure}

The main geometric tool of Sections~\ref{sec:CBA_BB}--\ref{sec:AA} converts membership questions in $H$ into coordinatewise comparisons in $\N^3$: by symmetry of $H$, a combination $x \cdot (g_1, g_3, g_5) + \delta$ fails to lie in $H$ if and only if $x$ is dominated coordinatewise by a factorization of $F - \delta$ in $\langle g_1, g_3, g_5 \rangle$ (illustrated in Figure~\ref{fig:b_box_duality}(a)). Formally, define the upper and lower $3$-generated submonoids $\SUP := \langle g_1, g_3, g_5 \rangle$ and $\SDN := \langle g_0, g_2, g_4 \rangle$, with generator vectors $\mathbf{g}_{\mathrm{up}} := (g_1, g_3, g_5)$ and $\mathbf{g}_{\mathrm{dn}} := (g_0, g_2, g_4)$. For $x \in \N^3$, set $W_{\mathrm{UP}}(x) := x \cdot \mathbf{g}_{\mathrm{up}} + \delta$ and $W_{\mathrm{DN}}(x) := x \cdot \mathbf{g}_{\mathrm{dn}} - \delta$. Define
\begin{align*}
\IUP &:= \{x \in \N^3 : W_{\mathrm{UP}}(x) \in H\}, & \DUP &:= \bigcup_{P \in \ZUP(F - \delta)} [0, P],\\
\IDN &:= \{x \in \N^3 : W_{\mathrm{DN}}(x) \in H\}, & \DDN &:= \bigcup_{Q \in \ZDN(F + \delta)} [0, Q],
\end{align*}
where $\ZUP(n) := \{x \in \N^3 : x \cdot \mathbf{g}_{\mathrm{up}} = n\}$, $\ZDN(n) := \{x \in \N^3 : x \cdot \mathbf{g}_{\mathrm{dn}} = n\}$, and $[0, P] := \{x \in \N^3 : x \le P \text{ coordinatewise}\}$. Let $m_1, m_3, m_5$ be the minimal positive multiples of $g_1, g_3, g_5$ expressible in the other two generators of $\SUP$:
\[
m_1 g_1 = r_{13} g_3 + r_{15} g_5, \qquad m_3 g_3 = r_{31} g_1 + r_{35} g_5, \qquad m_5 g_5 = r_{51} g_1 + r_{53} g_3,
\]
with Herzog relation vectors $\mathbf{v}_1 := (-m_1, r_{13}, r_{15})$, $\mathbf{v}_3 := (r_{31}, -m_3, r_{35})$, $\mathbf{v}_5 := (r_{51}, r_{53}, -m_5)$. Dividing $(g_1, g_3, g_5)$ by $\gcd(g_1, g_3, g_5)$ preserves its integer relation lattice $\ker_\Z(g_1, g_3, g_5)$ and reduces to a $3$-generated numerical semigroup, so by Herzog's theorem~\cite{H70}: when $\SUP$ is not a complete intersection (\emph{non-CI}), $\mathbf{v}_1 + \mathbf{v}_3 + \mathbf{v}_5 = \mathbf{0}$ and any two of $\{\mathbf{v}_1, \mathbf{v}_3, \mathbf{v}_5\}$ form a $\Z$-basis of $\ker_\Z(g_1, g_3, g_5)$; when $\SUP$ is a complete intersection (\emph{CI}), choose a pair of equal critical degrees and take their pure $2$-generator relation in opposite orientations for the two corresponding vectors (so $\mathbf{v}_1 = -\mathbf{v}_3$, $\mathbf{v}_3 = -\mathbf{v}_5$, or $\mathbf{v}_1 = -\mathbf{v}_5$); together with the critical relation for the remaining generator, this pure relation gives a $\Z$-basis of $\ker_\Z(g_1, g_3, g_5)$. Make the analogous choice for $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$, $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4$, $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2$ and vectors $\mathbf{v}'_0, \mathbf{v}'_2, \mathbf{v}'_4$ of $\SDN$.

\begin{proposition}[Three-Dimensional Box-Partition Duality]\label{prop:z3dual}
For every constant-step symmetric $e = 6$ numerical semigroup $H$:
\begin{enumerate}
\item $\N^3 = \IUP \sqcup \DUP$ and $\N^3 = \IDN \sqcup \DDN$ are exact disjoint partitions.
\item Every $P = (u, v, w) \in \ZUP(F - \delta)$ satisfies $u < c_{10}$, $v < c_{32}$, $w < c_{54}$, and every $Q = (u', v', w') \in \ZDN(F + \delta)$ satisfies $u' < c_{01}$, $v' < c_{23}$, $w' < c_{45}$.
\item $|\ZUP(F - \delta)| = 1$ if and only if $m_1 g_1 + \delta, m_3 g_3 + \delta, m_5 g_5 + \delta \in H$ (and symmetrically for $\ZDN(F + \delta)$ with $m'_{2i} g_{2i} - \delta \in H$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~If $x \in \IUP$ and $x \le P \in \ZUP(F - \delta)$, then $F = W_{\mathrm{UP}}(x) + (P - x) \cdot \mathbf{g}_{\mathrm{up}} \in H$, contradiction; hence $\IUP \cap \DUP = \emptyset$. If $x \notin \IUP$, then $W_{\mathrm{UP}}(x) \notin H$, so symmetry gives $Y := F - W_{\mathrm{UP}}(x) \in H$. For each $j \in \{0, 1, 2\}$, $Y - g_{2j} = F - ((x + e_{j+1}) \cdot \mathbf{g}_{\mathrm{up}}) \notin H$, so $Y = y \cdot \mathbf{g}_{\mathrm{up}} \in \SUP$ and $x \le x + y \in \ZUP(F - \delta)$, giving $x \in \DUP$. The $\SDN$ partition is the parity mirror.

(2)~Note $c_{10} g_1 + \delta = (c_{01} - 1) g_0 + g_1 \in H$, so $(c_{10}, 0, 0) \in \IUP$ and $u < c_{10}$; similarly for the remaining five coordinates.

(3)~First, $\ZUP(F - \delta) \ne \emptyset$: since $\delta \notin H$, we have $(0, 0, 0) \in \DUP$, so (1) supplies at least one corner in $\ZUP(F - \delta)$ (and symmetrically $-\delta \notin H$ gives $\ZDN(F + \delta) \ne \emptyset$). If $m_1 g_1 + \delta \notin H$, then $Y := F - (m_1 g_1 + \delta) \in \SUP$ (same even-generator exclusions as in (1)); choosing any factorization $y \in \ZUP(Y)$ produces two distinct corners $y + (m_1, 0, 0)$ and $y + (0, r_{13}, r_{15})$ in $\ZUP(F - \delta)$. Conversely, for any distinct $P_1, P_2 \in \ZUP(F - \delta)$, writing $P_2 - P_1 = R^+ - R^-$ with disjoint supports forces one of $R^+, R^-$ to have support size $1$, say $R^+ = (A, 0, 0)$ with $A \ge m_1$, giving $(m_1, 0, 0) \le P_2 \in \DUP$, hence $m_1 g_1 + \delta \notin H$.
\end{proof}

\begin{lemma}[Unconditional Axis Bounds]\label{lem:axis_uncond}
Let $h_1, \dots, h_K$ ($h_r = h_1 + (r - 1)\delta$, $K \ge 2$) be a contiguous step-$\delta$ walk of elements all in $\mathcal{B}_{01;45}$ or all in $\mathcal{B}_{123}$, with unique unwrapped representations $h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5$ (and also $h_r = c'_r g_2 + d'_r g_3$ when $h_r \in \mathcal{B}_{123}$), and set $h_0 := h_1 - \delta$, $h_{K+1} := h_K + \delta$.
\begin{enumerate}
\item If $h_0 = p g_1 + v g_3 + s g_5 \in \SUP$, then $p \le b_1$ and $s \le d_1$ (and $v \le d'_1$ on $\mathcal{B}_{123}$).
\item Symmetrically, if $h_{K+1} = p' g_0 + v' g_2 + s' g_4 \in \SDN$, then $p' \le a_K$ and $s' \le c_K$ (and $v' \le c'_K$ on $\mathcal{B}_{123}$).
\end{enumerate}
\end{lemma}

\begin{proof}
We prove $s \le d_1$; all remaining inequalities follow by pair and parity symmetry. Set $t := d_1 + 1 \ge 2$. Since $h_1 = c_1 g_4 + d_1 g_5$ is unique on the isolated pair $\{4, 5\}$, we have $h_1 - t g_5 \notin H$, whereas $K \ge 2$ gives $h_2 - t g_5 = (h_1 + \delta) - (d_1 + 1) g_5 = (c_1 - 1) g_4 \in H$. Suppose for contradiction $s \ge t$. Then $W_{\mathrm{UP}}(p, v, s - t) = h_1 - t g_5 \notin H$, so by Proposition~\ref{prop:z3dual}(1) some corner $P = (u_1, v_1, w_1) \in \ZUP(F - \delta)$ covers $(p, v, s - t)$; moreover $W_{\mathrm{UP}}(p, v, s - t + 1) = h_1 - d_1 g_5 = c_1 g_4 \in H$ forces $w_1 = s - t$. Computing $F - (h_1 - t g_5) = (P \cdot \mathbf{g}_{\mathrm{up}} + \delta) - (h_0 + \delta - t g_5)$ yields
\[
F - (h_1 - t g_5) = (u_1 - p) g_1 + (v_1 - v) g_3.
\]
If $(u_1 - p) + (v_1 - v) \ge 1$, subtracting $\delta$ converts one $g_1 \to g_0$ or $g_3 \to g_2$, giving $F - (h_2 - t g_5) \in H$, contradicting $h_2 - t g_5 \in H$. If $u_1 = p$ and $v_1 = v$, then $F = h_1 - t g_5$; hence $g_0 = (F - h_1 + g_0 + g_5) + (t - 1) g_5 = W_{05}(h_1) + d_1 g_5$ (with $W_{05}(h_1) := F - h_1 + g_0 + g_5 \in H$ by Corollary~\ref{cor:nowrap_x}, where it is denoted $X(h_1)$ on $\mathcal{B}_{01;45}$, and $d_1 \ge 1$), contradicting minimal generation of $g_0$.
\end{proof}

\section{All Ways $G_h$ Can Split and the Non-Matched Bound ($\le 60$)}\label{sec:nonmatched}

We now show that the Betti elements outside the three pure-matched orbits (two-pair, pair-quadruple, and three-pair) together contribute at most $60$ to $\rho(H)$ (Proposition~\ref{prop:nonmatched_budget}).

We first account for all \emph{singleton-containing} Betti elements (those whose Rosales graph $G_h$ has at least one isolated vertex $\{i\}$)---including any element of $\{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$ having a singleton component---via Lemma~\ref{lem:orbits13}(1) below. Next, among the at most $3$ remaining singleton-free special four-sum elements in $\{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$, every component has size at least $2$, so $c(h) \le 6/2 = 3$ and $c(h) - 1 \le 2$, contributing at most $3 \cdot 2 = 6$ in total regardless of their partition.

\begin{lemma}[Singleton budget and complete singleton-free classification]\label{lem:orbits13}
\leavevmode
\begin{enumerate}
\item The total contribution $\sum (c(h) - 1)$ over all singleton-containing Betti elements of $H$ is at most $12$.
\item For every singleton-free Betti element $h \notin \{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$, the component partition of $G_h$ lies in one of exactly $13$ orbits under $S_3 \times \Z_2$: the $3$ pure-matched orbits $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$ (three-pair), $\{0, 1\} \mid \{2, 3\}$ (two-pair), and $\{0, 1\} \mid \{2, 3, 4, 5\}$ (pair-quadruple), together with exactly $10$ non-matched orbits:
\begin{itemize}
\item the seven four-sum-witness orbits $\{0, 2\} \mid \{1, 3\}$, $\{0, 2, 4\} \mid \{1, 3, 5\}$, $\{0, 1\} \mid \{2, 4\} \mid \{3, 5\}$, $\{0, 1, 2\} \mid \{3, 4, 5\}$, $\{0, 2\} \mid \{1, 4, 5\}$, $\{0, 2\} \mid \{1, 3, 5\}$, and $\{0, 2\} \mid \{1, 3, 4, 5\}$;
\item the $(2, 2)$ orbit $\{0, 2\} \mid \{1, 5\}$ ($6$ slots); and
\item the two matched-pair/non-matched orbits $\{0, 1\} \mid \{2, 4\}$ ($6$ slots) and $\{0, 1\} \mid \{2, 3, 4\}$ ($12$ slots).
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~At a Betti element $h \in \Betti(H)$, each generator $g_i$ forms a singleton component of $G_h$ only at its unique minimal positive multiple $m^*_i g_i \in \langle g_j : j \ne i \rangle$ (any larger multiple connects $i$ to an outside generator). If $G_h$ has $s \ge 1$ singleton components and $r \ge 0$ non-singleton components, then $s + 2r \le 6$, which gives $c(h) - 1 = s + r - 1 \le 2s$ for all $s \in \{1, \dots, 6\}$. Summing over all singleton-containing Betti elements yields $\sum (c(h) - 1) \le 2 \sum s \le 12$.

(2)~By Lemma~\ref{lem:edge_collapse}, no $2$-element component can be a cross-pair $\{2i, 2j+1\}$ ($i \ne j$), so every $2$-element component is either \emph{matched} $\{2i, 2i+1\}$ or \emph{same-parity} $\{2i, 2j\}$ / $\{2i+1, 2j+1\}$. Exhausting the five possible component-size multisets on $\le 6$ vertices:
\begin{itemize}
\item \emph{$(2, 2, 2)$:} Cannot have $3$ same-parity pairs (only $3$ vertices of each parity), so either $3$ matched pairs ($\{0,1\} \mid \{2,3\} \mid \{4,5\}$) or $1$ matched and $2$ same-parity ($\{0,1\} \mid \{2,4\} \mid \{3,5\}$): $2$ orbits.
\item \emph{$(2, 2)$:} Either $2$ matched ($\{0,1\} \mid \{2,3\}$), $1$ matched and $1$ same-parity ($\{0,1\} \mid \{2,4\}$), or $2$ same-parity of opposite parity (cannot share the same parity on $3$ vertices), occupying either the same two pairs ($\{0,2\} \mid \{1,3\}$) or overlapping in one pair ($\{0,2\} \mid \{1,5\}$): $4$ orbits.
\item \emph{$(2, 3)$:} If the pair is matched ($\{0,1\}$), the triple omits one of $\{2,3,4,5\}$, giving $\{0,1\} \mid \{2,3,4\}$. If the pair is same-parity ($\{0,2\}$), the triple omits one of $\{1,3,4,5\}$: omitting $4$ gives $\{0,2\} \mid \{1,3,5\}$; omitting $3$ (or $1$) gives $\{0,2\} \mid \{1,4,5\}$; omitting $5$ leaves $\{1, 3, 4\}$, where vertex $4$ can only attach via forbidden cross-edges $(1, 4)$ or $(3, 4)$, impossible: $3$ orbits.
\item \emph{$(3, 3)$:} Splitting $\{0,2,4\}$ as $(3, 0)$ gives $\{0,2,4\} \mid \{1,3,5\}$. Splitting as $(2, 1)$ gives a component $\{0, 2, v\}$ with $v \in \{1, 3, 5\}$: taking $v \in \{1, 3\}$ yields $\{0,1,2\} \mid \{3,4,5\}$; taking $v = 5$ isolates $5$ inside $\{0, 2, 5\}$ since both $(0, 5)$ and $(2, 5)$ are forbidden cross-edges, impossible: $2$ orbits.
\item \emph{$(2, 4)$:} The $2$-element component is either matched ($\{0,1\} \mid \{2,3,4,5\}$) or same-parity ($\{0,2\} \mid \{1,3,4,5\}$): $2$ orbits.
\end{itemize}
In total, $2 + 4 + 3 + 2 + 2 = 13$ orbits.
\end{proof}

\begin{proposition}[Unified Six-Slot Collapse for the Seven Witness Orbits]\label{prop:unified6}
Across all three four-sum targets in $\{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$, the combined contribution to $\rho(H)$ from all singleton-free Betti elements $h \notin \{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$ lying in the seven orbits $\{0,2\}\mid\{1,3\}$, $\{0,2,4\}\mid\{1,3,5\}$, $\{0,1\}\mid\{2,4\}\mid\{3,5\}$, $\{0,1,2\}\mid\{3,4,5\}$, $\{0,2\}\mid\{1,4,5\}$, $\{0,2\}\mid\{1,3,5\}$, and $\{0,2\}\mid\{1,3,4,5\}$ is at most $6$.
\end{proposition}

\begin{proof}
Fix a four-sum target, without loss of generality $g_0 + g_5 = g_1 + g_4$, with complementary pair $\{2, 3\}$, and define three sets of Betti elements:
\begin{itemize}
\item $\mathcal{P}_{05}$: all $h$ in $\{0,4\}\mid\{1,5\}$ (orbit of $\{0,2\}\mid\{1,3\}$, $3$ slots across the $3$ targets), $\{0,2,4\}\mid\{1,3,5\}$ ($1$ slot; by pigeonhole, at least one matched pair of same-parity edges $(2i, 2j)$ and $(2i+1, 2j+1)$ is present, assigning $h$ to target $05$ only when both $(0, 4)$ and $(1, 5)$ are edges of $G_h$), or $\{2,3\}\mid\{0,4\}\mid\{1,5\}$ (orbit of $\{0,1\}\mid\{2,4\}\mid\{3,5\}$, $3$ slots). For each such $h$, $W_{05}(h) := F - h + g_0 + g_5 = F - h + g_1 + g_4 \in H$ excludes $0, 1, 4, 5$, so $W_{05}(h) \in S_{23}$, while both $W_{05}(h) - \delta = F - (h - g_0 - g_4) \notin H$ and $W_{05}(h) + \delta = F - (h - g_1 - g_5) \notin H$, forcing $W_{05}(h) = 0$, i.e., $h = F + g_0 + g_5$. Thus $|\mathcal{P}_{05}| \le 1$, $c(h) - 1 \le 2$, and the component of $3$ (and of $2$) in $G_h$ has size $\le 3$.
\item $\mathcal{U}_{05, 3}$: all $h$ in the six slots $\{0,2,3\}\mid\{1,4,5\}$ and $\{0,1,5\}\mid\{2,3,4\}$ (orbit of $\{0,1,2\}\mid\{3,4,5\}$, $6$ slots), $\{0,2\}\mid\{1,4,5\}$ and $\{2,4\}\mid\{0,1,5\}$ (orbit of $\{0,2\}\mid\{1,4,5\}$, $12$ slots), $\{1,5\}\mid\{0,2,4\}$ (orbit of $\{0,2\}\mid\{1,3,5\}$, $6$ slots), and $\{1,5\}\mid\{0,2,3,4\}$ (orbit of $\{0,2\}\mid\{1,3,4,5\}$, $6$ slots). Each has $c(h) - 1 = 1$, $|V_h| \ge 5$, and component of $3$ of size $\le 4$ (empty when $3 \notin V_h$).
\item $\mathcal{U}_{05, 2}$: the parity mirror of $\mathcal{U}_{05, 3}$ ($2j \leftrightarrow 2j+1$).
\end{itemize}
Under $S_3 \times \Z_2$, the sets $\mathcal{P}_{2i, 2j+1}$ and $\mathcal{U}_{2i, 2j+1;\, r}$ over the $3$ targets $g_{2i} + g_{2j+1}$ and $2$ complementary indices $r \notin \{2i, 2i+1, 2j, 2j+1\}$ cover all $3 + 1 + 3 + 6 + 12 + 6 + 6 = 37$ slots of the seven orbit families.

For every $h \in \mathcal{U}_{05, 3}$, vertices $0, 1, 4, 5$ all lie in $V_h$ with either $0, 5$ or $1, 4$ separated, so $W_{05}(h) \in H \cap S_{23}$. Moreover, edge $(1, 5)$ is present in $G_h$ (directly in $\{1, 5\}$, and by Lemma~\ref{lem:edge_collapse} forbidding $(1, 4)$ in $\{1, 4, 5\}$ and $(0, 5)$ in $\{0, 1, 5\}$), so $W_{05}(h) + \delta = F - (h - g_1 - g_5) \notin H$, forcing $W_{05}(h) = \beta g_3$ ($\beta \ge 0$). Symmetrically, every $h \in \mathcal{U}_{05, 2}$ satisfies $W_{05}(h) = \alpha g_2$ ($\alpha \ge 0$).

Now suppose $h_1, h_2 \in \mathcal{P}_{05} \cup \mathcal{U}_{05, 3}$ are distinct, with $W_{05}(h_1) = \beta_1 g_3$ and $W_{05}(h_2) = \beta_2 g_3$. Without loss of generality $\beta_1 > \beta_2 \ge 0$, so $h_1 \in \mathcal{U}_{05, 3}$ and $h_2 = h_1 + k g_3$ with $k := \beta_1 - \beta_2 \ge 1$. Then $h_2 - g_3 \in H$, and for every $v \in V_{h_1} \setminus \{3\}$ we have $h_2 - g_v - g_3 = (h_1 - g_v) + (k - 1) g_3 \in H$, placing all of $V_{h_1}$ (size $\ge 5$) inside the connected component of $3$ in $G_{h_2}$ (size $\le 4$ in $\mathcal{U}_{05, 3}$ and $\le 3$ in $\mathcal{P}_{05}$), contradiction. Thus $|\mathcal{P}_{05} \cup \mathcal{U}_{05, 3}| \le 1$, and symmetrically $|\mathcal{P}_{05} \cup \mathcal{U}_{05, 2}| \le 1$. If $\mathcal{P}_{05} \ne \emptyset$ then $\mathcal{U}_{05, 3} = \mathcal{U}_{05, 2} = \emptyset$ ($\Delta\rho \le 2$); if $\mathcal{P}_{05} = \emptyset$ then $|\mathcal{U}_{05, 3}| + |\mathcal{U}_{05, 2}| \le 2$ ($\Delta\rho \le 2$). Summing over all $3$ targets yields $\Delta\rho \le 6$.
\end{proof}

\begin{proposition}[Bounds for the remaining three non-matched orbits]\label{prop:rem3}
\leavevmode
\begin{enumerate}
\item Every slot of the orbit $\{0, 2\} \mid \{1, 5\}$ ($6$ slots) contains at most $2$ Betti elements (contributing at most $12$).
\item For each matched pair (say $\{0, 1\}$) and each excluded generator outside it (say $g_5$, $12$ slots total), the union $\mathcal{B}_{01;\bar{5}}$ of Betti elements in $\{0, 1\} \mid \{2, 4\}$ and $\{0, 1\} \mid \{2, 3, 4\}$ has cardinality at most $2$ (contributing at most $24$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Let $h_1, h_2, h_3$ be three distinct Betti elements in $\{0, 2\} \mid \{1, 5\}$. Writing $h_k = a_k g_0 + b_k g_2 = c_k g_1 + d_k g_5$ ($a_k, b_k, c_k, d_k \ge 1$), the pairs $(a_k, b_k)$ form a strict antichain (else the larger $h_k$ mixes $\{0, 2\}$ with $\{1, 5\}$); order them $a_1 < a_2 < a_3$ ($b_1 > b_2 > b_3 \ge 1$). For each $k$, $U_k := F - h_k + g_3 \in H$ satisfies $U_k - g_3 = F - h_k \notin H$, $U_k - g_2 = F - (h_k - \delta) \notin H$ (since $c_k \ge 1$), and $U_k - g_1 = F - (h_k - g_2 + g_0) \notin H$, $U_k - g_5 = F - (h_k - g_2 + g_4) \notin H$ (since $b_k \ge 1$). Thus $U_k = \alpha_k g_0 + \beta_k g_4$, giving a corner $Q_k := (u_k, b_k - 1, \beta_k) \in \ZDN(F + \delta)$ with $u_k := a_k + \alpha_k$. Meanwhile $h_k - \delta = c_k g_1 + (d_k - 1) g_5 + g_4 \in H$ puts $(a_k, b_k, 0) \in \IDN$. Since $b_1 - 1 \ge b_2$ and $b_2 - 1 \ge b_3$, Proposition~\ref{prop:z3dual}(1) forces $u_1 < a_2 \le u_2 < a_3$. Subtracting $h_1 + U_1 = F + g_3 = h_2 + U_2$ yields
\[
(u_2 - u_1) g_0 + (\beta_2 - \beta_1) g_4 = (b_1 - b_2) g_2, \qquad 1 \le u_2 - u_1 < a_3,\;\; 1 \le b_1 - b_2 < b_1.
\]
If $\beta_2 > \beta_1$, substituting $(b_1 - b_2) g_2$ into $h_1$ yields $h_1 - g_4 \in H$, contradiction; if $\beta_2 = \beta_1$, then $h_1 - h_2 = (\alpha_2 - \alpha_1) g_0$ mixes $\{0, 2\}$ and $\{1, 5\}$, contradiction; if $\beta_2 < \beta_1$, substituting $(u_2 - u_1) g_0$ into $h_3$ yields $h_3 - g_4 \in H$, contradiction.

(2)~For every $h \in \mathcal{B}_{01;\bar{5}}$, Lemma~\ref{lem:edge_collapse} forbids edge $(3, 4)$ in $\{2, 3, 4\}$ (since $5 \notin V_h$), so no factorization of $h$ uses both $g_3$ and $g_4$; since $\{2, 3, 4\}$ is connected and $4$ is adjacent only to $2$, choosing a factorization realizing the edge $(2, 4)$ uses only $\{2, 4\}$, giving a representation $h = c g_2 + d g_4$ ($c, d \ge 1$) alongside $h = a g_0 + b g_1$ ($a, b \ge 1$). Assume $h_1, h_2, h_3 \in \mathcal{B}_{01;\bar{5}}$ are ordered $c_1 < c_2 < c_3$ ($d_1 > d_2 > d_3 \ge 1$). Here $W_5(h_k) := F - h_k + g_5 \in H$ excludes $g_5, g_4, g_1, g_3$ (using $h_k - \delta \in H$ and $d_k \ge 1$), so $W_5(h_k) = \gamma_k g_0 + \eta_k g_2$, giving $Q_k := (\gamma_k, v_k, d_k - 1) \in \ZDN(F + \delta)$ ($v_k := c_k + \eta_k$) while $(0, c_k, d_k) \in \IDN$. As in (1), $v_1 < c_2 \le v_2 < c_3$, and subtracting $h_1 + W_5(h_1) = h_2 + W_5(h_2)$ gives $(\gamma_2 - \gamma_1) g_0 + (v_2 - v_1) g_2 = (d_1 - d_2) g_4$, yielding a forbidden cross-edge with $g_0$ in $h_1$ (if $\gamma_2 > \gamma_1$), a forbidden $g_2$-difference $h_1 - h_2 = (\eta_2 - \eta_1) g_2 \ne 0$ mixing $\{0, 1\}$ with $g_2$ in $h_1$ or $h_2$ (if $\gamma_2 = \gamma_1$), or a forbidden cross-edge with $g_0$ in $h_3$ (if $\gamma_2 < \gamma_1$).
\end{proof}

\begin{proposition}[Non-matched and special four-sum budget]\label{prop:nonmatched_budget}
The total contribution to $\rho(H)$ from all singleton-containing Betti elements, the at most three special four-sum elements $g_0 + g_3, g_0 + g_5, g_2 + g_5$, and all Betti elements in the $10$ non-matched orbits of Lemma~\ref{lem:orbits13}(2) is at most $60$.
\end{proposition}

\begin{proof}
Summing the special four-sum elements ($\le 6$), Lemma~\ref{lem:orbits13}(1) ($\le 12$), Proposition~\ref{prop:unified6} ($\le 6$), and Proposition~\ref{prop:rem3} ($\le 12 + 24$) yields $6 + 12 + 6 + 12 + 24 = 60$.
\end{proof}

\section{Counting Walks: Two-Pair and Pair-Quadruple Elements}\label{sec:walk_c6}

Fix the two-pair slot $\{0, 1\} \mid \{4, 5\}$ (absent pair $\{2, 3\}$; $3$ slots total) and let $\mathcal{B}_{01;45}$ be the set of all Betti elements in this slot. By Theorem~\ref{thm:nowrap}, every $h \in \mathcal{B}_{01;45}$ has unique representations $h = a g_0 + b g_1 = c g_4 + d g_5$ with $a < c_{01}, b < c_{10}, c < c_{45}, d < c_{54}$. Because $h - g_0, h - g_1, h - g_4, h - g_5 \in H$ (each component has size $2$), uniqueness immediately forces $a, b, c, d \ge 1$---no pure-power element exists in $\mathcal{B}_{01;45}$.

Given two elements $h = a g_0 + b g_1 = c g_4 + d g_5$ and $h' = a' g_0 + b' g_1 = c' g_4 + d' g_5$ with unwrapped representations on two matched pairs $\{0, 1\}$ and $\{4, 5\}$, we say that $(h, h')$ has the \emph{same antichain orientation} on $\{0, 1\}$ and $\{4, 5\}$ if either ($a > a', b < b'$ and $c > c', d < d'$) or ($a < a', b > b'$ and $c < c', d > d'$); otherwise, when $(a, b)$ and $(a', b')$ are strictly incomparable in the opposite direction to $(c, d)$ and $(c', d')$, we say that $(h, h')$ has \emph{opposite orientation}. We state the next lemma with the exact inter-pair edge hypotheses needed in both Sections~\ref{sec:walk_c6} and~\ref{sec:three_pair}.

\begin{lemma}[Same-Orientation Walk Lock]\label{lem:walklock}
Let $h = a g_0 + b g_1 = c g_4 + d g_5$ and $h' = a' g_0 + b' g_1 = c' g_4 + d' g_5$ be two elements of $H$ with unwrapped representations on $\{0, 1\}$ and $\{4, 5\}$ ($a, a' < c_{01}$, $b, b' < c_{10}$, $c, c' < c_{45}$, $d, d' < c_{54}$) satisfying $a > a' \ge 1$, $0 \le b < b'$, $c > c' \ge 1$, and $0 \le d < d'$. Suppose that:
\begin{enumerate}
\item $h$ has no $\{0, 1\}$--$\{4, 5\}$ inter-pair edge of any kind (\emph{pure-\textup{UP}}: two odd indices; \emph{pure-\textup{DN}}: two even indices; \emph{mixed}: opposite parity); and
\item $h'$ has no non-pure-\textup{UP} $\{0, 1\}$--$\{4, 5\}$ inter-pair edge (that is, $h' - g_0 - g_4$, $h' - g_0 - g_5$, $h' - g_1 - g_4 \notin H$), and if $b = 0$ or $d = 0$ then $h'$ has no pure-\textup{UP} edge $(1, 5)$ either.
\end{enumerate}
Then $h' - h = (a - a')\delta = (c - c')\delta$. The exact same conclusion holds for any two matched pairs $\{2i, 2i+1\}$ and $\{2j, 2j+1\}$, and in particular for every same-orientation pair in $\mathcal{B}_{01;45}$ or $\mathcal{B}_{123}$.
\end{lemma}

\begin{proof}
Set $k_1 := a - a' \in [1, a - 1]$, $k_2 := b' - b \in [1, b']$, $m_1 := c - c' \in [1, c - 1]$, and $m_2 := d' - d \in [1, d']$. Notice that $h' - h = k_2 g_1 - k_1 g_0 = m_2 g_5 - m_1 g_4$. We rule out all three cases where $(k_1, m_1) \ne (k_2, m_2)$:
\begin{itemize}
\item \emph{Case 1 ($k_2 > k_1$ and $m_2 > m_1$):} We cannot have both $k_1 \ge c$ and $m_1 \ge a$, since $a > k_1$ and $c > m_1$ would give $a > k_1 \ge c > m_1 \ge a$. If $k_1 < c$, then $h' = (h + k_1 \delta) + (k_2 - k_1) g_1 = (c - k_1) g_4 + (d + k_1) g_5 + (k_2 - k_1) g_1$ has $c - k_1 \ge 1$ and $k_2 - k_1 \ge 1$, creating the forbidden mixed edge $(1, 4)$ in $h'$. Symmetrically, if $m_1 < a$, then $h' = (h + m_1 \delta) + (m_2 - m_1) g_5 = (a - m_1) g_0 + (b + m_1) g_1 + (m_2 - m_1) g_5$ has $a - m_1 \ge 1$ and $m_2 - m_1 \ge 1$, creating the forbidden mixed edge $(0, 5)$ in $h'$.
\item \emph{Case 2 ($k_2 < k_1$ and $m_2 < m_1$):} We cannot have both $k_2 > d'$ and $m_2 > b'$ (since $b' \ge k_2$ and $d' \ge m_2$ would give $b' \ge k_2 > d' \ge m_2 > b'$). If $k_2 \le d'$, then $h = (h' - k_2 \delta) + (k_1 - k_2) g_0 = (c' + k_2) g_4 + (d' - k_2) g_5 + (k_1 - k_2) g_0$ has $c' + k_2 \ge 2$ and $k_1 - k_2 \ge 1$, creating the forbidden edge $(0, 4)$ in $h$. Symmetrically, if $m_2 \le b'$, then $h = (h' - m_2 \delta) + (m_1 - m_2) g_4$ creates $(0, 4)$ in $h$.
\item \emph{Case 3 ($k_2 \ge k_1$ and $m_2 \le m_1$ with not both equal, or symmetrically $k_2 \le k_1, m_2 \ge m_1$):} Rewriting $h' - h = k_1 \delta + (k_2 - k_1) g_1 = m_2 \delta - (m_1 - m_2) g_4$ gives
\[
(m_2 - k_1)\delta = (k_2 - k_1) g_1 + (m_1 - m_2) g_4 > 0,
\]
so $1 \le m_2 - k_1 < m_2 \le d'$ and $m_1 - k_1 \ge m_2 - k_1 \ge 1$. Rewriting $(m_2 - k_1) g_5 = (m_1 - k_1) g_4 + (k_2 - k_1) g_1$ and substituting into $h' = c' g_4 + d' g_5$ yields $h' = (c' + m_1 - k_1) g_4 + (d' - m_2 + k_1) g_5 + (k_2 - k_1) g_1$ with $c' + m_1 - k_1 \ge 2$. When $k_2 > k_1$, this creates the forbidden mixed edge $(1, 4)$ in $h'$; when $k_2 = k_1$, it gives $(m_2 - k_1) g_5 = (m_1 - k_1) g_4$ with $1 \le m_2 - k_1 < d' < c_{54}$, contradicting minimality of $c_{54}$.
\end{itemize}
Hence $k_1 = k_2$ and $m_1 = m_2$, giving $h' - h = k_1 \delta = m_1 \delta$. (The symmetry between $\{0, 1\}$ and $\{4, 5\}$ uses only hypothesis~(2) on $h'$ because every contradiction in $h'$ above produces $(0, 5)$ or $(1, 4)$, never $(1, 5)$.)
\end{proof}

\begin{lemma}[At Most Three Same-Orientation Chains of Walks]\label{lem:opp3}
Every set of pairwise opposite-orientation elements in $\mathcal{B}_{01;45}$ has size at most $3$. Consequently, $\mathcal{B}_{01;45}$ partitions into at most $3$ same-orientation chains of whole maximal contiguous walks, each chain lying on a single step-$\delta$ line (coset of $\delta\Z$).
\end{lemma}

\begin{proof}
For any opposite-orientation pair $(h_i, h_j)$ with $a_i < a_j, b_i > b_j$ and $c_i > c_j, d_i < d_j$, set $A := a_j - a_i$, $B := b_i - b_j$, $C := c_i - c_j$, $D := d_j - d_i \ge 1$. Since $(A - B) g_0 + (C - D) g_4 = (B + D)\delta > 0$, each pair falls into one of three types:
\begin{itemize}
\item \emph{Type~\textup{I} ($A > B, C > D$):} $h_j = (A - B) g_0 + (h_i - B\delta)$ forces $B > d_i$ (else $h_i - B\delta \in S_{45}$ mixes $g_0$ into $h_j$), and symmetrically $h_i = (C - D) g_4 + (h_j - D\delta)$ forces $D > b_j$.
\item \emph{Type~\textup{II} ($A > B, C \le D$):} As above, $B > d_i$. Putting $p := A - B \ge 1$ and $r := D - C \ge 0$, we have $p g_0 = r g_4 + (B + D)\delta$. For any third opposite-orientation element $h_k$ ($a_k > a_j$), if $B + D \le a_k - p$ then substituting $p g_0$ into $h_k = a_k g_0 + b_k g_1$ gives $h_k = (a_k - p - B - D) g_0 + (b_k + B + D) g_1 + r g_4$, either mixing $g_4$ into $h_k$ (if $r \ge 1$) or contradicting $a_k < c_{01}$ (if $r = 0$, as $(p + B + D) g_0 = (B + D) g_1$); hence $D > a_k - A = (a_k - a_j) + a_i$.
\item \emph{Type~\textup{III} ($A \le B, C > D$):} By $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry, $D > b_j$, and for any earlier opposite-orientation element $h_\ell$ ($c_\ell > c_i$), $B > (c_\ell - c_i) + c_j$.
\end{itemize}
On any opposite-orientation triple $(h_1, h_2, h_3)$, eight of the nine pairs $(\mathrm{type}(1, 2), \mathrm{type}(2, 3))$ fail immediately:
$(\textup{I}, \textup{I}), (\textup{I}, \textup{II}), (\textup{III}, \textup{I}), (\textup{III}, \textup{II})$ give $d_2 > D_{12} > b_2$ and $b_2 > B_{23} > d_2$;
$(\textup{II}, \textup{I}), (\textup{II}, \textup{II})$ give $d_2 > D_{12} > A_{23} + a_1 > B_{23} + a_1 > d_2$;
$(\textup{I}, \textup{III}), (\textup{III}, \textup{III})$ give $b_2 > B_{23} > C_{12} + c_3 > D_{12} + c_3 > b_2$.
Only $(\textup{II}, \textup{III})$ can survive. Thus on any $4$-tuple $(h_1, h_2, h_3, h_4)$, $\mathrm{type}(2, 3)$ would have to be both Type~\textup{III} and Type~\textup{II}, impossible. Partially ordering $\mathcal{B}_{01;45}$ by $h <_P h'$ iff $a < a'$ and $c < c'$ makes opposite-orientation sets exact antichains. Moreover, every maximal contiguous walk $W \subseteq \mathcal{B}_{01;45}$ is a chain in $<_P$ with uniform comparisons to every outside element: for adjacent $h, h + \delta \in W$, shifting one positive coefficient shows $a$ and $c$ each drop by $1$ (with uniqueness by Theorem~\ref{thm:nowrap}), so $h + \delta <_P h$; any outside $x \in \mathcal{B}_{01;45} \setminus W$ has $a$- and $c$-coordinates distinct from every point of $W$ (by strict incomparability on each binary component), so $x$ cannot lie between consecutive integers and therefore bears the exact same $<_P$-relation to $h + \delta$ as to $h$. Applying Dilworth's theorem to the induced quotient poset of maximal contiguous walks (whose antichains have size at most $3$) partitions $\mathcal{B}_{01;45}$ into at most $3$ same-orientation chains of whole maximal contiguous walks, each chain lying on a single step-$\delta$ line by Lemma~\ref{lem:walklock}.
\end{proof}

\begin{lemma}[No Cross-Edge Gaps and Walk-Gap Lock]\label{lem:gaplock}
Let $\mathcal{C} \subseteq \mathcal{B}_{01;45}$ be a same-orientation chain of whole maximal contiguous walks.
\begin{enumerate}
\item \textup{(No cross-edge gaps)} Between any two same-orientation elements $h_1 < h_2$ in $\mathcal{B}_{01;45}$ ($h_2 - h_1 = m\delta$, $m \ge 2$), no intermediate element $x = h_1 + r\delta$ ($1 \le r \le m - 1$) admits a representation in $\langle g_0, g_1, g_4, g_5 \rangle$ using generators from both $\{0, 1\}$ and $\{4, 5\}$. Consequently, every contiguous walk in $\mathcal{C}$ except possibly the topmost is top-\textup{A}-stopped ($h^{(i)} + \delta - g_2 \in H$).
\item \textup{(Top-\textup{A} walk lock)} $\mathcal{C}$ carries at most $2$ top-\textup{A}-stopped walks, hence at most $3$ contiguous walks in total.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Suppose $x = h_1 + r\delta = y_0 g_0 + y_1 g_1 + y_4 g_4 + y_5 g_5$ with $y_0 + y_1 \ge 1$ and $y_4 + y_5 \ge 1$. Avoiding mixed representations in $h_2 = x + (m - r)\delta$ and $h_1 = x - r\delta$ forces $y_0 + y_4 \le m - r - 1$ and $y_1 + y_5 \le r - 1$, so $y_0 + y_1 + y_4 + y_5 \le m - 2$. Subtracting $y_0 g_0 + y_1 g_1$ from $x = (a_1 - r) g_0 + (b_1 + r) g_1$ gives $y_4 g_4 + y_5 g_5 = (a_1 - r - y_0) g_0 + (b_1 + r - y_1) g_1$ (both right-hand coefficients $\ge 2$). If $y_5 \le d_1$, substituting into $h_1 = c_1 g_4 + d_1 g_5$ mixes $g_4$ with $g_0$ (as $y_4 < m < c_1$). If $y_5 > d_1$, set $t := y_5 - d_1 \in [1, r - y_1 - 1]$; subtracting $t\delta$ gives $(y_4 + t) g_4 + d_1 g_5 = (a_1 - r - y_0 + t) g_0 + (b_1 + r - y_1 - t) g_1$ with $y_4 + t = y_4 + y_5 - d_1 \le m - 3 < c_1$, again mixing $g_4$ with $\{0, 1\}$ in $h_1$. Now take $h_1 = h^{(i)}$ to be the top endpoint of any non-topmost walk in $\mathcal{C}$ and pick any element $h_2 \in \mathcal{C}$ in a higher walk (so $h_1, h_2$ are same-orientation with $h_2 - h_1 = m\delta$, $m \ge 2$, and $a_1, c_1 \ge m + 1 \ge 3$ by Lemma~\ref{lem:walklock}): if $h_1 + \delta - g_2 \notin H$, then since $h_1 + \delta - g_3 = h_1 - g_2 \notin H$, every factorization of $h_1 + \delta$ lies in $\langle g_0, g_1, g_4, g_5 \rangle$, so $h_1 + \delta$ has no $\{0, 1\}$--$\{4, 5\}$ inter-pair edge; moreover $h_1 + \delta = (a_1 - 1) g_0 + (b_1 + 1) g_1 = (c_1 - 1) g_4 + (d_1 + 1) g_5$ has all four coefficients $\ge 2$ (precluding a Type-\textup{B} boundary stop), which would force $h_1 + \delta \in \mathcal{B}_{01;45}$, contradicting maximality of the walk. Hence $h^{(i)} + \delta - g_2 \in H$.

(2)~Suppose $\mathcal{C}$ carries three top-\textup{A}-stopped walks with top endpoints $h^{(1)} < h^{(2)} < h^{(3)}$, writing $h^{(2)} - h^{(1)} = D_{12}\delta$ and $h^{(3)} - h^{(2)} = D_{23}\delta$ ($D_{12}, D_{23} \ge 2$). Since $h^{(1)}, h^{(2)}, h^{(3)} \in \mathcal{C}$ are pairwise same-orientation, Lemma~\ref{lem:walklock} gives $a^{(1)}, c^{(1)} \ge D_{12} + D_{23} + 1$. For each $i \in \{1, 2, 3\}$, $W_i := F - h^{(i)} + g_2 \in H$ satisfies $W_i - \delta = F - (h^{(i)} + \delta - g_2) \notin H$ and excludes $g_1, g_2, g_3, g_5$ (using $h^{(i)} + \delta - g_2 \in H$), so $W_i = \alpha_i g_0 + \gamma_i g_4$ with $W_1 - W_2 = D_{12}\delta$ and $W_2 - W_3 = D_{23}\delta$.

In $(\alpha_1 - \alpha_2) g_0 + (\gamma_1 - \gamma_2) g_4 = D_{12}\delta$, same-sign differences fail ($\le 0$ is impossible, and $\ge 0$ writes $h^{(2)} = h^{(1)} + u g_0 + v g_4$, mixing components in $h^{(2)}$). Thus $\alpha_1 - \alpha_2$ and $\gamma_1 - \gamma_2$ have opposite signs. If $\alpha_2 + \gamma_2 \ge D_{12} - 1$, picking $0 \le r_0 \le \alpha_2, 0 \le r_4 \le \gamma_2$ with $r_0 + r_4 = D_{12} - 1$ gives $W_1 - \delta = W_2 + (D_{12} - 1)\delta = (\alpha_2 - r_0) g_0 + r_0 g_1 + (\gamma_2 - r_4) g_4 + r_4 g_5 \in H$, contradiction; hence $\alpha_2 + \gamma_2 \le D_{12} - 2$.

Similarly, $\alpha_2 - \alpha_3$ and $\gamma_2 - \gamma_3$ have opposite signs; by $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry, assume $p := \alpha_2 - \alpha_3 \ge 1$ and $q := \gamma_3 - \gamma_2 \ge 1$ (so $p \le \alpha_2 \le D_{12} - 2$), giving $p g_0 = q g_4 + D_{23}\delta$. If $q \ge D_{23}$, then $p g_0 = (q - D_{23}) g_4 + D_{23} g_5$ ($p < a^{(1)}$); if $q < D_{23}$, setting $s := D_{23} - q \ge 1$ gives $(p + s) g_0 = s g_1 + q g_5$ ($p + s \le D_{12} + D_{23} - 3 < a^{(1)}$). In either case substituting into $h^{(1)} = a^{(1)} g_0 + b^{(1)} g_1$ mixes $\{0, 1\}$ with $g_5$, contradiction.
\end{proof}

\begin{lemma}[Bottom-\textup{A} Walk Lock]\label{lem:gaplock_dn}
Every same-orientation chain $\mathcal{C} \subseteq \mathcal{B}_{01;45}$ of whole maximal contiguous walks carries at most $2$ bottom-\textup{A}-stopped walks.
\end{lemma}

\begin{proof}
Apply the parity involution $2j \leftrightarrow 2j + 1$ to Lemma~\ref{lem:gaplock}(2): three bottom-\textup{A}-stopped walk endpoints $u^{(1)} < u^{(2)} < u^{(3)}$ in $\mathcal{C}$ produce witnesses $\widetilde{W}_i := F - u^{(i)} + g_3 = \beta_i g_1 + \varepsilon_i g_5$ with $\widetilde{W}_1 - \widetilde{W}_2 = D_{12}\delta$ and $\widetilde{W}_2 - \widetilde{W}_3 = D_{23}\delta$. Neither $(\beta_1 - \beta_2, \varepsilon_1 - \varepsilon_2)$ nor $(\beta_2 - \beta_3, \varepsilon_2 - \varepsilon_3)$ can have the same weak sign (otherwise one of the two endpoints equals the other plus a nonzero nonnegative combination of $g_1, g_5$, and substituting the $\{4, 5\}$ or $\{0, 1\}$ representation of the smaller creates an inter-pair edge in the larger---a sign-independent argument requiring no use of $\delta > 0$). The remaining steps mirror Lemma~\ref{lem:gaplock}(2) verbatim, forcing $\beta_2 + \varepsilon_2 \le D_{23} - 2$ and substituting into $u^{(3)}$ to mix components, contradiction.
\end{proof}

\begin{proposition}[Two-pair walk-count budget]\label{prop:twopair_budget}
Each of the three two-pair slots $\{2i, 2i+1\} \mid \{2j, 2j+1\}$ partitions into at most $3$ same-orientation chains of whole maximal contiguous walks (each chain lying on a single step-$\delta$ line and carrying at most $3$ contiguous walks, with at most $2$ top-\textup{A}-stopped and at most $2$ bottom-\textup{A}-stopped). Across all three two-pair slots, there are at most $27 K_{\max}(H)$ Betti elements.
\end{proposition}

\begin{proof}
Combining Lemmas~\ref{lem:opp3}, \ref{lem:gaplock}, and~\ref{lem:gaplock_dn}, each two-pair slot partitions into at most $3$ same-orientation chains of whole maximal contiguous walks, each carrying at most $3$ walks of length at most $K_{\max}(H)$. Thus every two-pair slot satisfies $|\mathcal{B}_{2i,2i+1;\,2j,2j+1}| \le 9 K_{\max}(H)$, contributing at most $27 K_{\max}(H)$ across all $3$ slots.
\end{proof}

We now turn to the three pair-quadruple slots $\{2i, 2i+1\} \mid \{0, \dots, 5\} \setminus \{2i, 2i+1\}$ (excluding $\{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$, already counted in Section~\ref{sec:nonmatched}). In slot $\{0, 1\} \mid \{2, 3, 4, 5\}$, Theorem~\ref{thm:nowrap} gives unique $h = a g_0 + b g_1$ ($a, b \ge 1$). At most $2$ elements per slot have $a = 1$ or $b = 1$ (antichain on $\{0, 1\}$), contributing at most $6$ across all $3$ slots. For every remaining element ($a, b \ge 2$), set
\[
W_{03}(h) := F - h + g_0 + g_3 = u_4 g_4 + u_5 g_5 \in S_{45}, \qquad W_{05}(h) := F - h + g_0 + g_5 = v_2 g_2 + v_3 g_3 \in S_{23},
\]
and define the two injective dual maps
\[
\psi^*(h) := W_{03}(h) + g_4 = W_{05}(h) + g_2 = F - h + g_0 + g_2 + g_4 + \delta = (v_2 + 1) g_2 + v_3 g_3 = (u_4 + 1) g_4 + u_5 g_5,
\]
\[
\psi_*(h) := \psi^*(h) + \delta = v_2 g_2 + (v_3 + 1) g_3 = u_4 g_4 + (u_5 + 1) g_5.
\]
Since $a, b \ge 2$, both $\psi^*(h)$ and $\psi_*(h)$ have zero $\{2, 3\}$--$\{4, 5\}$ inter-pair edges: in particular, $\psi^*(h) - g_3 - g_5 = F - (h - g_0 + \delta) \notin H$ (using $a \ge 2$), $\psi_*(h) - g_2 - g_4 = F - (h - g_1 - \delta) \notin H$ (using $b \ge 2$), while $\psi^*(h) - g_2 - g_4 = F - (h - g_1) \notin H$, $\psi_*(h) - g_3 - g_5 = F - (h - g_0) \notin H$, and the mixed inter-pair edges subtract $h - g_0$ or $h - g_1$ from $F$. They also satisfy the four exact membership identities
\begin{align*}
\psi^*(h) - g_0 &= F - (h - g_2 - g_5), & \psi^*(h) - g_1 &= F - (h - g_2 - g_4),\\
\psi_*(h) - g_0 &= F - (h - g_3 - g_5), & \psi_*(h) - g_1 &= F - (h - g_2 - g_5).
\end{align*}
Define the cross-edge signature $(e_{24}, e_{25}, e_{35}) := (\mathbf{1}[h - g_2 - g_4 \in H], \mathbf{1}[h - g_2 - g_5 \in H], \mathbf{1}[h - g_3 - g_5 \in H])$. Connectivity of $\{2, 3, 4, 5\}$ forbids $(0, 0, 0)$, and pattern $(0, 1, 0)$ forces $h = g_2 + g_5$ (if $h = g_2 + g_5 + u$ with $u \in H \setminus \{0\}$, any generator $g_k$ with $u - g_k \in H$ creates $e_{24} = 1$, $e_{35} = 1$, or an inter-pair edge to $\{0, 1\}$), which was already excluded.

\begin{proposition}[Minimal-Multiple Exclusion Across All Three Slots]\label{prop:c6_minmult}
Across all three pair-quadruple slots combined (excluding $\{g_0+g_3, g_0+g_5, g_2+g_5\}$ and the $\le 6$ elements with $a = 1$ or $b = 1$), let $S_{\mathrm{pure}}$ be the set of elements having signature $(1, 0, *)$ or $(0, 0, 1)$, or hitting a pure generator multiple via $\psi^*$ (when $v_3 = 0$ or $u_5 = 0$ in $(1, 1, 1)$ or $(1, 1, 0)$) or via $\psi_*$ (when $v_2 = 0$ or $u_4 = 0$ in $(1, 1, 1)$ or $(0, 1, 1)$). Then $|S_{\mathrm{pure}}| \le 6$.
\end{proposition}

\begin{proof}
Note that $\psi^*$ only hits pure multiples of even generators $g_0, g_2, g_4$, while $\psi_*$ only hits pure multiples of odd generators $g_1, g_3, g_5$, and each map is injective within its slot. Fix any generator, without loss of generality $g_0$, and let $m^*_0 := \min\{m \ge 1 : m g_0 \in \langle g_1, \dots, g_5 \rangle\}$. Three slot-cases can produce a pure multiple of $g_0$:
\begin{itemize}
\item \emph{Slot $\{0, 1\} \mid \{2, 3, 4, 5\}$, signature $(1, 0, *)$:} Here $y := \psi^*(h) - g_0 \in H$ satisfies $y - \delta = F - (h - g_2 - g_4) \notin H$ (so $y \in \SDN$), $y - g_2 = F - (h - g_5) \notin H$, and $y - g_4 = F - (h - g_3) \notin H$. Thus $y = m' g_0$ with $m' < m^*_0$, giving $\psi^*(h) = m^*_0 g_0$ with $(m^*_0 g_0 - g_2 \in H,\; m^*_0 g_0 - g_4 \in H) = (\textup{T}, \textup{T})$.
\item \emph{Slot $\{2, 3\} \mid \{0, 1, 4, 5\}$, pure-$g_0$ hit:} Here $\psi^*(h) = k g_0 = (u_4 + 1) g_4 + u_5 g_5$ excludes $g_2, g_3$ and has zero $\{0, 1\}$--$\{4, 5\}$ inter-pair edges. Theorem~\ref{thm:nowrap} applied directly to $z = k g_0$ forces $m^*_0 \le k < c_{01}$, so every outside representation of $m^*_0 g_0$ uses at least one generator from $\{g_2, g_3, g_4, g_5\}$. If $k > m^*_0$, substituting into $k g_0$ either introduces $g_2, g_3$ or creates a $\{0, 1\}$--$\{4, 5\}$ inter-pair edge, contradiction. Thus $\psi^*(h) = m^*_0 g_0$ with signature $(\textup{F}, \textup{T})$.
\item \emph{Slot $\{4, 5\} \mid \{0, 1, 2, 3\}$, pure-$g_0$ hit:} Symmetrically $\psi^*(h) = m^*_0 g_0$ with signature $(\textup{T}, \textup{F})$.
\end{itemize}
The three signatures $(\textup{T}, \textup{T}), (\textup{F}, \textup{T}), (\textup{T}, \textup{F})$ are pairwise mutually exclusive, so at most $1$ element across all three slots hits a pure multiple of $g_0$. Summing over $g_0, \dots, g_5$ gives $|S_{\mathrm{pure}}| \le 6$.
\end{proof}

In slot $\{0, 1\} \mid \{2, 3, 4, 5\}$, let $S_{\mathrm{main}}$ be the set of remaining pair-quadruple Betti elements (with $a, b \ge 2$ and outside $S_{\mathrm{pure}}$), partitioned by cross-edge signature $\sigma = (e_{24}, e_{25}, e_{35})$ as $S_{\mathrm{main}} = S'_{(1,1,1)} \sqcup S'_{(1,1,0)} \sqcup S'_{(0,1,1)}$. Fix a partition of $\mathcal{B}_{23;45}$ into at most $3$ same-orientation chains $\mathcal{C}$ of whole maximal contiguous walks (Lemma~\ref{lem:opp3}), and for each chain $\mathcal{C}$ write $S_{\mathrm{main}}(\mathcal{C})$ for the subset of $h \in S_{\mathrm{main}}$ whose dual image ($\psi^*(h)$ on $S'_{(1,1,1)} \sqcup S'_{(1,1,0)}$, or $\psi_*(h)$ on $S'_{(0,1,1)}$) lands in $\mathcal{C}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  scale=1.05, transform shape,
  bucket/.style={draw=black!70, rounded corners=2.5pt, inner sep=4pt, align=center, font=\scriptsize},
  tgt/.style={draw=black!70, rounded corners=2.5pt, inner sep=4pt, align=center, font=\scriptsize}
]
\definecolor{cGreen}{RGB}{34,122,68}
\definecolor{cBlue}{RGB}{44,98,162}
\definecolor{cAmber}{RGB}{214,148,26}

\node[font=\footnotesize\bfseries] at (7.0, 4.45) {Counting pair-quadruple elements ($\{0, 1\} \mid \{2, 3, 4, 5\}$): each $h \in S_{\mathrm{main}}$ maps into a chain $\mathcal{C} \subseteq \mathcal{B}_{23;45}$};

\node[bucket, fill=cGreen!16, draw=cGreen, minimum width=3.85cm] (s111) at (2.15, 3.30) {\textbf{$S'_{(1,1,1)}$}\\[1pt]{\scriptsize $e_{24} = e_{25} = e_{35} = 1$}};
\node[bucket, fill=cBlue!16, draw=cBlue, minimum width=3.85cm] (s110) at (2.15, 1.98) {\textbf{$S'_{(1,1,0)}$}\\[1pt]{\scriptsize $e_{24} = e_{25} = 1,\; e_{35} = 0$}};
\node[bucket, fill=cAmber!22, draw=cAmber, minimum width=3.85cm] (s011) at (2.15, 0.66) {\textbf{$S'_{(0,1,1)}$}\\[1pt]{\scriptsize $e_{24} = 0,\; e_{25} = e_{35} = 1$}};

\node[tgt, fill=cGreen!10, draw=cGreen!80, minimum width=5.90cm] (t111) at (10.70, 3.30) {Adjacent pairs $(b, b{+}\delta)$ inside walks in $\mathcal{C}$\\[1pt]{\scriptsize count $\le \sum_{i=1}^{N_{\mathcal{C}}} (K_i - 1) \le N_{\mathcal{C}}(K_{\max} - 1)$}};
\node[tgt, fill=cBlue!10, draw=cBlue!80, minimum width=5.90cm] (t110) at (10.70, 1.98) {Top-\textup{A}-stopped walk endpoints in $\mathcal{C}$\\[1pt]{\scriptsize count $\le \min(N_{\mathcal{C}}, 2)$ by Lemma~\ref{lem:gaplock}(2)}};
\node[tgt, fill=cAmber!14, draw=cAmber!90!black, minimum width=5.90cm] (t011) at (10.70, 0.66) {Bottom-\textup{A}-stopped walk endpoints in $\mathcal{C}$\\[1pt]{\scriptsize count $\le \min(N_{\mathcal{C}}, 2)$ by Lemma~\ref{lem:gaplock_dn}}};

\draw[->, >=stealth, thick, cGreen] (s111.east) -- (t111.west) node[midway, above, font=\scriptsize] {$h \mapsto (\psi^*(h), \psi_*(h))$};
\draw[->, >=stealth, thick, cBlue] (s110.east) -- (t110.west) node[midway, above, font=\scriptsize] {$h \mapsto \psi^*(h)$};
\draw[->, >=stealth, thick, cAmber!75!black] (s011.east) -- (t011.west) node[midway, above, font=\scriptsize, text=cAmber!65!black] {$h \mapsto \psi_*(h)$};

\node[draw=cGreen, fill=cGreen!8, rounded corners=2pt, inner sep=4.5pt, font=\scriptsize, align=center] at (7.0, -0.55) {
  Per chain $\mathcal{C}$ ($N_{\mathcal{C}} \le 3$ walks): $|S_{\mathrm{main}}(\mathcal{C})| \le N_{\mathcal{C}}(K_{\max} - 1) + 2\min(N_{\mathcal{C}}, 2) \le 3 K_{\max} + 1$.\\
  Across $\le 9$ chains: $\le 27 K_{\max} + 9$ (plus $\le 6$ boundary and $\le 6$ minimal-multiple elements $\implies 27 K_{\max} + 21$).
};
\end{tikzpicture}
\caption{How pair-quadruple Betti elements in slot $\{0, 1\} \mid \{2, 3, 4, 5\}$ are counted via the dual maps $\psi^*(h) = F - h + g_0 + g_2 + g_4 + \delta$ and $\psi_*(h) = \psi^*(h) + \delta$ (Theorem~\ref{thm:c6_sharp}). Here $e_{ij} = 1$ if $h - g_i - g_j \in H$ (the edge $i\text{--}j$ lies in $G_h$) and $0$ otherwise; $S_{\mathrm{main}}$ is the set of elements with $a, b \ge 2$ outside the minimal-multiple subset $S_{\mathrm{pure}}$; and $N_{\mathcal{C}} \le 3$ is the number of walks in a same-orientation chain $\mathcal{C} \subseteq \mathcal{B}_{23;45}$. Adding the at most six boundary elements ($a = 1$ or $b = 1$) and the at most six minimal-multiple elements in $S_{\mathrm{pure}}$ (Proposition~\ref{prop:c6_minmult}) gives at most $27 K_{\max}(H) + 21 \le 102$ pair-quadruple elements across all three slots.}
\label{fig:b_c6_injection}
\end{figure}

\needspace{8\baselineskip}
\begin{theorem}[Three-Way Pair-Quadruple Reduction]\label{thm:c6_sharp}
In slot $\{0, 1\} \mid \{2, 3, 4, 5\}$, each of the at most $3$ same-orientation chains $\mathcal{C} \subseteq \mathcal{B}_{23;45}$ receives at most $|S_{\mathrm{main}}(\mathcal{C})| \le 3 K_{\max}(H) + 1$ elements of $S_{\mathrm{main}}$ under the dual maps $\psi^*, \psi_*$. Consequently, across all three pair-quadruple slots (excluding $\{g_0+g_3, g_0+g_5, g_2+g_5\}$), there are at most $27 K_{\max}(H) + 21$ Betti elements.
\end{theorem}

\begin{proof}
Figure~\ref{fig:b_c6_injection} summarizes the injective maps on the three disjoint subsets $S'_{(1,1,1)}, S'_{(1,1,0)}, S'_{(0,1,1)}$ into each same-orientation chain $\mathcal{C} \subseteq \mathcal{B}_{23;45}$ carrying $N_{\mathcal{C}} \in \{0, 1, 2, 3\}$ maximal contiguous walks of lengths $K_i \le K_{\max}(H)$:
\begin{itemize}
\item On $S'_{(1,1,1)}$, both $\psi^*(h)$ and $\psi_*(h) = \psi^*(h) + \delta$ exclude $g_0, g_1$ and have positive coefficients on $\{2, 3\}$ and $\{4, 5\}$, so both belong to the same maximal contiguous walk of $\mathcal{B}_{23;45}$ (and hence to the same chain $\mathcal{C}$). Thus $h \mapsto \psi^*(h)$ injects into adjacent pairs $(b, b + \delta)$ inside walks in $\mathcal{C}$, contributing at most $\sum_{i=1}^{N_{\mathcal{C}}} (K_i - 1) \le N_{\mathcal{C}}(K_{\max} - 1)$.
\item On $S'_{(1,1,0)}$, $\psi^*(h) \in \mathcal{B}_{23;45}$ and $e_{35} = 0$ gives $(\psi^*(h) + \delta) - g_0 = F - (h - g_3 - g_5) \in H$, so $\psi^*(h)$ is the top endpoint of a top-\textup{A}-stopped walk in $\mathcal{C}$, contributing at most $\min(N_{\mathcal{C}}, 2)$ by Lemma~\ref{lem:gaplock}(2).
\item On $S'_{(0,1,1)}$, $\psi_*(h) \in \mathcal{B}_{23;45}$ and $e_{24} = 0$ gives $(\psi_*(h) - \delta) - g_1 = F - (h - g_2 - g_4) \in H$, so $\psi_*(h)$ is the bottom endpoint of a bottom-\textup{A}-stopped walk in $\mathcal{C}$, contributing at most $\min(N_{\mathcal{C}}, 2)$ by Lemma~\ref{lem:gaplock_dn}.
\end{itemize}
When $K_{\max}(H) = 0$, we have $\mathcal{B}_{23;45} = \emptyset$, so $S_{\mathrm{main}} = \emptyset$ and the bound $|S_{\mathrm{main}}(\mathcal{C})| \le 3 K_{\max}(H) + 1 = 1$ holds trivially. When $K_{\max}(H) \ge 1$, summing over $N_{\mathcal{C}} \in \{0, 1, 2, 3\}$ gives $|S_{\mathrm{main}}(\mathcal{C})| \le N_{\mathcal{C}}(K_{\max} - 1) + 2\min(N_{\mathcal{C}}, 2) \in \{0,\; K_{\max} + 1,\; 2K_{\max} + 2,\; 3K_{\max} + 1\} \le 3 K_{\max}(H) + 1$. Across all $\le 9$ chains of the three slots, $|S_{\mathrm{main}}| \le 27 K_{\max}(H) + 9$; adding the $\le 6$ boundary elements ($a = 1$ or $b = 1$) and $|S_{\mathrm{pure}}| \le 6$ (Proposition~\ref{prop:c6_minmult}) gives $27 K_{\max}(H) + 21$.
\end{proof}

\needspace{5\baselineskip}
\section{At Most Three Elements Split Into All Three Pairs ($M_3(H) \le 3$)}\label{sec:three_pair}

Let $\mathcal{B}_{123}$ be the set of three-pair Betti elements (Rosales graph $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$), with $M_3(H) := |\mathcal{B}_{123}|$. Matching the notation of Lemma~\ref{lem:axis_uncond}, by Theorem~\ref{thm:nowrap} every $h \in \mathcal{B}_{123}$ has unique unwrapped representations
\[
h = a g_0 + b g_1 = c' g_2 + d' g_3 = c g_4 + d g_5
\]
with all six coefficients $\ge 1$, and by Corollary~\ref{cor:nowrap_x}(2) its three complements $W_{25}(h) = \mu g_0 + \nu g_1$, $W_{05}(h) = \gamma g_2 + \eta g_3$, and $W_{03}(h) = \alpha g_4 + \beta g_5$ are unwrapped. Call an inter-pair edge of $G_x$ \emph{pure-\textup{UP}} if it joins two odd indices $(1, 3), (1, 5), (3, 5)$, \emph{pure-\textup{DN}} if it joins two even indices $(0, 2), (0, 4), (2, 4)$, and \emph{mixed} if it has opposite parity. Define the involution (matching Section~\ref{sec:walk_c6}, since $g_0 + g_2 + g_5 = g_0 + g_2 + g_4 + \delta$)
\[
\psi^*(h) := F - h + g_0 + g_2 + g_5 = (\mu + 1) g_0 + \nu g_1 = (\gamma + 1) g_2 + \eta g_3 = (\alpha + 1) g_4 + \beta g_5.
\]

\begin{lemma}[Single Line, Self-Line Involution, and No Third-Pair Wrap]\label{lem:o12_line}
\leavevmode
\begin{enumerate}
\item All elements of $\mathcal{B}_{123}$ lie on a single step-$\delta$ line.
\item For every $h \in \mathcal{B}_{123}$, all $9$ non-pure-\textup{UP} inter-pair edges of $\psi^*(h)$ vanish ($\psi^*(h) - g_{2i} - g_{2j}, \psi^*(h) - g_{2i} - g_{2j+1} \notin H$ for $i \ne j$), and $\psi^*(h) - h = s\delta$ for some $s \in \Z$.
\item Whenever $s \ge 1$ or $s \le -2$, all three matched pairs shift linearly between $h$ and $\psi^*(h)$: $(\mu+1, \nu) = (a - s, b + s)$, $(\gamma+1, \eta) = (c' - s, d' + s)$, and $(\alpha+1, \beta) = (c - s, d + s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~For any distinct $h, h' \in \mathcal{B}_{123}$, writing $h' = \hat{a} g_0 + \hat{b} g_1 = \hat{c}' g_2 + \hat{d}' g_3 = \hat{c} g_4 + \hat{d} g_5$, the three differences $a - \hat{a}$, $c' - \hat{c}'$, and $c - \hat{c}$ are nonzero (since all three pairs have unique unwrapped representations and zero inter-pair edges); by pigeonhole, two pairs share the same orientation, so Lemma~\ref{lem:walklock} forces $h' - h \in \delta\Z$.

(2)~Using $g_0 + g_2 + g_5 = g_0 + g_3 + g_4 = g_1 + g_2 + g_4$, we have $\psi^*(h) - g_0 - g_2 = F - (h - g_5) \notin H$ and $\psi^*(h) - g_0 - g_3 = \psi^*(h) - g_1 - g_2 = F - (h - g_4) \notin H$, and cyclically across all three pairs; hence all $9$ non-pure-\textup{UP} inter-pair edges of $\psi^*(h)$ vanish. If $\psi^*(h) = h$, then $s = 0$ and we are done. Suppose $\psi^*(h) \ne h$. On pair $\{0, 1\}$, $(a, b)$ and $(\mu + 1, \nu)$ are strictly incomparable:
if $(a, b) \le (\mu + 1, \nu)$ with strict inequality in one coordinate, then $\psi^*(h) - h = (\mu + 1 - a) g_0 + (\nu - b) g_1 > 0$; substituting $h = c' g_2 + d' g_3$ ($c', d' \ge 1$) into $\psi^*(h)$ creates either $(0, 2)$ or $(1, 2)$ in $\psi^*(h)$, contradiction;
if $(\mu + 1, \nu) \le (a, b)$ strictly, substituting $\psi^*(h) = (\gamma + 1) g_2 + \eta g_3$ ($\gamma + 1 \ge 1$, even if $\eta = 0$) into $h$ creates an inter-pair edge $(0, 2)$ or $(1, 2)$ in $h$, contradiction.
The same holds on $\{2, 3\}$ and $\{4, 5\}$. By pigeonhole, two pairs---without loss of generality $\{0, 1\}$ and $\{2, 3\}$---share the same orientation between $h$ and $\psi^*(h)$.
\begin{itemize}
\item \emph{Subcase $a > \mu + 1, b < \nu$ and $c' > \gamma + 1, d' < \eta$:} Here $b \ge 1$, $d' \ge 1$, $\mu + 1 \ge 1$, $\gamma + 1 \ge 1$, $h$ has no inter-pair edges, and $\psi^*(h)$ has no non-pure-\textup{UP} inter-pair edges. Thus Lemma~\ref{lem:walklock} applies directly with $(h, h') = (h, \psi^*(h))$ on $\{0, 1\}$ and $\{2, 3\}$, giving $\psi^*(h) = h + s\delta$ with $s = a - (\mu + 1) = c' - (\gamma + 1) \ge 1$.
\item \emph{Subcase $a < \mu + 1, b > \nu$ and $c' < \gamma + 1, d' > \eta$:} Set $k_1 := (\mu + 1) - a \in [1, \mu]$, $k_2 := b - \nu \in [1, b]$, $m_1 := (\gamma + 1) - c' \in [1, \gamma]$, and $m_2 := d' - \eta \in [1, d']$, so $h - \psi^*(h) = k_2 g_1 - k_1 g_0 = m_2 g_3 - m_1 g_2$.
  \begin{itemize}
  \item If $k_2 > k_1$ and $m_2 > m_1$: since $k_1 < \mu + 1$ and $m_1 < \gamma + 1$ cannot satisfy both $k_1 \ge \gamma + 1$ and $m_1 \ge \mu + 1$, either $k_1 \le \gamma$ (so $h = (\psi^*(h) + k_1\delta) + (k_2 - k_1) g_1 = (\gamma + 1 - k_1) g_2 + (\eta + k_1) g_3 + (k_2 - k_1) g_1$ creates $(1, 2)$ in $h$) or $m_1 \le \mu$ (so $h = (\psi^*(h) + m_1\delta) + (m_2 - m_1) g_3$ creates $(0, 3)$ in $h$).
  \item If $k_2 < k_1$ and $m_2 < m_1$: since $k_2 \le b$ and $m_2 \le d'$ cannot satisfy both $k_2 > d'$ and $m_2 > b$, either $k_2 \le d'$ (so $\psi^*(h) = (h - k_2\delta) + (k_1 - k_2) g_0 = (c' + k_2) g_2 + (d' - k_2) g_3 + (k_1 - k_2) g_0$ creates $(0, 2)$ in $\psi^*(h)$) or $m_2 \le b$ (so $\psi^*(h) = (h - m_2\delta) + (m_1 - m_2) g_2$ creates $(0, 2)$ in $\psi^*(h)$).
  \item If $k_2 \ge k_1$ and $m_2 \le m_1$ with not both equal (symmetric to $k_2 \le k_1, m_2 \ge m_1$): then $(m_2 - k_1)\delta = (k_2 - k_1) g_1 + (m_1 - m_2) g_2 > 0$ gives $1 \le m_2 - k_1 < d'$. Rewriting $(m_2 - k_1) g_3 = (m_1 - k_1) g_2 + (k_2 - k_1) g_1$ and substituting into $h = c' g_2 + d' g_3$ either creates $(1, 2)$ in $h$ (if $k_2 > k_1$) or contradicts $d' < c_{32}$ (if $k_2 = k_1$).
  \end{itemize}
  Hence $k_1 = k_2$ and $m_1 = m_2$, giving $\psi^*(h) = h - k_1 \delta$ (so $s = -k_1 \le -1$) with linear shifts on $\{0, 1\}$ and $\{2, 3\}$.
\end{itemize}

(3)~Write $\alpha + 1 = c - s + k_4 c_{45}$ and $\beta = d + s - k_4 c_{54}$ with $k_4 \in \Z$.

\emph{Case $s \ge 1$.} By (2), $(\mu + 1, \nu) = (a - s, b + s)$ and $(\gamma + 1, \eta) = (c' - s, d' + s)$, so $a - s \ge 1$, $b + s < c_{10}$, $c' - s \ge 1$, and $d' + s < c_{32}$.
\begin{itemize}
\item If $k_4 \le -1$: then $\beta = d + s - k_4 c_{54} > c_{54}$, contradicting unwrappedness of $W_{03}(h)$.
\item If $k_4 \ge 2$: then $\alpha + 1 \le c_{45}$ forces $s > c_{54}$, so $\psi^*(h) = (a - s + c_{54}) g_0 + (b + s - c_{54}) g_1 + (c_{45} - c_{54}) g_4$ has $a - s + c_{54} \ge 2$ and $c_{45} - c_{54} \ge 1$, creating the forbidden edge $(0, 4)$ in $\psi^*(h)$.
\item If $k_4 = 1$: set $t_0 := c_{54} - d \in [1, s]$, so $\beta = s - t_0 \in [0, s - 1]$. First check that for every $t \in [1, s]$, all $8$ inter-pair edges between $\{4, 5\}$ and $\{0, 1, 2, 3\}$ vanish in $h + t\delta$: indeed, $W_{05}(h) = \gamma g_2 + (d' + s) g_3$ has $\eta = d' + s \ge s + 1 \ge t + 1$, so $F - (h + t\delta - g_0 - g_5) = W_{05}(h) - t\delta \in H$, $F - (h + t\delta - g_0 - g_4) = W_{05}(h) - (t + 1)\delta \in H$, and $F - (h + t\delta - g_1 - g_5) = W_{05}(h) - (t - 1)\delta \in H$ (using $\eta \ge t + 1$ for $t \le s$), excluding all four $\{0, 1\}$--$\{4, 5\}$ edges in $h + t\delta$; the same check with $W_{25}(h)$ ($\nu = b + s \ge t + 1$) excludes all four $\{2, 3\}$--$\{4, 5\}$ edges.

At $t = t_0$, using $c_{54} g_5 = c_{45} g_4$ gives $h + t_0\delta = (c - t_0) g_4 + c_{54} g_5 = (c_{45} + c - t_0) g_4$. If $c \ge t_0$, then $h + t_0\delta$ is wrapped on $\{4, 5\}$ while admitting the outside representation $(a - t_0) g_0 + (b + t_0) g_1$ with zero $\{4, 5\}$-edges, contradicting Theorem~\ref{thm:nowrap}. Thus $c < t_0$, so $M := c_{45} - (t_0 - c) < c_{45}$ and $(h + t_0\delta) - g_5 \notin H$ by Theorem~\ref{thm:nowrap}. Set $Y := F - (h + t_0\delta - g_5) \in H$. We exclude $g_5, g_4, g_1, g_3$ from $Y$:
first, $Y - g_5 = F - (h + t_0\delta) \notin H$ and $Y - g_4 = F - (h + (t_0 - 1)\delta) \notin H$ (since $h + (t_0 - 1)\delta = (a - t_0 + 1) g_0 + (b + t_0 - 1) g_1 \in H$);
second, since $h + t_0\delta = M g_4$ ($M \ge 1$) and $g_1 - g_5 = g_0 - g_4$, we have $h + t_0\delta - g_5 + g_1 = (M - 1) g_4 + g_0 \in H$, so $Y - g_1 \notin H$, and symmetrically $h + t_0\delta - g_5 + g_3 = (M - 1) g_4 + g_2 \in H$, so $Y - g_3 \notin H$.
Therefore $Y = u_0 g_0 + v_0 g_2 \in \langle g_0, g_2 \rangle$. Adding $g_0 + g_2$ and using $F - (h + t_0\delta) + g_0 + g_2 + g_5 = \psi^*(h) - t_0\delta = h + \beta\delta$ yields
\[
h + \beta\delta = (u_0 + 1) g_0 + (v_0 + 1) g_2.
\]
If $\beta = 0$, this gives $h = (u_0 + 1) g_0 + (v_0 + 1) g_2$, creating a forbidden $(0, 2)$ edge in $h \in \mathcal{B}_{123}$. If $1 \le \beta \le s - 1$, compare $(u_0 + 1) g_0 + (v_0 + 1) g_2$ with $h + \beta\delta = (a - \beta) g_0 + (b + \beta) g_1 = (c' - \beta) g_2 + (d' + \beta) g_3$:
  \begin{itemize}
  \item if $u_0 + 1 \le a - \beta$ and $v_0 + 1 \le c' - \beta$, then subtracting $(u_0 + 1) g_0$ from $(a - \beta) g_0 + (b + \beta) g_1$ gives $(v_0 + 1) g_2 = (a - \beta - u_0 - 1) g_0 + (b + \beta) g_1$; substituting $(v_0 + 1) g_2$ into $h = c' g_2 + d' g_3$ (valid since $v_0 + 1 \le c' - \beta < c'$) creates a forbidden $(1, 3)$ edge in $h$;
  \item if $u_0 + 1 > a - \beta$ (or symmetrically $v_0 + 1 > c' - \beta$), then $(b + \beta) g_1 = (u_0 + 1 - a + \beta) g_0 + (v_0 + 1) g_2$; substituting $(b + \beta) g_1$ into $\psi^*(h) = (a - s) g_0 + (b + s) g_1$ (valid since $b + \beta < b + s$) creates the forbidden edge $(0, 2)$ in $\psi^*(h)$.
  \end{itemize}
\end{itemize}
Hence $k_4 = 0$.

\emph{Case $s \le -2$.} Write $\psi^*(h) = h - s'\delta$ ($s' \ge 2$) and consider $\psi_*(h) := \psi^*(h) + \delta = h - (s' - 1)\delta$, which has no non-pure-\textup{DN} inter-pair edges (exact parity mirror of $\psi^*(h)$: $\psi_*(h) - g_1 - g_3 = F - (h - g_4) \notin H$, etc.). Here $\alpha = c + (s' - 1) + k_4 c_{45}$ and $\beta + 1 = d - (s' - 1) - k_4 c_{54}$. If $k_4 \ge 1$ then $\alpha > c_{45}$, contradicting unwrappedness of $W_{03}(h)$. If $k_4 \le -2$, then $\alpha \ge 0$ and $c < c_{45}$ force $s' - 1 \ge 2 c_{45} - c > c_{45}$, so $b \ge s' > c_{45}$ (from $\nu = b - s' \ge 0$); using $c_{45}\delta = (c_{45} - c_{54}) g_5$ with $c_{45} > c_{54}$ gives $h = (a + c_{45}) g_0 + (b - c_{45}) g_1 + (c_{45} - c_{54}) g_5$, creating the forbidden edge $(0, 5)$ in $h$. If $k_4 = -1$, setting $t_0 := c_{45} - c \in [1, s' - 1]$ gives $h - t_0\delta = (d - t_0 + c_{54}) g_5$; if $d \ge t_0$, this wraps on $\{4, 5\}$ while admitting an outside representation $(a + t_0) g_0 + (b - t_0) g_1$ with zero $\{4, 5\}$-edges (excluded identically to the positive-shift case), contradicting Theorem~\ref{thm:nowrap}. Hence $d < t_0$, so $h - t_0\delta = M' g_5$ ($1 \le M' < c_{54}$) with $Y' := F - (h - t_0\delta - g_4) = u'_0 g_1 + v'_0 g_3$ (excluding $g_4, g_5$ by membership and $g_0, g_2$ via $(M' - 1) g_5 + g_1, (M' - 1) g_5 + g_3 \in H$), whence $h - (s' - 1 - t_0)\delta = (u'_0 + 1) g_1 + (v'_0 + 1) g_3$ yields the exact parity-mirror contradiction in $h$ or $\psi_*(h)$. Hence $k_4 = 0$.
\end{proof}

\begin{theorem}[Sharp Three-Pair Bound $M_3(H) \le 3$]\label{thm:o12_sharp}
In every constant-step symmetric $e = 6$ numerical semigroup $H$, either $\mathcal{B}_{123} = \emptyset$ (so $M_3(H) = 0$, as in $\langle 7, 8, 9, 10, 11, 12 \rangle$) or $\mathcal{B}_{123}$ forms a single contiguous step-$\delta$ walk $h_1, \dots, h_K$ satisfying $\psi^*(h_1) \in \{h_K, h_K - \delta\}$ and $M_3(H) = K \le 3$. Equality $M_3(H) = 3$ is attained.
\end{theorem}

\begin{proof}
If $\mathcal{B}_{123} = \emptyset$, then $M_3(H) = 0$ and there is nothing to prove; assume henceforth that $\mathcal{B}_{123} \ne \emptyset$. By Lemma~\ref{lem:o12_line}(3), if $h \in \mathcal{B}_{123}$ has $\psi^*(h) = h + s\delta$ ($s \ge 1$), then for every $1 \le t \le s$, $h + t\delta$ has positive coefficients on all six generators and zero inter-pair edges (e.g., $W_{03}(h) - (t + 1)\delta \in H$ since $\beta = d + s \ge s + 1 > t$), so $h + t\delta \in \mathcal{B}_{123}$; symmetrically, if $\psi^*(h) = h - s'\delta$ ($s' \ge 2$), then $h - t\delta \in \mathcal{B}_{123}$ for all $1 \le t \le s' - 1$. Writing $h_1 < \dots < h_K$ for the min-to-max span of $\mathcal{B}_{123}$ along its step-$\delta$ line, we have $\psi^*(h_1) - h_K = \psi^*(h_K) - h_1$: if this difference were $\ge \delta$ then $h_K + \delta \in \mathcal{B}_{123}$, and if it were $\le -2\delta$ then $h_1 - \delta \in \mathcal{B}_{123}$. Hence $h_1 - \delta \le \psi^*(h_K)$ and $\psi^*(h_1) \le h_K$, so $\mathcal{B}_{123} = \{h_1, \dots, h_K\}$ is a single contiguous walk with $\psi^*(h_1) \in \{h_K, h_K - \delta\}$, i.e., $h_1 + h_K \in \{F + g_0 + g_2 + g_5,\; F + g_0 + g_2 + g_5 + \delta\}$.

Assume for contradiction $K \ge 4$ (so $a_1, b_K, c'_1, d'_K, c_1, d_K \ge K \ge 4$). Look at the neighboring degrees $h_0 := h_1 - \delta$ and $h_{K+1} := h_K + \delta$. Since $h_1, h_K \in \mathcal{B}_{123}$, $h_0$ has no pure-\textup{DN} or mixed inter-pair edges (only possible pure-\textup{UP} edges $(1, 3), (1, 5), (3, 5)$) and $h_{K+1}$ has no pure-\textup{UP} or mixed inter-pair edges (only possible pure-\textup{DN} edges $(0, 2), (0, 4), (2, 4)$).
\begin{itemize}
\item \emph{Case 1 (At least one end has an inter-pair edge):} By parity and pair symmetry, assume $h_{K+1} - g_0 - g_2 \in H$. Since $h_{K+1}$ excludes $g_1, g_3, g_5$ from $h_{K+1} - g_0 - g_2$, we have $h_{K+1} = (p' + 1) g_0 + (q' + 1) g_2 + s' g_4 \in \SDN$. By Lemma~\ref{lem:axis_uncond}(2), $A := a_K - (p' + 1) \ge 0$, $C' := c'_K - (q' + 1) \ge 0$, and $C := c_K - s' \ge 0$. Subtracting $h_{K+1} = h_K + \delta$ from $3 h_K = (a_K g_0 + b_K g_1) + (c'_K g_2 + d'_K g_3) + (c_K g_4 + d_K g_5)$ yields $2 h_K - \delta = A g_0 + C' g_2 + C g_4 + b_K g_1 + d'_K g_3 + d_K g_5$. Substituting $h_1 + h_K = 2 h_K - (K - 1)\delta$ into $F = h_1 + h_K - g_0 - g_2 - g_5$ (when $\psi^*(h_1) = h_K$) and using $g_1 + g_3 + g_5 - (g_0 + g_2 + g_5) = 2\delta$ gives
\[
F = A g_0 + C' g_2 + C g_4 + (b_K - 1) g_1 + (d'_K - 1) g_3 + (d_K - 1) g_5 - (K - 4)\delta.
\]
Converting $K - 4$ copies of $g_1 \to g_0 + \delta$ (valid since $b_K - 1 \ge K - 1 > K - 4$) yields $F \in H$, contradiction. (When $\psi^*(h_1) = h_K - \delta$, the shift is $-(K - 3)\delta$, ruling out every $K \ge 3$.)
\item \emph{Case 2 (Neither end has an inter-pair edge):} Because $h_{K+1}$ has no inter-pair edge and does not lie in $\mathcal{B}_{123}$, at least one of $a_K, c'_K, c_K$ equals $1$ (if all three were $\ge 2$, then $h_{K+1} = (a_K - 1) g_0 + (b_K + 1) g_1 = (c'_K - 1) g_2 + (d'_K + 1) g_3 = (c_K - 1) g_4 + (d_K + 1) g_5$ would belong to $\mathcal{B}_{123}$); similarly at least one of $b_1, d'_1, d_1$ equals $1$. We cannot have both $b_1 = d'_1 = d_1 = 1$ and $a_K = c'_K = c_K = 1$ (else $h_0 = (K+1) g_0 = (K+1) g_2 = (K+1) g_4 \implies g_0 = g_2 = g_4$). Without loss of generality (by parity and pair symmetry), $c_K = 1$ and $a_K \ge 2$, so $h_{K+1} = (a_K - 1) g_0 + (b_K + 1) g_1 = (d_K + 1) g_5$ and $h_{K+2} = (a_K - 2) g_0 + (b_K + 2) g_1 \in H$. Since $h_{K+1}$ has no inter-pair edges, Theorem~\ref{thm:nowrap} gives $h_{K+1} - g_4 \notin H$, so $Y_{\mathrm{top}} := F - h_{K+1} + g_4 \in H$. Check every generator in $Y_{\mathrm{top}}$: $Y_{\mathrm{top}} - g_4 = F - h_{K+1} \notin H$; $Y_{\mathrm{top}} - g_5 = F - h_{K+2} \notin H$; and for $j \in \{0, 2\}$, $Y_{\mathrm{top}} - g_j = F - (h_{K+1} - g_4 + g_j) = F - (d_K g_5 + g_{j+1}) \notin H$ (since $d_K \ge 1$). Hence $Y_{\mathrm{top}} = u_0 g_1 + v_0 g_3 \in \langle g_1, g_3 \rangle$. Rewriting via $\psi^*(h_K) = F - h_K + g_0 + g_2 + g_5 = (F - h_{K+1} + g_4) + g_1 + g_3 = Y_{\mathrm{top}} + g_1 + g_3$ gives $\psi^*(h_K) = (u_0 + 1) g_1 + (v_0 + 1) g_3$, creating a forbidden $(1, 3)$ inter-pair edge in $h_1$ (if $\psi^*(h_1) = h_K$, so $\psi^*(h_K) = h_1$) or in $h_0$ (if $\psi^*(h_1) = h_K - \delta$, so $\psi^*(h_K) = h_1 - \delta = h_0$, contradicting the assumption that $h_0$ has no inter-pair edge), contradiction.
\end{itemize}
Hence $M_3(H) = K \le 3$. Sharpness is attained, for example, by $H = \langle 112, 143, 80, 111, 140, 171 \rangle$ ($\delta = 31$, $F = 881$), whose three-pair Betti walk is $\{591, 622, 653\}$.
\end{proof}

\section{How Long a Walk Can Be: All Stop Types Except \textup{AA}}\label{sec:CBA_BB}

Throughout Sections~\ref{sec:CBA_BB} and~\ref{sec:AA}, fix a maximal contiguous two-pair walk $h_1, \dots, h_K$ ($h_r = h_1 + (r - 1)\delta$, $K \ge 1$) in slot $\mathcal{B}_{01;45}$ (absent pair $\{2, 3\}$). By Theorem~\ref{thm:nowrap}, every $h_r$ has unique unwrapped representations
\[
h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5 \qquad (1 \le a_r < c_{01},\; 1 \le b_r < c_{10},\; 1 \le c_r < c_{45},\; 1 \le d_r < c_{54}),
\]
with linear shifts $a_r = a_K + K - r$, $b_r = b_1 + r - 1$, $c_r = c_K + K - r$, $d_r = d_1 + r - 1$ (hence $a_1, b_K, c_1, d_K \ge K$). Put $h_0 := h_1 - \delta$ and $h_{K+1} := h_K + \delta$. Since $h_1, h_K \in \mathcal{B}_{01;45}$, we automatically have $h_0 - g_2 = h_1 - g_3 \notin H$, $h_{K+1} - g_3 = h_K - g_2 \notin H$, and zero mixed inter-pair edges $(0, 5), (1, 4)$ at both $h_0$ and $h_{K+1}$. At each end, the walk stops for one of three exhaustive reasons (reading ordered stop types as $(\text{lower}, \text{upper}) \in \{\textup{A}, \textup{B}, \textup{C}\}^2$):
\begin{itemize}
\item \emph{Type~\textup{A} (exterior stop):} $h_0 - g_3 \in H$ (lower), respectively $h_{K+1} - g_2 \in H$ (upper);
\item \emph{Type~\textup{C} (inter-pair edge stop):} not Type~\textup{A}, and $G_{h_0}$ (resp.\ $G_{h_{K+1}}$) has an inter-pair edge between $\{0, 1\}$ and $\{4, 5\}$;
\item \emph{Type~\textup{B} (pure-power boundary stop):} neither Type~\textup{A} nor Type~\textup{C} (forcing $b_1 = 1$ or $d_1 = 1$ at $h_0$, resp.\ $a_K = 1$ or $c_K = 1$ at $h_{K+1}$, by maximality of the walk).
\end{itemize}
Write $X_r := F - h_r + g_0 + g_5 = \gamma_r g_2 + \eta_r g_3 \in S_{23}$ ($1 \le r \le K$; unwrapped by Corollary~\ref{cor:nowrap_x}(1)).

\subsection{Foundational walk barriers}

\begin{lemma}[Six-Axis Membership and Herzog Barriers]\label{lem:6axis}
For every two-pair walk $h_1, \dots, h_K$ ($K \ge 2$):
\begin{enumerate}
\item $K + 1 \le \min(c_{10}, c_{32}, c_{54})$.
\item $m_1 \ge b_K + 1$, $m_5 \ge d_K + 1$, $m'_0 \ge a_1 + 1$, $m'_4 \ge c_1 + 1$, $m_3 \ge \eta_1 + 1$ (and $m_3 \ge \eta_1 + \min(\gamma_1, r_{31} + r_{35}) + 1$, so $m_3 \ge \eta_1 + 2$ whenever $\gamma_1 \ge 1$ and $m_3 \ge \eta_1 + 3$ whenever $\gamma_1 \ge 2$), and symmetrically $m'_2 \ge \gamma_K + \min(\eta_K, r'_{20} + r'_{24}) + 1$.
\item $(b_K - 1, 0, 0), (0, \eta_1 - 1, 0), (0, 0, d_K - 1) \in \DUP$ and $(a_1 - 1, 0, 0), (0, \gamma_K - 1, 0), (0, 0, c_1 - 1) \in \DDN$.
\item \textup{(Herzog substitution barrier)} For every $1 \le r \le K$, no relation $A g_1 = B g_3 + C g_5$ ($A \ge 1$) in $\SUP$ can satisfy $B \le \eta_r$ and $C \le d_r$ (or $B = \eta_r + 1$, $C \le d_r - 1$, and $\gamma_r \ge 1$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~By Theorem~\ref{thm:nowrap}, $c_{10} > b_K \ge K$ and $c_{54} > d_K \ge K$, so $K + 1 \le \min(c_{10}, c_{54})$. Moreover, since $b_1 \ge 1$, we have $h_0 = (a_1 + 1) g_0 + (b_1 - 1) g_1 \in H$ unconditionally; since $c_{32} \delta = (c_{23} - c_{32}) g_2$, having $K \ge c_{32}$ gives $h_{c_{32}} = h_0 + (c_{23} - c_{32}) g_2 \in H + g_2$, contradicting $h_{c_{32}} \in \mathcal{B}_{01;45}$. Thus $K + 1 \le c_{32}$.

(2)~If $m_1 \le b_K$, substituting $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ into $h_K = a_K g_0 + b_K g_1$ introduces $g_3$ or a $(0, 5)$ cross-edge into $h_K$; symmetrically for $m_5, m'_0, m'_4$. For $m_3$: $X_1 = \gamma_1 g_2 + \eta_1 g_3$ excludes $g_1, g_5$, forcing $m_3 \ge \eta_1 + 1$. Set $t_0 := \min(\gamma_1, r_{31} + r_{35})$ and let $t := \min(t_0, m_3)$. Pick $0 \le t_1 \le r_{31}$ and $0 \le t_5 \le r_{35}$ with $t_1 + t_5 = t$. Subtracting $t\delta$ from $m_3 g_3 = r_{31} g_1 + r_{35} g_5$ yields
\[
t g_2 + (m_3 - t) g_3 = (r_{31} - t_1) g_1 + t_1 g_0 + (r_{35} - t_5) g_5 + t_5 g_4 \in \langle g_0, g_1, g_4, g_5 \rangle \setminus \{0\}.
\]
If $m_3 \le t_0$, then $t = m_3 \le \gamma_1$, so this substitutes $m_3 g_2$ directly into $X_1 = \gamma_1 g_2 + \eta_1 g_3$, placing a generator from $\{0, 1, 4, 5\}$ in $X_1$, contradiction. Hence $m_3 > t_0$, so $t = t_0 < m_3$, and avoiding a $\{0, 1, 4, 5\}$-term inside $X_1$ forces $m_3 - t_0 \ge \eta_1 + 1$. Note that $r_{31} + r_{35} \ge 2$ by minimal generation of $g_1, g_5$.

(3)~If $b_K g_1 - g_0 = (b_K - 1) g_1 + \delta \in H$, then $h_K = (a_K + 1) g_0 + (b_K g_1 - g_0)$ forces $b_K g_1 - g_0 \in S_{01}$, contradicting $b_K < c_{10}$; hence $(b_K - 1, 0, 0) \in \DUP$ (and symmetrically the other three axes). Moreover, by Corollary~\ref{cor:nowrap_x}(1), $\eta_1 = \eta_K + K - 1 \ge 1$ and $X_1 = (\gamma_1 + 1) g_2 + ((\eta_1 - 1) g_3 + \delta)$; if $(\eta_1 - 1) g_3 + \delta \in H$, it must lie in $S_{23}$ and force $\eta_1 \ge c_{32}$, contradicting Corollary~\ref{cor:nowrap_x}(1). Thus $(0, \eta_1 - 1, 0) \in \DUP$, and symmetrically $(0, \gamma_K - 1, 0) \in \DDN$.

(4)~From $F + g_1 = h_r + X_r - g_4 = (c_r - 1) g_4 + d_r g_5 + \gamma_r g_2 + \eta_r g_3 = c_r g_4 + (d_r - 1) g_5 + (\gamma_r - 1) g_2 + (\eta_r + 1) g_3$ (the second valid when $\gamma_r \ge 1$), substituting $B g_3 + C g_5 = A g_1$ and canceling $g_1$ yields $F \in H$.
\end{proof}

\subsection{Bounds for all five \textup{C}-stopped types ($K \le 1$)}

\begin{proposition}[Bound for \textup{C}-Stopped Walks]\label{prop:c_kill}
Every two-pair walk $h_1, \dots, h_K$ in $\mathcal{B}_{01;45}$ with a Type-\textup{C} stop at either end (\textup{CC}, \textup{CA}, \textup{AC}, \textup{CB}, or \textup{BC}) satisfies $K \le 1$.
\end{proposition}

\begin{proof}
Assume for contradiction $K \ge 2$ and $h_0$ is a Type-\textup{C} stop (upper Type-\textup{C} is the parity mirror). Since $h_0 - g_2, h_0 - g_3 \notin H$ and mixed inter-pair edges $(0, 5), (1, 4)$ vanish at $h_0$, either $h_0 - g_1 - g_5 \in H$ or $h_0 - g_0 - g_4 \in H$.
\begin{itemize}
\item If $h_0 - g_1 - g_5 \in H$: any factorization of $h_0$ using both $g_1$ and $g_5$ cannot use $g_0, g_2, g_3$, or $g_4$ (else an exterior generator or forbidden mixed cross-edge occurs in $h_0$), giving $h_0 = (p + 1) g_1 + (s + 1) g_5 \in \SUP$ ($p, s \ge 0$). By Lemma~\ref{lem:axis_uncond}(1), $B := b_1 - (p + 1) \ge 0$ and $D := d_1 - (s + 1) \ge 0$. Subtracting $h_0$ from $2 h_1 = (a_1 g_0 + b_1 g_1) + (c_1 g_4 + d_1 g_5)$ yields
\[
h_2 = 2 h_1 - h_0 = a_1 g_0 + B g_1 + c_1 g_4 + D g_5,
\]
creating a forbidden $(0, 4)$ inter-pair edge in $G_{h_2}$ (since $a_1, c_1 \ge 1$ and $K \ge 2$), contradiction.
\item If $h_0 - g_0 - g_4 \in H$ (and $h_0 - g_1 - g_5 \notin H$): any factorization of $h_0$ using both $g_0$ and $g_4$ cannot use $g_1, g_2, g_3$, or $g_5$, giving $h_0 = (x + 1) g_0 + (y + 1) g_4$ ($x, y \ge 0$). If $x + 1 \ge a_1 + 1$, then $h_0 = (a_1 + 1) g_0 + (b_1 - 1) g_1$ forces $b_1 \ge 2$ and $(b_1 - 1) g_1 = (x - a_1) g_0 + (y + 1) g_4$, which substitutes into $h_1 = a_1 g_0 + b_1 g_1$ to create a $(1, 4)$ cross-edge, contradiction. Thus $x + 1 \le a_1$, and symmetrically $y + 1 \le c_1$. Subtracting $h_0$ from $2 h_1$ yields $h_2 = (a_1 - x - 1) g_0 + b_1 g_1 + (c_1 - y - 1) g_4 + d_1 g_5$, creating a forbidden $(1, 5)$ inter-pair edge in $G_{h_2}$, contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Pure-power boundary corners and bounds for \textup{BA}/\textup{AB} walks ($K \le 3$)}

We first isolate the shared corner-comparison lemma for any walk with a lower Type-\textup{B} stop; it will be used in both Proposition~\ref{prop:ba_sharp} (\textup{BA}/\textup{AB}) and Proposition~\ref{prop:bb_sharp} (\textup{BB}).

\begin{lemma}[Corner Comparison at a Lower Type-\textup{B} Stop]\label{lem:bot_compare}
Let $h_1, \dots, h_K$ ($K \ge 2$) be a two-pair walk in $\mathcal{B}_{01;45}$ whose lower stop $h_0$ is Type-\textup{B} with $b_1 = 1$ (so $h_0 = (a_1 + 1) g_0 = (c_1 + 1) g_4 + (d_1 - 1) g_5$). Then:
\begin{enumerate}
\item $Y_{\mathrm{bot}} := F - h_0 + g_1$ lies in $\SDN$, say $Y_{\mathrm{bot}} = u'_0 g_0 + v'_0 g_2 + w'_0 g_4$ (with $u'_0 = 0$ if $d_1 \ge 2$), giving a corner $P_{\mathrm{bot}} := (a_1 + u'_0, v'_0, w'_0) \in \ZDN(F + \delta)$ that satisfies $Y_{\mathrm{bot}} + g_4 = X_1 + \delta$ and $v'_0 \le \gamma_1$.
\item For \emph{every} corner $Q = (\tilde{u}, \tilde{v}, \tilde{w}) \in \ZDN(F + \delta)$ with $\tilde{v} > v'_0$, we have $\tilde{v} - v'_0 \ge m'_2$ (and in particular $\tilde{v} \ge m'_2$ and $m'_2 g_2 - \delta \notin H$).
\end{enumerate}
Symmetrically, at an upper Type-\textup{B} stop $h_{K+1}$ with $c_K = 1$, $Y_{\mathrm{top}} := F - h_{K+1} + g_4 = u_0 g_1 + v_0 g_3 + w_0 g_5 \in \SUP$ (with $w_0 = 0$ if $a_K \ge 2$) yields a corner $P_{\mathrm{top}} := (u_0, v_0, d_K + w_0) \in \ZUP(F - \delta)$ with $Y_{\mathrm{top}} + g_1 = X_K - \delta$ and $v_0 \le \eta_K$, and any corner $P = (\tilde{u}, \tilde{v}, \tilde{w}) \in \ZUP(F - \delta)$ with $\tilde{v} > v_0$ satisfies $\tilde{v} - v_0 \ge m_3$ (and hence $m_3 g_3 + \delta \notin H$).
\end{lemma}

\begin{proof}
Since $h_0$ has an outside representation $(c_1 + 1) g_4 + (d_1 - 1) g_5$ and no inter-pair edges from $\{0, 1\}$, Theorem~\ref{thm:nowrap} gives $h_0 - g_1 \notin H$. Thus $Y_{\mathrm{bot}} := F - h_0 + g_1 \in H$. We exclude the three odd generators from $Y_{\mathrm{bot}}$: $Y_{\mathrm{bot}} - g_1 = F - h_0 \notin H$; $Y_{\mathrm{bot}} - g_3 = F - (h_0 - g_1 + g_3) = F - (a_1 g_0 + g_2) \notin H$ (since $h_0 - g_1 + g_3 = h_1 + g_2 - g_1 = a_1 g_0 + g_2 \in H$); and $Y_{\mathrm{bot}} - g_5 = F - (h_0 - g_1 + g_5) = F - (a_1 g_0 + g_4) \notin H$ (since $h_0 - g_1 + g_5 = h_1 + g_4 - g_1 = a_1 g_0 + g_4 \in H$). Hence $Y_{\mathrm{bot}} = u'_0 g_0 + v'_0 g_2 + w'_0 g_4 \in \SDN$. When $d_1 \ge 2$, we have $h_{-1} := h_0 - \delta = (c_1 + 2) g_4 + (d_1 - 2) g_5 \in H$, so $Y_{\mathrm{bot}} - g_0 = F - h_{-1} \notin H$, forcing $u'_0 = 0$. Adding $a_1 g_0 = h_0 - g_0$ to $Y_{\mathrm{bot}}$ gives $P_{\mathrm{bot}} \cdot \mathbf{g}_{\mathrm{dn}} = F + \delta$, so $P_{\mathrm{bot}} \in \ZDN(F + \delta)$, and $Y_{\mathrm{bot}} + g_4 = F - (h_1 - \delta) + g_1 + g_4 = F - h_1 + g_0 + g_5 + \delta = X_1 + \delta$.

(1)~To prove $v'_0 \le \gamma_1$, assume for contradiction $v'_0 \ge \gamma_1 + 1$ and set $t_0 := v'_0 - \gamma_1 \ge 1$. Since $K \ge 2$, Corollary~\ref{cor:nowrap_x}(1) gives $\eta_1 \ge K - 1 \ge 1$, so $W_{\mathrm{DN}}(u'_0, t_0 - 1, w'_0 + 1) = (u'_0 g_0 + t_0 g_2 + (w'_0 + 1) g_4) - g_2 - \delta = (\eta_1 - 1) g_3 + \delta$. Since $X_1 = (\gamma_1 + 1) g_2 + ((\eta_1 - 1) g_3 + \delta)$ is unwrapped in $S_{23}$, we have $(\eta_1 - 1) g_3 + \delta \notin H$. By Proposition~\ref{prop:z3dual}(1), some corner $Q' = (u'', v'', w'') \in \ZDN(F + \delta)$ covers $(u'_0, t_0 - 1, w'_0 + 1)$, so $u'' \ge u'_0$, $v'' \ge t_0 - 1$, and $w'' \ge w'_0 + 1 > w'_0$. Compare $Q'$ with $P_{\mathrm{bot}} = (a_1 + u'_0, v'_0, w'_0)$:
\begin{itemize}
\item If $u'' \ge a_1 + u'_0$: since $Q' \cdot \mathbf{g}_{\mathrm{dn}} = P_{\mathrm{bot}} \cdot \mathbf{g}_{\mathrm{dn}}$, we must have $v'' < v'_0$, giving $(v'_0 - v'') g_2 = (u'' - a_1 - u'_0) g_0 + (w'' - w'_0) g_4$ with $1 \le v'_0 - v'' \le v'_0 - (t_0 - 1) = \gamma_1 + 1$. Substituting into $X_1 = \gamma_1 g_2 + \eta_1 g_3$ (converting one $g_3 \to g_2 + \delta$ and absorbing $+\delta$ into $g_4 \to g_5$ when $v'_0 - v'' = \gamma_1 + 1$) places $g_4$ or $g_5$ inside $X_1$, contradiction.
\item If $u'' < a_1 + u'_0$ and $v'' \ge v'_0$: then $(a_1 + u'_0 - u'') g_0 = (v'' - v'_0) g_2 + (w'' - w'_0) g_4$ with $1 \le a_1 + u'_0 - u'' \le a_1$, substituting into $h_1 = a_1 g_0 + g_1$ to create a $(1, 4)$ cross-edge in $h_1$, contradiction.
\item If $u'' < a_1 + u'_0$ and $v'' < v'_0$: put $A_0 := a_1 + u'_0 - u'' \in [1, a_1]$, $B_0 := v'_0 - v'' \in [1, \gamma_1 + 1]$, and $C_0 := w'' - w'_0 \ge 1$, so $A_0 g_0 + B_0 g_2 = C_0 g_4$. Substituting into $F + g_4 = h_1 + X_1 - g_0 - g_5 + g_4 = a_1 g_0 + \gamma_1 g_2 + \eta_1 g_3$ cancels $g_4$ to give $F \in H$ if $B_0 \le \gamma_1$; if $B_0 = \gamma_1 + 1$, rewriting one $g_3 = g_2 + \delta$ gives $F + g_4 = (a_1 - A_0) g_0 + C_0 g_4 + (\eta_1 - 1) g_3 + \delta$, giving $F \in H$ if $C_0 \ge 2$ and contradicting minimal generation $g_4 = A_0 g_0 + (\gamma_1 + 1) g_2$ if $C_0 = 1$.
\end{itemize}
Thus $v'_0 \le \gamma_1$.

(2)~Let $Q = (\tilde{u}, \tilde{v}, \tilde{w}) \in \ZDN(F + \delta)$ satisfy $\tilde{v} > v'_0$. Note that if $\tilde{v} - v'_0 \ge m'_2$, then $\tilde{v} \ge m'_2$, so $(0, m'_2, 0) \le Q \in \DDN$ forces $m'_2 g_2 - \delta \notin H$ by Proposition~\ref{prop:z3dual}(1). Thus it suffices to prove $\tilde{v} - v'_0 \ge m'_2$.
\begin{itemize}
\item \emph{Subcase $d_1 \ge 2$:} Then $u'_0 = 0$, $P_{\mathrm{bot}} = (a_1, v'_0, w'_0)$, and $W_{\mathrm{DN}}(a_1 + 1, 0, 0) = h_0 - \delta = h_{-1} \in H$, so Proposition~\ref{prop:z3dual}(1) forces $\tilde{u} \le a_1$. Subtracting $Q \cdot \mathbf{g}_{\mathrm{dn}} = P_{\mathrm{bot}} \cdot \mathbf{g}_{\mathrm{dn}}$ gives
\[
(\tilde{v} - v'_0) g_2 = (a_1 - \tilde{u}) g_0 + (w'_0 - \tilde{w}) g_4.
\]
If $\tilde{w} \le w'_0$, then $(\tilde{v} - v'_0) g_2 \in \langle g_0, g_4 \rangle$, forcing $\tilde{v} - v'_0 \ge m'_2$ by definition of $m'_2$. If $\tilde{w} > w'_0$, then $a_1 - \tilde{u} \ge 1$ and $(a_1 - \tilde{u}) g_0 = (\tilde{v} - v'_0) g_2 + (\tilde{w} - w'_0) g_4$ substitutes directly into $h_1 = a_1 g_0 + g_1$, giving $h_1 - g_2 \in H$, contradiction.
\item \emph{Subcase $d_1 = 1$:} Then $h_0 = (a_1 + 1) g_0 = (c_1 + 1) g_4$. Repeatedly replacing $(a_1 + 1) g_0$ by $(c_1 + 1) g_4$ inside both $P_{\mathrm{bot}}$ and $Q$ produces corners $\widehat{P} = (\hat{u}, v'_0, \hat{w})$ and $\widetilde{Q} = (\tilde{u}_1, \tilde{v}, \tilde{w}_1)$ in $\ZDN(F + \delta)$ with $0 \le \hat{u}, \tilde{u}_1 \le a_1$.
  \begin{itemize}
  \item If $\tilde{u}_1 \le \hat{u}$ and $\tilde{w}_1 \le \hat{w}$: then $(\tilde{v} - v'_0) g_2 = (\hat{u} - \tilde{u}_1) g_0 + (\hat{w} - \tilde{w}_1) g_4 \in \langle g_0, g_4 \rangle$, so $\tilde{v} - v'_0 \ge m'_2$.
  \item If $\tilde{u}_1 < \hat{u}$ and $\tilde{w}_1 > \hat{w}$: then $(\hat{u} - \tilde{u}_1) g_0 = (\tilde{v} - v'_0) g_2 + (\tilde{w}_1 - \hat{w}) g_4$ with $1 \le \hat{u} - \tilde{u}_1 \le a_1$, substituting into $h_1 = a_1 g_0 + g_1$ to give $h_1 - g_2 \in H$, contradiction.
  \item If $\tilde{u}_1 \ge \hat{u}$ and $\tilde{w}_1 < \hat{w}$: then $(\hat{w} - \tilde{w}_1) g_4 = (\tilde{u}_1 - \hat{u}) g_0 + (\tilde{v} - v'_0) g_2$. Divide $\hat{w} - \tilde{w}_1$ by $c_1 + 1$: write $\hat{w} - \tilde{w}_1 = Q_w(c_1 + 1) + R_w$ with $Q_w \ge 0$ and $0 \le R_w \le c_1$. If $Q_w = 0$, then $1 \le \hat{w} - \tilde{w}_1 \le c_1$, so substituting into $h_1 = c_1 g_4 + g_5$ gives $h_1 - g_2 \in H$, contradiction. If $Q_w \ge 1$, replace $Q_w(c_1 + 1) g_4$ by $Q_w(a_1 + 1) g_0$ and cancel $(\tilde{u}_1 - \hat{u}) g_0$ (valid since $\tilde{u}_1 - \hat{u} \le a_1 < Q_w(a_1 + 1)$); this leaves $(\tilde{v} - v'_0) g_2 = \bigl(Q_w(a_1 + 1) - (\tilde{u}_1 - \hat{u})\bigr) g_0 + R_w g_4 \in \langle g_0, g_4 \rangle$, forcing $\tilde{v} - v'_0 \ge m'_2$.
  \end{itemize}
\end{itemize}
The upper Type-\textup{B} statement follows identically by parity and $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry.
\end{proof}

\begin{proposition}[Sharp Bound for Half-Stopped Walks]\label{prop:ba_sharp}
Every \textup{BA} or \textup{AB} two-pair walk $h_1, \dots, h_K$ in $\mathcal{B}_{01;45}$ satisfies $K \le 3$, and equality is attained.
\end{proposition}

\begin{proof}
We first outline the proof, in three short steps. Since neither Lemma~\ref{lem:bot_compare} nor the steps below rely on the sign of $\delta$, parity symmetry ($\delta \mapsto -\delta$, swapping even and odd generators) reduces \textup{AB} to \textup{BA}; we therefore treat \textup{BA} ($h_0$ Type-\textup{B}, $h_{K+1} - g_2 \in H$) with $K \ge 2$. First, Lemma~\ref{lem:bot_compare} gives a lower corner $P_{\mathrm{bot}} \in \ZDN(F + \delta)$ with $v'_0 \le \gamma_1$. Second, the upper Type-\textup{A} witness produces a corner $P'_{\mathrm{hi}} \in \ZDN(F + \delta)$ whose $g_2$-coordinate $q' < m'_2$ must satisfy $q' \le v'_0 \le \gamma_1$ by Lemma~\ref{lem:bot_compare}(2). Third, substituting $h_{K+1}$ into $F$ gives an explicit identity forcing $F \in H$ whenever $K \ge 4$.

\emph{Step 1 (Lower and upper corners).} Since $h_0$ is Type-\textup{B}, without loss of generality $b_1 = 1$, so Lemma~\ref{lem:bot_compare}(1) gives $P_{\mathrm{bot}} = (a_1 + u'_0, v'_0, w'_0) \in \ZDN(F + \delta)$ with $v'_0 \le \gamma_1$. At the upper Type-\textup{A} stop $h_{K+1} - g_2 \in H$, every factorization of $h_{K+1} - g_2$ lies in $\SDN$ (as $h_{K+1} - g_2 - g_{2j+1} = h_K - g_2 - g_{2j} \notin H$); choose $h_{K+1} - g_2 = p' g_0 + q' g_2 + s' g_4 \in \SDN$ minimizing $q' < m'_2$. As in Lemma~\ref{lem:gaplock}(2), $W_{K+1} := F - h_K + g_2 \in H$ excludes $g_1, g_2, g_3, g_5$, so $W_{K+1} = \alpha'_0 g_0 + \gamma'_4 g_4$. Adding $h_{K+1} - g_2$ to $W_{K+1}$ yields the corner $P'_{\mathrm{hi}} := (p' + \alpha'_0, q', s' + \gamma'_4) \in \ZDN(F + \delta)$.

\emph{Step 2 ($q' \le \gamma_1$).} If $q' > v'_0$, then Lemma~\ref{lem:bot_compare}(2) applied to $Q = P'_{\mathrm{hi}}$ yields $q' \ge m'_2$, contradicting $q' < m'_2$. Hence $q' \le v'_0 \le \gamma_1$.

\emph{Step 3 (Direct contradiction for $K \ge 4$).} By Lemma~\ref{lem:axis_uncond}(2), $A := a_K - p' \ge 0$ and $C := c_K - s' \ge 0$. Substituting $h_K = (a_K g_0 + b_K g_1) + (c_K g_4 + d_K g_5) - (h_{K+1} - \delta)$ directly into $F = h_K - (K - 1)\delta + \gamma_1 g_2 + \eta_1 g_3 - g_0 - g_5$ yields
\begin{equation}\label{eq:master_zc}
F = A g_0 + (b_K - 1) g_1 + (\gamma_1 - q') g_2 + (\eta_1 - 1) g_3 + C g_4 + (d_K - 1) g_5 - (K - 4)\delta.
\end{equation}
Since $K \ge 4$, Corollary~\ref{cor:nowrap_x}(1) gives $\eta_1 \ge K - 1 \ge 3$, so every coefficient in~\eqref{eq:master_zc} is nonnegative. Converting $K - 4$ copies of $g_1 \to g_0 + \delta$ (valid since $b_K - 1 \ge K - 1$) yields $F \in H$, contradiction. Thus $K \le 3$. Sharpness is attained for \textup{BA} by $\langle 112, 125, 132, 145, 64, 77 \rangle$ ($\delta = 13, F = 707$, walk $\{461, 474, 487\}$) and for \textup{AB} by $\langle 57, 64, 77, 84, 73, 80 \rangle$ ($\delta = 7, F = 407, \rho(H) = 20$, walk $\{299, 306, 313\}$ in $\{0, 1\} \mid \{4, 5\}$, with $299 = 3 g_0 + 2 g_1 = 3 g_4 + g_5$, lower Type-\textup{A} neighbor $292 = 2 g_1 + g_3 + g_5$, and upper Type-\textup{B} neighbor $320 = 5 g_1 = 4 g_5$).
\end{proof}

\subsection{Bound for all \textup{BB} walks ($K \le 2$)}

\begin{proposition}[Sharp Bound for Doubly Boundary-Stopped Walks]\label{prop:bb_sharp}
Every \textup{BB} two-pair walk $h_1, \dots, h_K$ in $\mathcal{B}_{01;45}$ satisfies $K \le 2$, and equality is attained.
\end{proposition}

\begin{proof}
Assume for contradiction $K \ge 3$. By Proposition~\ref{prop:c_kill}, neither $h_0$ nor $h_{K+1}$ has an inter-pair edge, so $b_1 = 1$ or $d_1 = 1$, and $a_K = 1$ or $c_K = 1$. We cannot have $b_1 = d_1 = a_K = c_K = 1$ (else $h_0 = (K + 1) g_0 = (K + 1) g_4 \implies g_0 = g_4$). By Corollary~\ref{cor:nowrap_x}(1), $X_1, \dots, X_K$ is jump-free with $\eta_1 = \eta_K + K - 1$ and $\gamma_K = \gamma_1 + K - 1$. Our plan is three steps: first, maximizing the $g_3$- and $g_2$-coordinates of the two Type-\textup{B} corners forces gaps $j_{\mathrm{hi}}, j_{\mathrm{lo}} \ge 3$; second, this constructs a dual element $Z_{\mathrm{hi}} \in S_{45}$ whose $g_5$-drop forces $s'_0 \ge b_K + 1$; third, comparing with the lower corner yields either $K \ge K + 1$ or $h_K - g_2 \in H$.

Since not all four of $b_1, d_1, a_K, c_K$ equal $1$, without loss of generality (by parity and $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry) $c_K = 1$ and $a_K \ge 2$. Then $h_{K+1} = (d_K + 1) g_5$ and $h_{K+2} = (a_K - 2) g_0 + (b_K + 2) g_1 \in H$, so $W_{\mathrm{UP}}(0, 0, d_K + 1) = h_{K+2} \in H$ forces $w' \le d_K$ for every \textup{UP} corner, and Lemma~\ref{lem:bot_compare}(1) gives $w_0 = 0$. Choose $P_{\mathrm{top}} = (u_0, v_0, d_K) \in \ZUP(F - \delta)$ maximizing $v_0 \le \eta_K$, and put $j_{\mathrm{hi}} := \eta_K - v_0 \ge 0$. At $h_0$ we have $b_1 = 1$ or $d_1 = 1$. We write Steps~1 and~2 for $b_1 = 1$ (choosing $P_{\mathrm{bot}} = (a_1 + u'_0, v'_0, w'_0) \in \ZDN(F + \delta)$ maximizing $v'_0 \le \gamma_1$, with $j_{\mathrm{lo}} := \gamma_1 - v'_0 \ge 0$); if instead $d_1 = 1 < b_1$, apply Lemma~\ref{lem:bot_compare} with $\{0, 1\}$ and $\{4, 5\}$ exchanged at the lower stop only, leaving $X_r$ and all upper data in Step~2 unchanged so $j_{\mathrm{lo}}, j_{\mathrm{hi}} \ge 3$ and $s'_0 \ge b_K + 1$ hold verbatim.
\begin{itemize}
\item \emph{Step 1 ($m_3 g_3 + \delta \notin H$, $m'_2 g_2 - \delta \notin H$, and $j_{\mathrm{lo}}, j_{\mathrm{hi}} \ge 3$).} Since $K \ge 3$, we have $\eta_1 - 1 = \eta_K + K - 2 \ge \eta_K + 1 > v_0$. By Lemma~\ref{lem:6axis}(3), $(0, \eta_1 - 1, 0) \in \DUP$, so some corner $P \in \ZUP(F - \delta)$ has $g_3$-coordinate $> v_0$; Lemma~\ref{lem:bot_compare}(2) therefore forces $m_3 g_3 + \delta \notin H$. Symmetrically, $m'_2 g_2 - \delta \notin H$.

Now cancel $v'_0 g_2$ from $Y_{\mathrm{bot}} + g_4 = X_1 + \delta$ to obtain
\[
u'_0 g_0 + (w'_0 + 1) g_4 = j_{\mathrm{lo}} g_2 + \eta_1 g_3 + \delta.
\]
If $j_{\mathrm{lo}} = 0$, this says $\eta_1 g_3 + \delta \in H$, which gives $m_3 g_3 + \delta \in H$ (as $m_3 \ge \eta_1 + 1$), contradiction. If $j_{\mathrm{lo}} \in \{1, 2\}$, note that $u'_0 + w'_0 + 1 \ge 2$ (otherwise $u'_0 = w'_0 = 0$ gives $g_4 = (j_{\mathrm{lo}} - 1) g_2 + (\eta_1 + 1) g_3$, contradicting minimal generation or distinctness of $g_4$). Adding $j_{\mathrm{lo}}\delta$ to both sides turns $j_{\mathrm{lo}}$ copies of $g_0, g_4$ into $g_1, g_5$ and turns $j_{\mathrm{lo}} g_2$ into $j_{\mathrm{lo}} g_3$, yielding $(\eta_1 + j_{\mathrm{lo}}) g_3 + \delta \in H$. Yet Lemma~\ref{lem:6axis}(2) gives $m_3 \ge \eta_1 + 2$ when $j_{\mathrm{lo}} = 1$ (since $\gamma_1 \ge 1$) and $m_3 \ge \eta_1 + 3$ when $j_{\mathrm{lo}} = 2$ (since $\gamma_1 \ge 2$), so $(\eta_1 + j_{\mathrm{lo}}) g_3 + \delta \in H$ implies $m_3 g_3 + \delta \in H$, contradiction. Thus $j_{\mathrm{lo}} \ge 3$, and symmetrically $j_{\mathrm{hi}} \ge 3$. Moreover, $u_0 \ge 1$: if $u_0 = 0$, then $Y_{\mathrm{top}} = v_0 g_3$ gives $g_1 = (X_K - \delta) - Y_{\mathrm{top}} = (\gamma_K + 1) g_2 + (j_{\mathrm{hi}} - 1) g_3$, contradicting minimal generation of $g_1$.

\item \emph{Step 2 (Dual element $Z_{\mathrm{hi}} \in S_{45}$ and $s'_0 \ge b_K + 1$).} Set $Z_{\mathrm{hi}} := h_{K+1} - g_4 + (v_0 + 1) g_3$, so $F - Z_{\mathrm{hi}} = Y_{\mathrm{top}} - (v_0 + 1) g_3$. Since every representation of $Y_{\mathrm{top}}$ lies in $\SUP$ and has $g_3$-coefficient at most $v_0$, we have $Y_{\mathrm{top}} - (v_0 + 1) g_3 \notin H$, so by symmetry $Z_{\mathrm{hi}} \in H$. Adding $\gamma_K g_2 + (j_{\mathrm{hi}} - 1) g_3$ to $Z_{\mathrm{hi}}$ and using $Y_{\mathrm{top}} + g_1 = X_K - \delta$ yields
\[
Z_{\mathrm{hi}} + \gamma_K g_2 + (j_{\mathrm{hi}} - 1) g_3 = F + g_1 + \delta.
\]
We exclude $g_0, g_1, g_2, g_3$ from $Z_{\mathrm{hi}}$:
$Z_{\mathrm{hi}} - g_3 = F - (Y_{\mathrm{top}} - v_0 g_3) = F - u_0 g_1 \notin H$ (since $u_0 \ge 1$);
$Z_{\mathrm{hi}} - g_2 = F - (Y_{\mathrm{top}} - v_0 g_3 - \delta) = F - ((u_0 - 1) g_1 + g_0) \notin H$ (since $u_0 \ge 1$);
$Z_{\mathrm{hi}} - g_1 \notin H$ (else $F = (Z_{\mathrm{hi}} - g_1) + (\gamma_K + 1) g_2 + (j_{\mathrm{hi}} - 2) g_3 \in H$, using $j_{\mathrm{hi}} \ge 3$);
and $Z_{\mathrm{hi}} - g_0 \notin H$ (else $F = (Z_{\mathrm{hi}} - g_0) + (\gamma_K + 2) g_2 + (j_{\mathrm{hi}} - 3) g_3 \in H$, using $j_{\mathrm{hi}} \ge 3$).
Hence $Z_{\mathrm{hi}} = y_4 g_4 + y_5 g_5 \in S_{45}$.

Set $s'_0 := d_K - y_5$. If $s'_0 < 0$ (i.e., $y_5 \ge d_K + 1$), then substituting $h_{K+1} = (d_K + 1) g_5$ into $Z_{\mathrm{hi}} = (d_K + 1) g_5 - g_4 + (v_0 + 1) g_3 = y_4 g_4 + y_5 g_5$ gives $(v_0 + 1) g_3 = (y_4 + 1) g_4 + (y_5 - d_K - 1) g_5$, which substitutes into $X_K = \gamma_K g_2 + \eta_K g_3$ (as $v_0 + 1 \le \eta_K$) to place $g_4$ in $X_K$, contradiction. Thus $s'_0 \ge 0$, and the same equation rearranges to
\[
(y_4 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_3.
\]
Subtracting $g_5 = g_4 + \delta$ gives $y_4 g_4 - \delta = s'_0 g_5 + (v_0 + 1) g_3 \in H$, so $(0, 0, y_4) \in \IDN$ and every corner of $\ZDN(F + \delta)$ satisfies $w' \le y_4 - 1$. Moreover, $y_4 \ge s'_0 + 1$: when $\delta > 0$ ($g_5 > g_4$), this follows directly from $(y_4 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_3$; when $\delta < 0$ (this happens only if the parity exchange was used, that is, for data with $a_K = c_K = 1$; so now $b_1 = d_1 = 1$), Lemma~\ref{lem:6axis}(3) and $(0, 0, y_4) \in \IDN$ give $y_4 \ge c_1 = K = d_K \ge s'_0$, and equality $y_4 = s'_0$ would give $h_0 = (c_1 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_3$, contradicting Type-\textup{B} at $h_0$. Writing $Z_{\mathrm{hi}} = y_4 g_4 + (d_K - s'_0) g_5 = (y_4 - s'_0 - 1) g_4 + (g_4 + d_K g_5) - s'_0\delta = (y_4 - s'_0 - 1) g_4 + h_K - s'_0\delta$, substituting $h_K = a_K g_0 + b_K g_1$ into $Z_{\mathrm{hi}} + \gamma_K g_2 + (j_{\mathrm{hi}} - 1) g_3 = F + g_1 + \delta$, and subtracting $g_1 + \delta$ yields
\[
F = a_K g_0 + (b_K - 1) g_1 + \gamma_K g_2 + (j_{\mathrm{hi}} - 1) g_3 + (y_4 - s'_0 - 1) g_4 - (s'_0 + 1)\delta.
\]
If $s'_0 + 1 \le (b_K - 1) + (j_{\mathrm{hi}} - 1)$, converting $s'_0 + 1$ copies of $g_1 \to g_0 + \delta$ and $g_3 \to g_2 + \delta$ yields $F \in H$, contradiction. Hence $s'_0 \ge b_K + j_{\mathrm{hi}} - 2 \ge b_K + 1$.

\item \emph{Step 3 (Closing both $d_1 = 1$ and $d_1 \ge 2$).}
If $d_1 = 1$ (valid for every $b_1 \ge 1$), then $K = d_K \ge s'_0 \ge b_K + 1 \ge K + 1$, contradiction.
Otherwise $d_1 \ge 2$, which forces $b_1 = 1$ and $u'_0 = 0$, so $P_{\mathrm{bot}} = (a_1, v'_0, w'_0) \in \ZDN(F + \delta)$ satisfies $w'_0 \le y_4 - 1$ (hence $y_4 - w'_0 \ge 1$) and $(w'_0 + 1) g_4 = j_{\mathrm{lo}} g_2 + \eta_1 g_3 + \delta = (j_{\mathrm{lo}} - 1) g_2 + (\eta_1 + 1) g_3$. Subtracting this from $(y_4 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_3$ yields
\[
(s'_0 + 1) g_5 = (y_4 - w'_0) g_4 + (j_{\mathrm{lo}} - 1) g_2 + (\eta_1 - v_0) g_3,
\]
where $y_4 - w'_0 \ge 1$, $j_{\mathrm{lo}} - 1 \ge 2$, and $\eta_1 - v_0 = j_{\mathrm{hi}} + K - 1 \ge 5$. If $y_5 \ge 1$ (so $s'_0 + 1 \le d_K$), substituting into $h_K = g_4 + d_K g_5$ gives $h_K - g_2 \in H$, contradiction; if $y_5 = 0$ (so $s'_0 + 1 = d_K + 1$), substituting into $h_{K+1} = (d_K + 1) g_5$ gives $h_{K+1} - g_2 \in H$, contradicting Type-\textup{B}.
\end{itemize}
Hence $K \le 2$. Sharpness is attained by $\langle 40, 79, 114, 153, 24, 63 \rangle$ ($\delta = 39, F = 323$, walk $\{159, 198\}$).
\end{proof}

\section{The Last Type (\textup{AA} Walks, $K \le 3$) and Proof of Theorem~\ref{thm:main}}\label{sec:AA}

Let $h_1, \dots, h_K$ ($K \ge 2$) be any double-stopped (\textup{AA}) two-pair walk in $\mathcal{B}_{01;45}$, so $h_0 - g_3 \in H$ and $h_{K+1} - g_2 \in H$. Since $(h_0 - g_3) - g_{2j} = h_1 - g_3 - g_{2j+1} \notin H$, every factorization of $h_0 - g_3$ lies in $\SUP = \langle g_1, g_3, g_5 \rangle$; symmetrically, every factorization of $h_{K+1} - g_2$ lies in $\SDN = \langle g_0, g_2, g_4 \rangle$.

\subsection*{Notation and roadmap for Section~\ref{sec:AA}}
Throughout this section we fix the following notation:
\begin{itemize}
\item $(p, q, s) \in \ZUP(h_0 - g_3)$ minimizes $q < m_3$, and $(p', q', s') \in \ZDN(h_{K+1} - g_2)$ minimizes $q' < m'_2$. By Lemma~\ref{lem:axis_uncond},
\begin{equation}\label{eq:axis_aa}
0 \le p \le b_1, \qquad 0 \le s \le d_1, \qquad 0 \le p' \le a_K, \qquad 0 \le s' \le c_K.
\end{equation}
\item $W_1 := F - h_1 + g_3$ and $W_{K+1} := F - h_K + g_2$ are the dual witnesses of the two stops; Lemma~\ref{lem:aa_setup}(1) proves that they share the same coefficients $\beta_1, \varepsilon_1 \ge 0$ with $\beta_1 + \varepsilon_1 = K$, namely $W_1 = \beta_1 g_1 + \varepsilon_1 g_5$ and $W_{K+1} = \beta_1 g_0 + \varepsilon_1 g_4$.
\item Adding $h_0 - g_3$ to $W_1$ (resp.\ $h_{K+1} - g_2$ to $W_{K+1}$) yields the reference corners
\[
P_2 := (u_2, q, w_2) \in \ZUP(F - \delta), \qquad P'_2 := (u'_2, q', w'_2) \in \ZDN(F + \delta),
\]
where $u_2 := \beta_1 + p$, $w_2 := \varepsilon_1 + s$, $u'_2 := \beta_1 + p'$, and $w'_2 := \varepsilon_1 + s'$.
\item A corner $P^* = (u^*, v^*, w^*) \in \ZUP(F - \delta)$ is called \emph{$u$-exceeding} if $u^* > u_2$ and \emph{$w$-exceeding} if $w^* > w_2$ (and analogously for $P'^* \in \ZDN(F + \delta)$).
\end{itemize}
The proof of $K \le 3$ proceeds in four stages: (i)~Lemma~\ref{lem:aa_setup} proves the weight identity $\beta_1 + \varepsilon_1 = K$, determines the Herzog vector $\mathbf{v}_3$ when $p, s, p', s' \ge 1$, and forces every $u$-exceeding corner into the form $P^* = P_2 - x \mathbf{v}_1$; (ii)~Proposition~\ref{prop:aa_interior} closes the interior case $p, s, p', s' \ge 1$; (iii)~Lemmas~\ref{lem:aa_uxkill_eta0}--\ref{lem:aa_g0_g4} rule out simultaneous same-axis exceeding corners on both $\ZUP$ and $\ZDN$ when $\min(p, s, p', s') = 0$ across all six orderings of $\{g_0, g_2, g_4\}$; and (iv)~Lemma~\ref{lem:boundary_sat} and Theorem~\ref{thm:aa_sharp} combine the resulting non-exceeding axis bounds to force $\beta_1 \le 2$ and $\varepsilon_1 \le 1$, hence $K = \beta_1 + \varepsilon_1 \le 3$.

\needspace{5\baselineskip}
\begin{lemma}[Weight Rigidity, Herzog Identification, and Exceeding Corners]\label{lem:aa_setup}
\leavevmode
\begin{enumerate}
\item \textup{(Weight rigidity and boundary exclusion)} $W_1 = \beta_1 g_1 + \varepsilon_1 g_5$ and $W_{K+1} = \beta_1 g_0 + \varepsilon_1 g_4$ are unique representations in $H$, with $\beta_1 + \varepsilon_1 = K$; hence $P_2 \in \ZUP(F - \delta)$ and $P'_2 \in \ZDN(F + \delta)$. Moreover:
\begin{itemize}
\item $V_A := (p, q + 1, 0)$ and $V_B := (0, q + 1, s)$ lie in $\IUP$;
\item $q g_3 - g_1, q g_3 - g_5 \notin H$ and $q' g_2 - g_0, q' g_2 - g_4 \notin H$;
\item if $\min(p, s) = 0$ (resp.\ $\min(p', s') = 0$), then $v \le q$ on all of $\ZUP(F - \delta)$ (resp.\ $v' \le q'$ on all of $\ZDN(F + \delta)$);
\item the boundary configuration $(c_K = 1, \beta_1 = 0, s = d_1)$ is impossible, and no relation $A g_1 = (d_K + 1) g_5$ with $A \ge b_K + 1$ holds when $\beta_1 = 0$ and $s = d_1$.
\end{itemize}
\item \textup{(Herzog relation when $p, s, p', s' \ge 1$)} Whenever $p, s \ge 1$, there is a corner $P_1 := (p - 1, q + \kappa, s - 1) \in \ZUP(F - \delta)$ with $(\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = \kappa g_3$. Whenever $p, s, p', s' \ge 1$, we have $\kappa = \kappa' = K + 2$, $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$, and $\mathbf{v}_3 = (\beta_1 + 1, -(K + 2), \varepsilon_1 + 1)$ is the minimal Herzog vector of $g_3$ in $\SUP$ (and likewise $\mathbf{v}'_2 = \mathbf{v}_3$ in $\SDN$).
\item \textup{(Form of exceeding corners)} Any corner $P^* = (u^*, v^*, w^*) \in \ZUP(F - \delta)$ with $u^* > u_2$ satisfies $v^* < q$ and $w^* < w_2$, and has the exact form $P^* = P_2 - x \mathbf{v}_1$ with $x \ge 1$ and $r_{13}, r_{15} \ge 1$ (ruling out \textup{CI} relations $m_1 g_1 = m_5 g_5$ and $m_1 g_1 = m_3 g_3$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~We first establish $W_1 = \beta_1 g_1 + \varepsilon_1 g_5$ and $W_{K+1} = \beta_1 g_0 + \varepsilon_1 g_4$ with $\beta_1 + \varepsilon_1 = K$. Since $h_1 \in \mathcal{B}_{01;45}$ and $h_0 - g_3 \in H$, $W_1 = F - h_1 + g_3 \in H$ excludes $g_0, g_2, g_3, g_4$, so $W_1 = \beta_1 g_1 + \varepsilon_1 g_5$; symmetrically, $W_{K+1} = \alpha'_0 g_0 + \gamma'_4 g_4$. If $\beta_1 + \varepsilon_1 \ge K + 1$, lowering $K + 1$ summands by $\delta$ gives $W_{K+1} - \delta = W_1 - (K + 1)\delta \in H$, contradicting $h_{K+1} - g_2 \in H$. Thus $\Delta_1 := K - \beta_1 - \varepsilon_1 \ge 0$ and $\Delta_2 := K - \alpha'_0 - \gamma'_4 \ge 0$. Rewriting $W_1 - W_{K+1} = K\delta$ gives $u g_0 + v g_4 = \Delta_1 \delta$ with $u := \beta_1 - \alpha'_0$ and $v := \varepsilon_1 - \gamma'_4$:
\begin{itemize}
\item $u, v \le 0$ forces $u = v = \Delta_1 = 0$;
\item $u, v \ge 0$ with $u + v \ge 1$ has $1 \le \Delta_1 \le K \le \min(b_K, d_K)$, so substituting $u g_0 + v g_4 = \Delta_1 \delta$ into $h_K$ either mixes $\{0, 1\}$ and $\{4, 5\}$ (if $u, v \ge 1$) or violates $b_K < c_{10}$ or $d_K < c_{54}$ (if $v = 0$ or $u = 0$);
\item $u > 0, v < 0$ (put $p_0 := u$, $q_4 := -v$) gives either $p_0 g_0 = (q_4 - \Delta_1) g_4 + \Delta_1 g_5$ (if $\Delta_1 \le q_4$, with $p_0 \le \beta_1 \le K \le a_1$) or $(p_0 + \Delta_1 - q_4) g_0 = (\Delta_1 - q_4) g_1 + q_4 g_5$ (if $\Delta_1 > q_4$, with $p_0 + \Delta_1 - q_4 = \Delta_2 \le K \le a_1$), substituting into $h_1 = a_1 g_0 + b_1 g_1$ to mix $\{0, 1\}$ with $\{4, 5\}$; the case $u < 0, v > 0$ is symmetric.
\end{itemize}
Thus $u = v = \Delta_1 = 0$, proving uniqueness and $\beta_1 + \varepsilon_1 = K$. Adding $h_0 - g_3$ to $W_1$ gives $P_2 \in \ZUP(F - \delta)$.

Next, $W_{\mathrm{UP}}(V_A) = h_1 - s g_5 \in H$ and $W_{\mathrm{UP}}(V_B) = h_1 - p g_1 \in H$ by~\eqref{eq:axis_aa}, giving $V_A, V_B \in \IUP$. Because every factorization of $h_0 - g_3$ lies in $\SUP$, if $q g_3 - g_1 \in H$ then writing $h_0 - g_3 = (p + 1) g_1 + (q g_3 - g_1) + s g_5$ forces every factorization of $q g_3 - g_1$ to lie in $\SUP$ with $g_3$-coefficient $< q$, contradicting minimality of $q$; thus $q g_3 - g_1, q g_3 - g_5 \notin H$, and symmetrically $q' g_2 - g_0, q' g_2 - g_4 \notin H$. If $p = 0$ or $s = 0$, then $(0, q + 1, 0) \in \{V_A, V_B\} \subseteq \IUP$, forcing $v \le q$ on $\ZUP(F - \delta)$ by Proposition~\ref{prop:z3dual}(1).

Finally, suppose $\beta_1 = 0$ and $s = d_1$ (so $\varepsilon_1 = K$). If $c_K = 1$, then $c_1 = K = \varepsilon_1$, so $W_{K+1} = c_1 g_4 = h_1 - d_1 g_5 = (h_0 + \delta) - s g_5 = p g_1 + (q + 1) g_3 + \delta$; subtracting $\delta$ gives $W_{K+1} - \delta = p g_1 + (q + 1) g_3 \in H$, contradicting $h_{K+1} - g_2 \in H$. And if $A g_1 = (d_K + 1) g_5$ ($A \ge b_K + 1$), substituting into $h_{K+1} = (a_K - 1) g_0 + (b_K + 1) g_1 = (c_K - 1) g_4 + (d_K + 1) g_5$ yields $(a_K - 1) g_0 = (c_K - 1) g_4 + (A - b_K - 1) g_1$; this mixes $g_0, g_4$ in $h_K$ if $c_K \ge 2$, violates $a_K - 1 < c_{01}$ if $c_K = 1$ and $A > b_K + 1$, and triggers the forbidden $(c_K = 1, \beta_1 = 0, s = d_1)$ case if $c_K = 1$ and $A = b_K + 1$.

(2)~When $p, s \ge 1$, we have $W_{\mathrm{UP}}(p - 1, q + 1, s - 1) = h_1 - g_1 - g_5 \notin H$, whereas $W_{\mathrm{UP}}(p - 1, q + 1, s) = h_1 - g_1 \in H$ and $W_{\mathrm{UP}}(p, q + 1, s - 1) = h_1 - g_5 \in H$. By Proposition~\ref{prop:z3dual}(1), some corner $P_1 \in \ZUP(F - \delta)$ covers $(p - 1, q + 1, s - 1)$ with $u_1 = p - 1$ and $w_1 = s - 1$. Putting $\kappa := v_1 - q \ge 1$, comparing $P_1$ and $P_2$ gives $(\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = \kappa g_3$ with $q + \kappa < c_{32}$ (Proposition~\ref{prop:z3dual}(2)).

When $p, s, p', s' \ge 1$, subtracting the \textup{DN} mirror $(\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 = \kappa' g_2$ gives $(\kappa - \kappa') g_2 = (K + 2 - \kappa)\delta$:
if $\kappa > \kappa'$, then $j := K + 2 - \kappa \in [1, K]$ and $h_K = h_{K-j} + (\kappa - \kappa') g_2 \in H + g_2$, contradiction;
if $\kappa < \kappa'$, then $c_{32} \mid (\kappa - K - 2)$ forces $c_{32} < \kappa$, contradicting $\kappa < c_{32}$.
Hence $\kappa = \kappa' = K + 2$. If $D := \gcd(\beta_1 + 1, \varepsilon_1 + 1) \ge 2$, then $D \mid (K + 2)$ and substituting $\frac{\beta_1+1}{D} g_1 + \frac{\varepsilon_1+1}{D} g_5 = \frac{K+2}{D} g_3$ into $W_1$ gives $W_1 - g_3 = F - h_1 \in H$, contradiction.

To verify minimality of $\mathbf{v}_3 = (\beta_1 + 1, -(K+2), \varepsilon_1 + 1)$, compare with $m_3 g_3 = r_{31} g_1 + r_{35} g_5$ ($m_3 \le K + 2$):
\begin{itemize}
\item If $r_{31} \le \beta_1 + p$ and $r_{35} \le \varepsilon_1 + s$, then $P_2 - (r_{31}, -m_3, r_{35}) \in \ZUP(F - \delta)$ must avoid dominating $V_A = (p, q+1, 0)$ and $V_B = (0, q+1, s) \in \IUP$, forcing $r_{31} \ge \beta_1 + 1$ and $r_{35} \ge \varepsilon_1 + 1$, hence $m_3 = K + 2$ and $\mathbf{v}_3 = (\beta_1 + 1, -(K+2), \varepsilon_1 + 1)$.
\item Otherwise, by symmetry assume $r_{31} > \beta_1 + p$ and $r_{35} \le \varepsilon_1$. Subtracting $m_3 g_3 = r_{31} g_1 + r_{35} g_5$ from $(K+2) g_3 = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5$ gives $(\varepsilon_1 + 1 - r_{35}) g_5 = (r_{31} - \beta_1 - 1) g_1 + (K + 2 - m_3) g_3$. By Lemma~\ref{lem:6axis}(2), $d_1 + K \le m_5 \le \varepsilon_1 + 1 - r_{35} \le K + 1$, forcing $d_1 = 1$, $\beta_1 = 0$, $r_{35} = 0$, $m_5 = d_K + 1$, and $s = 1$. Substituting $(d_K + 1) g_5 = (r_{31} - 1) g_1 + (K + 2 - m_3) g_3$ into $h_K = h_{K+1} - \delta = (c_K - 1) g_4 + (d_K + 1) g_5 - \delta$ yields $h_K - g_2 \in H$ (if $m_3 < K + 2$, converting one $g_3 - \delta = g_2$) or $(r_{31} - 1) g_1 = (d_K + 1) g_5$ (if $m_3 = K + 2$, ruled out by Part~(1)).
\end{itemize}

(3)~Let $P^* = (u^*, v^*, w^*) \in \ZUP(F - \delta)$ satisfy $u^* > u_2$. We first show $v^* < q$ and $w^* < w_2$:
\begin{itemize}
\item If $v^* < q$ and $w^* \ge w_2$: then $P^* - (\beta_1, 0, \varepsilon_1)$ lies in $\N^3$ and represents $h_0 - g_3$ with $g_3$-coefficient $v^* < q$, contradicting minimality of $q$.
\item If $v^* \ge q$ and $w^* < w_2$: then $(u^* - u_2) g_1 + (v^* - q) g_3 = (w_2 - w^*) g_5$, so $d_1 + K \le m_5 \le w_2 - w^* \le \varepsilon_1 + d_1 - w^*$ forces $\beta_1 = 0$, $\varepsilon_1 = K$, $w^* = 0$, and $s = d_1$. Since $u^* > u_2 \ge p$, avoiding $V_A = (p, q + 1, 0) \in \IUP$ forces $v^* = q$, giving $(u^* - p) g_1 = (d_K + 1) g_5$ with $u^* - p \ge m_1 \ge b_K + 1$, ruled out by Part~(1).
\end{itemize}
Thus $v^* < q$ and $w^* < w_2$. We now express $P^* - P_2$ in the Herzog lattice of $\SUP$:
\begin{itemize}
\item \emph{Non-\textup{CI} $\SUP$:} Write $P^* - P_2 = x(-\mathbf{v}_1) + y \mathbf{v}_3$, where $x \ge 1$ (since $u^* > u_2, w^* < w_2$) and $y \le 0$ (since $y \ge 1$ would give $v^* \le q - m_3 < 0$). If $-y \ge 1$, then $q - v^* = x r_{13} - (-y) m_3 \ge 1$ with $r_{13} < m_3$ forces $-y \le x - 1$ ($x \ge 2$), whence $w_2 - w^* = (x - 1) r_{15} + (-y - 1) r_{35} + m_5 \ge 1 + (d_K + 1) > \varepsilon_1 + d_1 \ge w_2$, contradiction. Hence $y = 0$ and $P^* = P_2 - x \mathbf{v}_1$ with $r_{13}, r_{15} \ge 1$.
\item \emph{\textup{CI} $\SUP$ with $m_1 g_1 = m_5 g_5$:} Then $q - v^* = y m_3 \ge m_3$ ($y \ge 1$), impossible since $q < m_3$.
\item \emph{\textup{CI} $\SUP$ with $m_1 g_1 = m_3 g_3$:} Writing $P^* - P_2 = x(-\mathbf{v}_1) + z \mathbf{v}_5$ ($z \ge 1$) gives $w_2 - w^* = z m_5 \ge d_1 + K$, forcing $\beta_1 = 0$, $s = d_1$, $w^* = 0$, and $m_5 = d_K + 1$. Substituting $(d_K + 1) g_5 = r_{51} g_1 + r_{53} g_3$ into $h_K = h_{K+1} - \delta$ yields $h_K - g_2 \in H$ if $r_{53} \ge 1$, or triggers Part~(1) if $r_{53} = 0$.
\item \emph{\textup{CI} $\SUP$ with $m_3 g_3 = m_5 g_5$:} Then $q - v^* = x r_{13} + y m_3$ and $w_2 - w^* = x r_{15} - y m_5$. Here $y \ge 1$ contradicts $q < m_3$, while $y \le -1$ forces $w_2 \ge m_5 \ge d_1 + K$, giving $\beta_1 = 0$, $s = d_1$, $m_5 = d_K + 1$, and $h_K - g_2 \in H$ via $(d_K + 1) g_5 = m_3 g_3$. Hence $y = 0$, $P^* = P_2 - x \mathbf{v}_1$, and $r_{13}, r_{15} \ge 1$. \qedhere
\end{itemize}
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize, scale=0.95, transform shape]
\definecolor{dBlue}{RGB}{44,98,162}
\definecolor{iGreen}{RGB}{34,122,68}
\definecolor{excRed}{RGB}{192,52,46}

\begin{scope}[shift={(0.0, 0.20)}]
  \node[font=\footnotesize\bfseries] at (2.85, 4.78) {(a) Box duality $\N^3 = \mathcal{I}_{\mathrm{UP}} \sqcup \mathcal{D}_{\mathrm{UP}}$ ($v = 0$ slice)};

  \fill[dBlue!18] (0, 0) rectangle (2.9, 2.75);
  \fill[excRed!14] (2.9, 0) rectangle (4.55, 1.15);
  \fill[iGreen!10] (0, 2.75) rectangle (5.45, 3.85);
  \fill[iGreen!10] (2.9, 1.15) rectangle (5.45, 2.75);
  \fill[iGreen!10] (4.55, 0) rectangle (5.45, 1.15);

  \draw[->, >=stealth, thick] (0, 0) -- (5.70, 0) node[right] {$u$ ($g_1$)};
  \draw[->, >=stealth, thick] (0, 0) -- (0, 4.05) node[above] {$w$ ($g_5$)};

  \draw[thick, dBlue] (0, 2.75) -- (2.9, 2.75) -- (2.9, 0);
  \draw[thick, excRed, dashed] (2.9, 1.15) -- (4.55, 1.15) -- (4.55, 0);

  \fill[dBlue] (2.9, 2.75) circle (2.5pt) node[above right, font=\scriptsize\bfseries, text=dBlue] {$P_2 = (\beta_1{+}p, q, \varepsilon_1{+}s)$};
  \fill[dBlue!70!black] (1.05, 1.20) circle (2.2pt) node[below right, font=\scriptsize, text=dBlue!85!black] {$P_1$};
  \fill[excRed] (4.55, 1.15) circle (2.5pt) node[above right, font=\scriptsize\bfseries, text=excRed] {$P^*$};
  \fill[dBlue] (2.25, 0) circle (2.3pt) node[below, font=\scriptsize, text=dBlue!90!black] {$b_K{-}1$};
  \fill[dBlue] (0, 2.15) circle (2.3pt) node[left, font=\scriptsize, text=dBlue!90!black] {$d_K{-}1$};

  \draw[->, >=stealth, thick, excRed] (2.9, 2.75) -- (4.49, 1.21) node[midway, above right, font=\scriptsize, text=excRed] {$-x\mathbf{v}_1$};
  \draw[->, >=stealth, thick, dBlue!80!black] (2.84, 2.70) -- (1.10, 1.25) node[midway, above left, font=\scriptsize, text=dBlue!80!black] {$-\mathbf{v}_3$};

  \node[font=\footnotesize\bfseries, text=dBlue] at (0.85, 2.30) {$\mathcal{D}_{\mathrm{UP}}$};
  \node[font=\scriptsize\bfseries, text=iGreen] at (3.95, 3.52) {$\mathcal{I}_{\mathrm{UP}}$ ($x\cdot\mathbf{g}_{\mathrm{up}}+\delta \in H$)};
  \node[font=\scriptsize, align=left, anchor=north west, text=black!85] at (-0.10, -0.52) {Blue: covered by $\mathcal{D}_{\mathrm{UP}}$;\; green: $\mathcal{I}_{\mathrm{UP}}$;\\red: box of a putative exceeding corner $P^*$ (ruled out).};
\end{scope}

\begin{scope}[shift={(7.05, 0.0)}]
  \node[font=\footnotesize\bfseries] at (3.20, 4.98) {(b) Eliminating simultaneous corners $\implies K \le 3$};

  \node[draw=dBlue!80, fill=dBlue!10, rounded corners=2.5pt, text width=6.15cm, align=flush left, inner sep=4.5pt, font=\scriptsize] at (3.20, 3.85) {
    \textbf{1.\ Interior ($p, s, p', s' \ge 1$):} $\mathbf{v}_3 = (\beta_1{+}1, -(K{+}2), \varepsilon_1{+}1)$ is primitive (Lemma~\ref*{lem:aa_setup}(2)); the Herzog lattice rules out simultaneous exceeding corners $\implies \beta_1, \varepsilon_1 \le 2$ and $\gcd(\beta_1{+}1, \varepsilon_1{+}1) = 1 \implies K \le 3$.
  };
  \node[draw=excRed!80, fill=excRed!8, rounded corners=2.5pt, text width=6.15cm, align=flush left, inner sep=4.5pt, font=\scriptsize] at (3.20, 1.98) {
    \textbf{2.\ Zero-side ($\min(p,s,p',s') = 0$):} Exhausting all $6$ orderings of $\{g_0, g_2, g_4\}$ (via the $g_2$-maximum case and direct $F \in H$ contradictions) rules out simultaneous exceeding corners on both axes.
  };
  \node[draw=iGreen!85, fill=iGreen!12, rounded corners=2.5pt, text width=6.15cm, align=flush left, inner sep=4.5pt, font=\scriptsize] at (3.20, 0.15) {
    \textbf{3.\ Boundary saturation:} Assuming $p = 0$, if UP has an exceeding corner $u^* > u_2$, then $p' \le a_K - 1$ and DN has no $u'$-exceeding corner $\implies \varepsilon_1 \le 1$; combined with $\beta_1 \le 2$, $K = \beta_1 + \varepsilon_1 \le 3$.
  };
\end{scope}
\end{tikzpicture}
\caption{(a)~Schematic $v = 0$ slice (with corners projected onto $(u, w)$) of the exact three-dimensional box partition $\N^3 = \mathcal{I}_{\mathrm{UP}} \sqcup \mathcal{D}_{\mathrm{UP}}$ (Proposition~\ref{prop:z3dual}) for a double-stopped (\textup{AA}) two-pair walk in the interior case ($p, s, p', s' \ge 1$), showing the reference corner $P_2$, the pinned corner $P_1 = (p - 1, q + \kappa, s - 1)$ (where $\kappa \ge 1$ satisfies $(\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = \kappa g_3$, with $\kappa = K + 2$ and $P_2 - P_1 = \mathbf{v}_3$ when $p, s, p', s' \ge 1$; in this flat $(u, w)$-projection $P_1$ appears inside $[0, P_2]$, while $q + \kappa > q$ keeps it outside $[0, P_2]$ in the third coordinate $v$), the axis points $(b_K - 1, 0, 0), (0, 0, d_K - 1) \in \mathcal{D}_{\mathrm{UP}}$, and a putative $u$-exceeding corner $P^* = P_2 - x\mathbf{v}_1$. (b)~Summary of the proof of $K \le 3$ for \textup{AA} walks (Section~\ref{sec:AA}).}
\label{fig:b_box_duality}
\end{figure}

\begin{proposition}[Interior Case $p, s, p', s' \ge 1 \implies K \le 3$]\label{prop:aa_interior}
Every \textup{AA} two-pair walk $h_1, \dots, h_K$ with $p, s, p', s' \ge 1$ satisfies $K \le 3$.
\end{proposition}

\begin{proof}
Assume for contradiction $K \ge 4$. By Lemma~\ref{lem:6axis}(3), $(b_K - 1, 0, 0) \in \DUP$: if $\ZUP(F - \delta)$ has no $u$-exceeding corner, then $b_1 + \beta_1 + \varepsilon_1 - 2 = b_K - 1 \le \beta_1 + p$ forces $\varepsilon_1 \le 2 + (p - b_1) \le 2$ (and symmetrically if $\ZDN(F + \delta)$ has no $u'$-exceeding corner). Similarly, if either side lacks a $w$-exceeding corner, then $\beta_1 \le 2$. Since $K = \beta_1 + \varepsilon_1 \ge 4$ and $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$ (Lemma~\ref{lem:aa_setup}(2)) forbids $\beta_1 = \varepsilon_1 = 2$, either one side has both a $u$- and a $w$-exceeding corner (Case~1), or both sides have exceeding corners along the same axis (Case~2).

\emph{Case 1 (One side has both $u^* > u_2$ and $w^{**} > w_2$, say in $\ZUP(F - \delta)$).} By Lemma~\ref{lem:aa_setup}(2)--(3), $\SUP$ is non-\textup{CI} with $\mathbf{v}_3 = (\beta_1 + 1, -(K+2), \varepsilon_1 + 1)$ and $P^* = P_2 - x \mathbf{v}_1$ ($x \ge 1$). From $w^* = \varepsilon_1 + s - x r_{15} \ge 0$, we obtain $r_{15} \le (\varepsilon_1 + d_1 - w^*)/x$. Using $m_5 = r_{15} + \varepsilon_1 + 1 \ge d_1 + K$ yields $\beta_1 \le \varepsilon_1 + 1$, and symmetrically (from $w^{**} > w_2$) $\varepsilon_1 \le \beta_1 + 1$.
\begin{itemize}
\item If $K$ is even, $|\beta_1 - \varepsilon_1| \le 1$ forces $\beta_1 = \varepsilon_1 = K/2$, contradicting $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$.
\item If $K \ge 5$ is odd, without loss of generality $\beta_1 = \varepsilon_1 + 1$. Then equality holds throughout above, forcing $x = 1$, $s = d_1$, $w^* = 0$, and $m_5 = d_K + 1$. Substituting $(d_K + 1) g_5 = r_{51} g_1 + r_{53} g_3$ (with $r_{53} = m_3 - r_{13} \ge 1$) into $h_K = h_{K+1} - \delta$ yields $h_K - g_2 \in H$, contradiction.
\end{itemize}

\emph{Case 2 (Simultaneous same-axis exceeding corners $u^* > u_2$ and $u'^* > u'_2$, with no $w$-exceeding corner on either side).} Then $\beta_1 \le 2$ and $\varepsilon_1 \ge 3$ (by $K \ge 4$ and $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$). Both $\SUP$ and $\SDN$ are non-\textup{CI} (by Lemma~\ref{lem:aa_setup}(2), since $\mathbf{v}_3$ has all entries nonzero, a \textup{CI} $\SUP$ would require $m_1 g_1 = m_5 g_5$, ruled out by Lemma~\ref{lem:aa_setup}(3)), with $P^* = P_2 - x\mathbf{v}_1$ and $P'^* = P'_2 - x'\mathbf{v}'_0$; hence $u^* > m_1$, $q \ge r_{13}$, $\varepsilon_1 + s \ge r_{15}$ and $u'^* > m'_0$, $q' \ge r'_{02}$, $\varepsilon_1 + s' \ge r'_{04}$.

By Lemma~\ref{lem:aa_setup}(2), $(\beta_1 + 1)(g_2 - g_0) = (\varepsilon_1 + 1)(g_4 - g_2)$ with $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$, so there is a unique nonzero integer $D_g \in \Z \setminus \{0\}$ such that
\[
g_2 = g_0 + (\varepsilon_1 + 1) D_g, \qquad g_4 = g_0 + (K + 2) D_g.
\]
Set $\Delta_1 := r_{13} + r_{15} - m_1$ and $\Delta'_0 := r'_{02} + r'_{04} - m'_0$. Dotting $\mathbf{v}_1 \cdot \mathbf{g}_{\mathrm{up}} = 0$ and $\mathbf{v}'_0 \cdot \mathbf{g}_{\mathrm{dn}} = 0$ yields $\operatorname{sgn}(\Delta_1) = \operatorname{sgn}(\Delta'_0) = -\operatorname{sgn}(D_g)$, and $\mathbf{1} \cdot \mathbf{v}_3 = 0$ gives $r_{51} + r_{53} = m_5 - \Delta_1$ and $r'_{40} + r'_{42} = m'_4 - \Delta'_0$.
\begin{itemize}
\item \emph{Subcase $D_g < 0$ ($\Delta_1, \Delta'_0 \ge 1$):} Subtracting $(m_1 + 1)\delta$ from $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ (valid since $r_{13} + r_{15} \ge m_1 + 1$) gives $m_1 g_0 - \delta \in H$. Thus $(m_1, 0, 0) \in \IDN$, forcing $u'^* < m_1$. Symmetrically, $u^* < m'_0$, contradicting $m_1 < u^* < m'_0 < u'^* < m_1$.
\item \emph{Subcase $D_g > 0$ ($\Delta_1, \Delta'_0 \le -1$):} Subtracting $(r_{13} + r_{15} + 1)\delta$ from $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ (valid since $m_1 \ge r_{13} + r_{15} + 1$) gives $r_{13} g_2 + r_{15} g_4 - \delta \in H$, so $(0, r_{13}, r_{15}) \in \IDN$; symmetrically, $(0, r'_{02}, r'_{04}) \in \IUP$. Since $P'_2 \not\ge (0, r_{13}, r_{15})$ and $P_2 \not\ge (0, r'_{02}, r'_{04})$, up to parity we have $r'_{02} \le q' < r_{13} \le q$ and $r_{15} \le \varepsilon_1 + s < r'_{04} \le \varepsilon_1 + s'$, forcing $c_K \ge s' \ge s + 1 \ge 2$.

Now put $k_0 := m_5 - d_K \ge 1$ (Lemma~\ref{lem:6axis}(2)). Since $r_{51} + r_{53} = m_5 - \Delta_1 > k_0$ and $r_{53} \ge 1$, subtracting $k_0 \delta$ from $m_5 g_5 = r_{51} g_1 + r_{53} g_3$ (lowering at least one $g_3 \to g_2$) shows $k_0 g_4 + d_K g_5 \in H + g_2$. Avoiding $h_K - g_2 \in H$ forces $k_0 \ge c_K + 1$, whence $r_{15} = m_5 - (\varepsilon_1 + 1) \ge c_K + d_1 + \beta_1 - 1$. Set $k := r_{15} - d_1 + 1$; then $2 \le c_K + \beta_1 \le k \le \varepsilon_1 + 1 \le c_1$ (as $c_K \ge 2$) and $k < m_5 \le r_{51} + r_{53} - 1$. Picking $0 \le k_1 \le r_{51}$ and $0 \le k_3 \le r_{53} - 1$ with $k_1 + k_3 = k$ gives $k g_4 + (d_1 + \varepsilon_1) g_5 = m_5 g_5 - k\delta \in H + g_3$. Substituting this into $F + g_3 = \beta_1 g_1 + c_1 g_4 + (d_1 + \varepsilon_1) g_5$ cancels $g_3$ and yields $F \in H$, contradiction. \qedhere
\end{itemize}
\end{proof}

We now eliminate simultaneous same-axis exceeding corners for arbitrary $p, s, p', s' \ge 0$ (without assuming $p, s, p', s' \ge 1$) across all six relative orderings of $\{g_0, g_2, g_4\}$ (assuming $u^* > u_2$ and $u'^* > u'_2$ by $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry). We first isolate two ordering-independent lemmas.

\begin{lemma}[Exceeding-Corner Elimination from $X_K, X_1$ and Boundary-Dual Positivity]\label{lem:aa_uxkill_eta0}
Let $h_1, \dots, h_K$ ($K \ge 4$) be any \textup{AA} two-pair walk with arbitrary $p, s, p', s' \ge 0$ and arbitrary relative ordering of $\{g_0, g_2, g_4\}$.
\begin{enumerate}
\item \textup{(Eliminating exceeding corners from $X_K$ and $X_1$)} If $\eta_K \ge 1$ and $X_K - \delta + g_2 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 = A g_2 + B g_3$ (with $A := \gamma_K + 2 \ge 2$, $B := \eta_K - 1 \ge 0$) satisfies $2 \le A \le K + 1$, then $\ZUP(F - \delta)$ has neither a $u$-exceeding corner nor a $w$-exceeding corner. Symmetrically, if $\gamma_1 \ge 1$ and $X_1 + g_3 + \delta = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = A' g_2 + B' g_3$ (with $A' := \gamma_1 - 1 \ge 0$, $B' := \eta_1 + 2 \ge 2$) satisfies $2 \le B' \le K + 1$, then $\ZDN(F + \delta)$ has neither a $u'$-exceeding corner nor a $w'$-exceeding corner.
\item \textup{(Boundary-dual positivity)} For every \textup{AA} two-pair walk of length $K \ge 4$, we have $\eta_K \ge 1$ and $\gamma_1 \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Assume $\eta_K \ge 1$, $2 \le A \le K + 1$, and $\ZUP(F - \delta)$ has a $u$-exceeding corner $P^* = P_2 - x \mathbf{v}_1$ (Lemma~\ref{lem:aa_setup}(3), so $q \ge r_{13}$ and $\varepsilon_1 + s \ge r_{15}$). Set $t_1 := K + 2 - A \in [1, K]$. Adding $(K + 2)\delta$ to $(\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 = A g_2 + B g_3$ and subtracting $t_1 \delta$ rearranges to
\[
(A + B) g_3 = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 - t_1 \delta \in g_5 + H.
\]
Since $q g_3 - g_5 \notin H$ (Lemma~\ref{lem:aa_setup}(1)), we have $A + B \ge q + 1 \ge r_{13} + 1$. Add $m_1 g_1 - r_{13} g_3 - r_{15} g_5 = 0$ to $(A + B) g_3 + t_1 \delta - (\beta_1 + 1) g_1 - (\varepsilon_1 + 1) g_5 = 0$ and set $k := r_{15} + 1 - d_1 - t_1$. Substituting into $F + g_3 = \beta_1 g_1 + c_1 g_4 + (d_1 + \varepsilon_1) g_5$ cancels $g_3$:
\begin{itemize}
\item if $k \ge 0$, converting $k(g_1 - g_5) = k(g_0 - g_4)$ gives $F = k g_0 + (m_1 - 1 - k) g_1 + (A + B - r_{13} - 1) g_3 + (c_1 - r_{15} + d_1 - 1) g_4 \in H$ (note $m_1 - 1 \ge b_K \ge k$, and the single case where $c_1 < r_{15} - d_1 + 1$ is $c_K = 1, \beta_1 = 0, s = d_1$, already ruled out by Lemma~\ref{lem:aa_setup}(1));
\item if $k \le 0$, directly canceling yields $F = (m_1 - 1) g_1 + (A + B - r_{13} - 1) g_3 + (c_1 - t_1) g_4 + (-k) g_5 \in H$ (as $t_1 \le K \le c_1$).
\end{itemize}
Both cases contradict $F \notin H$. By $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry (leaving $X_r$ invariant), $w^{**} > w_2$ is ruled out identically, and parity gives the $\ZDN(F + \delta)$ half.

(2)~By parity, suppose for contradiction $\eta_K = 0$ (so $\eta_1 = K - 1$ and $\gamma_K = \gamma_1 + K - 1$). From $W_{K+1} = \beta_1 g_0 + \varepsilon_1 g_4$, we have $(\gamma_K + 1) g_2 - \delta = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 \in H$, so $(0, \gamma_K + 1, 0) \in \IDN$ forces $q' \le \gamma_K$; moreover $q' = \gamma_K$ would substitute $(\gamma_K + 1) g_2 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 + \delta$ into $h_{K+1}$ to mix $g_0, g_4$ in $h_K$, so $q' \le \gamma_K - 1$. Put $A_0 := a_K - p' \ge 0$, $C_0 := c_K - s' \ge 0$, and $r := q' - \gamma_1 \le K - 2$.

If $r < 0$, then~\eqref{eq:master_zc} directly yields $F \in H$ by converting $K - 4$ copies of $g_1 \to g_0 + \delta$. For $0 \le r \le K - 2$, rewrite $-r g_2 + (K - 2) g_3 = (K - 2 - r) g_3 + r\delta$ inside~\eqref{eq:master_zc} to obtain
\begin{equation}\label{eq:eta0_master}
F = A_0 g_0 + (b_K - 1) g_1 + (K - 2 - r) g_3 + C_0 g_4 + (d_K - 1) g_5 + (r - K + 4)\delta.
\end{equation}
We exhaust all values of $(r, A_0 + C_0)$:
\begin{itemize}
\item \emph{$r \le K - 4$, or $(r = K - 3, A_0 + C_0 \ge 1)$, or $(r = K - 2, A_0 + C_0 \ge 2)$:} Converting $g_1 \to g_0 + \delta$ (when $r \le K - 4$) or absorbing $+\delta$ or $+2\delta$ into $A_0 g_0 + C_0 g_4$ immediately yields $F \in H$.
\item \emph{$r = K - 2$ and $A_0 = C_0 = 0$:} Here $p' = a_K$ and $s' = c_K$ give $b_K g_1 + \delta \in H$ and $d_K g_5 + \delta \in H$ (so $u \le b_K - 1$ and $w \le d_K - 1$ on $\ZUP(F - \delta)$), while~\eqref{eq:eta0_master} reduces to $F - \delta = (b_K - 1) g_1 + (d_K - 1) g_5 + \delta$. Let $P = (b_K - 1, v, w) \in \ZUP(F - \delta)$ cover $(b_K - 1, 0, 0) \in \DUP$; comparing $P \cdot \mathbf{g}_{\mathrm{up}}$ with $F - \delta$ yields $(d_K - 1 - w) g_5 = g_2 + (v - 1) g_3$ (with $v \ge 1$, since $v = 0$ would give $(d_K - 1 - w) g_5 = -\delta$, impossible as $d_K - 1 - w \ge 0$ and $\pm\delta \notin H$), which substitutes into $h_K$ to give $h_K - g_2 \in H$, contradiction.
\item \emph{$r = K - 3$ and $A_0 = C_0 = 0$:} Here $p' = a_K \ge 1$, $s' = c_K \ge 1$, and~\eqref{eq:eta0_master} produces $P_0 := (b_K - 1, 1, d_K - 1) \in \ZUP(F - \delta)$, which has the maximum possible $u$- and $w$-coordinates on $\ZUP(F - \delta)$. Comparing $P_0$ with $P_2 = (\beta_1 + p, q, \varepsilon_1 + s)$ rules out $q \ge 2$ (else $(q - 1) g_3 \in \langle g_1, g_5 \rangle$, contradicting $q < m_3$) and $q = 0$ (else $P_0 \ge P_2$ strictly in $v$), forcing $P_2 = P_0$ and hence $(b_1 - p) + (d_1 - s) = 4 - K \le 0$. Thus $K = 4$ and $p = b_1 \ge 1, s = d_1 \ge 1$, contradicting Proposition~\ref{prop:aa_interior}.
\item \emph{$r = K - 2$ and $A_0 + C_0 = 1$ (say $A_0 = 0, C_0 = 1$):} Absorbing one $\delta$ into $g_4 \to g_5$ in~\eqref{eq:eta0_master} gives $P_0 := (b_K - 1, 0, d_K) \in \ZUP(F - \delta)$, again maximal in $u$ and $w$ on $\ZUP(F - \delta)$ (since $p' = a_K$ gives $b_K g_1 + \delta \in H$, and $s' = c_K - 1$ cancels $(c_K - 1) g_4$ from $h_{K+1}$ to give $(d_K + 1) g_5 + \delta = (a_K - 1) g_0 + g_1 + (q' + 1) g_2 \in H$). Comparing $P_0$ with $P_2$ gives $q g_3 = (b_K - 1 - \beta_1 - p) g_1 + (d_K - \varepsilon_1 - s) g_5$, contradicting $q g_3 - g_1, q g_3 - g_5 \notin H$ if $q \ge 1$, and giving $K = 3 + (p - b_1) + (s - d_1) \le 3$ if $q = 0$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Eliminating $K \ge 4$ When $g_2 = \max(g_0, g_2, g_4)$]\label{lem:aa_xjump_g2}
If $g_2 = \max(g_0, g_2, g_4)$, then every \textup{AA} two-pair walk $h_1, \dots, h_K$ satisfies $K \le 3$.
\end{lemma}

\begin{proof}
Assume for contradiction $g_2 = \max(g_0, g_2, g_4)$ and $K \ge 4$. By Corollary~\ref{cor:nowrap_x}(1) and Lemma~\ref{lem:aa_uxkill_eta0}(2), we have $\gamma_1 \ge 1$ and $\eta_K \ge 1$, so $\gamma_K = \gamma_1 + K - 1 \ge K$ and $\gamma_K + \eta_K \ge K + 1$. On the other hand, since $g_0, g_4 < g_2 < g_3$,
\[
(\gamma_K + 2) g_2 + (\eta_K - 1) g_3 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 < (K + 2) g_2,
\]
forcing $\gamma_K + \eta_K \le K$, contradiction.
\end{proof}

\begin{lemma}[Eliminating Simultaneous Exceeding Corners When $g_0 = \max$ or $g_4 = \max$]\label{lem:aa_g0_g4}
Let $h_1, \dots, h_K$ ($K \ge 4$) be an \textup{AA} walk with $\min(p, s, p', s') = 0$ and simultaneous $u$-exceeding corners ($u^* > u_2$ and $u'^* > u'_2$). Then no such walk exists in any of the remaining four orderings ($g_0 = \max$ or $g_4 = \max$).
\end{lemma}

\begin{proof}
We first outline the two cases. By Lemma~\ref{lem:aa_setup}(3), $P^* = P_2 - x \mathbf{v}_1$ ($u^* \ge m_1$, $q \ge r_{13}$, $\varepsilon_1 + s \ge r_{15}$) and $P'^* = P'_2 - x' \mathbf{v}'_0$ ($u'^* \ge m'_0$, $q' \ge r'_{02}$, $\varepsilon_1 + s' \ge r'_{04}$), with $r_{13}, r_{15}, r'_{02}, r'_{04} \ge 1$. When $g_0 = \max$, the inequalities $r_{13} + r_{15} > m_1$ and $r'_{02} + r'_{04} > m'_0$ give an immediate cycle $m_1 \le u^* < m'_0 \le u'^* < m_1$. When $g_4 = \max$, we first prove the strong lower bound $m_5 \ge c_1 + d_1 + \varepsilon_1 + 1$; this immediately kills the one-side-zero subcase via Lemma~\ref{lem:aa_setup}(2), and in the both-sides-zero subcase it forces $q \ge \eta_1 + 2$, $q' \ge \gamma_1 + K + 1$, and $c_K - s' \in \{0, 1, 2\}$, yielding an explicit $F \in H$ identity.

\emph{Case 1 ($g_0 = \max(g_0, g_2, g_4)$).} Then $r_{13} + r_{15} > m_1$ and $r'_{02} + r'_{04} > m'_0$. Subtracting $(m_1 + 1)\delta$ from $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ gives $m_1 g_0 - \delta \in H$ (so $u'^* < m_1$), and adding $(m'_0 + 1)\delta$ to $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ gives $m'_0 g_1 + \delta \in H$ (so $u^* < m'_0$), yielding $m_1 \le u^* < m'_0 \le u'^* < m_1$, contradiction.

\emph{Case 2 ($g_4 = \max(g_0, g_2, g_4)$).} Here $r_{51} + r_{53} > m_5$ and $r'_{40} + r'_{42} > m'_4$, with $r_{53}, r'_{42} \ge 1$ by Lemma~\ref{lem:aa_setup}(3) (since $m_1 g_1 = m_5 g_5$ is excluded, whether $\SUP$ is non-\textup{CI} or \textup{CI} with $m_3 g_3 = m_5 g_5$).

\emph{Step 2.0 (Lower bound on $m_5$ and $r_{35}$).} Put $k_0 := m_5 - d_K \ge 1$ (Lemma~\ref{lem:6axis}(2)). Since $r_{51} + r_{53} \ge m_5 + 1 > k_0$ and $r_{53} \ge 1$, subtracting $k_0\delta$ from $m_5 g_5 = r_{51} g_1 + r_{53} g_3$ (lowering at least one $g_3 \to g_2$) writes $k_0 g_4 + d_K g_5 \in H + g_2$; avoiding $h_K - g_2 \in H$ forces $k_0 \ge c_K + 1$, i.e., $m_5 \ge c_1 + d_1 + 1$. Next, if $m_5 \le c_1 + d_1 + \varepsilon_1$, set $k := m_5 - (d_1 + \varepsilon_1) \in [c_K + \beta_1, c_1]$. Since $k < m_5 \le r_{51} + r_{53} - 1$, picking $0 \le k_1 \le r_{51}$ and $0 \le k_3 \le r_{53} - 1$ with $k_1 + k_3 = k$ and substituting $k g_4 + (d_1 + \varepsilon_1) g_5 = m_5 g_5 - k\delta \in H + g_3$ into $F + g_3 = \beta_1 g_1 + c_1 g_4 + (d_1 + \varepsilon_1) g_5$ cancels $g_3$ to yield $F \in H$, contradiction. Hence
\[
m_5 \ge c_1 + d_1 + \varepsilon_1 + 1 \implies r_{35} \ge c_1 + (d_1 - s) + 1 \ge c_1 + 1,
\]
using $r_{35} = m_5 - r_{15}$ with $r_{15} \le \varepsilon_1 + s$ in non-\textup{CI} $\SUP$, and $r_{35} = m_5 \ge c_1 + d_1 + \varepsilon_1 + 1 \ge \beta_1 + \varepsilon_1 + 2$ in \textup{CI} $\SUP$ ($r_{31} = 0$). Symmetrically, $m'_4 \ge c_1 + d_1 + \varepsilon_1 + 1$ and $r'_{24} \ge d_K + (c_K - s') + 1 \ge d_K + 1$.

\emph{Subcase 2a (One side positive: $p, s \ge 1$, or symmetrically $p', s' \ge 1$).} Lemma~\ref{lem:aa_setup}(2) gives $\kappa g_3 = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5$ ($m_3 \le \kappa$). Compare this with $m_3 g_3 = r_{31} g_1 + r_{35} g_5$ (where $r_{35} \ge c_1 + 1 \ge \varepsilon_1 + 1$):
\begin{itemize}
\item if $r_{31} \ge \beta_1 + 1$, then minimality of $m_3$ forces $m_3 = \kappa$, $r_{31} = \beta_1 + 1$, and $r_{35} = \varepsilon_1 + 1$, hence $c_K = 1$, $\beta_1 = 0$, $s = d_1$, ruled out by Lemma~\ref{lem:aa_setup}(1);
\item if $r_{31} \le \beta_1$, subtracting yields $(r_{35} - \varepsilon_1 - 1) g_5 + (\kappa - m_3) g_3 = (\beta_1 + 1 - r_{31}) g_1$. Here $r_{35} - \varepsilon_1 - 1 \ge \beta_1 + 1 - r_{31} \ge 1$ (using $r_{31} \ge 1$ in non-\textup{CI} $\SUP$, and $r_{35} \ge \beta_1 + \varepsilon_1 + 2$ when $r_{31} = 0$ in \textup{CI} $\SUP$) while $g_5 > g_1$, making the left side strictly larger than the right, contradiction.
\end{itemize}

\emph{Subcase 2b (Both sides have a zero: $\min(p, s) = \min(p', s') = 0$).} By Corollary~\ref{cor:nowrap_x}(1) and Lemma~\ref{lem:aa_uxkill_eta0}(2), $X_1, \dots, X_K$ is jump-free with $\eta_K \ge 1$ and $\gamma_1 \ge 1$. Write $X_K - \delta + g_2 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 = A g_2 + B g_3$ ($A = \gamma_K + 2$, $B = \eta_K - 1 \ge 0$) and $X_1 + g_3 + \delta = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = A' g_2 + B' g_3$ ($A' = \gamma_1 - 1 \ge 0$, $B' = \eta_1 + 2$).
\begin{itemize}
\item \emph{Bounds on $q$ and $q'$:} If $B = 0$, then $A g_2 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4$ plays the exact role of $\kappa' g_2$ in the \textup{DN} mirror of Subcase~2a, impossible; symmetrically $A' = 0$ is impossible. Lemma~\ref{lem:aa_uxkill_eta0}(1) therefore forces $A \ge K + 2$ and $B' \ge K + 2$. Next, suppose $B' \ge r_{13} + 1$. Adding $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ to $A' g_2 + B' g_3 = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5$ gives $(r_{15} + \varepsilon_1 + 1) g_5 = (m_1 - \beta_1 - 1) g_1 + A' g_2 + (B' - r_{13}) g_3$. Setting $k := r_{15} - d_1 + 1$ and substituting into $F + g_3 = \beta_1 g_1 + c_1 g_4 + (d_1 + \varepsilon_1) g_5$ yields $F \in H$ directly if $k \le 0$, and after converting $k(g_1 - g_5) = k(g_0 - g_4)$ if $k \ge 1$ (since $g_5 > g_1$ gives $m_1 \ge r_{15} + 1 > k$, and the single boundary $c_1 < k$ is $c_K = 1, \beta_1 = 0, s = d_1$, excluded by Lemma~\ref{lem:aa_setup}(1)). Symmetrically, $A \ge r'_{02} + 1$ gives $F \in H$. Thus
\[
q \ge r_{13} \ge B' = \eta_1 + 2 > \eta_1 + 1 \qquad \text{and} \qquad q' \ge r'_{02} \ge A = \gamma_K + 2 = \gamma_1 + K + 1 > \gamma_1.
\]
\item \emph{No $w$-exceeding corners and $\beta_1 \le 2$:} Put $t := c_K - s' \ge 0$. Canceling $s' g_4$ from $h_{K+1} = (c_K - 1) g_4 + (d_K + 1) g_5 = p' g_0 + (q' + 1) g_2 + s' g_4$ gives $(t - 1) g_4 + (d_K + 1) g_5 = p' g_0 + (q' + 1) g_2$. Since $g_4 = \max(g_0, g_2, g_4)$ and $g_5 > g_4$, comparing magnitudes forces $t - 1 < p' + q' + 1$, hence $t \le p' + q' + 1$ by integrality (including when $t = 0$). Adding $t\delta$ to both sides raises $t$ of the $p' + q' + 1$ copies of $g_0, g_2$ to $g_1, g_3$ on the right and gives $(t - 1) g_4 + (d_K + 1) g_5 + t\delta = (d_K + t) g_5 + \delta$ on the left (valid at $t = 0$ as well, since $-g_4 + g_5 = \delta$), showing $(d_K + t) g_5 + \delta \in H$. Since $m_5 \ge c_1 + d_1 + \varepsilon_1 + 1 > d_K + t$, we get $m_5 g_5 + \delta \in H$. Hence no \textup{UP} corner exceeds $w_2$ (any such corner would have $w \ge m_5$, contradicting $m_5 g_5 + \delta \in H$), so $(0, 0, d_K - 1) \in \DUP$ yields $d_1 + \beta_1 \le s + 2$. By the same sign-independent count on the parity mirror ($m'_4 g_4 - \delta \in H$), $c_K + \beta_1 \le s' + 2$.
\item \emph{Direct $F \in H$ contradiction:} Thus $\beta_1 \le 2$, $\varepsilon_1 = K - \beta_1 \ge 2$ (with $\varepsilon_1 = K \ge 4$ if $\beta_1 = 0$), and $t' := c_K - s' \in \{0, 1, 2\}$ with $t' = 2 \implies \beta_1 = 0$. Subtracting the zero expression
\begin{align*}
\mathcal{E} &:= \bigl((c_K - 1) g_4 + (d_K + 1) g_5 - p' g_0 - (q' + 1) g_2 - s' g_4\bigr)\\
&\quad - \bigl((\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 - (\gamma_1 - 1) g_2 - (\eta_1 + 2) g_3\bigr) = 0
\end{align*}
from $F = (\beta_1 + p) g_1 + q g_3 + (\varepsilon_1 + s) g_5 + \delta$ (using $d_K = d_1 + \beta_1 + \varepsilon_1 - 1$, absorbing $+\delta$ into $g_2 \to g_3$, and rewriting $-g_4 = -g_5 + \delta$ when $t' = 2$) yields:
\begin{align*}
t' = 0: &\quad F = p' g_0 + (2\beta_1 + p + 1) g_1 + (q' - \gamma_1 + 1) g_2 + (q - \eta_1 - 1) g_3 + g_4 + (\varepsilon_1 + s - d_1 - \beta_1 + 1) g_5,\\
t' = 1: &\quad F = p' g_0 + (2\beta_1 + p + 1) g_1 + (q' - \gamma_1 + 1) g_2 + (q - \eta_1 - 1) g_3 + (\varepsilon_1 + s - d_1 - \beta_1 + 1) g_5,\\
t' = 2: &\quad F = p' g_0 + (p + 1) g_1 + (q' - \gamma_1) g_2 + (q - \eta_1) g_3 + (\varepsilon_1 + s - d_1) g_5.
\end{align*}
In all three cases every coefficient is nonnegative (for $t' \in \{0, 1\}$, $\varepsilon_1 + s - d_1 - \beta_1 + 1 = (\varepsilon_1 - 1) + (s + 2 - d_1 - \beta_1) \ge 1$; for $t' = 2$, $\beta_1 = 0$ gives $\varepsilon_1 + s - d_1 = (\varepsilon_1 - 2) + (s + 2 - d_1) \ge 2$), giving $F \in H$, contradiction. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Boundary Saturation]\label{lem:boundary_sat}
Let $h_1, \dots, h_K$ ($K \ge 2$) be any \textup{AA} two-pair walk. If $p' = a_K$, then $\ZUP(F - \delta)$ has no $u$-exceeding corner ($u \le u_2$ on all of $\ZUP(F - \delta)$). Symmetrically, $p = b_1 \implies$ no $u'$-exceeding corner; $s' = c_K \implies$ no $w$-exceeding corner; $s = d_1 \implies$ no $w'$-exceeding corner.
\end{lemma}

\begin{proof}
Plugging $p' = a_K$ into $h_{K+1} = (a_K - 1) g_0 + (b_K + 1) g_1 = p' g_0 + (q' + 1) g_2 + s' g_4$ and canceling $a_K g_0$ yields $b_K g_1 + \delta = (q' + 1) g_2 + s' g_4 \in H$, so $(b_K, 0, 0) \in \IUP$. Any $u$-exceeding corner $P^* \in \ZUP(F - \delta)$ satisfies $P^* = P_2 - x \mathbf{v}_1$ ($x \ge 1$) by Lemma~\ref{lem:aa_setup}(3), so $u^* = u_2 + x m_1 \ge m_1 \ge b_K + 1 > b_K$, contradicting $(b_K, 0, 0) \in \IUP$.
\end{proof}

\begin{theorem}[Sharp Bound for Double-Stopped Walks]\label{thm:aa_sharp}
Every \textup{AA} two-pair walk $h_1, \dots, h_K$ in $\mathcal{B}_{01;45}$ satisfies $K \le 3$, and equality is attained.
\end{theorem}

\begin{proof}
Assume for contradiction $K \ge 4$. By Proposition~\ref{prop:aa_interior}, $\min(p, s, p', s') = 0$. By Lemmas~\ref{lem:aa_xjump_g2} and~\ref{lem:aa_g0_g4} (and $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry), neither the $u$-axis nor the $w$-axis has simultaneous exceeding corners on both $\ZUP(F - \delta)$ and $\ZDN(F + \delta)$. By parity and $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry, assume $p = 0$.
\begin{itemize}
\item \emph{$\varepsilon_1 \le 1$:} If $\ZUP(F - \delta)$ has no $u$-exceeding corner, then $(b_K - 1, 0, 0) \in \DUP$ gives $b_1 + \beta_1 + \varepsilon_1 - 2 = b_K - 1 \le \beta_1 + p = \beta_1 \implies \varepsilon_1 \le 2 - b_1 \le 1$. If $\ZUP(F - \delta)$ has a $u$-exceeding corner, then Lemma~\ref{lem:boundary_sat} forces $p' \le a_K - 1$ while $\ZDN(F + \delta)$ has no $u'$-exceeding corner, so $(a_1 - 1, 0, 0) \in \DDN$ gives $a_K + \beta_1 + \varepsilon_1 - 2 = a_1 - 1 \le \beta_1 + p' \implies \varepsilon_1 \le 2 + (p' - a_K) \le 1$.
\item \emph{$\beta_1 \le 2$:} At least one of $\ZUP, \ZDN$ has no $w$-exceeding corner; $(0, 0, d_K - 1) \in \DUP$ (resp.\ $(0, 0, c_1 - 1) \in \DDN$) combined with $s \le d_1$ (resp.\ $s' \le c_K$) gives $\beta_1 \le 2 + (s - d_1) \le 2$ (resp.\ $\beta_1 \le 2 + (s' - c_K) \le 2$).
\end{itemize}
Hence $K = \beta_1 + \varepsilon_1 \le 2 + 1 = 3$, contradicting $K \ge 4$. Sharpness is attained, for example, by $H = \langle 80, 91, 88, 99, 100, 111 \rangle$ ($\delta = 11$, $F = 605$, $\rho(H) = 22$, realizing the length-$3$ \textup{AA} walk $\{411, 422, 433\}$ on $\{0, 1\} \mid \{4, 5\}$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(1) ($M_3(H) \le 3$, sharp) is Theorem~\ref{thm:o12_sharp}, contributing $2 M_3(H) \le 6$ to $\rho(H)$. Combining Propositions~\ref{prop:c_kill}, \ref{prop:ba_sharp}, and~\ref{prop:bb_sharp} with Theorem~\ref{thm:aa_sharp} proves Part~(2): $K_{\max}(H) \le 3$ across all nine stop types, with equality attained. For Part~(3), summing the four disjoint presentation buckets---non-matched orbits and special four-sums ($\le 60$, Proposition~\ref{prop:nonmatched_budget}), two-pair slots ($\le 27 K_{\max}(H)$, Proposition~\ref{prop:twopair_budget}), pair-quadruple slots ($\le 27 K_{\max}(H) + 21$, Theorem~\ref{thm:c6_sharp}), and three-pair Betti elements ($2 M_3(H)$, Theorem~\ref{thm:o12_sharp})---yields
\[
\rho(H) \le 60 + 27 K_{\max}(H) + \bigl(27 K_{\max}(H) + 21\bigr) + 2 M_3(H) = 81 + 54 K_{\max}(H) + 2 M_3(H) \le 249. \qedhere
\]
\end{proof}

\section{First Extension: Simultaneous Exterior Divisor Reduction}\label{sec:divisor_red}

We now prove our first extension beyond the equal-step hypothesis of Theorem~\ref{thm:main}: whenever $H$ is symmetric and the third pair satisfies a two-sided weighted step relation $q g_5 - p g_4 = \delta$ whose weights $p, q \ge 1$ are accounted for by common divisors of five-generator subsets, dividing out $p$ and $q$ gives a constant-step $6$-tuple $\widetilde{T}$ whose $6$-coordinate factorization map has the same minimal presentation count as $H$ (via a support-preserving bijection of Betti factorizations), so $\rho(H) \le 249$ independently of $p$ and $q$. The case of a single common divisor is classical. Let $R = \langle a_1, \dots, a_n \rangle$ be a numerical semigroup, let $d = \gcd(a_1, \dots, a_{n-1})$, and let $R' = \langle a_1/d, \dots, a_{n-1}/d, a_n \rangle$. Then $F(R) = d F(R') + (d - 1) a_n$, and $R$ is symmetric exactly when $R'$ is; this reduction goes back to Johnson~\cite{J60} for three generators and Brauer--Shockley~\cite{BS62} in general (see also~\cite{RGS09}). Moreover, if $a_1/d, \dots, a_{n-1}/d, a_n$ minimally generate $R'$, then $R$ and $R'$ have minimal presentations of the same size, indeed the same Betti numbers, by a theorem of Morales~\cite{M91}. Theorem~\ref{thm:divisor_red} applies this reduction at $g_4$ and $g_5$ at once to deduce the new bound $\rho(H) \le 249$ for the resulting divisor-weighted family (Part~(4) and Corollary~\ref{cor:divisor_family}); we include the short proof of Parts~(2)--(3) to keep the paper self-contained.

\begin{theorem}[Simultaneous Exterior Divisor Reduction]\label{thm:divisor_red}
Let $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle \subseteq \N$ be a numerical semigroup with six distinct minimal generators satisfying
\[
g_1 - g_0 = g_3 - g_2 = q g_5 - p g_4 = \delta > 0
\]
for positive integers $p, q \ge 1$. Set
\[
k := \gcd(g_0, g_1, g_2, g_3, g_5), \qquad
l := \gcd(g_0, g_1, g_2, g_3, g_4), \qquad
N := k l,
\]
and let $T \subseteq \N$ be the numerical semigroup generated by the displayed $6$-tuple
\[
\widetilde{T} := \left(\frac{g_0}{N},\; \frac{g_1}{N},\; \frac{g_2}{N},\; \frac{g_3}{N},\; \frac{g_4}{l},\; \frac{g_5}{k}\right).
\]
Then:
\begin{enumerate}
\item $\gcd(k, l) = 1$, $k \mid p$, $l \mid q$, and the displayed $6$-tuple $\widetilde{T}$ consists of positive integers whose step relations are $(g_1/N) - (g_0/N) = (g_3/N) - (g_2/N) = (q/l)(g_5/k) - (p/k)(g_4/l) = \delta/N > 0$, with every five entries of $\widetilde{T}$ having greatest common divisor $1$.
\item $F(H) = N F(T) + (k - 1) g_4 + (l - 1) g_5$, so $H$ is symmetric if and only if $T$ is symmetric.
\item Every Betti element of $H$ is a multiple $N m$ ($m \in T$), and the minimal presentation cardinality $\rho(H)$ equals the minimal presentation cardinality $\rho(\widetilde{T})$ of the $6$-coordinate factorization map $\N^6 \to T$ defined by $\widetilde{T}$.
\item In particular, if $H$ is symmetric and $k = p$, $l = q$, then $\rho(H) \le 249$ independently of $p$ and $q$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~Any prime dividing both $k$ and $l$ would divide all six generators of $H$, contradicting $\gcd(g_0, \dots, g_5) = 1$; thus $\gcd(k, l) = 1$, and likewise $\gcd(k, g_4) = 1$ and $\gcd(l, g_5) = 1$. Since both $k$ and $l$ divide $g_0, g_1, g_2, g_3$, their product $N = kl$ divides $g_0, g_1, g_2, g_3$ and $\delta = g_1 - g_0$. Reducing $q g_5 - p g_4 = \delta$ modulo $k$ (using $k \mid g_5, \delta$ and $\gcd(k, g_4) = 1$) gives $k \mid p$; reducing modulo $l$ (using $l \mid g_4, \delta$ and $\gcd(l, g_5) = 1$) gives $l \mid q$. Dividing the step equations by $N = kl$ yields the displayed relations for $\widetilde{T}$.

If a prime $r$ divided the five entries of $\widetilde{T}$ other than $g_4/l$, then $k r$ would divide $g_0, g_1, g_2, g_3, g_5$, contradicting the maximality of $k$; symmetrically no prime divides the five entries other than $g_5/k$. Finally, because $(g_0/N) + (g_3/N) = (g_1/N) + (g_2/N)$, any prime dividing five entries of $\widetilde{T}$ that include three of the first four must divide the fourth as well, hence divides all six entries of $\widetilde{T}$; since $\gcd(\widetilde{T}) = 1$ (any common factor of $\widetilde{T}$ divides all six generators of $H$), every five entries of $\widetilde{T}$ have greatest common divisor $1$.

(2)~Because $\gcd(k, l) = 1$, $\gcd(g_4, k) = 1$, and $\gcd(g_5, l) = 1$, every integer $n \in \Z$ admits a unique decomposition
\[
n = N m + r g_4 + s g_5 \qquad \text{with } m \in \Z,\;\; 0 \le r < k,\;\; 0 \le s < l:
\]
indeed $n \equiv r g_4 \pmod k$ uniquely fixes $r \in \{0, \dots, k - 1\}$ (since $k \mid N, g_5$), $n \equiv s g_5 \pmod l$ uniquely fixes $s \in \{0, \dots, l - 1\}$ (since $l \mid N, g_4$), and $n - r g_4 - s g_5$ is divisible by both $k$ and $l$, hence by $N = kl$.

For any $H$-factorization $n = a g_0 + b g_1 + c g_2 + d g_3 + u g_4 + v g_5$ ($a, b, c, d, u, v \in \N$), reducing modulo $k$ forces $u \equiv r \pmod k$, so $u = r + k u'$ with $u' \in \N$, and reducing modulo $l$ forces $v \equiv s \pmod l$, so $v = s + l v'$ with $v' \in \N$. Subtracting $r g_4 + s g_5$ and dividing by $N = kl$ yields the $\widetilde{T}$-factorization
\[
m = a\frac{g_0}{N} + b\frac{g_1}{N} + c\frac{g_2}{N} + d\frac{g_3}{N} + u'\frac{g_4}{l} + v'\frac{g_5}{k} \in T.
\]
Conversely, every $\widetilde{T}$-factorization $(a, b, c, d, u', v') \in \N^6$ of $m$ lifts to the $H$-factorization $(a, b, c, d, r + k u', s + l v')$ of $n = N m + r g_4 + s g_5$. Thus $n \in H \iff m \in T$. In particular, the largest gap of $H$ occurs at $(m, r, s) = (F(T), k - 1, l - 1)$, giving $F(H) = N F(T) + (k - 1) g_4 + (l - 1) g_5$, and the involution $n \mapsto F(H) - n$ maps $(m, r, s) \mapsto (F(T) - m, k - 1 - r, l - 1 - s)$, proving that $H$ is symmetric if and only if $T$ is symmetric.

(3)~If $r > 0$, then every $H$-factorization of $n = N m + r g_4 + s g_5$ has $u = r + k u' \ge 1$, so all factorizations share the generator $g_4$ and the factorization graph $\nabla_n(H)$ is connected; similarly, if $s > 0$, all factorizations share $g_5$ and $\nabla_n(H)$ is connected. Hence every Betti element of $H$ has $r = s = 0$, i.e., $n = N m$ with $m \in T$. At $r = s = 0$, the bijection $(a, b, c, d, k u', l v') \leftrightarrow (a, b, c, d, u', v')$ preserves the exact support of every factorization, so the factorization graph $\nabla_{N m}(H)$ is isomorphic to the $6$-coordinate factorization graph $\nabla_m(\widetilde{T})$ for every $m \in T \setminus \{0\}$. Summing $c(h) - 1$ over all $m$ yields $\rho(H) = \rho(\widetilde{T})$.

(4)~Assume now that $H$ is symmetric and $k = p$, $l = q$. By (2), $T$ is symmetric, and by (1) the entries of $\widetilde{T}$ satisfy $(g_1/N) - (g_0/N) = (g_3/N) - (g_2/N) = (g_5/k) - (g_4/l) = \delta/N > 0$. Notice that the first four entries $g_0/N, g_1/N, g_2/N, g_3/N$ are distinct and minimal in $T$: any nonnegative combination expressing one in terms of the remaining five entries of $\widetilde{T}$ would lift upon multiplying by $N = kl$ to a redundant expression for the corresponding generator among $g_0, g_1, g_2, g_3$ in $H$, impossible. Hence $\edim(T) \in \{4, 5, 6\}$.
\begin{itemize}
\item If $\edim(T) = 6$, then $\widetilde{T}$ is the minimal generating set of the symmetric constant-step $6$-generated numerical semigroup $T$, so Theorem~\ref{thm:main} gives $\rho(H) = \rho(T) \le 249$.
\item If $\edim(T) = 5$, choose a $5$-element minimal generating sublist of $\widetilde{T}$; because the first four distinct minimal generators satisfy $(g_0/N) + (g_3/N) = (g_1/N) + (g_2/N)$, Bresinsky's theorem for symmetric $5$-generated semigroups with a four-sum relation~\cite[Theorem~1]{B79} gives $\rho(T) \le 13$. Extending a minimal presentation of $T$ to the $6$ coordinates of $\widetilde{T}$ requires adjoining at most one identifying relation for the single redundant coordinate, yielding $\rho(H) = \rho(\widetilde{T}) \le \rho(T) + 1 \le 14 < 249$.
\item If $\edim(T) = 4$, adjoining at most two identifying relations to a minimal presentation of the symmetric $4$-generated semigroup $T$ and applying Bresinsky's bound $S(4) = 5$~\cite{B75a} gives $\rho(H) = \rho(\widetilde{T}) \le \rho(T) + 2 \le 7 < 249$. \qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Infinite Two-Parameter Weighted Family with $\rho(H) \le 249$]\label{cor:divisor_family}
For any two coprime integers $p, q \ge 2$ with $\gcd(pq, 42) = 1$ (in particular, any two distinct primes $p, q > 7$), the $6$-generated numerical semigroup
\[
H_{p, q} := \langle 40 p q,\; 79 p q,\; 114 p q,\; 153 p q,\; 24 q,\; 63 p \rangle
\]
is minimally $6$-generated, symmetric with Frobenius number $F(H_{p,q}) = 323 p q + 24 q(p - 1) + 63 p(q - 1)$, satisfies the weighted step relation $79pq - 40pq = 153pq - 114pq = q(63p) - p(24q) = 39pq$, and has minimal presentation cardinality $\rho(H_{p,q}) = \rho(T_0) \le 249$, where $T_0 = \langle 40, 79, 114, 153, 24, 63 \rangle$.
\end{corollary}

\begin{proof}
The base $6$-tuple $\widetilde{T}_0 := (40, 79, 114, 153, 24, 63)$ generates the minimally $6$-generated numerical semigroup $T_0 = \langle \widetilde{T}_0 \rangle$ (no generator is a nonnegative combination of the smaller ones, and $\gcd(40, 79) = 1$), which is symmetric with Frobenius number $F(T_0) = 323$ (a direct finite check of its Ap\'ery set modulo $24$, whose largest element is $347 = 323 + 24$; see Table~\ref{tab:b_summary} and Proposition~\ref{prop:bb_sharp}) with constant step $39$. Since $\gcd(40, 79, 114, 153) = 1$ and $\gcd(p, 24) = \gcd(q, 63) = \gcd(p, q) = 1$, the displayed generators of $H_{p,q}$ satisfy
\[
k = \gcd(40pq, 79pq, 114pq, 153pq, 63p) = p, \qquad
l = \gcd(40pq, 79pq, 114pq, 153pq, 24q) = q.
\]
Every generator other than $24q$ is divisible by $p > 1$ whereas $p \nmid 24q$, so $24q$ is minimal; symmetrically $63p$ is minimal (as $q > 1$ and $q \nmid 63p$); and the four ordinary generators are minimal because any representation of one in the others would lie at residues $r = s = 0$ and descend to a redundancy in $T_0$. Theorem~\ref{thm:divisor_red} therefore applies with $\widetilde{T} = \widetilde{T}_0$, yielding symmetry, the stated Frobenius number, and $\rho(H_{p,q}) = \rho(T_0) \le 249$.
\end{proof}

\section{Second Extension: Lower-Weighted Step Family ($g_1 - D g_0 = g_3 - g_2 = g_5 - g_4 = \delta$)}\label{sec:lower_weighted}

We now drop the equal-step assumption on one of the three pairs and allow an arbitrary positive integer weight $D \ge 1$ on its lower generator. After relabeling the three matched pairs so that the weighted pair is $\{0, 1\}$ (swapping $\{0, 1\} \leftrightarrow \{4, 5\}$ recovers the equivalent form $g_1 - g_0 = g_3 - g_2 = g_5 - D g_4 = \delta$ stated in Remark~\ref{rem:scope}), the defining step equations are
\begin{equation}\label{eq:lw_step}
g_1 - D g_0 \;=\; g_3 - g_2 \;=\; g_5 - g_4 \;=\; \delta \;>\; 0 \qquad (D \ge 1),
\end{equation}
producing the three weighted four-sum identities
\begin{equation}\label{eq:lw_foursum}
D g_0 + g_3 = g_1 + g_2, \qquad D g_0 + g_5 = g_1 + g_4, \qquad g_2 + g_5 = g_3 + g_4.
\end{equation}
Exchanging the two ordinary pairs $\{2, 3\} \leftrightarrow \{4, 5\}$ (denoted $\tau$) preserves~\eqref{eq:lw_step}. At $D = 1$,~\eqref{eq:lw_step} specializes to the constant-step family of Theorem~\ref{thm:main}. For arbitrary $D \ge 1$, the global minimal presentation cardinality grows at most linearly in $D$, while the three-pair count $M_3(H)$ and the maximum two-pair walk length $K_{\max}(H)$ remain bounded by absolute constants independent of $D$.

\begin{theorem}[Linear Presentation Bound for the Lower-Weighted Family]\label{thm:lower_weighted}
Let $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle$ be any symmetric $6$-generated numerical semigroup satisfying~\eqref{eq:lw_step} for an integer $D \ge 1$. Let $M_3(H)$ be the number of Betti elements with Rosales graph partition $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$, and let $K_{\max}(H)$ be the maximum length of a contiguous step-$\delta$ two-pair walk across the three slots $\{2, 3\} \mid \{4, 5\}$, $\{0, 1\} \mid \{4, 5\}$, and $\{0, 1\} \mid \{2, 3\}$ (or $0$ if none exist). Then:
\begin{enumerate}
\item \textup{(85-slot census)} $\rho(H) \le (37 D + 104) + 54 K_{\max}(H) + 2 M_3(H)$.
\item \textup{($D$-independent three-pair cap)} $M_3(H) \le 8$.
\item \textup{($D$-independent two-pair walk caps)} Every two-pair walk with a \textup{C}-stop satisfies $K \le 1$; every \textup{BB} walk satisfies $K \le 2$; every \textup{BA} walk satisfies $K \le 3$; every \textup{AA} walk satisfies $K \le 4$; and every \textup{AB} walk satisfies $K \le 3$ on $\{2, 3\} \mid \{4, 5\}$ and $K \le 4$ on $\{0, 1\} \mid \{4, 5\}$ and $\{0, 1\} \mid \{2, 3\}$. Thus $K_{\max}(H) \le 4$.
\item \textup{(Global linear bound)} Consequently,
\[
\rho(H) \;\le\; 37 D + 104 + 54 \cdot 4 + 2 \cdot 8 \;=\; 37 D + 336.
\]
Moreover, the local walk bounds $K_{\mathrm{BB}} \le 2$ and $K_{\mathrm{BA}} \le 3$ are attained for infinitely many integers $D \ge 1$.
\end{enumerate}
\end{theorem}

\subsection{Weighted Box Duality, No-Wrap, and Exterior Continuity}\label{subsec:lw_prelim}
We retain the notation of Section~\ref{sec:prelim}: $S_{2i, 2i+1} := \langle g_{2i}, g_{2i+1} \rangle$, $\Gamma_i := \gcd(g_{2i}, g_{2i+1}) = \gcd(g_{2i}, \delta)$, $c_{2i, 2i+1} := g_{2i+1}/\Gamma_i$, $c_{2i+1, 2i} := g_{2i}/\Gamma_i$, $\SUP := \langle g_1, g_3, g_5 \rangle$, $\SDN := \langle g_0, g_2, g_4 \rangle$, $W_{\mathrm{UP}}(x) := x \cdot (g_1, g_3, g_5) + \delta$, and $W_{\mathrm{DN}}(x) := x \cdot (g_0, g_2, g_4) - \delta$. Because~\eqref{eq:lw_step} places the weight $D$ on $g_0$, the lower box partition remains exact and single-slice, whereas the upper box partition decomposes into $D$ remainder slices indexed by $r \in \{0, \dots, D - 1\}$.

\begin{proposition}[Asymmetric Box-Partition Duality]\label{prop:lw_box}
For every symmetric $6$-generated numerical semigroup $H$ satisfying~\eqref{eq:lw_step}:
\begin{enumerate}
\item \textup{(Single-slice lower partition)} Setting $\IDN := \{x \in \N^3 : W_{\mathrm{DN}}(x) \in H\}$ and
\[
\DDN := \bigcup_{Q \in \ZDN(F + \delta)} [0, Q],
\]
we have the exact disjoint partition $\N^3 = \IDN \sqcup \DDN$, and every $Q = (u', v', w') \in \ZDN(F + \delta)$ satisfies $u' < c_{01}$, $v' < c_{23}$, and $w' < c_{45}$.
\item \textup{($D$-slice upper partition)} Setting $\IUP := \{x \in \N^3 : W_{\mathrm{UP}}(x) \in H\}$ and
\[
\DUP := \bigcup_{r=0}^{D-1} \bigcup_{P \in \ZUP(F - \delta - r g_0)} [0, P],
\]
we have $\N^3 = \IUP \sqcup \DUP$. Moreover, the top slice $\ZUP(F - \delta - (D - 1) g_0)$ is always nonempty.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Disjointness is immediate: $x \in \IDN$ and $x \le Q \in \ZDN(F + \delta)$ give $F = W_{\mathrm{DN}}(x) + (Q - x) \cdot (g_0, g_2, g_4) \in H$. Conversely, if $W_{\mathrm{DN}}(x) \notin H$, symmetry gives $Y := F - W_{\mathrm{DN}}(x) \in H$. Since $W_{\mathrm{DN}}(x) + g_1 = (x + (D, 0, 0)) \cdot (g_0, g_2, g_4) \in H$ and similarly $W_{\mathrm{DN}}(x) + g_3, W_{\mathrm{DN}}(x) + g_5 \in H$, we have $Y - g_1, Y - g_3, Y - g_5 \notin H$, so $Y \in \SDN$ and $x \le x + y \in \ZDN(F + \delta)$ for any $y \in \ZDN(Y)$. Finally, $(F + \delta) - g_1 = F - D g_0 \notin H$, $(F + \delta) - g_3 = F - g_2 \notin H$, and $(F + \delta) - g_5 = F - g_4 \notin H$, forcing the three period ceilings as in Proposition~\ref{prop:z3dual}(2).

(2)~If $x \in \IUP$ and $x \le P \in \ZUP(F - \delta - r g_0)$, then $F = W_{\mathrm{UP}}(x) + r g_0 + (P - x) \cdot (g_1, g_3, g_5) \in H$, impossible. Conversely, if $W_{\mathrm{UP}}(x) \notin H$, then $Y := F - W_{\mathrm{UP}}(x) \in H$ satisfies $Y - g_2 = F - (W_{\mathrm{UP}}(x) + g_2) = F - ((x + (0, 1, 0)) \cdot (g_1, g_3, g_5)) \notin H$, $Y - g_4 \notin H$, and $Y - D g_0 = F - ((x + (1, 0, 0)) \cdot (g_1, g_3, g_5)) \notin H$. Hence every factorization of $Y$ has the form $Y = r g_0 + y \cdot (g_1, g_3, g_5)$ with $0 \le r \le D - 1$ and $y \in \N^3$, giving $x \le x + y \in \ZUP(F - \delta - r g_0)$. For top-slice nonemptiness, $Y_{\mathrm{top}} := F - \delta - (D - 1) g_0 = F - (g_1 - g_0) \in H$ (by minimality of $g_1$) satisfies $Y_{\mathrm{top}} - g_0 = F - g_1 \notin H$, $Y_{\mathrm{top}} - g_2 = F - ((D - 1) g_0 + g_3) \notin H$, and $Y_{\mathrm{top}} - g_4 = F - ((D - 1) g_0 + g_5) \notin H$, so $Y_{\mathrm{top}} \in \SUP$.
\end{proof}

Next we establish universal unwrappedness on all three pairs and prove that every two-pair walk of length $K \ge 2$ is strictly interior to both binary boundaries on its exterior pair, eliminating all exterior wrap jumps at once.

\begin{proposition}[Universal Weighted No-Wrap and Jump-Free Exterior Walks]\label{prop:lw_nowrap}
Assume~\eqref{eq:lw_step}.
\begin{enumerate}
\item \textup{(Binary residue principle)} Let $(u, v)$ be one of the three matched pairs with $\Gamma = \gcd(u, v) = \gcd(u, \delta)$, $S = \langle u, v \rangle$, and $f = u v / \Gamma - u - v$. If an element $z = f + m$ ($m \in S \setminus \{0\}$) admits no factorization using both an outside generator and a generator occurring in $m$, then $H \cap \Gamma\Z = S$. Moreover:
\begin{itemize}
\item if $(u, v) = (g_0, g_1)$, then $F = f$;
\item if $(u, v) \in \{(g_2, g_3), (g_4, g_5)\}$, then $F = f + t g_0$ for some integer $0 \le t \le D - 1$.
\end{itemize}
\item \textup{(Occupied pair unwrappedness)} Every Betti element having $\{0, 1\}$, $\{2, 3\}$, or $\{4, 5\}$ as an isolated component is unwrapped (hence has a unique binary representation) on that pair. Furthermore, on any two-pair degree $h = a g_0 + b g_1$ in $\{0, 1\} \mid \{4, 5\}$ or $\{0, 1\} \mid \{2, 3\}$ (or any three-pair degree), we have $b \le c_{10} - 2$.
\item \textup{(Exterior continuity; zero $X$-jumps for $K \ge 2$)} Along any contiguous two-pair walk $h_1, \dots, h_K$ ($K \ge 2$, $h_r = h_1 + (r - 1)\delta$), the exterior dual $X_r$ (namely $F - h_r + g_2 + g_5 \in S_{01}$ on $\{2, 3\} \mid \{4, 5\}$, $F - h_r + g_0 + g_5 \in S_{23}$ on $\{0, 1\} \mid \{4, 5\}$, and $F - h_r + g_0 + g_3 \in S_{45}$ on $\{0, 1\} \mid \{2, 3\}$) is exclusively supported on the absent pair $\{2i, 2i+1\}$, lies strictly inside both binary boundaries ($\gamma_r \le c_{2i, 2i+1} - 2$, $\eta_r \le c_{2i+1, 2i} - 2$), and advances linearly on every step: $(\gamma_{r+1}, \eta_{r+1}) = (\gamma_r + D, \eta_r - 1)$ on $\{2, 3\} \mid \{4, 5\}$ and $(\gamma_{r+1}, \eta_{r+1}) = (\gamma_r + 1, \eta_r - 1)$ on the two weighted slots.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Take any $x \in (H \cap \Gamma\Z) \setminus S$. By Sylvester symmetry on $\Gamma\Z$, $f - x \in S$, so $z = x + (f - x) + m$ mixes an outside generator occurring in $x$ with a generator of $m$, contradiction. Thus $H \cap \Gamma\Z = S$ and $f \notin H$. If $\Gamma \mid F$, then $F = f$. Otherwise $y := F - f \in H \setminus \Gamma\Z$ satisfies $H \cap (y + \Gamma\Z) = y + S$, so $y$ is minimal in its residue modulo $\Gamma$ (excluding $u, v$), $y - \delta \notin H$ (since $\Gamma \mid \delta$), and $y + \delta \notin H$ (else $\delta \in S \subseteq H$, contradicting minimality of $g_3 = g_2 + \delta$). Any outside ordinary generator ($g_2, g_3, g_4, g_5$) can be raised or lowered by $\delta$, and $g_1$ or $D g_0$ can be lowered or raised by $\delta$. Hence for $(u, v) = (g_0, g_1)$ no generator can appear in $y$, forcing $F = f$; for $(u, v) \in \{(g_2, g_3), (g_4, g_5)\}$, $y = t g_0$ with $1 \le t \le D - 1$, giving $F = f + t g_0$.

(2)~For $(g_0, g_1)$ isolated with an outside generator $g_j$ ($j \ge 2$), if $h$ wraps or has $b = c_{10} - 1$ (with $a \ge 1$), then $h = f + m$ with $m \in S_{01} \setminus \{0\}$ (either $m = g_0 + g_1 + u$ or $m = (a + 1) g_0$); part~(1) forces $F = f$, whence $F - (h - g_0 - g_j) = g_j - (m - g_0) \in H$ contradicts minimal generation of $g_j$. For $(g_2, g_3)$ isolated (symmetrically $(g_4, g_5)$), if $h = c_{23} g_2 + u = f + g_2 + g_3 + u$ wraps, part~(1) gives $F = f + t g_0$ ($0 \le t \le D - 1$). If $h - g_0 \in H$, then $Z := F - (h - g_0 - g_3) = (t + 1) g_0 - g_2 - u \in H$ yields $g_1 = D g_0 + \delta = (D - t - 1) g_0 + g_3 + u + Z$, contradicting minimal generation of $g_1$. If $h - g_0 \notin H$, then $Z := F - (h - g_0) = (t + 1) g_0 - g_2 - g_3 - u \in H$ yields $g_1 = (D - t - 1) g_0 + Z + 2 g_3 + u$, again contradicting minimal generation of $g_1$.

(3)~On $\{2, 3\} \mid \{4, 5\}$, $X_r = F - h_r + g_2 + g_5 = F - h_r + g_3 + g_4 \in H$ excludes $g_2, g_3, g_4, g_5$ by symmetry, so $X_r \in S_{01}$. Since $2 h_r \ge (g_2 + g_3) + (g_4 + g_5) = 2(g_2 + g_5)$, we have $X_r \le F$. If $\gamma_r \ge c_{01} - 1$ or $\eta_r \ge c_{10} - 1$, then $X_r = f_{01} + m$ ($m \in S_{01} \setminus \{0\}$), and part~(1) gives $F = f_{01} < X_r$, contradiction. On $\{0, 1\} \mid \{4, 5\}$ (symmetrically $\{0, 1\} \mid \{2, 3\}$), $X_r = F - h_r + g_0 + g_5$ excludes $g_0$ ($F - (h_r - g_5)$), $g_5$ ($F - (h_r - g_0)$), $g_1$ ($F - ((h_r - g_4) + (D - 1) g_0)$), and $g_4$ (else adding $(D - 1) g_0$ gives $F - (h_r - g_1) \in H$), so $X_r \in S_{23}$. If $\gamma_r \ge c_{23} - 1$ or $\eta_r \ge c_{32} - 1$, then $X_r = f_{23} + m$ ($m \in S_{23} \setminus \{0\}$), so part~(1) gives $F = f_{23} + t g_0$ ($0 \le t \le D - 1$) and hence $(t + 1) g_0 = (h_r - g_5) + m$. Since $K \ge 2$, $h_1 = a_1 g_0 + b_1 g_1$ has $a_1 \ge D + 1 > t + 1$; substituting $(t + 1) g_0$ into $h_1$ introduces $\{g_2, g_3\}$ into $h_1$, contradiction. Finally, because both coordinates of $X_r$ and $X_{r+1} = X_r - \delta$ lie in $[0, c_{2i, 2i+1} - 2] \times [0, c_{2i+1, 2i} - 2]$ for the absent pair $\{2i, 2i+1\}$, subtracting $\delta$ cannot alter the coordinates by any nonzero multiple of the binary period $(c_{2i, 2i+1}, -c_{2i+1, 2i})$: on an ordinary absent pair the first coordinate increases by $1$ inside $[0, c_{23} - 2]$, and on the weighted absent pair $\{0, 1\}$ the second coordinate decreases by $1$ inside $[0, c_{10} - 2]$.
\end{proof}

\begin{proposition}[Weighted Walk-Count Collapse ($\le 27 K_{\max}(H)$)]\label{prop:lw_3line}
Under~\eqref{eq:lw_step}, in each of the three two-pair slots $\{2, 3\} \mid \{4, 5\}$, $\{0, 1\} \mid \{4, 5\}$, and $\{0, 1\} \mid \{2, 3\}$, the Betti elements partition into at most $3$ same-orientation chains of whole maximal contiguous walks (each chain lying on a single step-$\delta$ line and carrying at most $3$ contiguous walks, with at most $2$ top-\textup{A}-stopped). Consequently, all two-pair Betti elements combined contribute at most $27 K_{\max}(H)$ to $\rho(H)$, uniformly in $D \ge 1$.
\end{proposition}

\begin{proof}
On the ordinary slot $\{2, 3\} \mid \{4, 5\}$, the proofs of Lemmas~\ref{lem:walklock} and~\ref{lem:opp3} apply verbatim (using only $g_3 - g_2 = g_5 - g_4 = \delta$ and unwrappedness from Proposition~\ref{prop:lw_nowrap}(2)), and Lemma~\ref{lem:gaplock} transfers directly with $g_0, g_1$ replacing $g_2, g_3$: any intermediate element $h = h_1 + r\delta$ between two walks on one line has no $\{2, 3\}$--$\{4, 5\}$ cross-edge in $\langle g_2, g_3, g_4, g_5 \rangle$, and at $r = 1$ (immediately above a non-topmost walk endpoint $h^{(i)}$) we have $(h^{(i)} + \delta) - g_1 = h^{(i)} - D g_0 \notin H$, so every non-topmost walk is top-\textup{A}-stopped at $g_0$, and $W_i := F - h^{(i)} + g_0$ excludes $g_0$, $g_1$ ($F - (h^{(i)} + \delta + (D - 1) g_0)$), $g_3$, and $g_5$, giving $W_i = \alpha_i g_2 + \gamma_i g_4$ as in Section~\ref{sec:walk_c6}.

Fix now the weighted slot $\{0, 1\} \mid \{4, 5\}$ (symmetrically $\{0, 1\} \mid \{2, 3\}$), where every element has unique unwrapped representations $h = a g_0 + b g_1 = c g_4 + d g_5$ ($a, b, c, d \ge 1$).

\emph{Step 1 (Weighted walk-lock).} Let $h, h'$ satisfy $a > a'$, $b < b'$, $c > c'$, $d < d'$, and set $k_1 := a - a'$, $k_2 := b' - b$, $m_1 := c - c'$, $m_2 := d' - d \ge 1$. Write $k_1 = q_1 D + r_1$ ($0 \le r_1 < D$). Whenever $k_1 < k_2 D$, we have $q_1 \le k_2 - 1$ and $h' - h = (k_2 - q_1 - 1) g_1 + (D - r_1) g_0 + (q_1 + 1)\delta$. We eliminate every case other than $k_1 = k_2 D, m_1 = m_2 = k_2$:
\begin{itemize}
\item $k_1 < k_2 D, m_2 > m_1$: $h' - h = (m_2 - m_1) g_5 + m_1 \delta$. If $m_1 D \le a$, then $h' = (a - m_1 D) g_0 + (b + m_1) g_1 + (m_2 - m_1) g_5$ mixes $g_1, g_5$; else $m_1 D > a > k_1 \ge q_1 D \implies c > m_1 \ge q_1 + 1$, so adding $h' - h$ to $h = c g_4 + d g_5$ mixes $g_0, g_5$ in $h'$.
\item $k_1 > k_2 D, m_2 < m_1$: $h - h' = (k_1 - k_2 D) g_0 - k_2 \delta = (m_1 - m_2) g_4 - m_2 \delta$. If $k_2 \le d'$ or $m_2 \le b'$, then $h$ mixes $g_0, g_4$; else $b' > k_2 > d' > m_2 > b'$, impossible.
\item $k_1 < k_2 D, m_2 \le m_1$: if $q_1 + 1 \le c$, adding $h' - h$ to $h = c g_4 + d g_5$ mixes $g_0, g_5$ in $h'$; else $q_1 + 1 > c > m_1 \ge m_2$ gives $(k_2 - q_1 - 1) g_1 + (D - r_1) g_0 + (m_1 - m_2) g_4 + (q_1 + 1 - m_2)\delta = 0$, impossible.
\item $k_1 > k_2 D, m_2 \ge m_1$: if $m_1 D \le a$, then $h' = (a - m_1 D) g_0 + (b + m_1) g_1 + (m_2 - m_1) g_5$ either mixes $g_1, g_5$ ($m_2 > m_1$) or contradicts uniqueness ($m_2 = m_1$); else $m_1 > k_2$ gives $(k_1 - k_2 D) g_0 + (m_2 - m_1) g_5 + (m_1 - k_2)\delta = 0$, impossible.
\item $k_1 = k_2 D$: $m_2 > m_1$ gives $k_2 > m_1 \implies a > m_1 D$, mixing $g_1, g_5$ in $h'$; $m_2 < m_1$ gives $(m_1 - k_2) g_4 = (m_2 - k_2) g_5$ with $1 \le m_2 - k_2 < d'$, contradicting uniqueness of $(c', d')$.
\end{itemize}
Hence $k_1 = k_2 D$, $m_1 = m_2 = k_2$, and $h' - h = k_2 \delta$.

\emph{Step 2 (Opposite-orientation bound of $3$).} For $a_i < a_j, b_i > b_j, c_i > c_j, d_i < d_j$, set $A := a_j - a_i$, $B := b_i - b_j$, $C := c_i - c_j$, $E := d_j - d_i \ge 1$. Equating $h_j - h_i$ gives $(A - B D) g_0 + (C - E) g_4 = (B + E)\delta > 0$, yielding three cases: Case~1 ($A > B D, C > E$, forcing $B > d_i, E > b_j$); Case~2 ($A > B D, C \le E$, forcing $B > d_i$ and, for any later $h_k$ with $a_k > a_j$, $(A + E D) g_0 = (B + E) g_1 + (E - C) g_4 \implies E D > a_k - a_j = A_{jk}$); Case~3 ($A \le B D, C > E$, forcing $E > b_j$ and, for any earlier $h_\ell$ with $c_\ell > c_i$, $B > C_{\ell i}$). On any opposite-orientation triple $(h_1, h_2, h_3)$, every pair of cases other than $(2, 3)$ yields an immediate cycle ($E_{12} > b_2 > B_{23} > d_2 > E_{12}$, $E_{12} D > A_{23} > B_{23} D > d_2 D > E_{12} D$, or $B_{23} > C_{12} > E_{12} > b_2 > B_{23}$). As in Lemma~\ref{lem:opp3}, every maximal contiguous walk is a convex interval in the same-orientation poset (by Step~1), so Dilworth's theorem partitions all elements into at most $3$ same-orientation chains of whole maximal contiguous walks, each lying on a single step-$\delta$ line.

\emph{Step 3 (No internal mixed gaps and $\le 2$ top-\textup{A}-stopped walks per chain).} Between two same-orientation elements $h_1$ and $h_2 = h_1 + m\delta$ ($m \ge 2$) in one chain, suppose $h = h_1 + r\delta = h_2 - s\delta$ ($r, s \ge 1, r + s = m$) has a mixed $\{g_0, g_1, g_4, g_5\}$-representation $x_0 g_0 + x_1 g_1 + x_4 g_4 + x_5 g_5$ with $x_0 + x_1 \ge 1, x_4 + x_5 \ge 1$. Write $x_0 = q_0 D + r_0$ ($0 \le r_0 < D$). Shifting up to $h_2$ forces $q_0 + x_4 \le s - 1$; shifting down to $h_1$ forces $x_1 + x_5 \le r - 1$. Setting $t := r - x_1 - x_5 \ge 1$, $A := (q_0 + x_1) D + r_0$, and $C := x_4 + x_5 \ge 1$ gives $A g_0 + C g_4 = (a_1 - t D) g_0 + (b_1 + t) g_1$. Since $a_1 \ge 1 + m D$ and $s - q_0 \ge x_4 + 1$, we have $(a_1 - t D) - A \ge (x_4 + x_5) D + 2 > 0$ and $C \le m - 2 < c_1$; substituting $C g_4$ into $h_1 = c_1 g_4 + d_1 g_5$ mixes $\{0, 1\}$ with $g_5$, contradiction.

Thus every non-topmost walk in the chain has a top-\textup{A} stop at $g_2$ (since $(h^{(i)} + \delta) - g_3 = h^{(i)} - g_2 \notin H$). Suppose three top-\textup{A}-stopped walks in the chain have top endpoints $h^{(1)} < h^{(2)} < h^{(3)}$ with $h^{(2)} - h^{(1)} = D_{12}\delta$, $h^{(3)} - h^{(2)} = D_{23}\delta$ ($D_{12}, D_{23} \ge 2$). Each $W_i := F - h^{(i)} + g_2 \in H$ excludes $g_2, g_3, g_1, g_5$, so $W_i = \alpha_i g_0 + \gamma_i g_4 = (\tilde{\alpha}_i D + r_i) g_0 + \gamma_i g_4$ ($0 \le r_i < D$). Since $W_2 + (D_{12} - 1)\delta = W_1 - \delta \notin H$, we have $\tilde{\alpha}_2 + \gamma_2 \le D_{12} - 2$. From $W_2 - W_3 = D_{23}\delta$, we get $(\alpha_2 - \alpha_3) g_0 + (\gamma_2 - \gamma_3) g_4 = D_{23}\delta$. Same weak sign gives $h^{(3)} = h^{(2)} + (\alpha_2 - \alpha_3) g_0 + (\gamma_2 - \gamma_3) g_4$, mixing $\{0, 1\}$ and $\{4, 5\}$. Opposite signs split into two subcases:
\begin{itemize}
\item $\alpha_2 > \alpha_3, \gamma_3 > \gamma_2$: $p_{23} g_0 = q_{23} g_4 + D_{23}\delta$ with $p_{23} \le \alpha_2 \le (D_{12} - 1) D - 1$. If $q_{23} \ge D_{23}$, $p_{23} g_0 = (q_{23} - D_{23}) g_4 + D_{23} g_5$ fits in $h^{(1)}$; if $q_{23} < D_{23}$, setting $s_{23} := D_{23} - q_{23} \ge 1$ gives $(p_{23} + s_{23} D) g_0 = s_{23} g_1 + q_{23} g_5$ with $p_{23} + s_{23} D < a^{(1)}$, mixing $g_1, g_5$ in $h^{(1)}$.
\item $\alpha_3 > \alpha_2, \gamma_2 > \gamma_3$: $q_{23} g_4 = p_{23} g_0 + D_{23}\delta$ with $q_{23} \le \gamma_2 \le D_{12} - 2$; writing $p_{23} = \tilde{p} D + r_p$ ($0 \le r_p < D$), either $\tilde{p} \ge D_{23}$ gives $q_{23} g_4 = (p_{23} - D_{23} D) g_0 + D_{23} g_1$ (fitting in $h^{(1)}$), or $\tilde{p} < D_{23}$ gives $(q_{23} + s_{23}) g_4 = r_p g_0 + \tilde{p} g_1 + s_{23} g_5$ ($s_{23} := D_{23} - \tilde{p} \ge 1$, $q_{23} + s_{23} \le D_{12} + D_{23} - 2 < c^{(1)}$), mixing $\{0, 1\}$ with $g_5$ in $h^{(1)}$.
\end{itemize}
Hence at most $2$ top-\textup{A}-stopped walks and at most $3$ total walks occur per chain, giving $\le 9 K_{\max}(H)$ per slot and $\le 27 K_{\max}(H)$ across all three slots.
\end{proof}

\subsection{The 85-Slot Partition Census}\label{subsec:lw_census}

As in Section~\ref{sec:nonmatched}, all singleton-containing Betti elements (including any element of $\{g_1 + g_2, g_1 + g_4, g_2 + g_5\}$ with a singleton component) contribute at most $12$ to $\rho(H)$, and the at most $3$ remaining singleton-free elements of $\{g_1 + g_2, g_1 + g_4, g_2 + g_5\}$ contribute at most $6$.

\begin{lemma}[4-of-6 Edge Collapse and Exact 85-Slot Census]\label{lem:lw_4of6}
Let $h \in \Betti(H) \setminus \{g_1 + g_2, g_1 + g_4, g_2 + g_5\}$ be singleton-free under~\eqref{eq:lw_step}. Then:
\begin{enumerate}
\item Any edge in $F_{\mathrm{bad}} := \{(1, 2), (1, 4), (2, 5), (3, 4)\}$ merges all four vertices of its corresponding four-sum identity~\eqref{eq:lw_foursum} into one connected component of $G_h$. (Of the six opposite-parity inter-pair edges in~\eqref{eq:lw_foursum}, only $(0, 3)$ and $(0, 5)$ can occur as isolated two-vertex components, and only when $D \ge 2$.)
\item Across the five singleton-free component-size multisets $(2, 2, 2)$, $(2, 2)$, $(2, 3)$, $(3, 3)$, and $(2, 4)$, there are exactly $6 + 24 + 37 + 7 + 11 = 85$ admissible partitions.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~If $h = g_1 + g_2 + y = D g_0 + g_3 + y$ with $y > 0$, any generator $g_k$ appearing in $y$ is adjacent in $G_h$ to both $\{1, 2\}$ and $\{0, 3\}$, merging $\{0, 1, 2, 3\}$; identically for $(1, 4)$, $(2, 5)$, and $(3, 4)$.

(2)~A triple $T$ is forbidden as a component precisely when deleting all edges of $F_{\mathrm{bad}}$ disconnects $T$, giving the three forbidden triples $B_{\mathrm{bad}} := \{\{1, 2, 4\}, \{1, 2, 5\}, \{1, 3, 4\}\}$. Counting by inclusion--exclusion:
\begin{itemize}
\item $(2, 2, 2)$: pairing $1$ with $0$ gives $\{0,1\}\mid\{2,3\}\mid\{4,5\}$ and $\{0,1\}\mid\{2,4\}\mid\{3,5\}$; pairing $1$ with $3$ (avoiding $\{2, 5\}$) gives $\{0,2\}\mid\{1,3\}\mid\{4,5\}$ and $\{0,5\}\mid\{1,3\}\mid\{2,4\}$; pairing $1$ with $5$ gives the two $\tau$-mirrors: $6$ partitions.
\item $(2, 2)$: $\binom{6}{4}\cdot 3 = 45$ total minus $4 \cdot 6 = 24$ containing an edge of $F_{\mathrm{bad}}$ plus $3$ containing two ($\{1,2\}\mid\{3,4\}$, $\{1,4\}\mid\{2,5\}$, $\{2,5\}\mid\{3,4\}$) $= 24$ partitions.
\item $(2, 3)$: $6 \cdot \binom{5}{2} = 60$ total minus $4 \cdot 4 = 16$ with a pair in $F_{\mathrm{bad}}$ minus $3 \cdot 3 = 9$ with a triple in $B_{\mathrm{bad}}$ plus $2$ with both ($\{1,2,5\}\mid\{3,4\}$, $\{1,3,4\}\mid\{2,5\}$) $= 37$ partitions.
\item $(3, 3)$: $\frac{1}{2}\binom{6}{3} = 10$ minus $3$ containing a triple in $B_{\mathrm{bad}}$ $= 7$ partitions.
\item $(2, 4)$: $\binom{6}{2} = 15$ minus $4$ with a pair in $F_{\mathrm{bad}}$ (every remaining quadruple stays connected after deleting non-contained edges of $F_{\mathrm{bad}}$) $= 11$ partitions.
\end{itemize}
Summing gives $6 + 24 + 37 + 7 + 11 = 85$.
\end{proof}

\begin{proposition}[Complete 85-Slot Bound]\label{prop:lw_census}
Under~\eqref{eq:lw_step}, $\rho(H) \le (37 D + 104) + 54 K_{\max}(H) + 2 M_3(H)$.
\end{proposition}

\begin{proof}
We partition the $85$ admissible slots of Lemma~\ref{lem:lw_4of6} into seven disjoint groups ($44 + 6 + 24 + 2 + 5 + 3 + 1 = 85$) and bound each group.

\emph{Group 1 ($44$ unified witness slots; $\Delta\rho \le D + 6$).} As in Proposition~\ref{prop:unified6}, route $\{0, 2, 4\} \mid \{1, 3, 5\}$ by pigeonhole to whichever of the three targets $(0, 3)$, $(0, 5)$, $(2, 5)$ has both matched same-parity edges present:
\begin{itemize}
\item \emph{Target $(0, 3)$ ($13$ slots plus routed $\{0,2,4\}\mid\{1,3,5\}$; $\Delta\rho \le 2$):} Set $\mathcal{P}_{03} := \{0,2\}\mid\{1,3\} \cup \{0,2\}\mid\{1,3\}\mid\{4,5\} \cup \{1,3\}\mid\{0,2,5\}$ (plus routed $\{0,2,4\}\mid\{1,3,5\}$), $\mathcal{U}_{03,4} := \{0,1,2\}\mid\{3,4,5\} \cup \{3,5\}\mid\{0,1,2\} \cup \{0,2\}\mid\{1,3,5\} \cup \{0,2\}\mid\{1,3,4,5\}$, and $\mathcal{U}_{03,5} := \{1,2,3\}\mid\{0,4,5\} \cup \{0,4\}\mid\{1,2,3\} \cup \{0,5\}\mid\{1,2,3\} \cup \{1,3\}\mid\{0,2,4\} \cup \{1,3\}\mid\{0,2,4,5\} \cup \{0,5\}\mid\{1,2,3,4\}$ (note in $\{0,5\}\mid\{1,2,3,4\}$, deleting $F_{\mathrm{bad}}$ leaves path $1{-}3{-}2{-}4$, forcing edge $(1, 3)$). For every $h$ in these slots, $W_{03}(h) := F - h + g_0 + g_3 \in H$ excludes $g_0, g_3$, excludes $g_1$ via $F - ((h - g_2) + (D - 1) g_0)$, and excludes $g_2$ (else adding $(D - 1) g_0$ gives $F - (h - g_1) \in H$), so $W_{03}(h) \in S_{45}$. Edge $(0, 2)$ forbids $W_{03} - \delta$ (forcing $W_{03} = \alpha g_4$); edge $(1, 3)$ forbids $W_{03} + (D - 1) g_0 + \delta$ (forcing $W_{03} = \beta g_5$); both force $W_{03} = 0$. Since $|V_h| \ge 5$ on $\mathcal{U}_{03,4} \cup \mathcal{U}_{03,5}$ and the component of $4$ (resp.\ $5$) has size $\le 4$ on $\mathcal{U}_{03,4}$ (resp.\ $\mathcal{U}_{03,5}$) and $\le 3$ on $\mathcal{P}_{03}$, the difference argument of Proposition~\ref{prop:unified6} gives $|\mathcal{P}_{03} \cup \mathcal{U}_{03,4}| \le 1$ and $|\mathcal{P}_{03} \cup \mathcal{U}_{03,5}| \le 1$, hence $\Delta\rho \le 2$.
\item \emph{Target $(0, 5)$ ($13$ $\tau$-mirror slots plus routed $\{0,2,4\}\mid\{1,3,5\}$; $\Delta\rho \le 2$):} Identical by $\tau$-symmetry.
\item \emph{Target $(2, 5)$ even ($13$ slots plus routed $\{0,2,4\}\mid\{1,3,5\}$; $\Delta\rho \le 2$):} The $13$ slots $\{2,4\}\mid\{3,5\}$, $\{0,1\}\mid\{2,4\}\mid\{3,5\}$, $\{0,3\}\mid\{1,5\}\mid\{2,4\}$, $\{0,5\}\mid\{1,3\}\mid\{2,4\}$, $\{0,1,3\}\mid\{2,4,5\}$, $\{0,1,5\}\mid\{2,3,4\}$, $\{2,4\}\mid\{1,3,5\}$, $\{1,3\}\mid\{2,4,5\}$, $\{1,5\}\mid\{2,3,4\}$, $\{0,3\}\mid\{2,4,5\}$, $\{0,5\}\mid\{2,3,4\}$, $\{2,4\}\mid\{0,3,5\}$, and $\{2,4\}\mid\{0,1,3,5\}$ all have $2, 3, 4, 5 \in V_h$, either $2, 5$ or $3, 4$ separated, and edge $(2, 4)$ forced. Hence $W_{25}(h) := F - h + g_2 + g_5 = F - h + g_3 + g_4 \in S_{01}$ satisfies $W_{25} - \delta \notin H$, forcing $W_{25}(h) = a g_0$. Any two distinct elements give $h_2 = h_1 + k g_0$ ($k \ge 1$), connecting $0$ to at least $4$ other vertices (component size $\ge 5$ or $0 \notin V_{h_2}$), contradiction. Thus at most $1$ element exists ($\Delta\rho \le 2$).
\item \emph{Target $(2, 5)$ odd ($4$ slots; $\Delta\rho \le D$):} The $4$ slots $\{3,5\}\mid\{0,2,4\}$, $\{0,2\}\mid\{3,4,5\}$, $\{0,4\}\mid\{2,3,5\}$, $\{3,5\}\mid\{0,1,2,4\}$ have $2, 3, 4, 5 \in V_h$, either $2, 5$ or $3, 4$ separated, edge $(3, 5)$ forced, $|V_h| \ge 5$, and component of $1$ of size $\le 4$ (or $1 \notin V_h$). Hence $W_{25}(h) = a g_0 + b g_1$ satisfies $W_{25} + \delta \notin H \implies 0 \le a \le D - 1$. Within each fixed $a$-slice, two elements give $h_2 = h_1 + k g_1$, impossible; hence $\le D$ elements ($\Delta\rho \le D$).
\end{itemize}

\emph{Group 2 ($6$ isolated $\{0, 3\}$ or $\{0, 5\}$ $(2, 2)$ slots; $\Delta\rho \le 2D - 2$).} For any $h \ne g_1 + g_2$ with isolated component $\{0, 3\}$ (covering $\{4,5\}\mid\{0,3\}$, $\{2,4\}\mid\{0,3\}$, $\{1,5\}\mid\{0,3\}$), write $h = a g_0 + b g_3$ ($a, b \ge 1$). Having $a \ge D$ puts edge $(1, 2)$ into $G_h$ via $D g_0 + g_3 = g_1 + g_2$, contradicting Lemma~\ref{lem:lw_4of6}(1). Thus $1 \le a \le D - 1$. Two elements with the same $a$ differ by a positive multiple of $g_3$, connecting $3$ to the opposite component. Hence $\le D - 1$ elements in total, and symmetrically $\le D - 1$ for $\{0, 5\}$.

\emph{Group 3 ($24$ two-per-slice antichain slots; $\Delta\rho \le 22 D + 14$).} We use a uniform two-element lemma: suppose every $h$ in a family has a pure binary representation $h = c x + d y$ ($c, d \ge 1$) with pairs $(c, d)$ forming a strict antichain (guaranteed whenever a fixed vertex outside $\{x, y\}$ lies in another component), no representation of $h$ mixes a third generator $z$ with $\{x, y\}$, $h + y - C \in H$ for a fixed shift $C$, and $V(h) := F - h + C = R + \eta x + \gamma z$ with $R \in H$ fixed across a slice. Setting $m := \min\{k \ge 1 : k x \in \langle y, z \rangle\}$ and minimizing $c$ and $\eta$ gives $1 \le c \le m$ and $0 \le \eta \le m - 1$ (since $V(h) - y = F - (h + y - C) \notin H$). For two elements $h_1, h_2$ in the same $R$-slice with $c_1 > c_2, d_1 < d_2$, having $\eta_2 \ge c_1 - c_2$ yields $F = (h_1 + y - C) + R + (c_2 + \eta_2 - c_1) x + (d_2 - d_1 - 1) y + \gamma_2 z \in H$; hence $c_1 + \eta_1 - \eta_2 > c_2$. Then $\gamma_1 > \gamma_2$ yields $h_2 = (c_1 + \eta_1 - \eta_2) x + d_1 y + (\gamma_1 - \gamma_2) z$, contradicting isolation; thus $\gamma_1 \le \gamma_2$ and $((c_1 + \eta_1) - (c_2 + \eta_2)) x = (d_2 - d_1) y + (\gamma_2 - \gamma_1) z$ forces $(c_1 + \eta_1) - (c_2 + \eta_2) \ge m$. Since $c + \eta \in [1, 2m - 1]$, each $R$-slice holds at most $2$ elements.

Applying this lemma (taking $R = 0$ when $C = g_5$ or $g_3$, and $R = r_0 g_0$ with $0 \le r_0 \le D - 1$ when $C \in \{g_4, g_2, D g_0\}$) to the nine $\tau$-pairs of patterns in Table~\ref{tab:lw_group3} (each row plus its $\tau$-mirror, noting that the two-vertex slots $\{0, 1\} \mid \{2, 4\}$ in row~1 and $\{0, 1\} \mid \{3, 5\}$ in row~3 are $\tau$-invariant while their paired triples $\{0, 1\} \mid \{2, 3, 4\}$ and $\{0, 1\} \mid \{2, 3, 5\}$ each have a distinct $\tau$-mirror, so rows~1--4 contribute $3 + 4 + 3 + 4 = 14$ distinct slots and rows~5--9 contribute $5 \cdot 2 = 10$ distinct slots; in rows~1--4 Lemma~\ref{lem:lw_4of6}(1) forces the pure binary representation inside the alternative triple, and in row~3 we first discard the $\le D - 1$ elements with $a < D$ in $h = a g_0 + b g_1$ so that $h + \delta \in H$) covers $14 + 10 = 24$ distinct slots with combined contribution $(10 D + 6) + (12 D + 8) = 22 D + 14$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cllccc@{}}
\toprule
\textbf{\#} & \textbf{Slot / union (plus $\tau$-mirror)} & \textbf{$(x, y, z)$} & \textbf{$C$} & \textbf{Per side} & \textbf{With $\tau$} \\
\midrule
1 & $\{0,1\}\mid(\{2,4\} \cup \{2,3,4\})$ & $(g_2, g_4, g_0)$ & $g_5$ & $2$ & $4$ \\
2 & $\{2,3\}\mid(\{0,4\} \cup \{0,1,4\})$ & $(g_0, g_4, g_2)$ & $g_5$ & $2$ & $4$ \\
3 & $\{0,1\}\mid(\{3,5\} \cup \{2,3,5\})$ & $(g_3, g_5, g_1)$ & $g_4$ & $3D - 1$ & $6D - 2$ \\
4 & $\{2,3\}\mid(\{1,5\} \cup \{1,4,5\})$ & $(g_5, g_1, g_3)$ & $D g_0$ & $2D$ & $4D$ \\
5 & $\{2,4\}\mid\{0,1,3\}$ & $(g_2, g_4, g_0)$ & $g_5$ & $2$ & $4$ \\
6 & $\{1,5\}\mid\{0,2,3\}$ & $(g_1, g_5, g_3)$ & $g_4$ & $2D$ & $4D$ \\
7 & $\{0,2\}\mid\{1,5\}$ & $(g_1, g_5, g_3)$ & $g_4$ & $2D$ & $4D$ \\
8 & $\{0,2\}\mid\{3,5\}$ & $(g_3, g_5, g_1)$ & $g_4$ & $2D$ & $4D$ \\
9 & $\{2,4\}\mid\{1,3\}$ & $(g_2, g_4, g_0)$ & $g_5$ & $2$ & $4$ \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{The nine $\tau$-pairs of two-per-slice antichain patterns covering the $24$ slots of Group~3 in the lower-weighted census. Here $(x, y, z)$ and $C$ are the generators and shift in the two-element antichain lemma above; ``Per side'' bounds the row's contribution to $\rho(H)$, and ``With $\tau$'' adds its mirror under $\tau$ ($\{2, 3\} \leftrightarrow \{4, 5\}$); the final column sums to $\Delta\rho \le 22 D + 14$.}
\label{tab:lw_group3}
\end{table}

\emph{Group 4 ($2$ remaining $\{2, 3\} \mid \{0, 1, 5\}$ and $\{4, 5\} \mid \{0, 1, 3\}$ slots; $\Delta\rho \le 6D + 26$).} Fix $\{2, 3\} \mid \{0, 1, 5\}$ (mirror by $\tau$). Connectivity of $\{0, 1, 5\}$ forces $(e_{05}, e_{15}) \ne (0, 0)$:
\begin{itemize}
\item $(1, 0)$: $h = \alpha g_0 + \beta g_5$ with $1 \le \alpha \le D - 1$ (since $D g_0 + g_5 = g_1 + g_4$ and $4 \notin V_h$), giving $\le D - 1$.
\item $(0, 1)$: $h = c g_1 + d g_5$ with $C = g_4$, giving $\le 2D$ by the two-per-slice lemma.
\item $(1, 1)$: By Proposition~\ref{prop:lw_nowrap}(2), $h = c g_2 + d g_3$ is unwrapped and forms a strict antichain; discard $\le 3$ elements with $c \le 2$ or $d = 1$. For $c \ge 3, d \ge 2$, $X_{03}(h) := F - h + g_0 + g_3 = u_4 g_4 + u_5 g_5 \in S_{45}$ gives $H_*(h) := X_{03}(h) + g_5$ excluding $g_2, g_3$ (specifically, $H_*(h) - g_2 = F - ((h - g_1 - g_5) + (D - 1) g_0) \notin H$ since $e_{15} = 1$, and $H_*(h) - g_3 = F - (h - g_0 - g_5) \notin H$) and all four $\{0, 1\}$--$\{4, 5\}$ cross-edges, with $H_*(h) - g_0 = F - (h - g_3 - g_5) \in H$. Discard $\le 1$ element with $H_*(h) - g_1 \notin H$ (pure power of $g_0$) and $\le 1$ with $u_4 = 0$ (pure power of $g_5$). Every remaining $h$ has $H_*(h) \in \mathcal{B}_{01;45}$ and $(H_*(h) - \delta) - g_3 = F - (h - g_0 - g_4) \in H$, injecting into bottom walk endpoints of $\mathcal{B}_{01;45}$ ($\le 9$ by Proposition~\ref{prop:lw_3line}).
\end{itemize}
Summing gives $(D - 1) + 2D + (3 + 2 + 9) = 3D + 13$ per slot, or $6D + 26$ for both.

\emph{Group 5 ($3$ pair-quadruple slots plus $2$ remaining $\{2, 3\} \mid \{0, 4, 5\}$ and $\{4, 5\} \mid \{0, 2, 3\}$ slots; $\Delta\rho \le 6D + 42 + 27 K_{\max}(H)$).} Notice first that in any fixed pair-quadruple (or merged) slot and any fixed shift $S$ and generator $g_k$, at most $1$ element satisfies $F - h + S = m g_k$ ($m \ge 1$), since $h_2 = h_1 + (m_1 - m_2) g_k$ mixes components.
\begin{itemize}
\item \emph{Slot $(\{0, 1\} \mid \{2, 3, 4, 5\}) \setminus \{g_2 + g_5\}$ ($\le 2D + 12 + 9 K_{\max}(H)$):} Write $h = a g_0 + b g_1$ (unwrapped) and discard $\le D + 1$ elements with $a \le D$ or $b = 1$ (noting $D + 1 \le 2D$ for all $D \ge 1$). For $a \ge D + 1$ and $b \ge 2$, $X_{03}(h) = u_4 g_4 + u_5 g_5 \in S_{45}$ and $X_{05}(h) = v_2 g_2 + v_3 g_3 \in S_{23}$ yield $H^*(h) := F - h + g_0 + g_2 + g_5 = (v_2 + 1) g_2 + v_3 g_3 = (u_4 + 1) g_4 + u_5 g_5$ and $H_*(h) := H^*(h) + \delta$, both free of $\{2, 3\}$--$\{4, 5\}$ cross-edges (since $h - g_0 + \delta = (a - D - 1) g_0 + (b + 1) g_1 \in H$ and $h - g_0 - 2\delta = (a + 2D - 1) g_0 + (b - 2) g_1 \in H$), with $H^*(h) - g_0 = F - (h - g_2 - g_5)$, $H^*(h) - g_1 = F - ((h - g_2 - g_4) + (D - 1) g_0)$, $H_*(h) - g_0 = F - (h - g_3 - g_5)$, and $H_*(h) - g_1 = F - ((h - g_2 - g_5) + (D - 1) g_0)$. Exhausting all eight triples $(e_{24}, e_{25}, e_{35}) \in \{0, 1\}^3$:
\begin{itemize}
\item $(0, 0, 0)$ is disconnected and $(0, 1, 0)$ forces $h = g_2 + g_5$;
\item $(1, 0, 0)$ and $(1, 0, 1)$ have $H^*(h) - g_1 \notin H$ and $H^*(h) - g_0 \in H$, forcing $H^*(h)$ to be a pure $g_0$-power ($\le 1$);
\item $(0, 0, 1)$ has $H_*(h) - g_0 \notin H$: if $H_*(h) - g_1 \in H$ then $H_*(h)$ is a pure $g_1$-power ($\le 1$, excluding $g_0$ via $h - g_2 - g_5 + D g_0 = h - g_3 - g_5 + g_1 \in H$ since $e_{35} = 1$, and excluding $g_2, \dots, g_5$ directly), while if $H_*(h) - g_1 \notin H$ then (outside pure powers) $H_*(h) \in \mathcal{B}_{23;45}$ is a bottom walk endpoint (since $H^*(h) - g_0 \in H$);
\item $(0, 1, 1)$ has $H^*(h) - g_0, H_*(h) - g_0, H_*(h) - g_1 \notin H$: if $H^*(h) - g_1 \in H$ then (outside pure powers) $H_*(h) \in \mathcal{B}_{23;45}$ is a bottom walk endpoint, while if $H^*(h) - g_1 \notin H$ then both $H^*(h), H_*(h) \in \mathcal{B}_{23;45}$ form an adjacent pair;
\item $(1, 1, 0)$ has $H^*(h) - g_0, H^*(h) - g_1, H_*(h) - g_1 \notin H$ and $H_*(h) - g_0 \in H$, so (outside pure powers) $H^*(h) \in \mathcal{B}_{23;45}$ is a top-\textup{A} walk endpoint;
\item $(1, 1, 1)$ has $H^*(h) - g_0, H^*(h) - g_1, H_*(h) - g_0, H_*(h) - g_1 \notin H$, so (outside pure powers) both $H^*(h), H_*(h) \in \mathcal{B}_{23;45}$ form an adjacent pair.
\end{itemize}
Pure-power hits on $g_2, g_4$ via $H^*$ or $g_3, g_5$ via $H_*$ contribute $\le 4$. Across each of the at most $3$ same-orientation chains $\mathcal{C}$ of $\mathcal{B}_{23;45}$ (carrying $N_{\mathcal{C}} \le 3$ walks, at most $2$ top-\textup{A}-stopped, by Proposition~\ref{prop:lw_3line}), the $3$-way split of Theorem~\ref{thm:c6_sharp} (adjacent pairs, top-\textup{A} endpoints, and bottom endpoints) counts at most $N_{\mathcal{C}}(K_{\max} - 1) + \min(N_{\mathcal{C}}, 2) + N_{\mathcal{C}} \le 3 K_{\max} + 2$ elements, giving $\le 9 K_{\max}(H) + 6$ across all $3$ chains. Total: $2D + 12 + 9 K_{\max}(H)$.
\item \emph{Merged $\mathcal{M}_1 := ((\{2, 3\} \mid \{0, 1, 4, 5\}) \setminus \{g_1 + g_4\}) \sqcup (\{2, 3\} \mid \{0, 4, 5\})$ (and $\tau$-mirror $\mathcal{M}_2$; $\le 2D + 15 + 9 K_{\max}(H)$ each):} Write $h = c g_2 + d g_3$ (unwrapped) and discard $\le 3$ elements with $c \le 2$ or $d = 1$. Then $X_{25}(h) = F - h + g_2 + g_5 = v_0 g_0 + v_1 g_1 \in S_{01}$ forms a strict antichain on $\mathcal{M}_1$; discard $\le D - 1$ elements with $v_0 \le D - 2$. For $c \ge 3, d \ge 2, v_0 \ge D - 1$, $H^*(h) := X_{25}(h) + g_0 = F - h + g_0 + g_2 + g_5$ and $H_*(h) := H^*(h) + \delta$ have zero $\{0, 1\}$--$\{4, 5\}$ cross-edges. Exhausting $(e_{04}, e_{05}, e_{15})$: $(0, 1, 0)$ forces $h = \alpha g_0 + \beta g_5$ with $1 \le \alpha \le D - 1$ ($\le D - 1$); $(1, 0, *)$ with $1 \in V_h$ forces $H^*(h) = m g_2$ ($\le 1$), while $(1, 0, 0)$ on $\{2, 3\} \mid \{0, 4, 5\}$ ($1 \notin V_h$) gives $h = c' g_0 + d' g_4$ with $W_{05}(h) := F - h + g_0 + g_5 = \alpha g_2 + \gamma g_4 \in \langle g_2, g_4 \rangle$ ($\le 2$ by the two-per-slice lemma with $(x, y, z) = (g_4, g_0, g_2)$, $C = g_0 + g_5$, and $R = 0$); $(0, 0, 1)$ forces $H_*(h) = m g_3$ ($\le 1$); on $\{2, 3\} \mid \{0, 4, 5\}$ ($1 \notin V_h$) with $(e_{04}, e_{05}) = (1, 1)$, $H^*(h) - g_2 = F - (h - g_0 - g_5) \notin H$ and $H^*(h) - g_3 = F - (h - g_0 - g_4) \notin H$ exclude $\{g_2, g_3\}$ from $H^*(h)$, which together with $H^*(h) - g_4 \in H$ and zero $\{0, 1\}$--$\{4, 5\}$ cross-edges forces $H^*(h) \in \mathcal{B}_{01;45}$ outside pure powers on $g_0, g_4$ (routing $H_*(h) - g_2 \in H$ vs.\ $\notin H$ cleanly into the $3$-way split); pure-power hits on $g_0, g_4, g_1, g_5$ contribute $\le 4$; all remaining elements inject into $\mathcal{B}_{01;45}$ via the $3$-way split ($\le 9 K_{\max}(H) + 6$). Total: $3 + (D - 1) + (D - 1) + (1 + 2 + 1 + 4) + (9 K_{\max}(H) + 6) = 2D + 15 + 9 K_{\max}(H)$.
\end{itemize}
Summing Group~5 gives $6D + 42 + 27 K_{\max}(H)$.

\emph{Groups 6 and 7 ($3$ two-pair slots and $1$ three-pair slot).} By Proposition~\ref{prop:lw_3line}, the $3$ two-pair slots contribute $\le 27 K_{\max}(H)$, and the $1$ three-pair slot contributes $2 M_3(H)$.

Adding singletons ($\le 12$), special four-sums ($\le 6$), and Groups~1--7 yields
\[
\rho(H) \;\le\; 12 + 6 + (D + 6) + (2D - 2) + (22D + 14) + (6D + 26) + (6D + 42 + 27 K_{\max}) + 27 K_{\max} + 2 M_3
\]
\[
\;=\; (37 D + 104) + 54 K_{\max}(H) + 2 M_3(H). \qedhere
\]
\end{proof}

\subsection{Non-\textup{AA} Two-Pair Walk Bounds (\textup{C}-Stops, \textup{BA}, \textup{BB}, and \textup{AB})}\label{subsec:lw_walks}
Throughout Subsections~\ref{subsec:lw_walks}--\ref{subsec:lw_aa}, let $h_1, \dots, h_K$ ($K \ge 2$, $h_r = h_1 + (r - 1)\delta$) be a maximal contiguous two-pair walk under~\eqref{eq:lw_step} in either the \emph{ordinary slot} $\{2, 3\} \mid \{4, 5\}$ (where $h_r = a_r g_2 + b_r g_3 = c_r g_4 + d_r g_5$ and $X_r = F - h_r + g_2 + g_5 = \gamma_r g_0 + \eta_r g_1$) or the \emph{weighted slot} $\{0, 1\} \mid \{4, 5\}$ (where $h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5$ and $X_r = F - h_r + g_0 + g_5 = \gamma_r g_2 + \eta_r g_3$; the second weighted slot $\{0, 1\} \mid \{2, 3\}$ is the $\tau$-mirror). By Proposition~\ref{prop:lw_nowrap}(2)--(3), every $h_r$ and $X_r$ is unwrapped and jump-free: on $\{2, 3\} \mid \{4, 5\}$, $(\gamma_r, \eta_r)$ shifts by $(+D, -1)$ per step; on $\{0, 1\} \mid \{4, 5\}$, $(a_r, b_r)$ shifts by $(-D, +1)$ and $(\gamma_r, \eta_r)$ shifts by $(+1, -1)$ per step. Set $h_0 := h_1 - \delta$ and $h_{K+1} := h_K + \delta$. Extending the equal-step terminology of Section~1 to~\eqref{eq:lw_step}, we classify each endpoint neighbor ($h_0$ at the lower end, $h_{K+1}$ at the upper end) into three mutually exclusive stop types: \emph{Type~\textup{A} (exterior stop)} if the absent pair enters the neighbor---that is, at $h_{K+1}$, $h_{K+1} - g_0 \in H$ (on $\{2, 3\} \mid \{4, 5\}$) or $h_{K+1} - g_2 \in H$ (on $\{0, 1\} \mid \{4, 5\}$), and at $h_0$, $h_0 - g_1 \in H$ or the \emph{weak lower \textup{A}-stop} $h_0 - g_0 \in H, h_0 - g_1 \notin H$ (on $\{2, 3\} \mid \{4, 5\}$), or $h_0 - g_3 \in H$ (on $\{0, 1\} \mid \{4, 5\}$); \emph{Type~\textup{C} (inter-pair edge stop)} if not Type~\textup{A} and an inter-pair edge joins the two occupied pairs at the neighbor; and \emph{Type~\textup{B} (pure-power boundary stop)} otherwise, meaning the neighbor has neither absent-pair vertices nor inter-pair edges, so by maximality at least one occupied pair drops to a boundary pure power ($b_1 = 1$ or $d_1 = 1$ at $h_0$; $a_K = 1$ or $c_K = 1$ on $\{2, 3\} \mid \{4, 5\}$, and $a_K \le D$ or $c_K = 1$ on $\{0, 1\} \mid \{4, 5\}$, at $h_{K+1}$).

\begin{proposition}[Two-Sided Axis Lock, Weak Lower Stops, and \textup{C}-Stops ($K \le 1$)]\label{prop:lw_c_axis}
Assume~\eqref{eq:lw_step} and $K \ge 2$.
\begin{enumerate}
\item \textup{(Two-sided axis lock)} At an upper \textup{A}-stop ($h_{K+1} - g_0 = q' g_0 + p' g_2 + s' g_4 \in \SDN$ on $\{2, 3\} \mid \{4, 5\}$, or $h_{K+1} - g_2 = p' g_0 + q' g_2 + s' g_4 \in \SDN$ on $\{0, 1\} \mid \{4, 5\}$), we have $p' \le a_K$ and $s' \le c_K$. At a lower \textup{A}-stop ($h_0 = r'' g_0 + q_{\mathrm{tot}} g_1 + p g_3 + s g_5$ with $0 \le r'' < D$ on $\{2, 3\} \mid \{4, 5\}$, or $h_0 - g_3 = r'' g_0 + p g_1 + q g_3 + s g_5$ with $0 \le r'' < D$ on $\{0, 1\} \mid \{4, 5\}$), we have $p \le b_1$ and $s \le d_1$.
\item \textup{(Weak lower \textup{A}-stop on $\{2, 3\} \mid \{4, 5\}$)} If $h_0 - g_1 \notin H$ and $h_0 - g_0 \in H$ on $\{2, 3\} \mid \{4, 5\}$, then $K \le 2$ (for every upper stop type).
\item \textup{(\textup{C}-stops)} Across all three two-pair slots, every walk with a \textup{C}-stop at either end (\textup{CC}, \textup{CA}, \textup{AC}, \textup{CB}, \textup{BC}) satisfies $K \le 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~On $\{2, 3\} \mid \{4, 5\}$, if $p' \ge t_2 := a_K + 1$, then $h_K - t_2 g_2 \notin H$, $h_K - (t_2 - 1) g_2 = b_K g_3 \in H$, and $h_{K-1} - t_2 g_2 = (b_K - 1) g_3 \in H$; by Proposition~\ref{prop:lw_box}(1) some corner $Q = (v_1, p' - t_2, w_1) \in \ZDN(F + \delta)$ ($v_1 \ge q' + 1, w_1 \ge s'$) gives $F - (h_K - t_2 g_2) = (v_1 - q' - 1) g_0 + (w_1 - s') g_4$. Since $F - (h_{K-1} - t_2 g_2) \notin H$, adding $\delta$ forces $w_1 = s'$ and $0 \le r_0 := v_1 - q' - 1 < D$. Subtracting $Q$ from $P'_2 = (q', \alpha'_2 + p', \gamma'_4 + s') \in \ZDN(F + \delta)$ (where $W_K = F - h_K + g_0 = \alpha'_2 g_2 + \gamma'_4 g_4$) yields $(r_0 + 1) g_0 = (\alpha'_2 + t_2) g_2 + \gamma'_4 g_4$; adding $(D - r_0 - 1) g_0 + \delta$ and converting one $g_2 + \delta = g_3$ gives $g_1 = (D - r_0 - 1) g_0 + (\alpha'_2 + a_K) g_2 + g_3 + \gamma'_4 g_4$, contradicting minimal $g_1$. Symmetrically $s' \le c_K$. On $\{0, 1\} \mid \{4, 5\}$, the exact same test at $t_0 := a_K + 1$ gives $F - h_K + (a_K + 1) g_0 = 0 \implies g_5 = X_K + a_K g_0$ (contradicting minimal $g_5$), and at $t_4 := c_K + 1$ gives $F - h_K + (c_K + 1) g_4 = r_0 g_0$ ($0 \le r_0 < D$) $\implies g_1 = (D - r_0 - 1) g_0 + X_K + c_K g_4$ (contradicting minimal $g_1$).

On the UP side for $\{2, 3\} \mid \{4, 5\}$, if $p \ge t_3 := b_1 + 1$, then $Z := F - (h_1 - t_3 g_3) \in H$ excludes $g_1, g_2, g_3, g_4, g_5$ and $D g_0$, forcing $Z = r^* g_0$ ($0 \le r^* < D$) and $r^* g_0 + g_4 = X_1 + b_1 g_3$. Note $\eta_1 = 0 \implies \gamma_1 \ge D$ (since $X_2 = X_1 - \delta \in S_{01}$ with $\delta \notin H$), giving $g_4 = (\gamma_1 - r^*) g_0 + b_1 g_3$ (minimal $g_4$); if $\eta_1 \ge 1$, converting $g_1 = D g_0 + \delta$ and substituting $g_4$ into $h_1 = c_1 g_4 + d_1 g_5$ ($c_1 \ge 2$) gives $h_1 - g_0 \in H$, contradiction. Symmetrically $s \le d_1$. On $\{0, 1\} \mid \{4, 5\}$, the identical six exclusions at $p \ge b_1 + 1$ give $g_4 = (D - 1 - r^*) g_0 + X_1 + b_1 g_1$ (minimal $g_4$), and at $s \ge d_1 + 1$ give $(r' + 1) g_0 = X_1 + d_1 g_5$, substituting into $h_1 = a_1 g_0 + b_1 g_1$ ($a_1 \ge D + 1 > r' + 1$) to mix $g_1, g_5$.

(2)~Here $h_0 = r'' g_0 + p g_3 + s g_5$ ($1 \le r'' \le D - 1$) with $B := b_1 - p \ge 0$, $E := d_1 - s \ge 0$ by~(1). Substituting $h_1 = 2 h_1 - (h_0 + \delta)$ into $F = h_1 + (K - 1)\delta + X_K - g_2 - g_5$ and converting one $g_4 + \delta = g_5$ gives
\[
F \;=\; (\gamma_K - r'') g_0 + \eta_K g_1 + (a_1 - 1) g_2 + B g_3 + (c_1 - 1) g_4 + E g_5 + (K - 3)\delta.
\]
If $\eta_K \ge 1$, converting $g_1 = D g_0 + \delta$ and $(K - 2)$ copies of $g_2 + \delta = g_3$ yields $F \in H$ for all $K \ge 2$; if $\eta_K = 0$, then $\gamma_K \ge D > r''$ and converting $(K - 3)$ copies of $g_2 + \delta = g_3$ yields $F \in H$ for all $K \ge 3$. Thus $K \le 2$.

(3)~On $\{2, 3\} \mid \{4, 5\}$ with $h_{K+1} - g_0 \notin H$: a mixed lower representation $h_{K+1} = x g_2 + z g_4$ obeys $x \le a_K, z \le c_K$ by the single-slice $\ZDN$ argument of~(1) (giving $r_0 g_0 + g_5 = X_K + a_K g_2$, contradicting minimal $g_5$), whence $2 h_K - h_{K+1} = h_{K-1}$ mixes $(3, 5)$; a mixed upper representation $h_{K+1} = x g_3 + y g_5$ obeys $x \le b_K, y \le d_K$ by binary uniqueness at $h_K$, so $2 h_K - h_{K+1} = h_{K-1}$ mixes $(2, 4)$. At $h_0$ with $h_0 - g_0, h_0 - g_1 \notin H$: the mirror test gives $x \le b_1, z \le d_1$ on $h_0 = x g_3 + z g_5$ and $x \le a_1, y \le c_1$ on $h_0 = x g_2 + y g_4$, mixing $h_2 = 2 h_1 - h_0$.

On $\{0, 1\} \mid \{4, 5\}$ (and $\tau$-mirror $\{0, 1\} \mid \{2, 3\}$): at $h_{K+1}$ with $h_{K+1} - g_2 \notin H$, $h_{K+1} = x g_0 + z g_4$ obeys $x \le a_K, z \le c_K$ by the same single-slice $\ZDN$ test as~(1) (mixing $h_{K-1}$), and $h_{K+1} = x g_1 + y g_5$ obeys $x \le b_K, y \le d_K$ directly from $h_K$ (mixing $h_{K-1}$). At $h_0$ with $h_0 - g_3 \notin H$, any mixed representation using $g_5$ and $\{g_0, g_1\}$ excludes $g_4$ and $D g_0$, so $h_0 = r g_0 + x g_1 + y g_5$ ($0 \le r < D, y \ge 1, r + x \ge 1$); the six-exclusion test of~(1) forces $x \le b_1, y \le d_1$, whence $2 h_1 - h_0 = h_2$ mixes $(0, 4)$ (since $a_1 - r \ge 2$). Finally, $h_0 = x g_0 + y g_4$ obeys $y \le c_1$ and $x \le a_1 + D - 1$ from $h_1$: if $x \le a_1$, then $2 h_1 - h_0 = h_2$ mixes $(1, 5)$; if $x = a_1 + \mu$ ($1 \le \mu < D$), then $(D - \mu) g_0 + (b_1 - 1) g_1 = y g_4$ substitutes into $h_1 = c_1 g_4 + d_1 g_5$ to mix $(0, 5)$. Thus $K \le 1$ across all five \textup{C}-stop types.
\end{proof}

\begin{proposition}[Sharp \textup{BA} Walk Bound ($K_{\mathrm{BA}} \le 3$)]\label{prop:lw_ba}
Under~\eqref{eq:lw_step}, every \textup{BA} two-pair walk across all three slots satisfies $K \le 3$.
\end{proposition}

\begin{proof}
Suppose $K \ge 4$. By Proposition~\ref{prop:lw_c_axis}(3), the lower \textup{B}-stop $h_0$ has zero cross-edges.

\emph{Case 1: Ordinary slot $\{2, 3\} \mid \{4, 5\}$.} Write $h_{K+1} - g_0 = q' g_0 + p' g_2 + s' g_4 \in \SDN$ minimizing $q' < m'_0 := \min\{m \ge 1 : m g_0 \in \langle g_2, g_4 \rangle\}$; by Proposition~\ref{prop:lw_c_axis}(1), $A := a_K - p' \ge 0$ and $C := c_K - s' \ge 0$. Exchanging $\{2, 3\} \leftrightarrow \{4, 5\}$, assume $b_1 = 1$, so $h_0 = (a_1 + 1) g_2$ excludes $g_3$ by unwrappedness. Then $Y_{\mathrm{bot}} := F - h_0 + g_3 = v'_0 g_0 + u'_0 g_2 + w'_0 g_4 \in \SDN$ (with $u'_0 = 0$ if $d_1 \ge 2$), giving $P_{\mathrm{bot}} := (v'_0, a_1 + u'_0, w'_0) \in \ZDN(F + \delta)$ and $Y_{\mathrm{bot}} + g_4 = X_1 + \delta = \gamma_1 g_0 + \eta_1 g_1 + \delta$.
\begin{itemize}
\item \emph{Prove $v'_0 \le \gamma_1 + D - 1$ (and $v'_0 \le \gamma_1$ if $\eta_1 = 0$):} If $\eta_1 = 0$ and $v'_0 > \gamma_1$, then $\delta = (v'_0 - \gamma_1) g_0 + u'_0 g_2 + (w'_0 + 1) g_4 \in H$, impossible. If $\eta_1 \ge 1$ and $v'_0 \ge \gamma_1 + D$, set $t_0 := v'_0 - \gamma_1 \ge D$; then $W_{\mathrm{DN}}(t_0 - D, u'_0, w'_0 + 1) = \eta_1 g_1 - D g_0 \notin H$ (unwrappedness of $X_1$), so single-slice $\ZDN(F + \delta)$ yields $Q' = (v'', u'', w'') \in \ZDN(F + \delta)$ with $v'' \ge t_0 - D, u'' \ge u'_0, w'' \ge w'_0 + 1 > w'_0$. Comparing $Q'$ with $P_{\mathrm{bot}}$: $u'' \ge a_1 + u'_0$ gives $(v'_0 - v'') g_0 = (u'' - a_1 - u'_0) g_2 + (w'' - w'_0) g_4$ ($1 \le v'_0 - v'' \le \gamma_1 + D$) into $X_1$, contradicting $X_1 \in S_{01}$; $u'' < a_1 + u'_0, v'' \ge v'_0$ gives $(a_1 + u'_0 - u'') g_2$ into $h_1$, mixing $(3, 4)$; $u'' < a_1 + u'_0, v'' < v'_0$ gives $A_0 g_2 + B_0 g_0 = C_0 g_4$ ($A_0 \le a_1, B_0 \le \gamma_1 + D, C_0 \ge 1$) into $F + g_4 = a_1 g_2 + \gamma_1 g_0 + \eta_1 g_1$, yielding $F \in H$ or contradicting minimal $g_4$.
\item \emph{Prove $q' \le v'_0$:} Compare $P'_{\mathrm{hi}} = (q', p' + \alpha'_2, s' + \gamma'_4) \in \ZDN(F + \delta)$ with $P_{\mathrm{bot}}$ (directly when $d_1 \ge 2$ where $u' \le a_1$ on $\ZDN$; or normalizing both modulo $(a_1 + 1) g_2 = (c_1 + 1) g_4$ to $u' \le a_1$ when $d_1 = 1$). Having $q' > v'_0$ yields either $m'_0 \le q' - v'_0 \le q'$ (contradicting minimal $q'$) or $h_1 - g_0 \in H$.
\item \emph{Eliminate $K \ge 4$:} Substituting $2 h_K - h_{K+1} = h_{K-1}$ into $F = h_K - (K - 1)\delta + X_1 - g_2 - g_5$ gives
\[
F \;=\; (\gamma_1 - q' - 1) g_0 + \eta_1 g_1 + A g_2 + (b_K - 1) g_3 + C g_4 + (d_K - 1) g_5 - (K - 3)\delta.
\]
If $\eta_1 \ge 1$, converting $g_1 = D g_0 + \delta$ and $(K - 4)$ copies of $g_3 - \delta = g_2$ yields $F \in H$; if $\eta_1 = 0$, then $q' \le \gamma_1$, and $q' = \gamma_1$ gives $h_K - g_0 = (X_1 - \delta) + p' g_2 + s' g_4 \in H$ (impossible), so $q' \le \gamma_1 - 1$ and converting $(K - 3)$ copies of $g_3 - \delta = g_2$ yields $F \in H$.
\end{itemize}

\emph{Case 2: Weighted slot $\{0, 1\} \mid \{4, 5\}$ (and $\tau$-mirror $\{0, 1\} \mid \{2, 3\}$).} Write $h_{K+1} - g_2 = p' g_0 + q' g_2 + s' g_4 \in \SDN$ minimizing $q' < m'_2$, with $A := a_K - p' \ge 0$ and $C := c_K - s' \ge 0$ by Proposition~\ref{prop:lw_c_axis}(1). Adding the two representations of $h_K$, subtracting $h_{K+1}$, and substituting into $F = h_K - (K - 1)\delta + X_1 - g_0 - g_5$ gives the identity
\begin{equation}\label{eq:lw_ba_master}
F \;=\; (A + D - 1) g_0 + (b_K - 1) g_1 + (\gamma_1 - q' - 1) g_2 + \eta_1 g_3 + C g_4 + (d_K - 1) g_5 - (K - 3)\delta.
\end{equation}
If $q' \le \gamma_1$, then~\eqref{eq:lw_ba_master} yields $F \in H$ immediately (for $\eta_1 \ge 1$, convert one $g_3 = g_2 + \delta$ and $K - 4$ copies of $g_5 - \delta = g_4$; for $\eta_1 = 0$, $W_{\mathrm{DN}}(0, \gamma_1, 0) = X_2 \in H$ forces $q' \le \gamma_1 - 1$, and $K - 3$ copies of $g_5 - \delta = g_4$ suffice). Thus $q' \ge \gamma_1 + 1$.
\begin{itemize}
\item \emph{Subcase 2a ($d_1 = 1$).} Here $h_0 = (c_1 + 1) g_4$, so $Y_{\mathrm{bot}} := F - h_0 + g_5 = u'_0 g_0 + v'_0 g_2 + w'_0 g_4 \in \SDN$ (with $w'_0 = 0$ if $b_1 \ge 2$), giving $P_{\mathrm{bot}} = (u'_0, v'_0, c_1 + w'_0) \in \ZDN(F + \delta)$ and $Y_{\mathrm{bot}} + g_0 = X_1 + \delta$. If $v'_0 \ge \gamma_1 + 1$, then $W_{\mathrm{DN}}(u'_0 + 1, v'_0 - \gamma_1 - 1, w'_0) = \eta_1 g_3 - g_2 \notin H$ yields $Q' = (u'', v'', w'') \in \ZDN(F + \delta)$ ($u'' > u'_0, w'' \ge w'_0$); comparing $Q'$ with $P_{\mathrm{bot}}$ contradicts either $X_1 \in S_{23}$, isolation of $h_1$, minimal $g_0$, or $F \notin H$ (using $a_1 \ge D + 1$ when $u'' - u'_0 \le D$). Hence $v'_0 \le \gamma_1$. Comparing $P'_{\mathrm{hi}} = (p' + \alpha'_0, q', s' + \gamma'_4)$ with $P_{\mathrm{bot}}$ (normalizing modulo $(c_1 + 1) g_4 = (a_1 + D) g_0$ if $b_1 = 1$) forces $q' \le v'_0 \le \gamma_1$, contradiction.
\item \emph{Subcase 2b ($b_1 = 1, d_1 \ge 2$).} Here $h_0 = (a_1 + D) g_0$ and $h_{-1} = h_0 - \delta \in H$. Choose $Y_{\mathrm{bot}} := F - h_0 + g_1 = u'_0 g_0 + v'_0 g_2 + w'_0 g_4 \in \SDN$ ($0 \le u'_0 \le D - 1$) maximizing $v'_0$, giving $P_{\mathrm{bot}} = (a_1 + u'_0, v'_0, w'_0) \in \ZDN(F + \delta)$ while $u' \le a_1 + D - 1$ on all of $\ZDN(F + \delta)$. Comparing $P'_{\mathrm{hi}}$ with $P_{\mathrm{bot}}$ yields $q' \le v'_0$ (if $q' > v'_0$: $p' + \alpha'_0 \le a_1 + u'_0$ contradicts minimal $q'$ or mixes $h_1$, while $p' + \alpha'_0 > a_1 + u'_0, s' + \gamma'_4 < w'_0$ contradicts maximality of $v'_0$). Set $t_0 := v'_0 - \gamma_1 \ge q' - \gamma_1 \ge 1$ and $r_0 := D - 1 - u'_0 \in [0, D - 1]$. From $Y_{\mathrm{bot}} + g_4 = X_1 + (D - 1) g_0 + \delta$, we obtain the starting relation $(E_0)$ and maintain for $m = 0, 1, \dots$ triples $(r_m, \eta_m, t_m)$ with $0 \le r_m \le r_0$, $0 \le \eta_m \le \eta_1$, $0 \le t_m \le t_0$ satisfying
\[
(E_m):\; t_m g_2 + (w'_0 + 1) g_4 = r_m g_0 + \eta_m g_3 + \delta, \qquad (A_m):\; (r_0 - r_m) g_0 + (\eta_1 - \eta_m) g_3 = (t_0 - t_m) g_2.
\]
Notice $X_1 + r_0 g_0 = F - h_1 + (r_0 + 1) g_0 + g_5$ excludes $(r_0 + 1) g_0, g_1, g_4, g_5$ (since $a_1 \ge 2 D + 1 > r_0 + D$). At step $m$:
\begin{enumerate}
\item If $\eta_m = 0$, adding $(D - r_m) g_0$ to $(E_m)$ decomposes minimal $g_1$.
\item If $t_m = 0$ and $\eta_m \ge 1$ (note this is impossible after any continuation since $\eta_m \le \eta_1 - 2$ would put $(w'_0 + 1) g_4 + g_2 = r_m g_0 + (\eta_m + 1) g_3$ inside $X_1 + r_0 g_0$, contradicting $g_4$-exclusion), adding $(A_m)$ to~\eqref{eq:lw_ba_master} (converting one $g_3 = g_2 + \delta$ when $q' = v'_0$, valid since $\eta_m \ge 1$) gives $F \in H$.
\item If $t_m, \eta_m \ge 1$ and $Z^{(m)} := W_{\mathrm{DN}}(0, t_m - 1, w'_0 + 1) = r_m g_0 + (\eta_m - 1) g_3 + \delta \in H$: since $Z^{(m)} + (r_0 - r_m) g_0 + (\eta_1 - \eta_m) g_3 + (\gamma_1 + 1) g_2 = X_1 + r_0 g_0$, we have $Z^{(m)} = r' g_0 + x g_2 + y g_3$ ($0 \le r' \le r_m$). Now $r' = r_m$ contradicts unwrappedness of $X_1$; $r' < r_m, y \ge \eta_m - 1$ decomposes minimal $g_1$; so $r' < r_m, y \le \eta_m - 2$ and $(r_m - r') g_0 + (\eta_m - 1 - y) g_3 + \delta = x g_2$ ($x \ge 1$). If $x \ge t_m$ (\emph{exit~3}), setting $X_{\mathrm{tot}} := t_0 - t_m + x \ge t_0$ gives $(r_0 - r') g_0 + (\eta_1 - y - 1) g_3 + \delta = X_{\mathrm{tot}} g_2$, and adding this to~\eqref{eq:lw_ba_master} (converting one $g_3 = g_2 + \delta$ and $K - 3$ copies of $g_5 - \delta = g_4$) yields $F \in H$. If $x \le t_m - 1$, setting $(r_{m+1}, \eta_{m+1}, t_{m+1}) := (r', y, t_m - x - 1)$ restores $(E_{m+1})$ with $r_{m+1} < r_m$ and $\eta_{m+1} \le \eta_m - 2$.
\item If $t_m, \eta_m \ge 1$ and $Z^{(m)} \notin H$: single-slice $\ZDN(F + \delta)$ yields $Q' = (u'', v'', w'') \in \ZDN(F + \delta)$ ($v'' \ge t_m - 1, w'' > w'_0, u'' \le a_1 + D - 1$). Comparing $Q'$ with $P_{\mathrm{bot}}$ using $X_1 + r_0 g_0 = r_m g_0 + (\gamma_1 + t_0 - t_m) g_2 + \eta_m g_3$ and $F + g_4 = (a_1 + u'_0 + r_m) g_0 + (\gamma_1 + t_0 - t_m) g_2 + \eta_m g_3$ kills all three cases ($u'' \ge a_1 + u'_0$ puts $g_4$ or $g_5$ in $X_1 + r_0 g_0$; $u'' < a_1 + u'_0, v'' \ge v'_0$ mixes $h_1$; $u'' < a_1 + u'_0, v'' < v'_0$ gives $F \in H$ or decomposes minimal $g_4$).
\end{enumerate}
Since $r_m \ge 0$ strictly decreases at every continuation, the descent terminates in at most $D$ steps, excluding $K \ge 4$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Sharp \textup{BB} Walk Bound ($K_{\mathrm{BB}} \le 2$)]\label{prop:lw_bb}
Under~\eqref{eq:lw_step}, every \textup{BB} two-pair walk across all three slots satisfies $K \le 2$.
\end{proposition}

\begin{proof}
Suppose $K \ge 3$ (so $X_r$ is jump-free by Proposition~\ref{prop:lw_nowrap}(3), and both $h_0, h_{K+1}$ have zero cross-edges by Proposition~\ref{prop:lw_c_axis}(3)).

\emph{Case 1: Ordinary slot $\{2, 3\} \mid \{4, 5\}$.} Exchanging $\{2, 3\} \leftrightarrow \{4, 5\}$, assume $c_K = 1$, so $h_{K+1} = (d_K + 1) g_5$ excludes $g_4$. Choose $Y_{\mathrm{top}} := F - h_{K+1} + g_4 = r_{\mathrm{top}} g_0 + v_0 g_1 + u_0 g_3 + w_0 g_5$ ($0 \le r_{\mathrm{top}} < D$) maximizing $v_0$, giving $P_{\mathrm{top}} = (v_0, u_0, d_K + w_0) \in \ZUP(F - \delta - r_{\mathrm{top}} g_0)$ and $r_{\mathrm{top}} g_0 + v_0 g_1 + (u_0 + 1) g_3 + w_0 g_5 = \gamma_K g_0 + \eta_K g_1 - \delta$.
\begin{itemize}
\item \emph{Prove $v_0 \le \eta_K$:} If $v_0 \ge \eta_K + 1$, then $W_{\mathrm{UP}}(v_0 - \eta_K - 1, u_0 + 1, w_0) = (\gamma_K - r_{\mathrm{top}} - D) g_0 - \delta \notin H$ (since $\gamma_K \ge 2 D > r_{\mathrm{top}} + D$, and membership would give $X_K = ((\gamma_K - r_{\mathrm{top}} - D) g_0 - \delta) + r_{\mathrm{top}} g_0 + (\eta_K + 1) g_1$, contradicting unwrappedness and exclusivity of $X_K \in S_{01}$), so Proposition~\ref{prop:lw_box}(2) yields $Q = (v'', u'', w'') \in \ZUP(F - \delta - r^* g_0)$ ($0 \le r^* < D$) with $v'' \ge v_0 - \eta_K - 1$, $u'' \ge u_0 + 1$, and $w'' \ge w_0$. Comparing $Q$ with $P_{\mathrm{top}} = (v_0, u_0, d_K + w_0)$ (set $\mu := r_{\mathrm{top}} - r^* \in [-(D - 1), D - 1]$):
\begin{itemize}
\item if $w'' \ge d_K + w_0$: then $v'' \le v_0$, and if $v'' = v_0$ then $\mu > 0$ puts $g_3$ in $X_K$ ($\mu < D \le \gamma_K$); if $v'' < v_0$ ($1 \le v_0 - v'' \le \eta_K + 1$), $(v_0 - v'') g_1 + \mu g_0 = (u'' - u_0) g_3 + (w'' - d_K - w_0) g_5$ substitutes into $X_K$ (when $\mu \ge 0, v_0 - v'' \le \eta_K$), into $X_{K-1} = (\gamma_K - D) g_0 + (\eta_K + 1) g_1$ (when $\mu \ge 0, v_0 - v'' = \eta_K + 1$), or into $X_K$ after rewriting one $g_1 = D g_0 + \delta$ and one $g_3 - \delta = g_2$ (when $\mu < 0$, since $D + \mu < D \le \gamma_K$), contradicting $X_K, X_{K-1} \in S_{01}$;
\item if $w'' < d_K + w_0$ ($1 \le d_K + w_0 - w'' \le d_K$) and $v'' \ge v_0$: then $(d_K + w_0 - w'') g_5 + \mu g_0 = (v'' - v_0) g_1 + (u'' - u_0) g_3$ mixes $h_K = g_4 + d_K g_5$ when $\mu \le 0$, and substitutes into $F + g_3 = g_4 + d_K g_5 + \gamma_K g_0 + \eta_K g_1$ to cancel $g_3$ and yield $F \in H$ when $\mu > 0$;
\item if $w'' < d_K + w_0$ and $v'' < v_0$: then $(v_0 - v'') g_1 + (d_K + w_0 - w'') g_5 + \mu g_0 = (u'' - u_0) g_3$ substitutes directly into $F + g_3 = g_4 + d_K g_5 + \gamma_K g_0 + \eta_K g_1$ when $v_0 - v'' \le \eta_K$ (yielding $F \in H$ for either sign of $\mu$), and into $F + g_3 = 2 g_4 + (d_K - 1) g_5 + (\gamma_K - D) g_0 + (\eta_K + 1) g_1$ when $v_0 - v'' = \eta_K + 1$ and $w'' \ge w_0 + 1$; at $v_0 - v'' = \eta_K + 1, w'' = w_0$ we get $F + g_3 = g_4 + (\gamma_K - D - \mu) g_0 + (u'' - u_0) g_3 - \delta$, which gives $F \in H$ if $u'' - u_0 \ge 2$ (via $g_3 - \delta = g_2$) and decomposes minimal $g_3$ (if $\mu \ge 0$) or minimal $g_2$ (if $\mu < 0$, via one $g_1 = D g_0 + \delta$) when $u'' - u_0 = 1$.
\end{itemize}
\item \emph{Prove $j_{\mathrm{hi}} := \eta_K - v_0 \ge 3$:} Since $\gamma_K = \gamma_1 + (K - 1) D \ge \gamma_1 + 2D$ while $v'_0 \le \gamma_1 + D - 1$ (Proposition~\ref{prop:lw_ba}, Case~1; here, if $d_1 = 1 < b_1$, the lower witness is taken with $\{2, 3\}$ and $\{4, 5\}$ exchanged at the lower stop only, leaving $v'_0$, $\gamma_1$, and $\eta_1$ unchanged), comparing a $\ZDN$-corner covering $(\gamma_K - D, 0, 0)$ with $P_{\mathrm{bot}}$ forces $m'_0 \le v'' - v'_0 \le v''$, hence $m'_0 g_0 - \delta \notin H$. Writing $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ ($r'_{02} + r'_{04} \ge 2$) and substituting into $X_K$ forces $m'_0 \ge \gamma_K + D \min(\eta_K, r'_{02} + r'_{04}) + 1$. Yet $(\gamma_K - r_{\mathrm{top}} + j_{\mathrm{hi}} D) g_0 - \delta = (u_0 + 1) g_3 + w_0 g_5 - j_{\mathrm{hi}}\delta \in H$ for $j_{\mathrm{hi}} \in \{0, 1, 2\}$ (noting $j_{\mathrm{hi}} \ge 1 \implies u_0 + w_0 \ge 1$ by minimal $g_3$), contradicting $m'_0 g_0 - \delta \notin H$. Thus $j_{\mathrm{hi}} \ge 3$ and $u_0 + w_0 \ge 1$.
\item \emph{Upper wall kills $K \ge 3$:} Maximality of $v_0$ gives $Z_{\mathrm{hi}} := F - (Y_{\mathrm{top}} - (v_0 + 1) g_1) = h_{K+1} - g_4 + (v_0 + 1) g_1 \in H$, which satisfies $Z_{\mathrm{hi}} + \gamma_K g_0 + (j_{\mathrm{hi}} - 1) g_1 = F + g_3 + \delta$ and excludes $g_1, D g_0, g_3, g_2$ (using $j_{\mathrm{hi}} \ge 3$), forcing $Z_{\mathrm{hi}} = r_{\mathrm{hi}} g_0 + y_4 g_4 + y_5 g_5$ ($0 \le r_{\mathrm{hi}} < D$) with $y_5 \le d_K$ (else $X_K - g_4 \in H$). Setting $s'_0 := d_K - y_5 \in [0, d_K]$ gives $r_{\mathrm{hi}} g_0 + (y_4 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_1$ (hence $y_4 \ge s'_0 + 1$ and $(r_{\mathrm{hi}}, 0, y_4) \in \IDN$), and plugging into $F = (a_K - 1) g_2 + b_K g_3 + X_K - g_5$ forces $s'_0 \ge b_K + j_{\mathrm{hi}} - 2 \ge b_K + 1$. This immediately kills $d_1 = 1$ (since $K = d_K \ge s'_0 \ge b_K + 1 \ge K + 1$). For $b_1 = 1, d_1 \ge 2$, comparing $(r_{\mathrm{hi}}, 0, y_4) \in \IDN$ against $P_{\mathrm{bot}} = (v'_0, a_1, w'_0) \in \ZDN(F + \delta)$ (where $Y_{\mathrm{bot}} + g_4 = v'_0 g_0 + (w'_0 + 1) g_4 = \gamma_1 g_0 + \eta_1 g_1 + \delta$ with $v'_0 \le \gamma_1 + D - 1$) yields two exhaustive cases:
\begin{itemize}
\item if $w'_0 \le y_4 - 1$, subtracting $Y_{\mathrm{bot}} + g_4 = X_1 + \delta$ from the upper wall, absorbing $+\delta$ into one of the $y_4 - w'_0 \ge 1$ copies of $g_4 + \delta = g_5$, and canceling $g_5$ yields $s'_0 g_5 = (\gamma_1 - v'_0 + r_{\mathrm{hi}}) g_0 + (\eta_1 - v_0 - 1) g_1 + (y_4 - w'_0 - 1) g_4$, where $\eta_1 - v_0 - 1 = j_{\mathrm{hi}} + K - 2 \ge 4$. If $\gamma_1 - v'_0 + r_{\mathrm{hi}} \ge 0$, substituting directly into $h_K = g_4 + d_K g_5$ ($s'_0 \le d_K$) introduces $g_1$ into $h_K$; if $\gamma_1 - v'_0 + r_{\mathrm{hi}} \in [-(D - 1), -1]$, converting one copy of $g_1 = D g_0 + \delta$ gives $s'_0 g_5 = (D + \gamma_1 - v'_0 + r_{\mathrm{hi}}) g_0 + (\eta_1 - v_0 - 2) g_1 + (y_4 - w'_0 - 1) g_4 + \delta$, and adding $g_4 + (d_K - s'_0) g_5$ to both sides (using $g_4 + \delta = g_5$) again mixes $g_0, g_1$ into $h_K$;
\item if $v'_0 < r_{\mathrm{hi}}$ and $w'_0 \ge y_4$, adding $(w'_0 - y_4) g_4 + a_1 g_2$ to the upper wall, converting one $g_1 = D g_0 + \delta$ (leaving $D - r_{\mathrm{hi}} + v'_0 \ge 1$ copies of $g_0$), canceling one $g_5 - g_4 = \delta$ (leaving $s'_0 \ge 1$ copies of $g_5$), and absorbing $+\delta$ into $g_2 + \delta = g_3$ yields $F = v'_0 g_0 + a_1 g_2 + w'_0 g_4 - \delta = (D - r_{\mathrm{hi}} + v'_0) g_0 + v_0 g_1 + (a_1 - 1) g_2 + g_3 + (w'_0 - y_4) g_4 + s'_0 g_5 \in H$.
\end{itemize}
\end{itemize}

\emph{Case 2: Weighted slot $\{0, 1\} \mid \{4, 5\}$ (and $\tau$-mirror) with $a_K \le D$.} By Proposition~\ref{prop:lw_nowrap}(2), $b_K \le c_{10} - 2$, so $h_{K+1} - g_0 \notin H$ (both for $c_K \ge 2$ and for $c_K = 1$, since any $S_{01}$-representation using $g_0$ would satisfy $(D - a_K + a') g_0 = (b_K + 1 - b') g_1$ with $1 \le b_K + 1 - b' \le c_{10} - 1$). Thus $Y_{\mathrm{top}} := F - (h_{K+1} - g_0)$ excludes $g_0$ ($F - h_{K+1}$) and $g_2, g_4$ ($Y_{\mathrm{top}} + \delta = F - (h_K - g_0) \notin H$), lying purely in $\SUP$: choose $Y_{\mathrm{top}} = u_0 g_1 + v_0 g_3 + w_0 g_5 \in \SUP$ maximizing $v_0$, giving $P_{\mathrm{top}} = (b_K + u_0, v_0, w_0) \in \ZUP(F - \delta - (a_K - 1) g_0)$ and $u_0 g_1 + v_0 g_3 + (w_0 + 1) g_5 = X_K - \delta$.
\begin{itemize}
\item \emph{Prove $v_0 \le \eta_K$:} If $v_0 \ge \eta_K + 1$, then $W_{\mathrm{UP}}(u_0, v_0 - \eta_K - 1, w_0 + 1) = (\gamma_K - 1) g_2 - \delta \notin H$ (else adding $g_2 + (\eta_K + 1) g_3$ contradicts unwrappedness and exclusivity of $X_K = \gamma_K g_2 + \eta_K g_3$), yielding $Q = (u'', v'', w'') \in \ZUP(F - \delta - r^* g_0)$ ($0 \le r^* < D$) with $u'' \ge u_0$, $v'' \ge v_0 - \eta_K - 1$, $w'' \ge w_0 + 1$. Comparing $Q$ with $P_{\mathrm{top}} = (b_K + u_0, v_0, w_0)$ (set $\mu := a_K - 1 - r^* \in [-(D - 1), a_K - 1]$, so $a_K - \mu = r^* + 1 \ge 1$): if $u'' \ge b_K + u_0$, then $(v_0 - v'') g_3 + \mu g_0 = (u'' - b_K - u_0) g_1 + (w'' - w_0) g_5$ substitutes into $F + g_5 = a_K g_0 + b_K g_1 + \gamma_K g_2 + \eta_K g_3$ (when $v_0 - v'' \le \eta_K$) or $F + g_5 = (a_K + D) g_0 + (b_K - 1) g_1 + (\gamma_K - 1) g_2 + (\eta_K + 1) g_3$ (when $v_0 - v'' = \eta_K + 1$) to give $F \in H$; if $u'' < b_K + u_0$ and $v'' \ge v_0$, then $(b_K + u_0 - u'') g_1 + \mu g_0 = (v'' - v_0) g_3 + (w'' - w_0) g_5$ mixes $g_5$ into $h_K = a_K g_0 + b_K g_1$; if $u'' < b_K + u_0$ and $v'' < v_0$, then $(b_K + u_0 - u'') g_1 + (v_0 - v'') g_3 + \mu g_0 = (w'' - w_0) g_5$ gives $F \in H$ via the same two forms of $F + g_5$ unless $v_0 - v'' = \eta_K + 1$ and $u'' = u_0$, where $F + g_5 + \delta = (r^* + 1) g_0 + (\gamma_K - 1) g_2 + (w'' - w_0) g_5$ gives $F \in H$ (if $w'' - w_0 \ge 2$, via $g_5 - \delta = g_4$) or decomposes minimal $g_5$ (if $w'' - w_0 = 1, \mu \ge 0$) or minimal $g_4$ (if $w'' - w_0 = 1, \mu < 0$, via one $g_1 = D g_0 + \delta$). Hence $v_0 \le \eta_K$.
\item Setting $j_{\mathrm{hi}} := \eta_K - v_0$, if $j_{\mathrm{hi}} \ge 3$ then $Z_{\mathrm{hi}} := F - (Y_{\mathrm{top}} - (v_0 + 1) g_3) = h_{K+1} - g_0 + (v_0 + 1) g_3 \in S_{01}$ has $y_1 \le b_K$; setting $s'_0 := b_K - y_1$ gives $(y_0 + 1 - a_K) g_0 = s'_0 g_1 + (v_0 + 1) g_3 + \delta$ ($y_0 \ge a_K + s'_0 D$, $(y_0, 0, 0) \in \IDN$) and $s'_0 \ge d_K + j_{\mathrm{hi}} - 2 \ge d_K + 1$. This kills $b_1 = 1$ ($K = b_K \ge s'_0 \ge d_K + 1$) and kills $d_1 = 1, b_1 \ge 2$ by subtracting $Y_{\mathrm{bot}} + g_0 = X_1 + \delta$ from the wall (using $u'_0 \le y_0 - 1$) to mix $h_K$.
\item Hence $j_{\mathrm{hi}} \in \{0, 1, 2\}$, and $(\gamma_K + j_{\mathrm{hi}}) g_2 = u_0 g_1 + w_0 g_5 + g_4 + (2 - j_{\mathrm{hi}})\delta$ gives $(0, \gamma_K + j_{\mathrm{hi}}, 0) \in \IDN$. If $v'_0 < \gamma_K - 1$ (automatic when $d_1 = 1$, where $v'_0 \le \gamma_1 \le \gamma_K - 2$), comparing a $\ZDN$-corner covering $(0, \gamma_K - 1, 0)$ with $P_{\mathrm{bot}}$ forces $m'_2 g_2 - \delta \notin H$, while $m'_2 \le \gamma_K + j_{\mathrm{hi}}$ contradicts $X_K \in S_{23}$ or isolation of $h_1$. If $b_1 = 1, d_1 \ge 2$ and $v'_0 \ge \gamma_K - 1$, then $t_0 := v'_0 - \gamma_1 \ge K - 2 \ge 1$; running the lower descent of Proposition~\ref{prop:lw_ba} (Subcase~2b) kills exits~1, 2 (since $\eta_m \le \eta_1 - 2$ violates $g_4$-exclusion in $X_1 + r_0 g_0$), and~4, leaving only exit~3, which gives $F + g_4 = (a_1 + u'_0 + r') g_0 + (\gamma_1 + X_{\mathrm{tot}}) g_2 + (y + 1) g_3 - \delta$; substituting $(\gamma_K + j_{\mathrm{hi}}) g_2$ cancels $g_4$ and leaves at most $2$ positive shifts, absorbed by $a_1 \ge 1 + 2D$ to give $F \in H$.
\end{itemize}

\emph{Case 3: Weighted slot $\{0, 1\} \mid \{4, 5\}$ (and $\tau$-mirror) with $c_K = 1, a_K \ge D + 1$.} Here $h_{K+1} = (d_K + 1) g_5 = (a_K - D) g_0 + (b_K + 1) g_1$ excludes $g_4$. Choose $Y := F - h_{K+1} + g_4 = r g_0 + u g_1 + v g_3 + w g_5$ ($0 \le r < D$) maximizing $v$, and set $R := D - 1 - r \in [0, D - 1]$ and $j := \eta_K - v \in \Z$. Then $X_K = (r + 1) g_0 + u g_1 + v g_3 + w g_5 + 2\delta$ and $F + g_4 = (d_K + 1 + w) g_5 + r g_0 + u g_1 + v g_3$. Let $v'$ be the maximal $g_2$-coefficient of the lower \textup{B} witness ($Y_{\mathrm{bot}} = F - h_0 + g_5$ if $d_1 = 1$, or $F - h_0 + g_1$ if $b_1 = 1, d_1 \ge 2$). Note that every contradiction below yields either $F \in H$, a minimal-generator decomposition, an outside term in $X_i$, or a cross-edge at some $h_r$ ($0 \le r \le K + 1$), so the proof applies without change if an unmixed third component $\{2, 3\}$ is also present at $h_1, \dots, h_K$. Three intervals exhaust $j$:
\begin{itemize}
\item \emph{Subcase 3a ($j \ge 3$):} Setting $Z := F - (Y - (v + 1) g_3) = d_K g_5 + \delta + (v + 1) g_3 \in H$, we have $u + w \ge 1$ (else $(r + 1) g_0 = (\gamma_K + 2) g_2 + (j - 2) g_3$ mixes $h_1$) and $Z + \gamma_K g_2 + (j - 1) g_3 = F + g_0 + 2\delta$, excluding $g_0, g_1, g_2, g_3$ and forcing $Z = y_4 g_4 + y_5 g_5$ with $s := d_K - y_5 \in [0, d_K]$ (else $X_K - g_4 \in H$) and the upper wall $(y_4 + 1) g_4 = (s + 1) g_5 + (v + 1) g_3$ ($y_4 \ge s + 1$, $(0, 0, y_4) \in \IDN$). Substituting into $F$ gives $d_K \ge s \ge b_K + j - 2 \ge b_K + 1$, killing $d_1 = 1$. For $b_1 = 1, d_1 \ge 2$, $(0, 0, y_4) \in \IDN$ gives $w' \le y_4 - 1$. If $v' \le \gamma_1$, subtracting the lower identity $(w' + 1) g_4 = r_0 g_0 + (\gamma_1 - v') g_2 + \eta_1 g_3 + \delta$ from the wall expresses $s g_5$ with positive $g_3$-coefficient $K + j - 2$, mixing $h_K$. If $v' > \gamma_1$, the lower descent of Proposition~\ref{prop:lw_ba} (Subcase~2b) ends at exit~3: $(r_0 - r') g_0 + (\eta_1 - y - 1) g_3 + \delta = X_{\mathrm{tot}} g_2$ with $X_{\mathrm{tot}} \ge t_0 := v' - \gamma_1 \ge 1$, $0 \le r' < r_0$, and $y \le \eta_1 - 2$; subtracting this from the lower identity $(w' + 1) g_4 = r_0 g_0 + (\gamma_1 - v') g_2 + \eta_1 g_3 + \delta$ gives $(w' + 1) g_4 = r_* g_0 + B g_2 + k g_3$ ($r_* := r' \ge 0$, $B := X_{\mathrm{tot}} - t_0 \ge 0$, $k := y + 1 \ge 1$). Substituting into the wall yields $(s + 1) g_5 + (v + 1 - k) g_3 = (y_4 - w') g_4 + r_* g_0 + B g_2$: if $k \le v$, plugging into $F + g_4 = (d_K + 1 + w) g_5 + r g_0 + u g_1 + v g_3$ cancels $g_4$ to give $F \in H$; if $k \ge v + 1$, moving $(k - v - 1) g_3$ to the right substitutes $(s + 1) g_5$ into $h_K$ (for $s < d_K$) or $h_{K+1} = (d_K + 1) g_5$ (for $s = d_K$), introducing $g_4$ or a cross-edge.
\item \emph{Subcase 3b ($0 \le j \le 2$):} Set $n := \gamma_K + j$; the upper identity reads $n g_2 + R g_0 = (u + 1) g_1 + w g_5 + (1 - j)\delta$. When $w = 0$, $(u + 2) g_1 = (D + R) g_0 + \gamma_K g_2 + j g_3$ forces $u + 2 > b_K \ge K$; thus $u + 1 + w \ge 2$ in all cases, giving $n g_2 + R g_0 - \delta \in H$ and hence $v' < n$ against the lower $\ZDN$-corner. For $b_1 = 1, d_1 \ge 2$, if $v' > \gamma_1$ then the lower descent ends at exit~3: subtracting $(r_0 - r') g_0 + (\eta_1 - y - 1) g_3 + \delta = X_{\mathrm{tot}} g_2$ from $F + g_4 = (a_1 + u' + r_0) g_0 + \gamma_1 g_2 + \eta_1 g_3$ gives $F + g_4 = (a_1 + u' + r_*) g_0 + p g_2 + k g_3 - \delta$ with $r_* := r'$, $p := \gamma_1 + X_{\mathrm{tot}} \ge v'$, and $k := y + 1 \ge 1$ (since $g_3 > g_2$, positivity of $(r_0 - r') g_0 + (\eta_1 - y - 1) g_3 + \delta = X_{\mathrm{tot}} g_2$ forces $X_{\mathrm{tot}} \ge \eta_1 - y$, hence $k = y + 1 \ge \eta_1 - (p - \gamma_1) + 1$): converting $\max(0, n - p)$ copies of $g_3 = g_2 + \delta$ and inserting the upper identity yields $F \in H$ (for $w = 0$, replace $(a_1 - D) g_0 + 2 g_1$ by $h_2 = (K - 1) g_4 + (d_1 + 1) g_5$ to cancel $g_4$ and absorb all shifts in $[-2, K - 2]$; for $w \ge 1$, cancel $g_4$ via $g_5 = g_4 + \delta$ and absorb positive shifts in $a_1 \ge 1 + (K - 1) D$ and the sole $-1$ shift at $p \ge n, j = 2$ in the surviving $g_3$). Thus $v' \le \gamma_1$ for every lower \textup{B} type.

Now claim $Z_{\mathrm{gap}} := R g_0 + (v' + 1) g_2 - \delta \notin H$: if $Z_{\mathrm{gap}} \in H$, then $X_3 + R g_0 = Z_{\mathrm{gap}} + (\gamma_3 - v' - 2) g_2 + (\eta_3 + 1) g_3$ excludes $(R + 1) g_0, g_1, g_4, g_5$, giving $Z_{\mathrm{gap}} = s_0 g_0 + x g_2 + y g_3$ ($s_0 \le R$) and $\lambda g_0 + (v' + 2 - x) g_2 = (y + 1) g_3$ with $1 \le \lambda := R - s_0 < D$, $v' + 2 - x \ge 1$, and $y \ge \eta_1$. Setting $M := \gamma_1 + 1 - x \in [0, \gamma_1 + 1]$:
\begin{itemize}
\item if $b_1 = 1, d_1 \ge 2$ (lower identity $r_0 g_0 + (\gamma_1 - v') g_2 + \eta_1 g_3 + \delta = (w' + 1) g_4$, where $r_0 := D - 1 - u' < D$), adding $\lambda g_0 + (v' + 2 - x) g_2 = (y + 1) g_3$ and canceling $(\eta_1 + 1) g_3$ (via $g_2 + \delta = g_3$) yields $(r_0 + \lambda) g_0 + M g_2 = (w' + 1) g_4 + (y - \eta_1) g_3$. Substituting into $F + g_4 = (a_1 + u' + r_0) g_0 + \gamma_1 g_2 + \eta_1 g_3$ (with $a_1 \ge 3 D + 1 > 2 D + \lambda$) and canceling $g_4$ yields $F = (a_1 + u' - \lambda) g_0 + (\gamma_1 - M) g_2 + y g_3 + w' g_4 \in H$ if $M \le \gamma_1$, and (first converting one $g_3 = g_2 + \delta$ and absorbing $+\delta$ via $D g_0 + \delta = g_1$) $F = (a_1 + u' - D - \lambda) g_0 + g_1 + (y - 1) g_3 + w' g_4 \in H$ if $M = \gamma_1 + 1$;
\item if $d_1 = 1$ (lower witness $Y_{\mathrm{bot}} = u'_0 g_0 + v'_0 g_2 + w'_0 g_4$ with $w'_0 = 0$ whenever $b_1 \ge 2$, and lower identity $(u'_0 + 1) g_0 + w'_0 g_4 = (\gamma_1 - v'_0) g_2 + \eta_1 g_3 + \delta$ from $Y_{\mathrm{bot}} + g_0 = X_1 + \delta$), combining with $\lambda g_0 + (v'_0 + 2 - x) g_2 = (y + 1) g_3$ (via $g_2 + \delta = g_3$) yields $(\lambda - u'_0 - 1) g_0 + M g_2 = w'_0 g_4 + (y - \eta_1) g_3$. If $u'_0 + 1 > \lambda$, moving $(u'_0 + 1 - \lambda) g_0$ to the right substitutes $M g_2$ ($M \le \gamma_1 + 1 < \gamma_K$) into $X_K = \gamma_K g_2 + \eta_K g_3$, contradicting $X_K \in S_{23}$. If $u'_0 + 1 \le \lambda$ and $w'_0 = 0$, then $(u'_0 + 1) g_0 = (\gamma_1 - v'_0) g_2 + \eta_1 g_3 + \delta$ with $u'_0 + 1 < D$ puts $h_1 = a_1 g_0 + b_1 g_1 = (a_1 - u'_0 - 1 - D) g_0 + (b_1 + 1) g_1 + (\gamma_1 - v'_0) g_2 + \eta_1 g_3$ (via $D g_0 + \delta = g_1$, since $a_1 \ge 3 D + 1$), mixing $h_1$. If $u'_0 + 1 \le \lambda$ and $w'_0 \ge 1$ (so $b_1 = 1$ and $F + g_4 = (a_1 + D - 1) g_0 + \gamma_1 g_2 + \eta_1 g_3$), substituting $(\lambda - u'_0 - 1) g_0 + M g_2 = w'_0 g_4 + (y - \eta_1) g_3$ and canceling $g_4$ yields $F \in H$ identically to $d_1 \ge 2$ above (converting one $g_3 = g_2 + \delta$ and $D g_0 + \delta = g_1$ if $M = \gamma_1 + 1$).
\end{itemize}
Since $Z_{\mathrm{gap}} \notin H$, single-slice $\ZDN(F + \delta)$ yields a corner with first coordinate $\ge R$ and second coordinate $v'' \ge v' + 1$; comparing with $P_{\mathrm{bot}}$ forces $m'_2 \le v'' - v'$, so $R g_0 + m'_2 g_2 - \delta \notin H$. Because $R g_0 + n g_2 - \delta \in H$, we get $m'_2 < n \le \gamma_K + 2$: $m'_2 \le \gamma_K$ contradicts $X_K \in S_{23}$, and $m'_2 = \gamma_K + 1$ ($j = 2$) contradicts $X_K \in S_{23}$ or mixes $h_1$ exactly as in Case~2.
\item \emph{Subcase 3c ($j = -t < 0$):} Here $\gamma_K g_2 + R g_0 - \delta = (u + 1) g_1 + w g_5 + t g_3 \in H$ and $(\gamma_K - 1) g_2 + 3 D g_0 = (r + 1) g_0 + (u + 3) g_1 + w g_5 + (t - 1) g_3$. Since $a_1 \ge 3D + 1$ when $b_1 = 1$, the second identity forces $v' \le \gamma_K - 2$ when $b_1 = 1, d_1 \ge 2$, while when $d_1 = 1$ we already have $v' \le \gamma_1 \le \gamma_K - 2$ by Proposition~\ref{prop:lw_ba} (Subcase~2a). Running the shifted-gap argument of Subcase~3b at $X_K + R g_0$ (with any $M < 0$ case giving $(r_0 + \lambda) g_0 = (w' + 1) g_4 + (y - \eta_1) g_3 + (-M) g_2$ inside $h_1$ since $r_0 + \lambda \le 2D - 2 < a_1$) proves $R g_0 + (v' + 1) g_2 - \delta \notin H$, hence $R g_0 + m'_2 g_2 - \delta \notin H$, hence $m'_2 < \gamma_K$, contradicting $X_K \in S_{23}$. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Re-use for three-pair walks]\label{rem:lw_bb_reuse}
In the proof of Proposition~\ref{prop:lw_bb}, Cases~2 and~3 (weighted slot $\{0, 1\} \mid \{4, 5\}$ with $a_K \le D$, or with $h_0 = (a_1 + D) g_0, h_{K+1} = (d_K + 1) g_5, a_K \ge D + 1, d_1 \ge 2$) use only zero cross-edges at $h_0, \dots, h_{K+1}$, unwrappedness on the two pairs $\{0, 1\}$ and $\{4, 5\}$, and exclusive $\{2, 3\}$-support and linearity of $X_r = F - h_r + g_0 + g_5$, so they exclude $K \ge 3$ even when $h_1, \dots, h_K$ carry an unmixed third component $\{2, 3\}$.
\end{remark}

\begin{proposition}[\textup{AB} Walk Bounds ($K_{\mathrm{AB}} \le 3$ Ordinary, $K_{\mathrm{AB}} \le 4$ Weighted)]\label{prop:lw_ab}
Under~\eqref{eq:lw_step}, every \textup{AB} two-pair walk satisfies $K \le 3$ on the ordinary slot $\{2, 3\} \mid \{4, 5\}$ and $K \le 4$ on the two weighted slots $\{0, 1\} \mid \{4, 5\}$ and $\{0, 1\} \mid \{2, 3\}$.
\end{proposition}

\begin{proof}
Suppose $K \ge 4$. By Proposition~\ref{prop:lw_c_axis}(2)--(3), on $\{2, 3\} \mid \{4, 5\}$ the lower stop is $h_0 - g_1 = r'' g_0 + q g_1 + p g_3 + s g_5$ ($0 \le r'' < D$, minimal $q$), and on $\{0, 1\} \mid \{4, 5\}$ it is $h_0 - g_3 = r'' g_0 + p g_1 + q g_3 + s g_5$ ($0 \le r'' < D$, minimal $q$); in both slots $p \le b_1, s \le d_1$ by Proposition~\ref{prop:lw_c_axis}(1); writing $g_{\mathrm{abs,up}}$ for the odd generator of the absent pair ($g_1$ on $\{2, 3\} \mid \{4, 5\}$ and $g_3$ on $\{0, 1\} \mid \{4, 5\}$), $g_{\mathrm{up},1}, g_{\mathrm{up},2}$ for the two odd occupied generators ($g_3, g_5$ resp.\ $g_1, g_5$), and $g_{\mathrm{dn},1}$ for the first even occupied generator ($g_2$ resp.\ $g_0$), the witness $W_1 := F - h_1 + g_{\mathrm{abs,up}} = r_1 g_0 + \beta g_{\mathrm{up},1} + \varepsilon g_{\mathrm{up},2}$ ($0 \le r_1 < D$) gives a lower $\ZUP$-corner on slice $r_{\mathrm{lo}} := r'' + r_1 < D$ (as $r'' + r_1 \ge D$ would convert $D g_0 = g_1 - \delta$ to put $F \in H$).

\emph{Step 1 (Upper witness $v \le \eta_K$ and normalized positive crossing).} Let $v$ be the maximized absent-upper coefficient in the upper \textup{B} witness $Y_{\mathrm{top}}$ (namely $F - h_{K+1} + g_4$ on $\{2, 3\} \mid \{4, 5\}$ assuming $c_K = 1$, $F - h_{K+1} + g_0$ on $\{0, 1\} \mid \{4, 5\}$ with $a_K \le D$, or $F - h_{K+1} + g_4$ on $\{0, 1\} \mid \{4, 5\}$ with $c_K = 1, a_K > D$). We have $v \le \eta_K$ in all cases: for $\{2, 3\} \mid \{4, 5\}$ and for $\{0, 1\} \mid \{4, 5\}$ ($a_K \le D$) this was proved in Proposition~\ref{prop:lw_bb} without using $h_0$; for $\{0, 1\} \mid \{4, 5\}$ ($c_K = 1, a_K > D$), recall from Proposition~\ref{prop:lw_bb} Case~3 that $h_{K+1} = (d_K + 1) g_5 = (a_K - D) g_0 + (b_K + 1) g_1$ and $Y_{\mathrm{top}} := F - h_{K+1} + g_4 = r g_0 + u g_1 + v g_3 + w g_5$ ($0 \le r < D$) maximizes $v$, giving $P_{\mathrm{top}} = (u, v, d_K + w) \in \ZUP(F - \delta - r g_0)$ and $X_K = (r + 1) g_0 + u g_1 + v g_3 + w g_5 + 2\delta = \gamma_K g_2 + \eta_K g_3$. First, the shifted element $Z := R g_0 + (\gamma_K - 1) g_2 - \delta$ ($R := D - 1 - r$) is a gap for every $0 \le R < D$: indeed, if $Z \in H$, then $Z + (\eta_K + 1) g_3 = X_K + R g_0$ (excluding $(R + 1) g_0, g_5, g_4, g_1$) forces $\lambda g_0 + P g_2 = (y + 1) g_3$ with $1 \le \lambda < D$, $1 \le P \le \gamma_K$, and $y \ge q + 1$; equating the two representations of $h_0$ after adding $(y - q) g_3$ gives
\[
(r'' + \lambda) g_0 + p g_1 + P g_2 \;=\; (c_1 + 1) g_4 + (d_1 - 1 - s) g_5 + (y - q) g_3.
\]
In $F + g_4 = (a_{K-2} - 1) g_0 + b_{K-2} g_1 + \gamma_{K-2} g_2 + \eta_{K-2} g_3 - \delta$, we have $a_{K-2} - 1 \ge 2 D > r'' + \lambda$ and $b_{K-2} \ge b_1 \ge p$; converting $t_e := \max(0, P - \gamma_{K-2}) \in \{0, 1, 2\}$ copies of $g_3 = g_2 + \delta$ (using $\eta_{K-2} = \eta_K + 2 \ge 2$), substituting the displayed identity, canceling $g_4$, and replacing $-g_5 + g_4 = -\delta$ if $s = d_1$ leaves a residual shift $(t_e - 1)\delta$ or $(t_e - 2)\delta \in [-2\delta, \delta]$, where any negative shifts are absorbed by the remaining $\eta_{K-2} - t_e \ge 2 - t_e$ copies of $g_3$ and any positive shift by the $c_1 \ge 4$ copies of $g_4$, yielding $F \in H$. Hence $Z \notin H$. Next, $v \le \eta_K$: if $v \ge \eta_K + 1$, then $W_{\mathrm{UP}}(u + 1, v - \eta_K - 1, w) = Z \notin H$, so by Proposition~\ref{prop:lw_box}(2) the point $(u + 1, v - \eta_K - 1, w)$ lies under an UP corner $Q = (U, V, W) \in \ZUP(F - \delta - r^* g_0)$ ($0 \le r^* < D$, $U > u, V \ge v - \eta_K - 1, W \ge w$). Whenever $W > d_K + w$, replacing $(d_K + 1) g_5 = (a_K - D) g_0 + (b_K + 1) g_1$ in $F - \delta = r^* g_0 + U g_1 + V g_3 + W g_5$ either makes the new $g_0$-coefficient $r^* + a_K - D \ge D$ (immediately giving $F \in H$ via $D g_0 + \delta = g_1$) or yields a valid UP corner on slice $r^* + a_K - D < D$ with smaller $W$ while preserving $U > u, V \ge v - \eta_K - 1, W \ge w$; repeating normalizes $w \le W \le d_K + w$. Comparing $Q$ with $P_{\mathrm{top}} = (u, v, d_K + w)$: if $V \ge v$, then $(d_K + w - W) g_5 + (r - r^*) g_0 = (U - u) g_1 + (V - v) g_3$ mixes $h_K = g_4 + d_K g_5$ directly when $r^* \ge r$, and when $r^* < r$ rewriting one $g_1 = D g_0 + \delta$ and adding $g_4 + (W - w) g_5$ to both sides (via $g_4 + \delta = g_5$) gives $h_K = (D - r + r^*) g_0 + (U - u - 1) g_1 + (V - v) g_3 + (W - w + 1) g_5$, again mixing $h_K$; if $V < v$ ($1 \le v - V \le \eta_K + 1$), substituting $(d_K + w - W) g_5 + (v - V) g_3 + (r - r^*) g_0 = (U - u) g_1$ into $F + g_1 = (D - 1) g_0 + \gamma_K g_2 + \eta_K g_3 + d_K g_5$ yields $F \in H$ directly when $v - V \le \eta_K$ (since $D - 1 - r + r^* \ge 0$), and when $v - V = \eta_K + 1$ yields $F \in H$ via $g_2 = g_3 - \delta$ and $g_1 - \delta = D g_0$ if $U - u \ge 2$, decomposes minimal $g_1$ if $U - u = 1, r \ge r^*$, or mixes $h_K = a_K g_0 + b_K g_1$ via $g_1 + (r^* - r) g_0$ (as $a_K > D > r^* - r$) if $U - u = 1, r^* > r$.

If $q \le v \le \eta_K$, then substituting $2 h_1 - h_0 = h_2$ into $F = h_1 + (K - 1)\delta + X_K - g_{\mathrm{dn},1} - g_{\mathrm{up},2}$ gives $F \in H$ directly for all $K \ge 4$. Thus $n := q - v \ge 1$. Subtracting the lower $\ZUP$-corner $P_{\mathrm{lo}}$ (slice $r_{\mathrm{lo}} = r'' + r_1 < D$, normalized along the top pure-power equality when needed so its occupied coordinates do not exceed those of $P_{\mathrm{top}}$: at $c_K = 1, a_K > D$, swapping $(d_K + 1) g_5 \to (a_K - D) g_0 + (b_K + 1) g_1$ inside $P_{\mathrm{lo}}$ strictly increases its slice $r^*_{\mathrm{lo}}$ while staying $< D$, else $D g_0 + \delta = g_1$ gives $F \in H$; and at $a_K \le D, c_K = 1$, swapping $(b_K + 1) g_1 \to (D - a_K) g_0 + (d_K + 1) g_5$ likewise keeps $r^*_{\mathrm{lo}} < D$) from $P_{\mathrm{top}}$ (slice $r_{\mathrm{top}} < D$) produces a crossing
\[
n g_1 + \mu g_0 = i g_3 + k g_5 \quad (\text{on } \{2, 3\} \mid \{4, 5\}), \qquad
n g_3 + \mu g_0 = i g_1 + k g_5 \quad (\text{on } \{0, 1\} \mid \{4, 5\}),
\]
with $i, k \ge 0$ (any remaining negative coordinate moves to the left and mixes $h_K$, using one $g_1 = D g_0 + \delta$ if $r^*_{\mathrm{lo}} < r_{\mathrm{top}}$), $i + k \ge 1$, and $\mu := r^*_{\mathrm{lo}} - r_{\mathrm{top}} < D$. Here $\mu > r''$: for any crossing with $\mu' \le r''$, substituting into $h_0 - g_{\mathrm{abs,up}}$ yields $g_0$-coefficient $r'' - \mu' \ge 0$ and absent coefficient $v < q$, contradicting minimal $q$ if $r'' - \mu' < D$ and contradicting $h_0 - g_{\mathrm{abs,up}} - D g_0 = h_1 - g_{\mathrm{abs,up}} - g_1 \notin H$ if $r'' - \mu' \ge D$ (and before any swap on the crossing itself, $r^*_{\mathrm{lo}} \ge r_{\mathrm{lo}} \ge r''$ already gives $r'' - \mu \le r_{\mathrm{top}} < D$). Moreover we obtain $i, k \ge 1$ while keeping $r'' < \mu < D$ in every subcase:
\begin{itemize}
\item on $\{2, 3\} \mid \{4, 5\}$ ($c_K = 1$): if $a_K \ge 2$, then $h_{K+1} + \delta = (a_K - 2) g_2 + (b_K + 2) g_3 \in H$ forces $F - \delta - (d_K + 1) g_5 \notin H$, so $w = 0$ and $k \le d_K$, whence $i = 0$ mixes $h_K$, while $k = 0$ has $i \le u$ and $r_{\mathrm{top}} + \mu = r_{\mathrm{lo}} < D$, substituting into $Y_{\mathrm{top}}$ to contradict maximality of $v$; if $a_K = 1$ (common power $(b_K + 1) g_3 = (d_K + 1) g_5$), $k = 0$ with $i \le b_K$ mixes $h_K$, $i = b_K + 1$ puts $g_1$ in the \textup{B}-stop $h_{K+1}$, and $i \ge b_K + 2$ replaces one $(b_K + 1) g_3$ by $(d_K + 1) g_5$ preserving $\mu$ (symmetrically for $i = 0$);
\item on $\{0, 1\} \mid \{4, 5\}$ with $a_K \le D$: if $c_K \ge 2$, $W_{\mathrm{UP}}(b_K + 1, 0, 0) = h_{K+2} + (D - a_K) g_0 \in H$ forces $u_0 = 0$ and $i \le b_K$, ruling out $k = 0$ (mixing $h_K$) and $i = 0$ ($k \le w_0$, contradicting maximality of $v$ in $Y_{\mathrm{top}}$); if $c_K = 1$ (so $(b_K + 1) g_1 = (D - a_K) g_0 + (d_K + 1) g_5$), $i = 0$ has $k \le w_0$ and $r_{\mathrm{top}} + \mu = r^*_{\mathrm{lo}} < D$ (contradicting maximality of $v$), while $k = 0$ mixes $h_K$ ($i \le b_K$), mixes $h_{K+1}$ ($i = b_K + 1$), or for $i \ge b_K + 2$ replaces one $(b_K + 1) g_1$ by $(D - a_K) g_0 + (d_K + 1) g_5$, yielding $i', k' \ge 1$ and $\mu' = \mu - (D - a_K) < D$ (with $\mu' > r''$ by the argument above);
\item on $\{0, 1\} \mid \{4, 5\}$ with $c_K = 1, a_K > D$ (so $(d_K + 1) g_5 = (a_K - D) g_0 + (b_K + 1) g_1$): before any crossing swap, $k = 0$ has $i \le u$ and $r + \mu = r^*_{\mathrm{lo}} < D$, substituting into $Y_{\mathrm{top}}$ to contradict maximality of $v$; while $i = 0$ mixes $h_K$ ($k \le d_K$), puts $g_3$ in the \textup{B}-stop $h_{K+1}$ ($k = d_K + 1$), or for $k \ge d_K + 2$ replaces one $(d_K + 1) g_5$ by $(a_K - D) g_0 + (b_K + 1) g_1$, yielding $i' = b_K + 1 \ge 1, k' = k - d_K - 1 \ge 1$, and $\mu' = \mu - (a_K - D) < \mu < D$ (with $\mu' > r''$ by the argument above).
\end{itemize}

\emph{Step 2 (Initial exterior bounds and $n \ge \eta_1 + 2$).}
\begin{itemize}
\item On $\{2, 3\} \mid \{4, 5\}$: first $n \ge \eta_1$, for otherwise $X_2 = (\gamma_1 + D) g_0 + (\eta_1 - 1) g_1$ contains $n g_1 + \mu g_0 = i g_3 + k g_5$ (as $\mu < D$). Hence $q = n + v \ge \eta_1$. Now from $X_1 + g_1 = W_1 + g_2 + g_5$ we get $h_1 = (p + \beta + 1) g_3 + (s + \varepsilon + 1) g_5 + (q - \eta_1) g_1 + (r_{\mathrm{lo}} - \gamma_1) g_0$, forcing $\gamma_1 > r_{\mathrm{lo}} \ge \mu$ and $n \ge \eta_1 + 1$ (since $n \le \eta_1$ puts $n g_1 + \mu g_0$ into $X_1$). If $1 \le \gamma_1 - r_{\mathrm{lo}} \le D$, lowering one $g_1$ gives $h_0 = P g_3 + S g_5 + (q - \eta_1 - 1) g_1 + d_0 g_0$ ($0 \le d_0 < D$), either lowering $q$ or (at $q = \eta_1 + 1$) obeying $P \le b_1, S \le d_1$ and giving $F + \delta = (a_1 - 1) g_2 + (b_1 - P) g_3 + (c_1 - 1) g_4 + (d_1 - S) g_5 + (\gamma_1 + D - d_0) g_0 + (\eta_1 - 1) g_1$, contradicting $F \notin H$. Thus $\gamma_1 \ge r_{\mathrm{lo}} + D + 1$, and lowering one upper term in $(\eta_1 + 1) g_1 + \mu g_0 = i g_3 + k g_5$ kills $n = \eta_1 + 1$ inside $X_1$, giving $n \ge \eta_1 + 2$.
\item On $\{0, 1\} \mid \{4, 5\}$: plugging $n g_3 + \mu g_0 = i g_1 + k g_5$ into $F + g_5 = (a_1 - 1) g_0 + b_1 g_1 + X_1$ (if $k \ge 1$) or $F + g_1 = (D - 1) g_0 + (c_1 - 1) g_4 + d_1 g_5 + X_1$ (if $i \ge 1$) forces $n \ge \eta_1 + 1$, and gives $n - \eta_1 \ge 2$ once $\gamma_1 \ge 1$. Meanwhile $(\eta_1 + 1) g_3 + \gamma_1 g_2 = (r_1 + 1) g_0 + \beta g_1 + (\varepsilon + 1) g_5$ immediately kills $\gamma_1 = 0$ (lowering $q$), and inserting the crossing into $F = h_0 + \delta + X_1 - g_0 - g_5$ (converting one $g_1 = D g_0 + \delta$) yields $F = (D - 1 + r'' - \mu) g_0 + (p + i - 1) g_1 + \gamma_1 g_2 + (\eta_1 + v + 1) g_3 + (s + k - 1) g_5 + 2\delta$, forcing $\gamma_1 = 1$ (since $\gamma_1 \ge 2$ converts two copies of $g_2 + \delta = g_3$ to give $F \in H$).
\end{itemize}

\emph{Step 3 (Two-step axis tests and final lower-root substitution).} Set $z := D + r'' - \mu \in [1, D - 1]$.
\begin{itemize}
\item \emph{Ordinary slot $\{2, 3\} \mid \{4, 5\}$:} Substituting $n g_1 = i g_3 + k g_5 - \mu g_0$ into $h_0 = r'' g_0 + p g_3 + (q + 1) g_1 + s g_5$ and converting one of the remaining $v + 1$ copies of $g_1 = D g_0 + \delta$ yields
\[
h_{-1} \;=\; z g_0 + P g_3 + v g_1 + S g_5, \qquad P := p + i,\;\; S := s + k.
\]
We claim $P \le b_1$ and $S \le d_1$: if $P \ge b_1 + 1$, then $Y := F - h_1 + (b_1 + 1) g_3 \in H$ satisfies $Y - \delta \notin H$ ($h_2$) and $Y + 2\delta \notin H$ ($h_{-1}$), forcing $Y = z_0 g_0 + x g_2 + y g_4$ with $\lfloor z_0 / D \rfloor + x + y \le 1$. Then $Y + g_4 = X_1 + b_1 g_3$ gives $(y + 1) g_4 = (\gamma_1 - z_0) g_0 + \eta_1 g_1 + (b_1 - x) g_3 + x\delta$, which substitutes into $h_1$ (using $\gamma_1 > D$ and converting one $g_1 = D g_0 + \delta$ if $z_0 > \gamma_1$) to mix $g_1, g_5$ (or $g_0, g_5$); symmetrically $S \le d_1$. Now subtracting $h_{-1}$ from the sum of the two pure representations of $h_1$ gives $h_3$, and inserting into $F = h_3 + (K - 3)\delta + X_K - g_2 - g_5$ gives
\[
F \;=\; (a_1 - 1) g_2 + (b_1 - P) g_3 + (c_1 - 1) g_4 + (d_1 - S) g_5 + (\gamma_K - z) g_0 + (\eta_K - v) g_1 + (K - 4)\delta.
\]
Every coefficient is nonnegative ($\gamma_K > D > z$, $v \le \eta_K$), and $a_1 - 1 \ge K - 1$ absorbs $(K - 4)\delta$ via $g_2 + \delta = g_3$, yielding $F \in H$ for all $K \ge 4$. Hence $K \le 3$ on $\{2, 3\} \mid \{4, 5\}$.
\item \emph{Weighted slot $\{0, 1\} \mid \{4, 5\}$ (and $\tau$-mirror):} Substituting $n g_3 = i g_1 + k g_5 - \mu g_0$ into $h_0 = r'' g_0 + p g_1 + (q + 1) g_3 + s g_5$ and converting one of the $p + i \ge 1$ copies of $g_1 = D g_0 + \delta$ yields
\[
h_{-1} \;=\; z g_0 + P g_1 + (v + 1) g_3 + S g_5, \qquad P := p + i - 1,\;\; S := s + k.
\]
Again $P \le b_1$ and $S \le d_1$: if $P \ge b_1 + 1$, then $Y := F - h_1 + (b_1 + 1) g_1 = z_0 g_0 + x g_2 + y g_4$ ($\lfloor z_0 / D \rfloor + x + y \le 1$) gives $(y + 1) g_4 = (D - 1 - z_0) g_0 + b_1 g_1 + (1 - x) g_2 + \eta_1 g_3$ (using $\gamma_1 = 1$), mixing $h_1$ (if $z_0 < D$) or decomposing minimal $g_4$ (if $z_0 \ge D$, where $x = y = 0$); if $S \ge d_1 + 1$, $Y := F - h_1 + (d_1 + 1) g_5 = z_0 g_0 + x g_2 + y g_4$ gives $(z_0 + 1) g_0 = (1 - x) g_2 + \eta_1 g_3 + (d_1 - y) g_5 + y\delta$, which fits into $h_1$ ($z_0 + 1 \le 2D \le a_1$) and introduces $g_3$. Subtracting $h_{-1}$ from $2 h_1$ and inserting into $F = h_3 + (K - 3)\delta + X_K - g_0 - g_5$ yields
\[
F \;=\; (a_1 - z - 1) g_0 + (b_1 - P) g_1 + (c_1 - 1) g_4 + (d_1 - S) g_5 + \gamma_K g_2 + (\eta_K - v - 1) g_3 + (K - 4)\delta.
\]
Here $a_1 \ge 1 + (K - 1) D > z + 1$, $c_1 \ge K$, and $\gamma_K = K$. If $v < \eta_K$, converting $(K - 4)$ copies of $g_4 + \delta = g_5$ yields $F \in H$ for $K \ge 4$; if $v = \eta_K$ and $K \ge 5$, converting one $g_2 + \delta = g_3$ cancels the $-g_3$ term and $(K - 5)$ copies of $g_4 + \delta = g_5$ absorb the rest, giving $F \in H$. Hence $K \le 4$ on the two weighted slots. \qedhere
\end{itemize}
\end{proof}

\subsection{Three-Pair Multiplicity ($M_3(H) \le 8$)}\label{subsec:lw_m3}

To bound $M_3(H)$, it is cleanest to read the three-pair progressions in the \emph{reverse} direction with signed increment $\tau_{\mathrm{rev}} := -\delta$: relabel the three pairs as
\[
(p_0, u_0) := (g_5, g_4), \qquad (p_1, u_1) := (g_3, g_2), \qquad (p_2, u_2) := (g_1, g_0),
\]
with weights $(w_0, w_1, w_2) := (1, 1, D)$, so that each \emph{source term} $p_i$ shifts by $+\tau_{\mathrm{rev}}$ to its \emph{target packet} $w_i u_i$: $p_i + \tau_{\mathrm{rev}} = w_i u_i$ for $i \in \{0, 1, 2\}$. Every $p_i, u_i$ is positive, neither $\tau_{\mathrm{rev}}$ nor $-\tau_{\mathrm{rev}}$ lies in $H$, and the reflection
\[
R(h) := F + C - h, \qquad C := p_0 + u_1 + u_2 = u_0 + p_1 + u_2 = g_5 + g_2 + g_0,
\]
coincides with the constant-step involution $\psi^*(h)$ of Section~\ref{sec:three_pair}.

\begin{proposition}[Uniform Three-Pair Cap $M_3(H) \le 8$]\label{prop:lw_m3}
Under~\eqref{eq:lw_step}, the set $\mathcal{B}_{123}$ of Betti elements with partition $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$ satisfies $M_3(H) = |\mathcal{B}_{123}| \le 8$, uniformly in $D \ge 1$.
\end{proposition}

\begin{proof}
We index runs in increasing signed step $h(t) = h_{\mathrm{base}} + t\tau_{\mathrm{rev}}$ (reverse of increasing numerical degree).

\emph{Step 1 (Single line and at most $3$ contiguous runs).} By Proposition~\ref{prop:lw_nowrap}(2), every $h \in \mathcal{B}_{123}$ has unique unwrapped representations $h = a_i p_i + b_i u_i$ ($a_i, b_i \ge 1$, $a_i < L_i := u_i / \gcd(p_i, u_i)$), and distinct elements of $\mathcal{B}_{123}$ have strictly incomparable coefficient pairs on each pair. For any two elements of $\mathcal{B}_{123}$, pigeonhole gives two pairs with the same orientation, so Proposition~\ref{prop:lw_3line} (Step~1) forces $h' - h \in \tau_{\mathrm{rev}}\Z$, placing all of $\mathcal{B}_{123}$ on one line $h_{\min} + t\tau_{\mathrm{rev}}$. Writing $a_i(t) = a_i(0) - t + k_i(t) L_i$ with $k_i(t)$ nondecreasing, compare the least and greatest line elements $h(0)$ and $h(t_{\max})$ ($t_{\max} > 0$): by incomparability, each of the three pairs has either forward orientation ($a_i(t_{\max}) < a_i(0), b_i(t_{\max}) > b_i(0)$) or reversed orientation ($a_i(t_{\max}) > a_i(0), b_i(t_{\max}) < b_i(0)$). Two reversed pairs are impossible (Proposition~\ref{prop:lw_3line} Step~1 applied to them would force $h(t_{\max}) - h(0) = k\tau_{\mathrm{rev}}$ with $k < 0$, contradicting $t_{\max} > 0$). Hence at least two pairs have forward orientation, and Proposition~\ref{prop:lw_3line} Step~1 applied to them forces $a_i(0) - a_i(t_{\max}) = t_{\max}$, i.e.\ $k_i(t_{\max}) = 0$, so $k_i \equiv 0$ on at least two pairs. On the remaining pair $j$, for any $t < t'$ with $k_j(t) < k_j(t')$, Step~1 against a $k_i \equiv 0$ pair rules out forward orientation on pair~$j$ and forces reversed orientation; four distinct $k_j$-values would therefore yield four pairwise opposite-oriented elements against one fixed pair, contradicting Proposition~\ref{prop:lw_3line} (Step~2). Hence at most $3$ distinct $k$-values occur.

For two elements $h, h + m\tau_{\mathrm{rev}} \in \mathcal{B}_{123}$ ($m \ge 2$) sharing the same $k$-values, every intermediate $n = h + r\tau_{\mathrm{rev}}$ ($0 < r < m$) has three positive pure representations. If $n$ had a mixed representation with $L$ source terms from $\{p_0, p_1, p_2\}$ and $U$ full target packets $w_i u_i$ (taking $\lfloor \cdot / D \rfloor$ on pair~$2$), shifting along $+\tau_{\mathrm{rev}}$ to $h + m\tau_{\mathrm{rev}}$ forbids $L \ge m - r$ and shifting along $-\tau_{\mathrm{rev}}$ to $h$ forbids $U \ge r$. Setting $P_{\max} := \max_i (w_i u_i)$, shifting all $L$ source terms in $n$ by $+\tau_{\mathrm{rev}}$ writes $h + (r + L)\tau_{\mathrm{rev}}$ with value at most $(L + U) P_{\max} + (D - 1) u_2 < (L + r) P_{\max}$, whereas the pure pair attaining $P_{\max}$ at $h$ has at least $m + 1 > r + L$ copies of $p_i$ and represents the same integer $h + (r + L)\tau_{\mathrm{rev}}$ with value at least $(r + L) P_{\max}$ (using only positivity of $p_i, u_i$), contradiction. Thus each $k$-class is a contiguous run, and $\mathcal{B}_{123}$ decomposes into at most $3$ maximal runs.

\emph{Step 2 (Reflection pairing of runs).} By Proposition~\ref{prop:lw_nowrap}(1)--(2), on the powered pair $(p_2, u_2) = (g_1, g_0)$ every $h \in \mathcal{B}_{123}$ has $a_2 \le L_2 - 2$, and every $X(h) := F - h + p_0 + u_1 \in S_{01}$ satisfies $X(h) \le F$, hence has $g_1$-coefficient $\gamma \le L_2 - 2$. Moreover, in any degree $n$ containing both vertices of an ordinary pair $(p, u)$, containing $u_2$, and having zero cross-edges, the ordinary pair must carry an edge: otherwise $n = \operatorname{lcm}(p, u) + z = f_{pu} + p + u + z$ with $z \in S_{pu}$ (as $n$ is a positive multiple of $\operatorname{lcm}(p, u)$), so Proposition~\ref{prop:lw_nowrap}(1) gives $F = f_{pu} + l u_2$ ($0 \le l < D$) and $V' := F - n + p + u_2 = (l + 1) u_2 - u - z \in H$, yielding $p_2 = (D - l - 1) u_2 + V' + z + p$, contradicting minimal generation of $p_2 = g_1$.

For every $h \in \mathcal{B}_{123}$, $R(h)$ contains the five vertices $p_0, u_0, p_1, u_1, u_2$ (each complement in $C$ is a forbidden cross-edge of $h$). Away from the first element $h_1$ of a run, all three target coefficients satisfy $b_i \ge w_i + 1$, so all $12$ cross-edges vanish in $R(h)$ (their complements in $F$ are $h - u_2 - \tau_{\mathrm{rev}}, h - u_2, h - u_2 + \tau_{\mathrm{rev}}$ for ordinary-ordinary and $h - u_1 - \tau_{\mathrm{rev}} + (D - 1) u_2, h - u_1 + (D - 1) u_2, h - u_1, h - p_1$ for pair~$0$ against pair~$2$, and mirror). Hence both ordinary edges exist in $R(h)$. If the powered edge were absent from $R(h_r)$ ($r \ge 2$), then $R(h_r) = M u_2$ (a pure multiple of $u_2$ with an outside representation), whence $R(h_{r-1}) = M u_2 + \tau_{\mathrm{rev}} = -p_2 + (M + D) u_2$ compared with $R(h_{r-1}) = X(h_{r-1}) + u_2$ gives $(\gamma + 1) p_2 = (M + D - \eta - 1) u_2$ with $1 \le \gamma + 1 \le L_2 - 1$, impossible. Thus $R(h_2), \dots, R(h_K)$ all lie consecutively in a single partner run $J$ of $\mathcal{B}_{123}$ (and the same boundary check shows $M u_2 + \tau_{\mathrm{rev}} \notin \mathcal{B}_{123}$). Reflecting back when $K \ge 3$ shows that in integer line coordinates $R(t) = S - t$, any run $I = [a, b]$ of length $\ge 3$ pairs with a run $J = [c, d]$ of length differing by at most $1$ satisfying $S - b - 1 \le c \le S - b$ and $S - a - 1 \le d \le S - a$. In particular, a self-paired run ($I = J$) has $R(h_1) = h_K$ or $R(h_1) = h_{K+1}$.

If both partners $I, J$ (of lengths $\ge 3$) have cross-free neighbors at both ends, then $d = S - a$ is impossible (since $R$ sends the cross-free neighbor above $J$ to the neighbor below $I$, which then contains $p_0, u_0, p_1, u_1, u_2$, has both ordinary edges, and either extends $I$ or equals $M u_2$ followed by $h_1 \in \mathcal{B}_{123}$, excluded). Thus $d = S - a - 1$, and $R(h_1(I))$ is the unique minimal outside-representable pure power $m^*_0 u_2 = m^*_0 g_0$ immediately above $J$. Applying the same argument with $I$ and $J$ swapped places $m^*_0 g_0$ immediately above $I$ as well, forcing $I = J$ (self-paired with $R(h_1) = h_{K+1} = m^*_0 g_0$).

\emph{Step 3 (Mixed endpoints force $K \le 3$ and self-pairing at $K = 3$).} Let $h_1, \dots, h_K$ ($K \ge 3$) be a run with a mixed neighbor.
\begin{itemize}
\item \emph{Predecessor mixed neighbor $h_0 := h_1 - \tau_{\mathrm{rev}}$:} Any mixed representation uses only target generators $h_0 = \sum_{i=0}^2 y_i u_i$ (shifting a $p_i$ by $+\tau_{\mathrm{rev}}$ mixes $h_1$). Each $y_i \le b_i(1)$: otherwise $h_1 - (b_i(1) + 1) u_i \notin H$ has both signed neighbors in $H$, so its complement $Z$ satisfies $Z \pm \tau_{\mathrm{rev}} \notin H$, forcing $Z = r u_2$ ($0 \le r < D$). For ordinary $i$, $Y := F - h_1 + p_i + u_2 \in H$ gives $p_2 = (D - r - 1) u_2 + Y + b_i(1) u_i$, contradicting minimality of $p_2$; for $i = 2$, $Z - u_2 \notin H$ forces $Z = 0$ and $p_0 = (F - h_1 + p_0 + u_2) + b_2(1) u_2$, contradicting minimality of $p_0$. If only two $y_i$ are positive, $2 h_1 - h_0 = h_2$ mixes those two pairs; hence all three $y_i \ge 1$. Then $h_0 - u_0 - u_1 - u_2 \in H$ makes $R(h_2) + 3\tau_{\mathrm{rev}} = F - (h_0 - u_0 - u_1 - u_2)$ a gap, so every source exponent of $R(h_2)$ is at most $2$, whereas every source exponent of $h_2$ is at least $K - 1 \ge 2$: equality in any coordinate forces $R(h_2) = h_2$ by the binary antichain, and otherwise all three orientations agree, forcing $R(h_2)$ into the same run ($R(h_1) = h_m$, $m \in \{K, K + 1\}$). For $K \ge 4$, subtracting $h_0$ from the sum of the three pure representations of $h_1$ and substituting $C = \sum p_i - (D - 1) u_2 + 2\tau_{\mathrm{rev}}$ gives $F = \sum (a_i(1) - 1) p_i + \sum (b_i(1) - y_i) u_i + (D - 1) u_2 + (m - 4)\tau_{\mathrm{rev}}$, where $a_0(1) - 1 \ge K - 1$ absorbs $0 \le m - 4 \le K - 3$, giving $F \in H$, contradiction.
\item \emph{Successor mixed neighbor $h_{K+1} := h_K + \tau_{\mathrm{rev}}$:} Any mixed representation has the form $\sum x_i p_i + r u_2$ ($0 \le r < D$). Each $x_i \le a_i(K)$: otherwise $h_K - (a_i(K) + 1) p_i \notin H$ has both neighbors in $H$, giving complement $r' u_2$ ($0 \le r' < D$), which yields $(r' + 1) u_2 = (F - h_K + p_i + u_2) + a_i(K) p_i$ (mixing $h_K$ on pair~$2$ for ordinary $i$) or $u_0 = (F - h_K + p_0 + u_2) + a_2(K) p_2 + (D - 1 - r') u_2$ (contradicting minimal $u_0$ for $i = 2$). Two pairs would mix $h_{K-1} = 2 h_K - h_{K+1}$; hence all three pairs occur. When $r > 0$, $R(h_K) - 2\tau_{\mathrm{rev}} \notin H$; when $r = 0$, $R(h_K) - 3\tau_{\mathrm{rev}} + (D - 1) u_2 \notin H$. In both cases every target exponent of $R(h_K)$ is at most $2 w_i$ while at $h_K$ it is at least $(K - 1) w_i + 1 \ge 2 w_i + 1$, forcing $R(h_K)$ into the same run ($m \in \{K, K + 1\}$). For $K \ge 4$, subtracting $h_{K+1}$ from the sum of the three pure representations of $h_K$ and using $C = \sum u_i - \tau_{\mathrm{rev}}$ gives $F = \sum (a_i(K) - x_i) p_i + \sum (b_i(K) - 1) u_i - r u_2 + (m + 3 - 2K)\tau_{\mathrm{rev}} \in H$ (using $b_2(K) - 1 \ge r$ and $b_0(K) - 1 \ge K - 1 \ge 2K - m - 3$), contradiction.
\end{itemize}

\emph{Step 4 (Exclusion of the unique $K \ge 4$ self-paired palindrome).} By Steps~2--3, any run of length $K \ge 4$ has cross-free ends, its partner has length $\ge 3$ and (if distinct) also has cross-free ends, forcing the run to be self-paired with $R(h_1) = h_{K+1} = m^*_0 g_0$ in signed order. Returning to original increasing order ($h_i = h_0 + i\delta$, $1 \le i \le K$), this gives a cross-free run with $R(h_i) = h_{K - i}$ (so $h_0 = (a_1 + D) g_0 = m^*_0 g_0$ has $b_1 = 1$), and $h_{K+1}$ cross-free with at least one ordinary pair becoming a pure upper power, say $c_K = 1$ on $\{2, 3\}$ (after exchanging $\{2, 3\} \leftrightarrow \{4, 5\}$ if needed), so $h_{K+1} = (d_K + 1) g_3$ (excluding $g_2$ by unwrappedness) and $h_i = a_i g_0 + i g_1 = c_i g_2 + d_i g_3$ with $c_1 = K, c_K = 1$. Moreover $d_1 \ge 2$ (since $R(h_K) = h_0$ contains vertex $3$ by Step~2, whereas $d_1 = 1$ would make $h_0 = (K + 1) g_2$ exclude $g_3$ by unwrappedness) and $a_K \ge D + 1$ (otherwise $a_K \le D$ is already excluded by Proposition~\ref{prop:lw_bb} Case~2). Furthermore, $X_i := F - h_i + g_0 + g_3 = h_{K - i} - g_4 = \gamma_i g_4 + \eta_i g_5$ is exclusively supported on $\{4, 5\}$ and linear ($\gamma_i = \gamma_1 + i - 1$, $\eta_i = \eta_K + K - i$), because any outside generator in $X_i$ would create a cross-edge at $h_{K - i} \in \{h_0, \dots, h_{K - 1}\}$. By Proposition~\ref{prop:lw_bb} (Case~3, with $\{2, 3\} \leftrightarrow \{4, 5\}$ exchanged), no such palindrome exists for $K \ge 3$.

\emph{Step 5 (Final count $M_3(H) \le 8$).} Every run has length at most $3$. Having $M_3(H) \ge 9$ would require three runs of length $3$. By Steps~2--3, two distinct paired runs of length $3$ both have cross-free ends and therefore coincide; hence all three would have to be self-paired, so all three disjoint integer intervals $[a, a + 2]$ would contain the unique real midpoint $S/2$ of $t \mapsto S - t$, impossible. Therefore $M_3(H) \le 8$.
\end{proof}

\subsection{Double-Stopped (\textup{AA}) Walks ($K \le 4$), Proof of Theorem~\ref{thm:lower_weighted}, and Sharp Infinite Families}\label{subsec:lw_aa}

We now prove $K_{\mathrm{AA}}(H) \le 4$ across all three two-pair slots, completing Theorem~\ref{thm:lower_weighted}, and exhibit the infinite-in-$D$ attaining families. Let $h_1, \dots, h_K$ ($K \ge 5$) be a putative \textup{AA} two-pair walk under~\eqref{eq:lw_step}. By Proposition~\ref{prop:lw_c_axis}(1)--(2), the minimized endpoint roots and endpoint witnesses $W_1, W_K$ have the following form:
\begin{itemize}
\item On the ordinary slot $\{2, 3\} \mid \{4, 5\}$: $h_0 - g_1 = r'' g_0 + q g_1 + p g_3 + s g_5$ ($0 \le r'' < D$, minimal $q$) and $h_{K+1} - g_0 = q' g_0 + p' g_2 + s' g_4 \in \SDN$ (minimal $q' < m'_0 := \min\{m \ge 1 : m g_0 \in \langle g_2, g_4 \rangle\}$), with $p \le b_1, s \le d_1, p' \le a_K, s' \le c_K$. Here $W_1 := F - h_1 + g_1 = r_1 g_0 + \beta_3 g_3 + \varepsilon_5 g_5$ ($0 \le r_1 < D$) and $W_K := F - h_K + g_0 = \alpha'_2 g_2 + \gamma'_4 g_4$, producing reference corners $P_2 = (q, u_2, w_2) := (q, \beta_3 + p, \varepsilon_5 + s) \in \ZUP(F - \delta - r_{\mathrm{lo}} g_0)$ ($r_{\mathrm{lo}} := r'' + r_1 < D$) and $P'_2 = (q', u'_2, w'_2) := (q', \alpha'_2 + p', \gamma'_4 + s') \in \ZDN(F + \delta)$.
\item On the weighted slot $\{0, 1\} \mid \{4, 5\}$ (and $\tau$-mirror $\{0, 1\} \mid \{2, 3\}$): $h_0 - g_3 = r'' g_0 + p g_1 + q g_3 + s g_5$ ($0 \le r'' < D$, minimal $q$) and $h_{K+1} - g_2 = p' g_0 + q' g_2 + s' g_4 \in \SDN$ (minimal $q' < m'_2$), with $p \le b_1, s \le d_1, p' \le a_K, s' \le c_K$. Here $W_1 := F - h_1 + g_3 = r_1 g_0 + \beta_1 g_1 + \varepsilon_5 g_5$ ($0 \le r_1 < D$) and $W_K := F - h_K + g_2 = \alpha'_0 g_0 + \gamma'_4 g_4$ (writing $\alpha'_0 = \tilde{\alpha}'_0 D + r'_0$ with $0 \le r'_0 < D$), producing $P_2 = (u_2, q, w_2) := (\beta_1 + p, q, \varepsilon_5 + s) \in \ZUP(F - \delta - r_{\mathrm{lo}} g_0)$ ($r_{\mathrm{lo}} := r'' + r_1 < D$) and $P'_2 = (u'_2, q', w'_2) := (\alpha'_0 + p', q', \gamma'_4 + s') \in \ZDN(F + \delta)$.
\end{itemize}
In either slot, let $g_{\mathrm{abs,dn}}, g_{\mathrm{abs,up}}$ denote the absent-pair lower and upper generators ($g_0, g_1$ on $\{2, 3\} \mid \{4, 5\}$; $g_2, g_3$ on $\{0, 1\} \mid \{4, 5\}$), and write $m'_i g_i = r'_{ij} g_j + r'_{ik} g_k$ for the minimal relation of $g_i$ in $\SDN = \langle g_0, g_2, g_4 \rangle$ ($i \in \{0, 2, 4\}$). Call a corner $P^* \in \bigcup_{r=0}^{D-1} \ZUP(F - \delta - r g_0)$ (resp.\ $P'^* \in \ZDN(F + \delta)$) \emph{exceeding on the $u$-axis} (resp.\ \emph{$w$-axis}) if its first (resp.\ second) occupied coordinate strictly exceeds that of $P_2$ (resp.\ $P'_2$); call it \emph{absent-coordinate-preserving} if its absent coordinate is $\ge q$ (resp.\ $\ge q'$), and \emph{absent-coordinate-dropping} if its absent coordinate is $< q$ (resp.\ $< q'$).

\begin{proposition}[\textup{AA} Rigidity, Same-Axis Corners, Herzog Floors, and Ordering Reduction]\label{prop:lw_aa_setup}
Let $h_1, \dots, h_K$ ($K \ge 5$) be a putative \textup{AA} two-pair walk under~\eqref{eq:lw_step}. Then:
\begin{enumerate}
\item \textup{(Same-axis absent-coordinate-dropping corners)} Neither $\ZDN(F + \delta)$ nor $\bigcup_{r=0}^{D-1} \ZUP(F - \delta - r g_0)$ has an absent-coordinate-preserving exceeding corner, and both boxes must possess absent-coordinate-dropping exceeding corners along the \emph{same} occupied axis ($u$-axis or $w$-axis).
\item \textup{(Exact two-sided $W$-rigidity, Herzog floors, and $\eta_K \ge 1$)} On $\{2, 3\} \mid \{4, 5\}$: $r_1 = D - 1$, $r'' = 0$, $r_{\mathrm{lo}} = D - 1$, $W_1 = (D - 1) g_0 + \beta g_3 + \varepsilon g_5$, and $W_K = \beta g_2 + \varepsilon g_4$ with $\beta + \varepsilon = K$. On $\{0, 1\} \mid \{4, 5\}$: $r_1 = r'_0 =: r_W \in [0, D - 1]$, $W_1 = r_W g_0 + \beta g_1 + \varepsilon g_5$, and $W_K = (\beta D + r_W) g_0 + \varepsilon g_4$ with $\beta + \varepsilon = K$. On single-slice $\ZDN(F + \delta)$, the same-axis exceeding corner $P'^*$ (or $P'^{**}$ on the $w$-axis) satisfies $P'^* - P'_2 = -x' \mathbf{v}'_{\mathrm{exc}}$ ($x' \ge 1$), where $\mathbf{v}'_{\mathrm{exc}}$ is the minimal Herzog vector of the exceeding lower generator in $\SDN$ (as in Section~\ref{sec:prelim}, with both off-axis entries $r'_{ij}, r'_{ik} \ge 1$), the exceeding walk pair satisfies $b_1 \ge 2$ (for $u$-axis) or $d_1 \ge 2$ (for $w$-axis), the sharp lower-box floors hold:
\begin{align}
m'_2 &\ge a_1 + 1 + \min\bigl(b_1 + \beta,\; r'_{24} + \lceil r'_{20}/D \rceil\bigr) && (\text{on } \{2, 3\} \mid \{4, 5\},\; u\text{-axis}), \label{eq:lw_m2_floor}\\
m'_0 &\ge a_1 + 1 + D \cdot \min\bigl(b_1 + \beta,\; r'_{02} + r'_{04}\bigr) && (\text{on } \{0, 1\} \mid \{4, 5\},\; u\text{-axis}), \label{eq:lw_m0_floor}\\
m'_4 &\ge c_1 + 1 + \min\bigl(d_1 + \varepsilon,\; r'_{42} + \lfloor (r'_{40} + r_W)/D \rfloor\bigr) && (\text{on } \{0, 1\} \mid \{4, 5\},\; w\text{-axis}), \label{eq:lw_m4_floor}
\end{align}
(here and in all $\min(\cdot, \cdot)$ floors below, we refer to the first argument of $\min$ as \emph{Branch~1} and the second argument as \emph{Branch~2}), and $\eta_K \ge 1$ unconditionally in every slot.
\item \textup{(Unique surviving generator ordering)} The three integers $D g_0, g_2, g_4$ are pairwise distinct, and the largest of $\{D g_0, g_2, g_4\}$ must be the lower generator of the \emph{non-exceeding} occupied pair:
\begin{itemize}
\item on $\{2, 3\} \mid \{4, 5\}$ (taking the $u$-axis $\{2, 3\}$ to be exceeding by symmetry): $g_4 > \max(D g_0, g_2)$;
\item on $\{0, 1\} \mid \{4, 5\}$ with $u$-axis $\{0, 1\}$ exceeding: $g_4 > \max(D g_0, g_2)$;
\item on $\{0, 1\} \mid \{4, 5\}$ with $w$-axis $\{4, 5\}$ exceeding: $D g_0 > \max(g_2, g_4)$.
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~First, set $A_{\mathrm{mat}} := a_K - p' \ge 0$ and $C_{\mathrm{mat}} := c_K - s' \ge 0$. On $\{2, 3\} \mid \{4, 5\}$, substituting $h_K = 2 h_K - (h_{K+1} - \delta)$ into $F = h_K + X_{K-2} - 2\delta - g_2 - g_5$ and converting one $g_3 = g_2 + \delta$ yields
\[
F = (\gamma_{K-2} - q' - 1) g_0 + \eta_{K-2} g_1 + A_{\mathrm{mat}} g_2 + (b_K - 1) g_3 + C_{\mathrm{mat}} g_4 + (d_K - 1) g_5,
\]
forcing $q' \ge \gamma_{K-2} \ge 2 D$, hence $h_{K+1} + \delta = (q' + 1 - D) g_0 + g_1 + p' g_2 + s' g_4 \in H$. On $\{0, 1\} \mid \{4, 5\}$, converting $(K - 3)$ copies of $g_3 = g_2 + \delta$ in~\eqref{eq:lw_ba_master} gives $F = (A_{\mathrm{mat}} + D - 1) g_0 + (b_K - 1) g_1 + (\gamma_K - 3 - q') g_2 + (\eta_K + 2) g_3 + C_{\mathrm{mat}} g_4 + (d_K - 1) g_5$, forcing $q' \ge \gamma_K - 2$, while $h_{K+1} + \delta = (h_{K+1} - g_2) + g_3 \in H$. In both slots, testing $W_1 - (K + 1)\delta = F - (h_{K+1} - g_{\mathrm{abs,dn}} - (D - 1)\mathbf{1}_{\{2,3\}\mid\{4,5\}} g_0) \notin H$ and $W_K + (K + 1)\delta \notin H$ gives $\beta_3 + \varepsilon_5 \le K$ and $\alpha'_2 + \gamma'_4 \le K$ on $\{2, 3\} \mid \{4, 5\}$, and $\beta_1 + \varepsilon_5 \le K$ and $\tilde{\alpha}'_0 + \gamma'_4 \le K$ on $\{0, 1\} \mid \{4, 5\}$.

On $\ZDN(F + \delta)$, suppose a corner $P'^*$ exceeds $P'_2$ on one occupied axis with absent coordinate $v'^* \ge q'$. By minimality of $q'$, the opposite occupied coordinate must drop strictly, by at most $c_1 + 1$ (or $a_1 + 2D - 1$ on $u'$ of $\{0, 1\} \mid \{4, 5\}$); substituting the resulting relation into $h_1$ (or into $h_0$ when the drop equals $c_1 + 1$ or $a_1 + D$, which contradicts $W_{\mathrm{DN}}(0, a_1 + 1, 0) \in H$ or $W_{\mathrm{DN}}(a_1 + D, 0, 0) \in H$ via $h_0 - \delta \in H$) mixes $h_1$ or decomposes minimal $g_1$ or $g_4$. On $\bigcup_r \ZUP(F - \delta - r g_0)$, suppose $P^*$ on slice $r^*$ exceeds $P_2$ on one occupied axis with $v^* \ge q$. If the opposite coordinate is $\ge$ that of $P_2$, then $r^* < r_{\mathrm{lo}}$ and $(r_{\mathrm{lo}} - r^*) g_0$ equals a positive upper sum, contradicting $X_K \in S_{01}$ (on $\{2, 3\} \mid \{4, 5\}$) or $g_1 > D g_0$ / $a_1 > D$ (on $\{0, 1\} \mid \{4, 5\}$). If the opposite coordinate drops strictly by $d_0 \ge 1$ (say $d_0 := w_2 - w^* \in [1, d_K + 1]$ on $u$-axis; the $w$-axis drop $b_0 := u_2 - u^* \in [1, b_K + 1]$ on $\{0, 1\} \mid \{4, 5\}$ is identical): note $d_0 = d_K + 1$ with $c_K = 1$ puts $h_{K+1} + \delta$ inside $F$ at $P_2$, impossible, so either $d_0 \le d_K$ or ($d_0 = d_K + 1, c_K \ge 2$). When $r^* \ge r_{\mathrm{lo}}$, $d_0 g_5 = (r^* - r_{\mathrm{lo}}) g_0 + (u^* - u_2) g_{\mathrm{up},1} + (v^* - q) g_{\mathrm{abs,up}}$ substitutes directly into $h_K = c_K g_4 + d_K g_5$ (converting one $g_{\mathrm{up},1} - \delta = g_{\mathrm{dn},1}$ if $d_0 = d_K + 1, c_K \ge 2$), creating a cross-edge at $h_K$. When $r^* < r_{\mathrm{lo}}$ ($\mu := r_{\mathrm{lo}} - r^* \in [1, D - 1]$), $\mu g_0 + d_0 g_5 = (u^* - u_2) g_{\mathrm{up},1} + (v^* - q) g_{\mathrm{abs,up}}$ substitutes into $F + g_3 = (c_K - 1) g_4 + d_K g_5 + \gamma_K g_0 + \eta_K g_1$ on $\{2, 3\} \mid \{4, 5\}$ (giving $F \in H$ or minimal $g_3$), and on $\{0, 1\} \mid \{4, 5\}$ converts $g_1 = D g_0 + \delta$ and $g_5 - \delta = g_4$ to give $g_4 + (d_0 - 1) g_5 = (D - \mu) g_0 + (u^* - u_2 - 1) g_1 + (v^* - q) g_3$ into $h_K$, creating a cross-edge.

By unwrappedness of $h_K$ and $h_1$, the pure-axis tests $(0, b_K - 1, 0), (0, 0, d_K - 1) \in \DUP$ and $(0, a_1 - 1, 0), (0, 0, c_1 - 1) \in \DDN$ (on $\{2, 3\} \mid \{4, 5\}$) and $(b_K - 1, 0, 0), (0, 0, d_K - 1) \in \DUP$ and $(a_1 - D, 0, 0), (0, 0, c_1 - 1) \in \DDN$ (on $\{0, 1\} \mid \{4, 5\}$) must each be covered by a corner. If either $P_2$ or $P'_2$ covered both pure-axis tests on its side, we would obtain $2K - 4 \le K \implies K \le 4$. Moreover, mixed-axis coverage is impossible: if UP has no $u$-exceeding corner and DOWN has no $w'$-exceeding corner, then $\beta_3 \ge K - 2$ (so $\varepsilon_5 \le 2$) and $\gamma'_4 \ge K - 2$ (so $\alpha'_2 \le 2$; or $\tilde{\alpha}'_0 \le 2$ on $\{0, 1\} \mid \{4, 5\}$); expanding $W_1 - W_K$ expresses $(\beta_3 - \alpha'_2) g_2$ (resp.\ $(r_1 + \beta_1 D - \alpha'_0) g_0$) as a positive $\{g_4, g_5\}$-sum (plus $(D - 1 - r_1) g_0$ on $\{2, 3\} \mid \{4, 5\}$) that substitutes into $h_1$ (or $h_2$ if $d_1 = 1, K - \beta_1 - \varepsilon_5 = 2$), mixing the occupied pairs. Symmetrically, UP having no $w$-exceeding corner and DOWN having no $u'$-exceeding corner expresses $(\varepsilon_5 - \gamma'_4) g_4$ as a positive $\{g_0, g_1\}$-sum fitting in $h_1$. Hence both boxes possess absent-coordinate-dropping exceeding corners along the same occupied axis.

(2)~Expanding $W_1 - W_K$ gives, with $t' := K - \beta_3 - \varepsilon_5 \in [0, K]$ and $\rho_1 := D - 1 - r_1 \in [0, D - 1]$ on $\{2, 3\} \mid \{4, 5\}$,
\[
(\beta_3 - \alpha'_2) g_2 + (\varepsilon_5 - \gamma'_4) g_4 \;=\; \rho_1 g_0 + t'\delta,
\]
and, with $t' := K - \beta_1 - \varepsilon_5 \in [0, K]$, $D_0 := (\beta_1 - \tilde{\alpha}'_0) D + (r_1 - r'_0)$, and $D_4 := \varepsilon_5 - \gamma'_4$ on $\{0, 1\} \mid \{4, 5\}$,
\[
D_0 g_0 + D_4 g_4 \;=\; t'\delta.
\]
We exclude every sign pattern other than all-zero:
\begin{itemize}
\item If both left-hand coefficients are $\le 0$: $\text{LHS} \le 0 \le \text{RHS}$ forces all terms to vanish, yielding the claimed equalities ($\beta + \varepsilon = K$, $r_1 = D - 1, r'' = 0$ on $\{2, 3\} \mid \{4, 5\}$; $r_1 = r'_0 =: r_W$ on $\{0, 1\} \mid \{4, 5\}$).
\item If both left-hand coefficients are $\ge 0$ with at least one strict: on $\{2, 3\} \mid \{4, 5\}$, $t' < K$ and $\gamma_K \ge 3D > \rho_1$ put $(\beta_3 - \alpha'_2) g_2 + (\varepsilon_5 - \gamma'_4) g_4$ into $X_{K - t'} = X_K + t'\delta \in S_{01}$, contradiction; on $\{0, 1\} \mid \{4, 5\}$, $t' \ge 1$, so $1 \le t' \le K - 1$ puts $D_0 g_0 + D_4 g_4$ into $h_{1 + t'} = h_1 + t'\delta$ (creating a cross-edge) while $t' = K$ gives $h_K = (h_0 - g_3) + g_3 + D_0 g_0 \implies h_K - g_3 \in H$.
\item If the two left-hand coefficients have opposite signs: say $\beta_3 > \alpha'_2, \varepsilon_5 < \gamma'_4$ on $\{2, 3\} \mid \{4, 5\}$ (mirror by $\tau$). Writing $(\beta_3 - \alpha'_2) g_2 = \rho_1 g_0 + (\gamma'_4 - \varepsilon_5) g_4 + t'\delta$: if $\gamma'_4 - \varepsilon_5 \ge t'$, converting $t'$ copies of $g_4 + \delta = g_5$ substitutes $(\beta_3 - \alpha'_2) g_2$ into $h_1$ (as $\beta_3 - \alpha'_2 \le K \le a_1$), mixing $(3, 4)$ or $(3, 5)$; if $\gamma'_4 - \varepsilon_5 < t'$, setting $u := t' - (\gamma'_4 - \varepsilon_5) \in [1, K - 2]$ substitutes into $F + g_2 + g_5 = h_{K - u} + X_K + u\delta$ to yield $F \in H$. On $\{0, 1\} \mid \{4, 5\}$, when $D_0 > 0, D_4 < 0$ ($E_4 := -D_4 \ge 1$), $E_4 \ge t'$ substitutes $D_0 g_0 = (E_4 - t') g_4 + t' g_5$ into $h_1$ (using $g_1 = D g_0 + \delta$ when $D_0 > a_1$), while $E_4 < t'$ substitutes $D_0 g_0 = E_4 g_5 + (t' - E_4)\delta$ into $h_K = h_{K - (t' - E_4)} + (t' - E_4)\delta$ to mix $(0, 4)$; symmetrically when $D_0 < 0, D_4 > 0$, substituting $D_4 g_4$ into $h_1$ or $h_K$ mixes $\{0, 1\}$ with $\{4, 5\}$.
\end{itemize}

For the single-slice $\ZDN(F + \delta)$ Herzog lock: let $P'^*$ (or $P'^{**}$ on the $w$-axis) be the absent-coordinate-dropping exceeding corner. Minimality of $q'$ forces the opposite occupied coordinate to drop strictly as well, and purity of $h_1$ (together with $W_{\mathrm{DN}}(0, 0, c_1 + 1) \in H$ when $d_1 = 1$, or $W_{\mathrm{DN}}(a_1 + D, 0, 0) \in H$ when $b_1 = 1$) bounds that opposite drop strictly below the minimal relation $m'_{\mathrm{opp}}$ of the opposite generator in $\SDN$. Applying elementary three-generator subtraction in $\SDN = \langle g_0, g_2, g_4 \rangle$ (repeatedly subtracting the minimal relation $\mathbf{v}'_{\mathrm{exc}}$ of the exceeding lower generator until the exceeding coordinate reaches $0$, valid in both CI and non-CI $\SDN$ because both off-axis drops lie strictly below their respective minimal relations) gives $P'^* - P'_2 = -x' \mathbf{v}'_{\mathrm{exc}}$ with $x' \ge 1$ and both off-axis relation entries $r'_{ij}, r'_{ik} \ge 1$.

Now we prove $b_1 \ge 2$ (resp.\ $d_1 \ge 2$) and the three floors~\eqref{eq:lw_m2_floor}--\eqref{eq:lw_m4_floor}:
\begin{itemize}
\item On $\{2, 3\} \mid \{4, 5\}$ ($u$-axis): purity of $h_1$ forces $m'_2 \ge a_1 + 1$. If $b_1 = 1$, then $h_0 = (a_1 + 1) g_2$ gives $W_{\mathrm{DN}}(0, a_1 + 1, 0) = (h_0 - g_1) + D g_0 \in H$, contradicting $u'^* \ge m'_2 \ge a_1 + 1$; hence $b_1 \ge 2$. If $k := m'_2 - a_1 \in [1, \min(b_1 + \beta, r'_{24} + \lceil r'_{20}/D \rceil)]$, pick $1 \le k_0 \le \lceil r'_{20}/D \rceil$ and $0 \le k_4 \le r'_{24}$ with $k_0 + k_4 = k$; converting $k$ copies of $g_3 = g_2 + \delta$ in $F + g_1 = (D - 1) g_0 + a_1 g_2 + (b_1 + \beta) g_3 + \varepsilon g_5$, substituting $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4$, converting $k_0$ copies of $D g_0 + \delta = g_1$ (valid since $\lfloor (D - 1 + r'_{20})/D \rfloor = \lceil r'_{20}/D \rceil \ge k_0 \ge 1$) and $k_4$ copies of $g_4 + \delta = g_5$, and canceling $g_1$ yields $F \in H$. This proves~\eqref{eq:lw_m2_floor}.
\item On $\{0, 1\} \mid \{4, 5\}$ ($u$-axis): purity of $h_1$ forces $m'_0 \ge a_1 + 1$. If $m'_0 \le a_1 + D \cdot \min(b_1 + \beta, r'_{02} + r'_{04})$, set $k := \lceil (m'_0 - a_1)/D \rceil$ and pick $1 \le k_2 \le r'_{02}, 0 \le k_4 \le r'_{04}$ with $k_2 + k_4 = k$; substituting $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ into $F + g_3 = (a_1 + r_W) g_0 + (b_1 + \beta) g_1 + \varepsilon g_5$ (converting $k$ copies of $g_1 = D g_0 + \delta$, $k_2$ copies of $g_2 + \delta = g_3$, and $k_4$ copies of $g_4 + \delta = g_5$) yields $F \in H$. This proves~\eqref{eq:lw_m0_floor}; in particular $m'_0 \ge a_1 + D + 1$, which excludes $b_1 = 1$ (since $h_0 = (a_1 + D) g_0$ gives $W_{\mathrm{DN}}(a_1 + D, 0, 0) \in H$), forcing $b_1 \ge 2$ and $m'_0 \ge a_1 + 2D + 1$.
\item On $\{0, 1\} \mid \{4, 5\}$ ($w$-axis): purity of $h_1$ forces $m'_4 \ge c_1 + 1$; substituting $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2$ into $F + g_3 = r_W g_0 + \beta g_1 + c_1 g_4 + (d_1 + \varepsilon) g_5$ with $1 \le k_2 \le r'_{42}$ and $0 \le k_0 \le \lfloor (r'_{40} + r_W)/D \rfloor$ proves~\eqref{eq:lw_m4_floor}; in particular $m'_4 \ge c_1 + 2$ (as $r'_{42} \ge 1$), excluding $d_1 = 1$ (since $W_{\mathrm{DN}}(0, 0, c_1 + 1) \in H$) and forcing $d_1 \ge 2$.
\end{itemize}

Next suppose $\eta_K = 0$. Comparing $P'_2$ with $F + \delta = X_K + h_K - g_{\mathrm{dn},1} - g_{\mathrm{dn},2}$ forces $q' \le \gamma_K - 1$. Set $A_{\mathrm{mat}} := a_K - p' \ge 0$, $C_{\mathrm{mat}} := c_K - s' \ge 0$, and $r_0 := \gamma_K - q' - 1 \ge 0$. On $\{2, 3\} \mid \{4, 5\}$, substituting $h_K = A_{\mathrm{mat}} g_2 + b_K g_3 + C_{\mathrm{mat}} g_4 + d_K g_5 - (q' + 1) g_0 + \delta$ into $F = h_K + \gamma_K g_0 - g_2 - g_5 = h_K + \gamma_K g_0 - g_3 - g_4$ forces $A_{\mathrm{mat}} + C_{\mathrm{mat}} \le 1$, and equating $h_0 = (F - \delta) - W_1 + g_1 = (a_1 + 1) g_2 + (b_1 - 1) g_3$ yields:
\begin{itemize}
\item if $(A_{\mathrm{mat}}, C_{\mathrm{mat}}) = (0, 1)$: $(a_1 + 1) g_2 - \delta = (r_0 + 1) g_0 + (\varepsilon - 1) g_3 + (d_1 + \beta - 1) g_5 \in H$ when $\varepsilon \ge 1$ (contradicting $u'^* \ge m'_2 \ge a_1 + 1$), or $(a_1 + 2) g_2 - \delta \in H$ when $\varepsilon = 0$ (contradicting $u'^* \ge a_K + K + m'_2 \ge 2 a_1 + 2$);
\item if $(A_{\mathrm{mat}}, C_{\mathrm{mat}}) = (1, 0)$: $(a_1 + 1) g_2 - \delta \in H$ when $d_1 + \beta \ge 2$, while at $\beta = 0, d_1 = 1$ we get $(0, a_1, 1) \in \IDN$, forcing $w'^* = 0$ and $x' r'_{24} = c_1 + 1$, whence substituting $(c_1 + 1) g_4 = h_0$ into $x' m'_2 g_2$ gives $(x' m'_2 - a_1 - 2) g_2 - \delta \in H$, contradicting $u'^* \ge x' m'_2$;
\item if $(A_{\mathrm{mat}}, C_{\mathrm{mat}}) = (0, 0)$: $p' = a_K \ge 1$ gives $u'^* \ge a_1 + 2$, contradicted by $(a_1 + 2) g_2 - \delta \in H$ (when $\varepsilon \ge 1, d_1 + \beta \ge 2$), $(a_1 + 3) g_2 - \delta \in H$ (when $\varepsilon = 0$), or $(0, a_1 + 1, 1) \in \IDN$ (when $\beta = 0, d_1 = 1$, killed identically).
\end{itemize}
On $\{0, 1\} \mid \{4, 5\}$, the exact same substitutions into $F = h_K + \gamma_K g_2 - g_0 - g_5 = h_K + \gamma_K g_2 + (D - 1) g_0 - g_1 - g_4$ leave either $q' = \gamma_K - 2$ with $A_{\mathrm{mat}} = C_{\mathrm{mat}} = 0$ or $q' = \gamma_K - 1$ with $(A_{\mathrm{mat}}, C_{\mathrm{mat}}) = (0, 1)$ or $(C_{\mathrm{mat}} = 0, 0 \le A_{\mathrm{mat}} \le D)$, and equating with $h_0 = (a_1 + D) g_0 + (b_1 - 1) g_1$ (on $u$-axis, contradicting $u'^* \ge m'_0 \ge a_1 + 2D + 1$) or $h_0 = (c_1 + 1) g_4 + (d_1 - 1) g_5$ (on $w$-axis, contradicting $w'^{**} \ge m'_4 \ge c_1 + 2$) yields the identical $\IDN$ contradictions. Hence $\eta_K \ge 1$ in every slot.

(3)~The three integers $D g_0, g_2, g_4$ are pairwise distinct (any equality makes two of $g_1, g_3, g_5$ equal). We exclude the two non-surviving orderings:
\begin{itemize}
\item \emph{Exceeding-axis lower generator is largest:} If $g_2 > \max(D g_0, g_4)$ on $\{2, 3\} \mid \{4, 5\}$ ($u$-axis), then $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4 < (\lceil r'_{20}/D \rceil + r'_{24}) g_2$ gives $\lceil r'_{20}/D \rceil + r'_{24} \ge m'_2 + 1$, so~\eqref{eq:lw_m2_floor} forces $m'_2 \ge a_1 + b_1 + \beta + 1 \ge a_1 + b_1 + 1$. Yet on $h_0 = (a_1 + 1) g_2 + (b_1 - 1) g_3 = (q + 1) g_1 + p g_3 + s g_5$ ($g_3 > g_1, g_5$), having $p = b_1$ gives $a_1 g_2 - \delta \in H$ (contradicting $u'^* \ge a_1 + 1$), while $p \le b_1 - 1$ gives $b_1 - p \le q + 1 + s$, so subtracting $(b_1 - p)\delta$ gives $(a_1 + b_1 - p) g_2 - \delta \in H$, forcing $m'_2 \le u'^* \le a_1 + b_1 - 1$, contradiction. Identically on $\{0, 1\} \mid \{4, 5\}$: $D g_0 > \max(g_2, g_4)$ on the $u$-axis forces $m'_0 \ge a_1 + b_1 D + 1$ via~\eqref{eq:lw_m0_floor} whereas $h_0$ gives $(a_1 + (b_1 - p) D - r'') g_0 - \delta \in H$; and $g_4 > \max(D g_0, g_2)$ on the $w$-axis forces $m'_4 \ge c_1 + d_1 + 1$ via~\eqref{eq:lw_m4_floor} whereas $h_0$ gives $(c_1 + d_1 - s) g_4 - \delta \in H$.
\item \emph{Absent-pair lower generator is largest:}
  \begin{itemize}
  \item On $\{2, 3\} \mid \{4, 5\}$ with $D g_0 > \max(g_2, g_4)$: from $X_K + g_0 - \delta = W_K + g_2 + g_4 = (\beta + 1) g_2 + (\varepsilon + 1) g_4$, converting one $g_1 - \delta = D g_0$ gives
  \[
  (\gamma_1 + K D + 1) g_0 + (\eta_K - 1) g_1 \;=\; (\beta + 1) g_2 + (\varepsilon + 1) g_4 \;<\; (K + 2)(D g_0),
  \]
  forcing $\eta_K \in \{1, 2\}$. If $\eta_K = 1$, set $M_0 := \gamma_1 + K D + 1$; then $M_0 g_0 = (\beta + 1) g_2 + (\varepsilon + 1) g_4 \in \langle g_2, g_4 \rangle$, so $r'_{20} \le q' < m'_0 \le M_0$. Adding $M_0 g_0$ and $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4$ gives $(M_0 - r'_{20}) g_0 + (m'_2 - \beta - 1) g_2 = (r'_{24} + \varepsilon + 1) g_4$, which forces $k := r'_{24} + \varepsilon + 1 - c_1 \in [1, d_1 + \varepsilon]$ (purity of $h_1$; for the upper bound: if $d_1 \ge 2$ use $r'_{24} \le w'_2 \le \varepsilon + s' \le c_1 - \beta + 1$, while if $d_1 = 1$ then $h_0 - \delta = (c_1 + 1) g_4 - \delta \in H$ since $b_1 \ge 2$, so $r'_{24} \le w'_2 \le c_1$) and substitutes into $F = c_1 g_4 + (d_1 + \varepsilon) g_5 + \beta g_3 - g_0 - \delta$ to yield $F = (M_0 - r'_{20} - 1) g_0 + (m'_2 - \beta - k) g_2 + (\beta + k - 1) g_3 + (d_1 + \varepsilon - k) g_5 \in H$. If $\eta_K = 2$ (so $0 \le \gamma_1 \le D - 2$), set $M_0 := \gamma_1 + 1 + (K + 1) D$; from $X_K + g_0 - \delta$ and $X_1 + g_1 + \delta = (D - 1) g_0 + (\beta + 1) g_3 + (\varepsilon + 1) g_5$ we get
  \[
  M_0 g_0 + \delta = (\beta + 1) g_2 + (\varepsilon + 1) g_4, \qquad
  (K + 2) g_1 + \delta = (D - 1 - \gamma_1) g_0 + (\beta + 1) g_3 + (\varepsilon + 1) g_5.
  \]
  If $r'_{20} \le M_0 - 1$, adding the first identity to $m'_2 g_2$ gives $F \in H$ exactly as for $\eta_K = 1$. If $r'_{20} \ge M_0$, the second identity gives $(K + 2) g_1 + \delta \in H$, forcing $q \le K$ ($q = K + 1$ puts $g_0$ in $h_1$). Let $P^* = (v^*, u^*, w^*) \in \ZUP(F - \delta - r^* g_0)$ be the $u$-exceeding UP corner, with $\mu := D - 1 - r^* \in [0, D - 1]$, $M_u := u^* - u_2 \ge 1$, $R_{31} := q - v^* \in [1, K]$, and $R_{35} := w_2 - w^*$. If $w^* \ge w_2$ (so $S := -R_{35} \ge 0$), then $\mu g_0 + R_{31} g_1 = M_u g_3 + S g_5 < (M_u + S) g_1$ forces $M_u + S \ge R_{31} + 1$, whence subtracting $(R_{31} + 1)\delta$ gives $(\mu + R_{31} D) g_0 - \delta \in H$ and $q' < \mu + R_{31} D \le (K + 1) D - 1 < M_0 \le r'_{20} \le q'$, contradiction. If $w^* < w_2$ ($R_{35} \ge 1$), purity of $h_K$ forces $M_u \ge b_K + 1$; set $C_0 := D - 1 - \gamma_1 + \mu \in [1, 2D - 2]$, $j := \lfloor C_0 / D \rfloor + 1 \in \{1, 2\}$, and $n := R_{35} + \varepsilon + 1$. Adding $(K + 2) g_1 + \delta$ to the corner relation $M_u g_3 = \mu g_0 + R_{31} g_1 + R_{35} g_5$ gives $(K + 2 - R_{31}) g_1 + (M_u - \beta - 1) g_3 + \delta = C_0 g_0 + n g_5$. If $c_K = 1$, $\beta = 0$, and $R_{35} = d_K + 1$, then $R_{35} g_5 = h_{K+1}$, and $h_{K+1} + \delta \in H$ because $h_{K+1} - g_0$ contains $q' g_0$ with $q' \ge r'_{20} \ge M_0 > D$; hence $M_u g_3 + \delta \in H$, contradicting $M_u \le u^*$ (the point $(0, M_u, 0)$ lies below the UP corner $P^*$). Otherwise set $N := \max(j + 1,\, n - d_K)$, $k := \max(0,\, n - d_K,\, N - \beta)$, $m := N - k$, and $L := N - j - 1$; then $0 \le m \le \beta$, $0 \le k \le c_K + \varepsilon$, and $0 \le L \le M_u - \beta - 1$ (indeed $n - d_K = R_{35} - \beta - d_1 + 2 \le \varepsilon - \beta + 2$ since $R_{35} \le w_2 \le \varepsilon + d_1$, and $M_u \ge b_K + 1 \ge K + 2$), and combining with $F + g_0 = \beta g_2 + (c_K + \varepsilon) g_4 + d_K g_5$ gives $F = (\beta - m) g_2 + m g_3 + (c_K + \varepsilon - k) g_4 + (d_K + k - n) g_5 + (K + 2 - R_{31} - j) g_1 + (j D - C_0 - 1) g_0 + (M_u - \beta - 1 - L) g_3 + L g_2 \in H$, a contradiction.
  \item On $\{0, 1\} \mid \{4, 5\}$ with $g_2 > \max(D g_0, g_4)$: from $X_K + g_2 - \delta = (\beta D + r_W + 1) g_0 + (\varepsilon + 1) g_4$, converting one $g_3 - \delta = g_2$ gives $(\gamma_K + 2) g_2 + (\eta_K - 1) g_3 < (K + 2) g_2$, forcing $\gamma_1 = 0$, $\eta_K = 1$, and $(K + 1) g_2 = (\beta D + r_W + 1) g_0 + (\varepsilon + 1) g_4 \in \langle g_0, g_4 \rangle$, so $q' < m'_2 \le K + 1$. On the $u$-axis, adding $(K + 1) g_2$ to $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ substitutes $(r'_{04} + \varepsilon + 1) g_4$ into $F + g_3 = r_W g_0 + \beta g_1 + c_1 g_4 + (d_1 + \varepsilon) g_5$ (converting $k := r'_{04} + \varepsilon + 1 - c_1 \in [1, d_1 + \varepsilon]$ copies of $g_5 = g_4 + \delta$---for the upper bound: if $d_1 \ge 2$ use $r'_{04} \le w'_2 \le c_1 - \beta + 1$, while if $d_1 = 1$ then $h_0 - \delta = (c_1 + 1) g_4 - \delta \in H$ since $b_1 \ge 2$, so $r'_{04} \le w'_2 \le c_1$---one $g_2 + \delta = g_3$, and $k - 1$ copies of $D g_0 + \delta = g_1$) to give $F \in H$. On the $w$-axis, adding $(K + 1) g_2$ to $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2$ substitutes $R_0 g_0 := (r'_{40} + \beta D + r_W + 1) g_0$ into $F + g_3 = (a_1 + r_W) g_0 + (b_1 + \beta) g_1 + \varepsilon g_5$ (converting $k := \max(1, \lceil (R_0 - a_1 - r_W)/D \rceil) \in [1, b_1 + \beta]$ copies of $g_1 = D g_0 + \delta$---for the upper bound: if $b_1 \ge 2$ use $r'_{40} \le u'_2 \le \beta D + r_W + a_K$ with $a_K = a_1 - (K - 1) D$, giving $k \le 2\beta - K + 2 \le b_1 + \beta$, while if $b_1 = 1$ then $h_0 - \delta = (a_1 + D) g_0 - \delta \in H$ since $d_1 \ge 2$, so $r'_{40} \le u'_2 \le a_1 + D - 1$ and $k \le \beta + 1 = b_1 + \beta$---one $g_2 + \delta = g_3$, and $k - 1$ copies of $g_4 + \delta = g_5$) to give $F \in H$. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

To close all three surviving configurations of Proposition~\ref{prop:lw_aa_setup}(3) ($K \ge 5$), we fix the dual walk parameters and exact dual zero-sum identities from Proposition~\ref{prop:lw_aa_setup}(2) for each flavor:
\begin{itemize}
\item \emph{Regime~I ($\{2, 3\} \mid \{4, 5\}$, $u$-axis $\{2, 3\}$ exceeding, $g_4 > \max(D g_0, g_2)$):} Set $A := \gamma_K + D + 1$, $B := \eta_K - 1 \ge 0$, $A' := \gamma_1 - 2D + 1$, $B' := \eta_1 + 2 = B + K + 2$, and common weight $W_X := A + B D = A' + B' D$, with dual zero-sum expressions
\begin{align*}
\mathcal{E}_{\mathrm{DN}} &:= (\beta + 1) g_2 + (\varepsilon + 1) g_4 - A g_0 - B g_1 = 0,\\
\mathcal{E}_{\mathrm{UP}} &:= (\beta + 1) g_3 + (\varepsilon + 1) g_5 - A' g_0 - B' g_1 = 0.
\end{align*}
\item \emph{Regime~II-U ($\{0, 1\} \mid \{4, 5\}$, $u$-axis $\{0, 1\}$ exceeding, $g_4 > \max(D g_0, g_2)$):} Set $A := \gamma_K + 2$, $B := \eta_K - 1 \ge 0$, $A'_0 := \gamma_1$, $B'_0 := \eta_1 + 1 = B + K + 1$, $B' := \eta_1 + 2$, and common weight $W_{X'} := A + B = A'_0 + B'_0$, with dual zero-sum expressions
\begin{align*}
\mathcal{E}'_{\mathrm{DN}} &:= (\beta D + r_W + 1) g_0 + (\varepsilon + 1) g_4 - A g_2 - B g_3 = 0,\\
\mathcal{E}'_{\mathrm{UP}} &:= (r_W + 1) g_0 + \beta g_1 + (\varepsilon + 1) g_5 - A'_0 g_2 - B'_0 g_3 = 0.
\end{align*}
\item \emph{Regime~II-W ($\{0, 1\} \mid \{4, 5\}$, $w$-axis $\{4, 5\}$ exceeding, $D g_0 > \max(g_2, g_4)$):} Same $A, B, A'_0, B'_0, B', W_{X'}$ and $\mathcal{E}'_{\mathrm{DN}} = 0, \mathcal{E}'_{\mathrm{UP}} = 0$ as Regime~II-U, with $\{4, 5\}$ rather than $\{0, 1\}$ as the exceeding axis (keeping $\beta$ on $\{0, 1\}$ and $\varepsilon$ on $\{4, 5\}$ inside $\mathcal{E}'_{\mathrm{DN}}, \mathcal{E}'_{\mathrm{UP}}$).
\end{itemize}
For quick reference across Lemmas~\ref{lem:lw_aa_stage12}--\ref{lem:lw_aa_stage4} below:
\begin{center}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning (Lemmas~\ref{lem:lw_aa_stage12}--\ref{lem:lw_aa_stage4})} & \textbf{Symbol} & \textbf{Meaning} \\
\midrule
$\beta, \varepsilon$ & $W_1, W_K$ weights ($\beta + \varepsilon = K$) & $r_W, r'', r_{\mathrm{lo}}$ & $g_0$-remainders ($r_{\mathrm{lo}} = r'' + r_W < D$) \\
$P_2, P'_2$ & UP/DOWN reference corners (absent coords $q, q'$) & $P^\dagger, P^{\dagger\dagger}$ & step-down UP corner (slice $r^\dagger$ or $r^{\dagger\dagger}$) \\
$m'_j, r'_{jk}$ & minimal $\SDN$-relation of exceeding generator $g_j$ & $M_u^\dagger, M_1^\dagger, M_5^{\dagger\dagger}$ & UP corner excess over $P_2$ on exceeding axis \\
$R_{ij}^\dagger, R_{ij}^{\dagger\dagger}$ & UP corner drops from $P_2$ on non-exceeding axes & $W_X, W_{X'}$ & dual relation weights ($A + B D$ or $A + B$) \\
$\Delta_{\mathrm{UP}}, \Delta'_{\mathrm{DN}}$ & signed excesses partitioning Half~1 vs.\ Half~2 & $r, r'; r_{\mathrm{up}}, z$ & quotients by $W_X$ or $W_{X'}$ (Lemmas~\ref{lem:lw_aa_stage3}--\ref{lem:lw_aa_stage4}) \\
\bottomrule
\end{tabular}
\end{center}
\noindent We break the closure into three modular lemmas (Stages~1--2, Stage~3, Stage~4), writing out Regime~I in full alongside the explicit bounds and displayed $F \in H$ identities for Regimes~II-U and~II-W.

\begin{lemma}[Lower-Weighted \textup{AA} Stages~1--2: Collapse, Step-Down Floors, Dichotomy, and Branch-1 Ceilings]\label{lem:lw_aa_stage12}
In each of the three surviving configurations of Proposition~\ref{prop:lw_aa_setup}(3) ($K \ge 5$):
\begin{enumerate}
\item \textup{(Collapse and step-down UP floor)} The non-exceeding axis collapses ($c_K + \beta \le s' + 2, \beta \le 2, \varepsilon \ge 3$ in Regimes~I and~II-U; $(a_K - p') + (\varepsilon - 2) D \le r_W, \varepsilon \le 2, \beta \ge 3$ in Regime~II-W), $B \ge 1$, $\min(p', s') = 0$, and the UP box admits a step-down corner $P^\dagger = (v^\dagger, u^\dagger, w^\dagger)$ (Regime~I) or $(u^\dagger, v^\dagger, w^\dagger)$ (Regime~II-U) on slice $r^\dagger$ with $w^\dagger \le \varepsilon$---setting $M_u^\dagger := u^\dagger - u_2 \ge 1$, $R_{31}^\dagger := q - v^\dagger$, $R_{35}^\dagger := w_2 - w^\dagger$ (Regime~I) and $M_1^\dagger := u^\dagger - u_2 \ge 1$, $R_{13}^\dagger := q - v^\dagger$, $R_{15}^\dagger := w_2 - w^\dagger$ (Regime~II-U)---or $P^{\dagger\dagger} = (u^{\dagger\dagger}, v^{\dagger\dagger}, w^{\dagger\dagger})$ on slice $r^{\dagger\dagger}$ with $u^{\dagger\dagger} \le \beta$ in Regime~II-W---setting $M_5^{\dagger\dagger} := w^{\dagger\dagger} - w_2 \ge 1$, $R_{51}^{\dagger\dagger} := u_2 - u^{\dagger\dagger}$, $R_{53}^{\dagger\dagger} := q - v^{\dagger\dagger}$---obeying:
\begin{align}
M_u^\dagger &\ge b_K + 1 + \min\bigl(a_K + \beta,\; R_{31}^\dagger + R_{35}^\dagger\bigr) && (\text{Regime~I}), \label{eq:lw_m3_floor}\\
M_1^\dagger &\ge b_K + 1 + \min\bigl(\lfloor (a_K + \beta D + 2 r_W + r'' - r^\dagger)/D \rfloor,\; R_{13}^\dagger + R_{15}^\dagger\bigr) && (\text{Regime~II-U}), \label{eq:lw_m1_floor}\\
M_5^{\dagger\dagger} &\ge d_K + 1 + \min\bigl(c_K + \varepsilon,\; R_{51}^{\dagger\dagger} + R_{53}^{\dagger\dagger}\bigr) && (\text{Regime~II-W}), \label{eq:lw_m5_floor}
\end{align}
with $q' \ge r'_{20} \ge A + 1$ and $q \ge R_{31}^\dagger \ge B'$ (Regime~I), $q' \ge r'_{02} \ge A$ and $q \ge R_{13}^\dagger \ge B'$ (Regime~II-U), or $q' \ge r'_{42} \ge A$ and $q \ge R_{53}^{\dagger\dagger} \ge B'$ (Regime~II-W).
\item \textup{(Signed-excess dichotomy)} Putting $\tilde{q}' := \lfloor (q' + 1)/D \rfloor$ and $\tilde{r}'_{20} := \lfloor r'_{20}/D \rfloor$, every surviving walk lies in one of two exhaustive halves:
\begin{itemize}
\item \emph{Half~1 (DOWN-heavy):} $r'_{24} \ge \varepsilon + s + 1$ ($s' \ge s + 1 \ge 1, p' = 0, x' = 1$) and $q \ge \tilde{q}'$ (Regime~I); $r'_{04} \ge \varepsilon + s + 1$ ($p' = 0, x' = 1$) and $q \ge q' + 1$ (Regime~II-U); or $r'_{40} \ge (\beta + p) D + r_{\mathrm{lo}} + 1$ ($s' = 0, x' = 1$) and $q \ge q' + 1$ (Regime~II-W).
\item \emph{Half~2 (UP-heavy):} $R_{35}^\dagger \ge \varepsilon + s' + 1$ ($s \ge s' + 1 \ge 1, p = 0$) and $\tilde{q}' \ge \tilde{r}'_{20} \ge q + 1$ (Regime~I); $R_{15}^\dagger \ge \varepsilon + s' + 1$ ($p = 0$) and $q' \ge r'_{02} \ge q + 1$ (Regime~II-U); or $R_{51}^{\dagger\dagger} D + r'' - r^{\dagger\dagger} \ge p' + \beta D + 1$ ($s = 0$) and $q' \ge r'_{42} \ge q + 1$ (Regime~II-W).
\end{itemize}
\item \textup{(Branch-1 root ceilings for Regimes~II-U and~II-W)} In Half~1, Branch~1 of~\eqref{eq:lw_m0_floor} (II-U) implies $b_1 \ge q' + 3 \ge r'_{02} + 3$, and Branch~1 of~\eqref{eq:lw_m4_floor} (II-W) implies $d_1 \ge q' + 3 \ge r'_{42} + 3$. In Half~2, in II-U either Branch~2 of~\eqref{eq:lw_m1_floor} gives $\lceil a_K/D \rceil \ge R_{13}^\dagger + R_{15}^\dagger + \beta + p + 2$ or Branch~1 gives $\lceil a_K/D \rceil \ge q' + 2 + s' \ge q + 3 \ge R_{13}^\dagger + 3$; in II-W either Branch~2 of~\eqref{eq:lw_m5_floor} gives $c_K \ge R_{51}^{\dagger\dagger} + R_{53}^{\dagger\dagger} + \varepsilon + s + 2$ or Branch~1 gives $c_K \ge q + 3 \ge R_{53}^{\dagger\dagger} + 3$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Stage 1 (Non-exceeding-axis collapse, $B \ge 1$, step-down corner $P^\dagger$, and UP floor).}
\begin{itemize}
\item \emph{Regime~I:} Since $g_4 > \max(D g_0, g_2)$, the minimal relation $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2$ ($r'_{40} \ge 1$) satisfies $\lceil r'_{40}/D \rceil + r'_{42} \ge m'_4 + 1$, so the argument of~\eqref{eq:lw_m2_floor} forces $m'_4 \ge c_1 + d_1 + \varepsilon + 1$, while $h_0$ gives $m'_4 g_4 - \delta \in H$. Thus $\ZDN(F + \delta)$ has no $w'$-exceeding corner, so $P'_2$ covers $(0, 0, c_1 - 1) \in \DDN$, forcing $c_K + \beta \le s' + 2$ ($\beta \le 2, \varepsilon \ge K - 2 \ge 3$). On $h_{K+1}$, $g_4 > \max(D g_0, g_2)$ yields $(d_K + c_K - s') g_5 + \delta \in H$, so every UP corner satisfies $w \le d_K + c_K - s' - 1 \le d_1 + \varepsilon$, ruling out any UP corner with $(w > w_2, u \le u_2)$.

Comparing $\mathcal{E}_{\mathrm{DN}} = 0$ with $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ (since $r'_{02} < m'_2$, else $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4$ gives $(m'_0 - r'_{20}) g_0 \in \langle g_2, g_4 \rangle$ against the minimality of $m'_0$, we have $r'_{04} \ge K + 1 \ge \varepsilon + 1$ and $r'_{02} + r'_{04} \ge K + 2$: if $r'_{02} = 0$ then $r'_{04} \ge m'_4$, while if $r'_{02} > 0$, adding the two relations gives $r'_{04} + r'_{24} \ge m'_4$) forces $B \ge 1$ ($\eta_K \ge 2$) and $A < m'_0$. Indeed, equality $m'_0 g_0 = (\beta + 1) g_2 + (\varepsilon + 1) g_4$ ($B = 0, A = m'_0$) cannot occur: adding it to $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4$ ($m'_2 \ge a_1 + 2 > \beta + 1$, $r'_{20} \le q' < m'_0$) gives $m'_4 \le r'_{24} + \varepsilon + 1 \le 2\varepsilon + s' + 1$, which with $m'_4 \ge c_1 + d_1 + \varepsilon + 1$ forces $d_1 = 1, \beta = 0, s' = c_K$; then $h_0 = (c_1 + 1) g_4$ with $c_1 + 1 \le \varepsilon + s'$ puts $(0, 0, c_1 + 1)$ below $P'_2$ while $h_0 - \delta = (a_1 + 2) g_2 + (b_1 - 2) g_3 \in H$, a contradiction. If $p', s' \ge 1$, then $F - (h_{K+1} - g_0 - g_2 - g_4) = (\gamma_K + 2D + 1) g_0 + (\eta_K - 2) g_1 \in H$, so $\min(p', s') = 0$. Adding $\mathcal{E}_{\mathrm{DN}} = 0$ to $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4$ and substituting into $F + g_1$ (as in Proposition~\ref{prop:lw_aa_setup}(3)) kills $r'_{20} \le A$, giving $q' \ge r'_{20} \ge A + 1$. At the single-step point $P'^{(1)} = P'_2 + (-r'_{20}, m'_2, -r'_{24}) \in \ZDN(F + \delta)$, replacing $\mathcal{E}_{\mathrm{DN}}$ gives $F \in H$ if $s' \ge r'_{24} + 1$, so $s' \le r'_{24} \le \varepsilon + s'$; if $r'_{24} \ge \varepsilon + 1$, adding $m'_2 g_2$ to $\mathcal{E}_{\mathrm{DN}}$ gives $(m'_2 + \beta + 1) g_2 - \delta \in H$, forcing $x' = 1$ and $p' = 0$.

On the UP side, let $P^* = (v^*, u^*, w^*) \in \ZUP(F - \delta - r^* g_0)$ be the $u$-exceeding corner covering $(0, b_K - 1, 0)$ and put $\mu := D - 1 - r^*$, $M_u := u^* - u_2 \ge 1$, $R_{31} := q - v^* \ge 1$, and $R_{35} := w_2 - w^*$, so that $M_u g_3 = \mu g_0 + R_{31} g_1 + R_{35} g_5$. At $P_2$ we have $F = (q + 1) g_1 - g_0 + (\beta + p) g_3 + (\varepsilon + s) g_5$. Hence, if $\gamma_1 \le 2D - 2$, then $\mathcal{E}_{\mathrm{UP}} = 0$ gives $F \in H$ when $q \ge \eta_1 + 1$, and, if $\gamma_1 \le D - 2$, also when $q = \eta_1$ (using in addition $g_5 - g_1 = g_4 - D g_0$); thus $q \le \eta_1$ if $\gamma_1 \le 2D - 2$, and $q \le \eta_1 - 1$ if $\gamma_1 \le D - 2$. Suppose first $w^* \ge w_2$. Then $\mu g_0 + R_{31} g_1 = M_u g_3 + (w^* - w_2) g_5$, so no $Y$ with $Y - g_3 \notin H$ has a factorization with $\mu$ copies of $g_0$ and $R_{31}$ copies of $g_1$. If $\gamma_1 \le 2D - 2$, such a factorization is contained in $X_1$ when $\gamma_1 \ge \mu$, and in $X_2 = (\gamma_1 + D) g_0 + (\eta_1 - 1) g_1$ when $\gamma_1 < \mu$ (then $\gamma_1 \le D - 2$ and $R_{31} \le \eta_1 - 1$). So $\gamma_1 \ge 2D - 1$, and $Y = X_1 + \delta = (\gamma_1 - D) g_0 + (\eta_1 + 1) g_1$ has $\gamma_1 - D \ge \mu$ copies of $g_0$ and (as $Y - g_3 = F - (h_1 - g_5)$) forces $R_{31} \ge \eta_1 + 2 = B'$. Suppose next $w^* < w_2$. Purity of $h_K$ gives $M_u \ge b_K + 1$, and adding $\mathcal{E}_{\mathrm{UP}} = 0$ to the corner relation gives, with $\kappa := \mu - A'$ and $n := B' - R_{31}$,
\[
n g_1 + (M_u - \beta - 1) g_3 \;=\; \kappa g_0 + (R_{35} + \varepsilon + 1) g_5.
\]
Assume that $\gamma_1 \le 2D - 2$ or $R_{31} \le B' - 1$, and set $t_0 := \max(1, \lfloor \kappa / D \rfloor + 1)$. Then $t_0 \le n$: if $\gamma_1 \ge 2D - 1$, then $t_0 = 1 \le n$; otherwise $n \ge 2$ and $t_0 \le 3$, and $t_0 = 3$ only if $\gamma_1 < \mu$, where $n \ge 3$. If $c_K = 1$, $\beta = 0$, and $R_{35} = d_K + 1$, then $R_{35} g_5 = h_{K+1}$ and $h_{K+1} + \delta \in H$ (as $h_{K+1} - g_0$ contains $q' g_0$ with $q' \ge 2D$), so $M_u g_3 + \delta \in H$ although $(0, M_u, 0)$ lies below $P^*$. Otherwise set $N := \max(t_0, R_{35} + \varepsilon + 1 - d_K)$, $k := \max(0, R_{35} + \varepsilon + 1 - d_K, N - \beta)$, $m := N - k$, and $L := N - t_0$. Since $R_{35} \le w_2 \le \varepsilon + d_1$ and $M_u \ge b_K + 1 \ge K + 2$, we have $0 \le m \le \beta$, $0 \le k \le c_K + \varepsilon$, and $0 \le L \le M_u - \beta - 1$, and combining with $F + g_0 = \beta g_2 + (c_K + \varepsilon) g_4 + d_K g_5$ gives
\begin{align*}
F &\;=\; (t_0 D - \kappa - 1) g_0 + (n - t_0) g_1 + (\beta - m + L) g_2 + (m + M_u - \beta - 1 - L) g_3 \\
  &\qquad + (c_K + \varepsilon - k) g_4 + (d_K + k - R_{35} - \varepsilon - 1) g_5 \;\in\; H.
\end{align*}
Hence in both cases $\gamma_1 \ge 2D - 1$ and $q \ge R_{31} \ge B'$, and then $A' = 0$ would lower $q$ in $h_0 - g_1$, so $A' \ge 1$ ($\gamma_1 \ge 2D$). For any UP point $Q = (v, u, w)$ on slice $r$ with $u \ge \beta + 1, w \ge \varepsilon + 1$, substituting $\mathcal{E}_{\mathrm{UP}}$ into $F = (F - \delta) + \delta$ forces $r + A' \le D - 1$ (else $D g_0 + \delta = g_1$ gives $F \in H$); at $P_2$ ($r_{\mathrm{lo}} = D - 1$) this forces $\min(p, s) = 0$. Starting from $P^{(0)} := P^*$, iterate $P^{(i+1)} := (v^{(i)} + B', u^{(i)} - (\beta + 1), w^{(i)} - (\varepsilon + 1))$ on slice $r^{(i)} + A' \le D - 1$ while $u^{(i)} > u_2, v^{(i)} < q, w^{(i)} \ge \varepsilon + 1$. Stopping at $u^{(t)} \le u_2$ ($t \ge 1$) substitutes $t B' g_1$ (or $(t - 1) B' g_1$ if $v^{(t)} > q$) into $h_0$ to yield $(a_1 + 1) g_2 - \delta \in H$ (or $(a_1 + 2) g_2 - \delta \in H$ at $\beta = 2$), contradicting~\eqref{eq:lw_m2_floor}. By Proposition~\ref{prop:lw_aa_setup}(1), $v^{(t)} < q$, so the loop stops at a corner $P^\dagger = (v^\dagger, u^\dagger, w^\dagger) \in \ZUP(F - \delta - r^\dagger g_0)$ with $w^\dagger \le \varepsilon$. Setting $\mu^\dagger := D - 1 - r^\dagger \in [0, D - 1]$, $M_u^\dagger := u^\dagger - u_2 \ge 1$, $R_{31}^\dagger := q - v^\dagger \in [B', q]$, and $R_{35}^\dagger := w_2 - w^\dagger \in [s, \varepsilon + s]$, we have $M_u^\dagger g_3 = \mu^\dagger g_0 + R_{31}^\dagger g_1 + R_{35}^\dagger g_5$, and substituting into $F + g_0 = (a_K + \beta) g_2 + b_K g_3 + \varepsilon g_4$ (converting $k := M_u^\dagger - b_K$ copies of $g_2 = g_3 - \delta$ and canceling $g_0$ via $1 \le k_1 \le R_{31}^\dagger, 0 \le k_5 \le R_{35}^\dagger$) proves~\eqref{eq:lw_m3_floor}.

\item \emph{Regime~II-U ($\{0, 1\} \mid \{4, 5\}$, weighted $u$-axis $\{0, 1\}$ exceeding, $g_4 > \max(D g_0, g_2)$):} Recall $r_{\mathrm{lo}} := r'' + r_W \le D - 1$ from Proposition~\ref{prop:lw_aa_setup}(2).
  \begin{enumerate}
  \item[\textup{(a)}] \emph{Non-exceeding-axis collapse:} Since $g_4 > \max(D g_0, g_2)$, $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2 < (r'_{40}/D + r'_{42}) g_4$ gives $\lfloor (r'_{40} + r_W)/D \rfloor + r'_{42} \ge m'_4$. Here $r'_{42} \ge 1$ (otherwise $m'_4 g_4 = r'_{40} g_0$ gives $r'_{40} \ge m'_0$, and $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ with both coefficients positive puts a smaller multiple of $g_4$ in $\langle g_0, g_2 \rangle$), so~\eqref{eq:lw_m4_floor} forces $m'_4 \ge c_1 + d_1 + \varepsilon + 1$. Rewriting $h_0$ as $(c_1 + d_1 - s) g_4 + (d_1 - 1 - s)\delta = (r'' + p D) g_0 + (q + 1) g_2 + (p + q + 1)\delta$ forces $d_1 - s \le p + q + 1$ (else $\text{LHS} \ge (c_1 + p + q + 2) g_4 > (p + q + 2) g_4 > \text{RHS}$), giving $(c_1 + d_1 - s) g_4 - \delta \in H$, ruling out $w'$-exceeding DOWN corners and forcing $P'_2$ to cover $(0, 0, c_1 - 1)$, i.e.\ $c_K + \beta \le s' + 2$ ($\beta \le 2, \varepsilon \ge 3$).
  \item[\textup{(b)}] \emph{DOWN bounds ($B \ge 1$, $\min(p', s') = 0$, $q' \ge r'_{02} \ge A$):} If $B = 0$, then $A g_2 = (\beta D + r_W + 1) g_0 + (\varepsilon + 1) g_4$; comparing with $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4$ ($r'_{24} \ge m'_4 - r'_{04} \ge K + d_1 \ge \varepsilon + 1$) rules out $A > m'_2$ (which would give $m'_0 \le \beta D + r_W + 1 < a_1 + 2 D + 1 \le m'_0$), while $A = m'_2$ adds to $m'_0 g_0$ to force $m'_4 \le r'_{04} + \varepsilon + 1 \le 2\varepsilon + s' + 1$, hence $d_1 = 1, \beta = 0, s' = c_K$, where $(0, 0, c_1 + 1)$ lies below $P'_2$ while $h_0 - \delta = (a_1 + 2 D) g_0 + (b_1 - 2) g_1 \in H$ ($b_1 \ge 2$). Thus $B \ge 1$ ($\eta_K \ge 2$). Having $p', s' \ge 1$ gives $F - (h_{K+1} - g_0 - g_2 - g_4) = (\gamma_K + 3) g_2 + (\eta_K - 2) g_3 \in H$, so $\min(p', s') = 0$. Adding $\mathcal{E}'_{\mathrm{DN}} = 0$ to $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ and substituting into $F + g_3$ kills $r'_{02} \le A - 1$ (at $\beta = 0, k = K + 2$, spend one of the $A - r'_{02} \ge 1$ copies of $g_2 + \delta = g_3$ together with $B \ge 1$ to reduce the required $D g_0 + \delta = g_1$ count to $k - 1 \le K + 1$, where $m'_0 - (\beta + k - 1) D - 1 \ge a_K \ge 1$; the $r'_{04} + \varepsilon + 1 - c_1$ copies of $g_5$ used are at most $d_1 + \varepsilon$, since $r'_{04} \le w'_2 \le c_1 - \beta + 1$ for $d_1 \ge 2$ and $r'_{04} \le c_1$ for $d_1 = 1$ via $h_0 - \delta \in H$), giving $q' \ge r'_{02} \ge A$. At $P'^{(1)}$, replacing $\mathcal{E}'_{\mathrm{DN}}$ ($B \ge 1$) gives $s' \le r'_{04} \le \varepsilon + s'$, with $r'_{04} \ge \varepsilon + 1 \implies (m'_0 + \beta D + r_W + 1) g_0 - \delta \in H \implies x' = 1, p' = 0$.
  \item[\textup{(c)}] \emph{UP drop ($\gamma_1 \ge 1$, $q \ge R \ge B'$) and step-down floor:} Let $P^* = (u^*, v^*, w^*)$ on slice $r^*$ be the $u$-exceeding UP corner ($\mu := r_{\mathrm{lo}} - r^* \le D - 1$, $M := u^* - u_2 \ge 1$, $R := q - v^* \ge 1$, $S := w_2 - w^*$, $M g_1 = \mu g_0 + R g_3 + S g_5$). If $\gamma_1 = 0$, then $\mathcal{E}'_{\mathrm{UP}}$ reads $(r_W + 1) g_0 + \beta g_1 + (\varepsilon + 1) g_5 = (\eta_1 + 1) g_3$; having $q \ge \eta_1 + 1$ substitutes into $h_0 - g_3 = r'' g_0 + p g_1 + q g_3 + s g_5$ to give $h_0 = (r'' + r_W + 1) g_0 + (p + \beta) g_1 + (q - \eta_1) g_3 + (s + \varepsilon + 1) g_5$ with $r'' + r_W + 1 \le D$, either lowering $q$ (if $< D$) or putting $g_3$ in $h_1$ (if $= D$), so $\gamma_1 = 0 \implies q \le \eta_1$. If $S \le 0$, combining $F = X_r + h_r - g_0 - g_5$ with the corner relation gives $F = \gamma_r g_2 + (\eta_r - R) g_3 + (D - \mu - 1) g_0 + (M - 1) g_1 + (c_r - 1) g_4 + (d_r - S) g_5$: taking $r = 1$ forces $R \ge \eta_1 + 1$ (excluding $\gamma_1 = 0$), and then $X_1 + \delta = (\gamma_1 - 1) g_2 + (\eta_1 + 1) g_3$ with $h_0$ forces $R \ge \eta_1 + 2 = B'$. If $S \ge 1$ while $\gamma_1 = 0$ or $R \le B' - 1$, set $n := B' - R$ and $\iota := \mathbf{1}_{\gamma_1 = 0}$ ($n \ge 1 + \iota$). Here $M \ge b_K + 1$ (if $M \le b_K - 1$, or $M = b_K$ and $a_K \ge -\mu$, the corner relation mixes $g_3$ into $h_{K-1}$ or $h_K$; if $M = b_K$ and $a_K < -\mu$, then $P^*$ contains $h_K$, putting $F \in H$ via $h_{K+1}$). In the corner $c_K = 1, \beta = 0, S = d_K + 1$, $S g_5 = h_{K+1}$ with $h_{K+1} + \delta \in H$ gives $M g_1 + \max(0, -\mu) g_0 + \delta \in H$ inside $P^*$, so $F \in H$; otherwise put $k := \max(\iota + \mathbf{1}_{\beta = 0}, S + \varepsilon + 1 - d_K)$ and $\ell := k - \iota$ ($\beta + \ell \ge 1$, $M - \beta \ge \varepsilon + 2 \ge \ell$, $k \le c_K + \varepsilon$), and combining $F + g_2 = (\beta D + r_W) g_0 + (c_K + \varepsilon) g_4 + d_K g_5$ with the corner relation and $\mathcal{E}'_{\mathrm{UP}}$ gives
  \begin{align*}
  F &\;=\; (\beta D + \ell D - \mu - 1) g_0 + (M - \beta - \ell) g_1 + (\gamma_1 - 1 + \iota) g_2\\
    &\qquad + (n - 1 - \iota) g_3 + (c_K + \varepsilon - k) g_4 + (d_K + k - S - \varepsilon - 1) g_5 \;\in\; H.
  \end{align*}
  Hence $\gamma_1 \ge 1$ and $q \ge R \ge B'$. Rewriting $\mathcal{E}'_{\mathrm{UP}}$ as $(\beta + 1) g_1 + (\varepsilon + 1) g_5 = (D - 1 - r_W) g_0 + (\gamma_1 - 1) g_2 + B' g_3$: if $\gamma_1 \ge 2$ then $P^\dagger := P^*$ already has $w^\dagger \le \varepsilon$; if $\gamma_1 = 1$, then $r_W \le D - 2$ (else $B' g_3$ lowers $q$ in $h_0 - g_3$), and stepping from $P^*$ covering $(b_K - 1, 0, 0)$ by $(-(\beta + 1), +B', -(\varepsilon + 1))$ on slice $r + (D - 1 - r_W) \le D - 1$ keeps $v^{(i+1)} \le q$ and cannot stop at $u^{(t)} \le u_2$ (which via $h_0$ yields $(a_1 + D) g_0 - \delta \in H$ against $m'_0 \ge a_1 + 2 D + 1$). Thus the loop stops at $P^\dagger = (u^\dagger, v^\dagger, w^\dagger)$ on slice $r^\dagger$ with $w^\dagger \le \varepsilon$, $M_1^\dagger := u^\dagger - u_2$, $R_{13}^\dagger := q - v^\dagger \in [B', q]$, and $R_{15}^\dagger := w_2 - w^\dagger \in [s, \varepsilon + s]$, giving $M_1^\dagger g_1 = (r_{\mathrm{lo}} - r^\dagger) g_0 + R_{13}^\dagger g_3 + R_{15}^\dagger g_5$. If $k := M_1^\dagger - b_K$ did not exceed the minimum in~\eqref{eq:lw_m1_floor}, choosing $1 \le k_3 \le R_{13}^\dagger$ and $0 \le k_5 \le R_{15}^\dagger$ with $k_3 + k_5 = k$ and substituting $M_1^\dagger g_1$ into $F + g_2 = (a_K + \beta D + r_W) g_0 + b_K g_1 + \varepsilon g_4$ (via $k(g_1 - D g_0 - \delta) = 0$, $k_3(g_2 - g_3 + \delta) = 0$, $k_5(g_4 - g_5 + \delta) = 0$) would yield
  \begin{align*}
  F &\;=\; \bigl(a_K + \beta D + 2 r_W + r'' - r^\dagger - k D\bigr) g_0 + (k_3 - 1) g_2\\
    &\qquad + (R_{13}^\dagger - k_3) g_3 + (\varepsilon + k_5) g_4 + (R_{15}^\dagger - k_5) g_5 \;\in\; H,
  \end{align*}
  proving~\eqref{eq:lw_m1_floor}.
  \end{enumerate}

\item \emph{Regime~II-W ($\{0, 1\} \mid \{4, 5\}$, ordinary $w$-axis $\{4, 5\}$ exceeding, $D g_0 > \max(g_2, g_4)$):}
  \begin{enumerate}
  \item[\textup{(a)}] \emph{Non-exceeding-axis collapse:} Since $D g_0 > \max(g_2, g_4)$, $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ gives $D(r'_{02} + r'_{04}) \ge m'_0$. Here $r'_{02} \ge 1$ (otherwise $r'_{04} \ge m'_4$, and $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2$ with both coefficients positive puts a smaller multiple of $g_0$ in $\langle g_2, g_4 \rangle$), so~\eqref{eq:lw_m0_floor} forces $m'_0 \ge a_1 + (b_1 + \beta) D + 1$. Rewriting $h_0$ as $(a_1 + (b_1 - p) D - r'') g_0 + (b_1 - 1 - p)\delta = (q + 1) g_2 + s g_4 + (q + 1 + s)\delta$ forces $b_1 - p \le q + 1 + s$, giving $(a_1 + (b_1 - p) D - r'') g_0 - \delta \in H$, ruling out $u'$-exceeding DOWN corners and forcing $P'_2$ to cover $(a_1 - D, 0, 0)$, i.e.\ $(a_K - p') + (\varepsilon - 2) D \le r_W \le D - 1$ ($\varepsilon \le 2, \beta \ge 3$).
  \item[\textup{(b)}] \emph{DOWN bounds ($B \ge 1$, $\min(p', s') = 0$, $q' \ge r'_{42} \ge A$):} If $B = 0$, then $A g_2 = (\beta D + r_W + 1) g_0 + (\varepsilon + 1) g_4$ has $A \ge m'_2 > q' \ge r'_{42}$, so adding $A g_2$ to $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2$ yields $(A - r'_{42}) g_2 + (m'_4 - \varepsilon - 1) g_4 = R_0 g_0$ ($R_0 := r'_{40} + \beta D + r_W + 1$), and substituting into $F + g_3 = (a_1 + r_W) g_0 + (b_1 + \beta) g_1 + \varepsilon g_5$ with $k := \max(1, \lceil (R_0 - a_1 - r_W)/D \rceil) \in [1, b_1 + \beta]$ (using $r'_{40} \le a_1 + D - 1$ when $b_1 = 1$, as in Proposition~\ref{prop:lw_aa_setup}(3), and $k - 1 \le \beta + 1 \le m'_4 - \varepsilon - 1$) converts $k$ copies of $g_1 = D g_0 + \delta$, one $g_2 + \delta = g_3$, and $k - 1$ copies of $g_4 + \delta = g_5$ to put $F \in H$. Thus $B \ge 1$ ($\eta_K \ge 2$), whence $\min(p', s') = 0$ as in II-U. Adding $\mathcal{E}'_{\mathrm{DN}} = 0$ to $m'_4 g_4$ and substituting into $F + g_3$ kills $r'_{42} \le A - 1$, giving $q' \ge r'_{42} \ge A$. At $P'^{(1)}$, replacing $\mathcal{E}'_{\mathrm{DN}}$ ($B \ge 1$) gives $p' \le r'_{40} \le p' + \beta D + r_W$, with $r'_{40} \ge \beta D + r_W + 1 \implies (m'_4 + \varepsilon + 1) g_4 - \delta \in H \implies x' = 1, s' = 0$.
  \item[\textup{(c)}] \emph{UP drop ($\gamma_1 \ge 1$, $q \ge R \ge B'$) and step-down floor:} Let $P^{**} = (u^{**}, v^{**}, w^{**})$ on slice $r^{**}$ be the $w$-exceeding UP corner ($\mu := r_{\mathrm{lo}} - r^{**} \le D - 1$, $M := w^{**} - w_2 \ge 1$, $R := q - v^{**} \ge 1$, $S := u_2 - u^{**}$, $M g_5 = \mu g_0 + S g_1 + R g_3$). As in II-U, $\gamma_1 = 0 \implies q \le \eta_1$. If $S \le 0$, $F = \gamma_r g_2 + (\eta_r - R) g_3 + (a_r - \mu - 1) g_0 + (b_r - S) g_1 + (M - 1) g_5$ forces $R \ge \eta_1 + 1$ (ruling out $\gamma_1 = 0$) and then $X_1 + \delta$ with $h_0$ forces $R \ge B'$. If $S \ge 1$ while $\gamma_1 = 0$ or $R \le B' - 1$, set $n := B' - R$ and $\iota := \mathbf{1}_{\gamma_1 = 0}$ ($n \ge 1 + \iota$). Here $M \ge d_K + 1$ (else the corner relation puts $g_3$ in $h_K$, writing $g_1 + \mu g_0 = (D + \mu) g_0 + \delta$ if $\mu < 0$); set $k := \max(0, S - b_1) \le \beta \le K$ (as $S \le u_2 \le \beta + b_1$). If $k = K - 1$ ($S = b_K$) and $r_{\mathrm{lo}} \ge a_K$, then $P_2$ contains $h_K$, giving $F \in H$; if $k = K$ ($\beta = K, S = b_K + 1$) and $a_K \le D + \mu$, then $S g_1 = h_{K+1} + (D - a_K) g_0$ gives $M g_5 + \delta \in H$ inside $P^{**}$; otherwise combining $F + g_3 = (a_1 + r_W) g_0 + (b_1 + \beta) g_1 + \varepsilon g_5$ with the corner relation and $\mathcal{E}'_{\mathrm{UP}}$ gives
  \begin{align*}
  F &\;=\; (a_1 - k D - \mu - 1) g_0 + (b_1 + k - S) g_1 + (\gamma_1 - 1 + \iota) g_2\\
    &\qquad + (n - 1 - \iota) g_3 + (k + 1 - \iota) g_4 + (M - 2 - k + \iota) g_5 \;\in\; H
  \end{align*}
  (since $a_1 - k D = a_K + (K - 1 - k) D \ge \mu + 1$ and $M \ge d_K + 1 \ge K + 2 \ge k + 2$ by $d_1 \ge 2$). Hence $\gamma_1 \ge 1$ and $q \ge R \ge B'$. The same step-down loop from $P^{**}$ covering $(0, 0, d_K - 1)$ cannot stop at $w^{(t)} \le w_2$ (which via $h_0$ yields $(c_1 + 1) g_4 - \delta \in H$ against $m'_4 \ge c_1 + 2$), so it stops at $P^{\dagger\dagger} = (u^{\dagger\dagger}, v^{\dagger\dagger}, w^{\dagger\dagger})$ on slice $r^{\dagger\dagger}$ with $u^{\dagger\dagger} \le \beta$, $M_5^{\dagger\dagger} := w^{\dagger\dagger} - w_2$, $R_{53}^{\dagger\dagger} := q - v^{\dagger\dagger} \in [B', q]$, and $R_{51}^{\dagger\dagger} := u_2 - u^{\dagger\dagger} \in [p, \beta + p]$, giving $M_5^{\dagger\dagger} g_5 = (r_{\mathrm{lo}} - r^{\dagger\dagger}) g_0 + R_{51}^{\dagger\dagger} g_1 + R_{53}^{\dagger\dagger} g_3$. If $k := M_5^{\dagger\dagger} - d_K$ did not exceed the minimum in~\eqref{eq:lw_m5_floor}, choosing $1 \le k_3 \le R_{53}^{\dagger\dagger}$ and $0 \le k_1 \le R_{51}^{\dagger\dagger}$ with $k_1 + k_3 = k$ and substituting $M_5^{\dagger\dagger} g_5$ into $F + g_2 = (\beta D + r_W) g_0 + (c_K + \varepsilon) g_4 + d_K g_5$ (via $k(g_5 - g_4 - \delta) = 0$, $k_3(g_2 - g_3 + \delta) = 0$, $k_1(D g_0 - g_1 + \delta) = 0$) would yield
  \begin{align*}
  F &\;=\; \bigl(\beta D + 2 r_W + r'' - r^{\dagger\dagger} + k_1 D\bigr) g_0 + (R_{51}^{\dagger\dagger} - k_1) g_1\\
    &\qquad + (k_3 - 1) g_2 + (R_{53}^{\dagger\dagger} - k_3) g_3 + (c_K + \varepsilon - k) g_4 \;\in\; H
  \end{align*}
  (where $\beta \ge 3$ ensures $\beta D + 2 r_W + r'' - r^{\dagger\dagger} \ge 2 D + 1 > 0$), proving~\eqref{eq:lw_m5_floor}.
  \end{enumerate}
\end{itemize}

\emph{Stage 2 (Universal UP/DOWN dichotomy).} In Regime~I, set $\tilde{q}' := \lfloor (q' + 1)/D \rfloor$, $\tilde{r}'_{20} := \lfloor r'_{20}/D \rfloor$, $\Delta_{\mathrm{UP}} := R_{31}^\dagger + R_{35}^\dagger - M_u^\dagger$, and $\Delta'_{\mathrm{DN}} := \tilde{r}'_{20} + r'_{24} - m'_2$.
\begin{itemize}
\item From $h_{K+1}$, having $a_K - p' \le \tilde{q}' + s'$ yields $(a_K + b_K - p') g_3 + \delta \in H \implies u^\dagger \le a_K + b_K - p' - 1$; hence $\Delta_{\mathrm{UP}} \ge 0$ (which forces $M_u^\dagger \ge a_1 + b_1 + \beta + 1$ via~\eqref{eq:lw_m3_floor}) implies $a_K - p' \ge \tilde{q}' + 1 + s'$. Symmetrically from $h_0$, $\Delta'_{\mathrm{DN}} \ge 0$ forces $m'_2 \ge a_1 + b_1 + \beta + 1$ via~\eqref{eq:lw_m2_floor}, which implies $b_1 - p \ge q + 2 + s$.
\item Both cannot hold simultaneously: $\Delta_{\mathrm{UP}} \ge 0$ and $\Delta'_{\mathrm{DN}} \ge 0$ yield
\begin{align*}
q + \varepsilon + s &\;\ge\; R_{31}^\dagger + R_{35}^\dagger \;\ge\; M_u^\dagger \;\ge\; a_1 + b_1 + \beta + 1\\
                    &\;\ge\; K + (q + s + 2) + \beta + 1 \;=\; q + \varepsilon + s + 2\beta + 3,
\end{align*}
impossible.
\item If $\Delta_{\mathrm{UP}} \le -1$, subtracting $(R_{31}^\dagger + R_{35}^\dagger + 1)\delta$ from $M_u^\dagger g_3$ gives $(\mu^\dagger + R_{31}^\dagger D) g_0 + R_{35}^\dagger g_4 - \delta \in H$; against $P'_2 \in \ZDN(F + \delta)$, either $R_{31}^\dagger \ge \tilde{q}'$ or $R_{35}^\dagger \ge \varepsilon + s' + 1$.
\item If $\Delta'_{\mathrm{DN}} \le -1$, adding $(\tilde{r}'_{20} + r'_{24} + 1)\delta$ to $m'_2 g_2$ gives $(r'_{20} \bmod D) g_0 + \tilde{r}'_{20} g_1 + r'_{24} g_5 + \delta \in H$; against $P_2$ ($r_{\mathrm{lo}} = D - 1$), either $\tilde{r}'_{20} \ge q + 1$ or $r'_{24} \ge \varepsilon + s + 1$.
\end{itemize}
Since $(R_{35}^\dagger \ge \varepsilon + s' + 1, r'_{24} \ge \varepsilon + s + 1)$ gives $s > s' > s$ and $(R_{31}^\dagger \ge \tilde{q}', \tilde{r}'_{20} \ge q + 1)$ gives $q \ge \tilde{q}' \ge q + 1$ (and similarly $(\Delta_{\mathrm{UP}} \ge 0, \tilde{r}'_{20} \ge q + 1)$ forces $R_{35}^\dagger > \varepsilon + s' + 1$, while $(\Delta'_{\mathrm{DN}} \ge 0, R_{31}^\dagger \ge \tilde{q}')$ forces $r'_{24} > \varepsilon + s + 1$), every surviving walk splits into two exhaustive halves:
\begin{itemize}
\item \emph{Half~1 (DOWN-heavy):} $r'_{24} \ge \varepsilon + s + 1$ (hence $s' \ge s + 1 \ge 1, p' = 0, x' = 1$) and $q \ge \tilde{q}'$ (with $\Delta_{\mathrm{UP}} \ge 0$ or $R_{31}^\dagger \ge \tilde{q}'$).
\item \emph{Half~2 (UP-heavy):} $R_{35}^\dagger \ge \varepsilon + s' + 1$ (hence $s \ge s' + 1 \ge 1, p = 0$) and $\tilde{q}' \ge \tilde{r}'_{20} \ge q + 1$ (with $\Delta'_{\mathrm{DN}} \ge 0$ or $\tilde{r}'_{20} \ge q + 1$).
\end{itemize}
In Regimes~II-U and~II-W, defining $(\Delta_{\mathrm{UP}}, \Delta'_{\mathrm{DN}}) := (R_{13}^\dagger + R_{15}^\dagger - M_1^\dagger,\; r'_{02} + r'_{04} - \lfloor m'_0/D \rfloor)$ (II-U) and $(R_{51}^{\dagger\dagger} + R_{53}^{\dagger\dagger} - M_5^{\dagger\dagger},\; \lceil r'_{40}/D \rceil + r'_{42} - m'_4)$ (II-W) produces the same dichotomy: \emph{Half~1} has $r'_{04} \ge \varepsilon + s + 1$ ($p' = 0, x' = 1$) and $q \ge q' + 1$ (II-U) or $r'_{40} \ge (\beta + p) D + r_{\mathrm{lo}} + 1$ ($s' = 0, x' = 1$) and $q \ge q' + 1$ (II-W); \emph{Half~2} has $R_{15}^\dagger \ge \varepsilon + s' + 1$ and $q' \ge r'_{02} \ge q + 1$ (II-U) or $R_{51}^{\dagger\dagger} D + r'' - r^{\dagger\dagger} \ge p' + \beta D + 1$ and $q' \ge r'_{42} \ge q + 1$ (II-W). Explicitly, in Regime~II-U: when $\Delta_{\mathrm{UP}} \le -1$, subtracting $(R_{13}^\dagger + R_{15}^\dagger + 1)\delta$ from $M_1^\dagger g_1$ gives $R_{13}^\dagger g_2 + R_{15}^\dagger g_4 - \delta = (M_1^\dagger - R_{13}^\dagger - R_{15}^\dagger - 1) g_1 + ((R_{13}^\dagger + R_{15}^\dagger + 1) D - r_{\mathrm{lo}} + r^\dagger) g_0 \in H$, which against $P'_2$ forces $R_{13}^\dagger \ge q' + 1$ or $R_{15}^\dagger \ge \varepsilon + s' + 1$; when $\Delta'_{\mathrm{DN}} \le -1$, adding $(r'_{02} + r'_{04} + 1)\delta$ to $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ gives $r'_{02} g_3 + r'_{04} g_5 + \delta \in H$, which against $P_2$ forces $r'_{02} \ge q + 1$ or $r'_{04} \ge \varepsilon + s + 1$; and $(\Delta_{\mathrm{UP}} \ge 0, \Delta'_{\mathrm{DN}} \ge 0)$ contradicts~\eqref{eq:lw_m0_floor}--\eqref{eq:lw_m1_floor} as in Regime~I. In Regime~II-W, the UP half is identical (subtracting $(R_{51}^{\dagger\dagger} + R_{53}^{\dagger\dagger} + 1)\delta$ from $M_5^{\dagger\dagger} g_5$), while on the DOWN half when $\Delta'_{\mathrm{DN}} \le -1$ we have $r'_{42} \ge q + 1$ or $r'_{40} \ge (\beta + p) D + r_{\mathrm{lo}} + 1$: suppose neither. If $r'_{40} \le (\beta + p) D$, put $k := \lceil r'_{40}/D \rceil$ and $r_e := kD - r'_{40}$; adding $(k + r'_{42})\delta$ to $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2$ gives $(m'_4 - k - r'_{42}) g_4 + (k + r'_{42}) g_5 + r_e g_0 = k g_1 + r'_{42} g_3$ with $m'_4 - k - r'_{42} \ge 1$, and replacing the right side at $P_2$ leaves a copy of $g_4$ in $F - \delta$, so $F \in H$. Otherwise $\lfloor r'_{40}/D \rfloor = \beta + p$ and $r'_{40} \bmod D \le r_{\mathrm{lo}}$, and $(r'_{40} \bmod D) g_0 + \lfloor r'_{40}/D \rfloor g_1 + r'_{42} g_3 + \delta \in H$ (add $(\lfloor r'_{40}/D \rfloor + r'_{42} + 1)\delta$ to $m'_4 g_4$) fits under $P_2$, so again $F \in H$.

\emph{Branch-1 root ceilings (used in Stages~3--4 for Regimes~II-U and~II-W):} Recall that Branch~1 (resp.\ Branch~2) of a $\min(\cdot, \cdot)$ floor denotes its first (resp.\ second) argument.
\begin{itemize}
\item \emph{Half~1 ($q \ge q' + 1$):} In II-U, if $b_1 - p \le q + 1 + s$, then subtracting $(b_1 - p)\delta$ from $h_0$ gives $(a_1 + (b_1 - p) D - r'') g_0 - \delta \in H$, forcing $m'_0 \le u'^* \le a_1 + (b_1 - p) D - r'' - 1$ and ruling out Branch~1 of~\eqref{eq:lw_m0_floor}; hence whenever Branch~1 of~\eqref{eq:lw_m0_floor} applies, $b_1 - p \ge q + 2 + s$ and $b_1 \ge q' + 3 \ge r'_{02} + 3$. Symmetrically in II-W, $d_1 - s \le p + q + 1$ gives $(c_1 + d_1 - s) g_4 - \delta \in H$, ruling out Branch~1 of~\eqref{eq:lw_m4_floor}; hence whenever Branch~1 of~\eqref{eq:lw_m4_floor} applies, $d_1 - s \ge p + q + 2$ and $d_1 \ge q' + 3 \ge r'_{42} + 3$.
\item \emph{Half~2 ($q' \ge q + 1$):} In II-U, put $t_1 := \lceil (a_K - r^\dagger)/D \rceil$; if $t_1 \le q' + 1 + s'$, adding $t_1\delta + (t_1 D + r^\dagger - a_K) g_0$ to $h_{K+1} = (a_K - D) g_0 + (b_K + 1) g_1 = p' g_0 + (q' + 1) g_2 + s' g_4$ yields $r^\dagger g_0 + (b_K + t_1) g_1 + \delta \in H$, forcing $u^\dagger \le b_K + t_1 - 1$ and ruling out Branch~1 of~\eqref{eq:lw_m1_floor} (since $1 + \lfloor (a_K - r^\dagger)/D \rfloor \ge t_1$). Hence either Branch~2 of~\eqref{eq:lw_m1_floor} applies (giving $\lceil a_K/D \rceil \ge t_1 \ge u^\dagger - b_K + 1 \ge R_{13}^\dagger + R_{15}^\dagger + \beta + p + 2$), or Branch~1 applies and $\lceil a_K/D \rceil \ge t_1 \ge q' + 2 + s' \ge q + 3 \ge R_{13}^\dagger + 3$. Symmetrically in II-W, if $c_K - s' \le \lfloor p'/D \rfloor + q' + 1$, raising $c_K - s'$ copies of $g_4 + \delta = g_5$ in $h_{K+1}$ yields $(c_K + d_K - s') g_5 + \delta \in H$, forcing $w^{\dagger\dagger} \le c_K + d_K - s' - 1$ and ruling out Branch~1 of~\eqref{eq:lw_m5_floor}. Hence either Branch~2 of~\eqref{eq:lw_m5_floor} applies (giving $c_K \ge R_{51}^{\dagger\dagger} + R_{53}^{\dagger\dagger} + \varepsilon + s + 2$), or Branch~1 applies and $c_K - s' \ge \lfloor p'/D \rfloor + q' + 2$, so $c_K \ge q + 3 \ge R_{53}^{\dagger\dagger} + 3$.
\end{itemize}
\end{proof}

\begin{lemma}[Lower-Weighted \textup{AA} Stage~3: Elimination of Half~1]\label{lem:lw_aa_stage3}
No surviving configuration of Lemma~\ref{lem:lw_aa_stage12} can lie in \textup{Half~1} (DOWN-heavy).
\end{lemma}

\begin{proof}
In Regime~I (Half~1):
\begin{enumerate}
\item If $\Delta_{\mathrm{UP}} \ge 0$, Stage~2 gives $a_K \ge \tilde{q}' + 1 + s' \ge \tilde{q}' + 2$ (as $s' \ge 1$); if $R_{31}^\dagger \ge \tilde{q}'$ and $a_K - p' \le \tilde{q}' + s'$, combining $u^\dagger \le a_K + b_K - p' - 1$ (from Stage~2) with~\eqref{eq:lw_m3_floor} cancels $b_K$ and gives $a_K \ge R_{31}^\dagger + R_{35}^\dagger + \beta + p + p' + 2 \ge \tilde{q}' + 2$. Thus $a_K \ge \tilde{q}' + 2$ in both cases. Setting $t := \lceil (q' + 1 - \gamma_K)/D \rceil \le \tilde{q}' - K$, if $\eta_K \ge t$ then converting $t$ copies of $g_1 = D g_0 + \delta$ and $(t + 1)$ copies of $\{g_2, g_4\} + \delta$ in $F = (2 h_K - h_{K+1} + \delta) + X_K - g_2 - g_5$ gives $F \in H$. Hence $q' \ge \gamma_K + \eta_K D = W_X - 1$, so $r := \lfloor (q' + 1)/W_X \rfloor \ge 1$. Set $r' := \lfloor r'_{20}/W_X \rfloor \in [0, r]$.
\item Suppose $r'_{24} + r'(\varepsilon + 1) \le c_1 + d_1 - 1$, and set $k := \max(0, r'_{24} + (r' + 1)(\varepsilon + 1) - c_1) \le d_1 + \varepsilon$ and $j' := \max(0, \lceil (r'_{20} - (r' + 1) A - D + 1)/D \rceil) \le (r' + 1) B - 1$. Combining $F + g_1 = (D - 1) g_0 + \beta g_3 + c_1 g_4 + (d_1 + \varepsilon) g_5$, $-(r' + 1)\mathcal{E}_{\mathrm{DN}} = 0$, $m'_2 g_2 - r'_{20} g_0 - r'_{24} g_4 = 0$, $j'(D g_0 - g_1 - g_2 + g_3) = 0$, and $k(-g_2 + g_3 + g_4 - g_5) = 0$ yields the exact identity
\begin{align*}
F \;=\;& \bigl(D - 1 + (r' + 1) A + j' D - r'_{20}\bigr) g_0 + \bigl((r' + 1) B - 1 - j'\bigr) g_1\\
&+ \bigl(m'_2 - (r' + 1)(\beta + 1) - j' - k\bigr) g_2 + (\beta + j' + k) g_3\\
&+ \bigl(c_1 - r'_{24} - (r' + 1)(\varepsilon + 1) + k\bigr) g_4 + (d_1 + \varepsilon - k) g_5.
\end{align*}
Every coefficient other than $g_2$ is nonnegative by definition of $j', k$, while $(r' + 1)(\beta + 1) + j' \le \lceil r'_{20}/D \rceil + \beta$ (since $A = \gamma_K + D + 1 \ge 7 D + 1$ from $\gamma_1 \ge 2 D$ and $K \ge 5$) and both branches of~\eqref{eq:lw_m2_floor} (using $a_K \ge \tilde{q}' + 2$ and $b_1 \ge q + 2 + s \ge d_1 + \beta$ in Branch~2) make the $g_2$-coefficient positive, giving $F \in H$. Thus $r'_{24} + r'(\varepsilon + 1) \ge c_1 + d_1$, whence $c_K + d_1 + \beta \le s' + r'(\varepsilon + 1) + 1$ (and $d_1 + \beta \le r(\varepsilon + 1) + 1$).
\item Adding $u^\dagger g_3 + \delta$ to both sides of $h_{K+1} - h_1 - K(g_3 - g_2) + r\,\mathcal{E}_{\mathrm{DN}} = 0$ (using $g_1 = D g_0 + \delta$ and $h_1 = (c_1 + d_1) g_4 + d_1\delta$) yields the exact identity
\begin{align*}
u^\dagger g_3 + \delta \;=\;& (q' + 1 - r W_X) g_0 + \bigl(K + p' + r(\beta + B + 1) + d_1 - 1\bigr) g_2\\
&+ (u^\dagger - K - r B - d_1 + 1) g_3 + \bigl(s' + 2 - c_K - \beta + (r - 1)(\varepsilon + 1) - d_1\bigr) g_4.
\end{align*}
Both branches of~\eqref{eq:lw_m3_floor} (with $\tilde{q}' \ge r(B + K + 2)$ and $d_1 + \beta \le r(\varepsilon + 1) + 1$) give $u^\dagger \ge K + r B + d_1 - 1$. Since $u^\dagger g_3 + \delta \notin H$, the $g_4$-coefficient must be $\le -1$, giving $c_K + d_1 + \beta \ge s' + (r - 1)(\varepsilon + 1) + 3$. Chaining with step~(2) forces $r' = r$ and $q' \ge r'_{20} \ge r W_X$.
\item Combining $F = h_1 + W_1 - g_1$ (using the $\{2, 3\}$-representation of $h_1$), $h_{K+1} - h_1 - K\delta = 0$ (equating the $\SDN$-root of $h_{K+1}$ with the $\{4, 5\}$-representation of $h_1 + K\delta$), and $+r\,\mathcal{E}_{\mathrm{DN}} = 0$ now yields
\begin{align*}
F \;=\;& (q' - r W_X) g_0 + \bigl(a_1 + \beta + p' + r(\beta + B + 1) + d_1 + 1\bigr) g_2\\
&+ (b_1 - d_1 - r B - 1) g_3 + \bigl(s' + r(\varepsilon + 1) + 1 - c_K - d_1 - \beta\bigr) g_4.
\end{align*}
The $g_0$- and $g_4$-coefficients are nonnegative by steps~(2)--(3), and both $b_1 - p \ge q + 2 + s$ and $b_1 - p \le q + 1 + s$ (where~\eqref{eq:lw_m2_floor} forces $b_1 \ge \lceil r W_X/D \rceil + \varepsilon + s + 3$) give $b_1 \ge d_1 + r B + 1$, yielding $F \in H$, contradiction.
\end{enumerate}
In Regimes~II-U and~II-W (Half~1), set $r := \lfloor (q' + 1)/W_{X'} \rfloor \ge 1$ (since $a_K$ or $c_K$ exceeds $q' - \gamma_K + 2$, forcing $q' \ge W_{X'} - 1$) and $r' := \lfloor r'_{02}/W_{X'} \rfloor$ (II-U) or $\lfloor r'_{42}/W_{X'} \rfloor$ (II-W) in $[0, r]$. We prove the $(r' + 1)$-fold wall~\eqref{eq:lw_h1_walls} separately in each flavor:
\begin{itemize}
\item \emph{Regime~II-U wall:} Suppose $c_K + d_1 + \beta \ge s' + r'(\varepsilon + 1) + 2$, so $r'_{04} + r'(\varepsilon + 1) \le c_1 + d_1 - 1$ (using $r'_{04} \le \varepsilon + s'$ and $c_1 = c_K + \beta + \varepsilon - 1$). Set $j' := \max(0, r'_{02} - (r' + 1) A) \le (r' + 1) B - 1$ and $k := \max(0, r'_{04} + (r' + 1)(\varepsilon + 1) - c_1) \le d_1 + \varepsilon$. Combining $F + g_3 = r_W g_0 + \beta g_1 + c_1 g_4 + (d_1 + \varepsilon) g_5$, $-(r' + 1)\mathcal{E}'_{\mathrm{DN}} = 0$, $m'_0 g_0 - r'_{02} g_2 - r'_{04} g_4 = 0$, $j'(-D g_0 + g_1 + g_2 - g_3) = 0$, and $k(-D g_0 + g_1 + g_4 - g_5) = 0$ yields
\begin{align*}
F \;=\;& \bigl(m'_0 + r_W - (r' + 1)(\beta D + r_W + 1) - (j' + k) D\bigr) g_0 + (\beta + j' + k) g_1\\
&+ \bigl((r' + 1) A + j' - r'_{02}\bigr) g_2 + \bigl((r' + 1) B - 1 - j'\bigr) g_3\\
&+ \bigl(c_1 + k - r'_{04} - (r' + 1)(\varepsilon + 1)\bigr) g_4 + (d_1 + \varepsilon - k) g_5 \;\in\; H,
\end{align*}
every coefficient other than $g_0$ nonnegative by definition of $j', k$, and the $g_0$-coefficient nonnegative via~\eqref{eq:lw_m0_floor} (using $b_1 \ge q' + 3 \ge r'_{02} + 3$ when Branch~1 applies), contradiction.
\item \emph{Regime~II-W wall:} Suppose $a_K + (b_1 + \varepsilon - 1) D \ge p' + r_W + r'(\beta D + r_W + 1) + 1$, so $r'_{40} + (r' + 1)(\beta D + r_W + 1) - a_1 - r_W \le (b_1 + \beta) D$ (using $r'_{40} \le p' + \beta D + r_W$ and $a_1 = a_K + (\beta + \varepsilon - 1) D$). Set $j' := \max(0, r'_{42} - (r' + 1) A) \le (r' + 1) B - 1$ and $k := \max(0, \lceil (r'_{40} + (r' + 1)(\beta D + r_W + 1) - a_1 - r_W)/D \rceil) \le b_1 + \beta$. Combining $F + g_3 = (a_1 + r_W) g_0 + (b_1 + \beta) g_1 + \varepsilon g_5$, $-(r' + 1)\mathcal{E}'_{\mathrm{DN}} = 0$, $m'_4 g_4 - r'_{40} g_0 - r'_{42} g_2 = 0$, $j'(g_2 - g_3 - g_4 + g_5) = 0$, and $k(D g_0 - g_1 - g_4 + g_5) = 0$ yields
\begin{align*}
F \;=\;& \bigl(a_1 + r_W + k D - r'_{40} - (r' + 1)(\beta D + r_W + 1)\bigr) g_0 + (b_1 + \beta - k) g_1\\
&+ \bigl((r' + 1) A + j' - r'_{42}\bigr) g_2 + \bigl((r' + 1) B - 1 - j'\bigr) g_3\\
&+ \bigl(m'_4 - (r' + 1)(\varepsilon + 1) - j' - k\bigr) g_4 + (\varepsilon + j' + k) g_5 \;\in\; H,
\end{align*}
every coefficient other than $g_4$ nonnegative by definition of $j', k$, and the $g_4$-coefficient nonnegative via~\eqref{eq:lw_m4_floor} (using $d_1 \ge q' + 3 \ge r'_{42} + 3$ when Branch~1 applies), contradiction.
\end{itemize}
Hence the $(r' + 1)$-fold wall holds:
\begin{equation}\label{eq:lw_h1_walls}
c_K + d_1 + \beta \le s' + r'(\varepsilon + 1) + 1 \;\;(\text{II-U}), \qquad
a_K + (b_1 + \varepsilon - 1) D \le p' + r_W + r'(\beta D + r_W + 1) \;\;(\text{II-W}).
\end{equation}
Adding $u^\dagger g_1 + \delta$ (II-U, $p' = 0$) or $w^{\dagger\dagger} g_5 + \delta$ (II-W, $s' = 0$) to $h_{K+1} - h_1 - K\delta + r\,\mathcal{E}'_{\mathrm{DN}} = 0$ yields
\begin{align*}
u^\dagger g_1 + \delta \;=\;& \bigl(r(\beta D + r_W + 1) + (K + d_1 + r B - 1) D\bigr) g_0 + (u^\dagger - K - r B - d_1 + 1) g_1\\
&+ (q' + 1 - r W_{X'}) g_2 + \bigl(s' + 2 - c_K - d_1 - \beta + (r - 1)(\varepsilon + 1)\bigr) g_4 && (\text{II-U}),\\
w^{\dagger\dagger} g_5 + \delta \;=\;& \bigl(p' + r_W + (r - 1)(\beta D + r_W + 1) + 1 - a_K - (b_1 + \varepsilon - 1) D\bigr) g_0 + (q' + 1 - r W_{X'}) g_2\\
&+ \bigl(K + b_1 + r(\varepsilon + B + 1) - 1\bigr) g_4 + (w^{\dagger\dagger} - K - r B - b_1 + 1) g_5 && (\text{II-W}).
\end{align*}
Since~\eqref{eq:lw_m1_floor}--\eqref{eq:lw_m5_floor} make the $g_1$- (II-U) and $g_5$-coefficients (II-W) nonnegative while $u^\dagger g_1 + \delta \notin H$ and $w^{\dagger\dagger} g_5 + \delta \notin H$, the $g_4$-coefficient (II-U) or $g_0$-coefficient (II-W) must be $\le -1$; chaining with~\eqref{eq:lw_h1_walls} locks $r' = r$ and $q' \ge r W_{X'}$. Substituting into $F = h_1 + W_1 - g_3 + (h_{K+1} - h_1 - K\delta) + r\,\mathcal{E}'_{\mathrm{DN}}$ then yields
\begin{align*}
F \;=\;& \bigl(a_1 + r_W + p' + \beta D + r(\beta D + r_W + 1 + B D) + (d_1 + 1) D\bigr) g_0\\
&+ (b_1 - d_1 - r B - 1) g_1 + (q' - r W_{X'}) g_2 + \bigl(s' + r(\varepsilon + 1) + 1 - c_K - d_1 - \beta\bigr) g_4 && (\text{II-U}),\\
F \;=\;& \bigl(p' + r_W + r(\beta D + r_W + 1) - a_K - (b_1 + \varepsilon - 1) D\bigr) g_0 + (q' - r W_{X'}) g_2\\
&+ \bigl(c_1 + \varepsilon + s' + r(\varepsilon + B + 1) + b_1 + 1\bigr) g_4 + (d_1 - b_1 - r B - 1) g_5 && (\text{II-W}).
\end{align*}
Every coefficient is nonnegative: $q' - r W_{X'} \ge 0$ and the $g_4$- (II-U) or $g_0$-coefficient (II-W) is $\ge 0$ by~\eqref{eq:lw_h1_walls} at $r' = r$; in II-U, $d_1 + \beta \le r(\varepsilon + 1) + 1$ (from~\eqref{eq:lw_h1_walls} with $s' \le c_K$) while either $b_1 - p \ge q + 2 + s$ (giving $b_1 \ge q' + 3 \ge r(B + K + 2) + 2 > d_1 + r B + 1$) or $b_1 - p \le q + 1 + s$ (where~\eqref{eq:lw_m0_floor} forces $b_1 \ge r'_{02} + r'_{04} + 1 \ge r W_{X'} + \varepsilon + s + 2 > d_1 + r B + 1$); symmetrically in II-W, $b_1 + \varepsilon \le r(\beta + 1) + 1$ while $d_1 - s \ge p + q + 2$ or~\eqref{eq:lw_m4_floor} gives $d_1 \ge r(B + K + 2) + 2 > b_1 + r B + 1$. Thus $F \in H$ in both flavors.
\end{proof}

\begin{lemma}[Lower-Weighted \textup{AA} Stage~4: Elimination of Half~2]\label{lem:lw_aa_stage4}
No surviving configuration of Lemma~\ref{lem:lw_aa_stage12} can lie in \textup{Half~2} (UP-heavy).
\end{lemma}

\begin{proof}
In Regime~I (Half~2, where $p = 0, s \ge s' + 1 \ge 1, \tilde{q}' \ge \tilde{r}'_{20} \ge q + 1, b_1 \ge q + 3$):
\begin{enumerate}
\item Setting $t_{\mathrm{up}} := q + 1 - \eta_1 \ge 3$, if $\gamma_1 \ge t_{\mathrm{up}} D$ then substituting $h_1 = c_1 g_4 + d_1 g_5$ (converting one $g_4 = g_5 - \delta$ if $s = d_1$) into $F = h_1 + X_1 - g_2 - g_5$, converting $t_{\mathrm{up}}$ copies of $D g_0 = g_1 - \delta$ inside $X_1 = \gamma_1 g_0 + \eta_1 g_1$, and replacing $(q + 1) g_1 + s g_5 = h_0 = (a_1 + 1) g_2 + (b_1 - 1) g_3$ cancels $g_2, g_5$ and leaves $b_1 - 1 \ge q + 2 > t_{\mathrm{up}} + 1$ copies of $g_3$ to absorb $-(t_{\mathrm{up}} + 1)\delta$ via $g_3 - \delta = g_2$, giving $F \in H$. Thus $(q + 1) D \ge W_X$, so $r_{\mathrm{up}} := \lfloor (q + 1) D / W_X \rfloor \ge 1$. Set $z := \lfloor (\mu^\dagger + R_{31}^\dagger D) / W_X \rfloor \in [0, r_{\mathrm{up}}]$.
\item Suppose $R_{35}^\dagger + z(\varepsilon + 1) \le c_K + d_K - 1$. Set $j^\dagger := \max(0, R_{31}^\dagger - (z + 1) B')$, $i^\dagger := 1$ if $j^\dagger = 0$ and $(z + 1) A' \le \mu^\dagger$ (else $i^\dagger := 0$), and $k^\dagger := \max(0, R_{35}^\dagger + (z + 1)(\varepsilon + 1) - d_K - i^\dagger) \le c_K + \varepsilon - i^\dagger$. Combining $F + g_0 = \beta g_2 + (c_K + \varepsilon) g_4 + d_K g_5$, $-(z + 1)\mathcal{E}_{\mathrm{UP}} = 0$, $M_u^\dagger g_3 - \mu^\dagger g_0 - R_{31}^\dagger g_1 - R_{35}^\dagger g_5 = 0$, $j^\dagger(-D g_0 + g_1 + g_2 - g_3) = 0$, $i^\dagger(D g_0 - g_1 - g_4 + g_5) = 0$, and $k^\dagger(g_2 - g_3 - g_4 + g_5) = 0$ yields
\begin{align*}
F \;=\;& \bigl((z + 1) A' - \mu^\dagger - 1 - (j^\dagger - i^\dagger) D\bigr) g_0 + \bigl((z + 1) B' - R_{31}^\dagger + j^\dagger - i^\dagger\bigr) g_1\\
&+ (\beta + j^\dagger + k^\dagger) g_2 + \bigl(M_u^\dagger - (z + 1)(\beta + 1) - j^\dagger - k^\dagger\bigr) g_3\\
&+ (c_K + \varepsilon - i^\dagger - k^\dagger) g_4 + \bigl(d_K + i^\dagger - R_{35}^\dagger - (z + 1)(\varepsilon + 1) + k^\dagger\bigr) g_5 \in H,
\end{align*}
all coefficients nonnegative by construction and~\eqref{eq:lw_m3_floor}, contradiction. Thus $c_K + d_1 + \beta \le s + z(\varepsilon + 1) + 1$.
\item Set $n_0 := \lceil r_{\mathrm{up}} A' / D \rceil \le q - K - 2$. Combining $h_0 - h_K + K\delta = 0$ ($p = 0$) and $r_{\mathrm{up}}\,\mathcal{E}_{\mathrm{UP}} = 0$ gives
\begin{align*}
u'^* g_2 - \delta \;=\;& (n_0 D - r_{\mathrm{up}} A') g_0 + (q + 1 - r_{\mathrm{up}} B' - n_0) g_1 + (u'^* - K - n_0 - c_K + 1) g_2\\
&+ \bigl(K + r_{\mathrm{up}}(\beta + 1) + n_0 + c_K - 1\bigr) g_3 + \bigl(s + 2 - d_1 - \beta + (r_{\mathrm{up}} - 1)(\varepsilon + 1) - c_K\bigr) g_5.
\end{align*}
Since~\eqref{eq:lw_m2_floor} gives $u'^* \ge m'_2 > K + n_0 + c_K - 1$ and $u'^* g_2 - \delta \notin H$, the $g_5$-coefficient is $\le -1$; chaining with step~(2) forces $z = r_{\mathrm{up}}$ and $(q + 1) D \ge r_{\mathrm{up}} W_X + 1$.
\item From $(q + 1) D \ge r_{\mathrm{up}}(A' + B' D) + 1$ in step~(3), $m_0 := \lceil (1 + r_{\mathrm{up}} A') / D \rceil$ satisfies $q + 1 - r_{\mathrm{up}} B' - m_0 \ge 0$ (and $m_0 \le q - K - 2$ since $B' \ge K + 3$). Combining $F = h_K + W_K - g_0$, $h_0 - h_K + K\delta = 0$, and $r_{\mathrm{up}}\,\mathcal{E}_{\mathrm{UP}} = 0$ yields
\begin{align*}
F \;=\;& (m_0 D - 1 - r_{\mathrm{up}} A') g_0 + (q + 1 - r_{\mathrm{up}} B' - m_0) g_1 + (a_K - c_K - m_0) g_2\\
&+ \bigl(b_K + \beta + r_{\mathrm{up}}(\beta + 1) + m_0 + c_K\bigr) g_3 + \bigl(s + r_{\mathrm{up}}(\varepsilon + 1) + 1 - c_K - d_1 - \beta\bigr) g_5 \in H,
\end{align*}
all coefficients nonnegative (using $a_K \ge c_K + m_0$ from the $h_{K+1}$ ceiling or~\eqref{eq:lw_m3_floor}), contradiction.
\end{enumerate}
In Regimes~II-U and~II-W (Half~2), set $r_{\mathrm{up}} := \lfloor (q + 1)/W_{X'} \rfloor \ge 1$ (since $b_1 - p$ or $d_1 - s$ exceeds $q - \eta_1 + 2$, forcing $q \ge W_{X'} - 1$) and $z := \lfloor R_{13}^\dagger / W_{X'} \rfloor$ (II-U) or $\lfloor R_{53}^{\dagger\dagger} / W_{X'} \rfloor$ (II-W) in $[0, r_{\mathrm{up}}]$. We prove the $(z + 1)$-fold UP wall~\eqref{eq:lw_h2_walls} separately in each flavor:
\begin{itemize}
\item \emph{Regime~II-U wall:} Suppose $c_K + d_1 + \beta \ge s + z(\varepsilon + 1) + 2$, so $k_0 := \max(0, R_{15}^\dagger + (z + 1)(\varepsilon + 1) - d_K) \le c_K + \varepsilon$ (using $R_{15}^\dagger \le \varepsilon + s$). Set $N_0 := \lceil ((z + 1)(r_W + 1) + r_{\mathrm{lo}} - r^\dagger - \beta D - r_W)/D \rceil$, $j^\dagger := \min((z + 1) A'_0 - 1,\; \max(0, R_{13}^\dagger - (z + 1) B'_0, N_0 - k_0))$, and $k^\dagger := \max(k_0, N_0 - j^\dagger)$. Since $r_W + 1 \le D$, $r_{\mathrm{lo}} \le D - 1$, and $A'_0 = \gamma_1 \ge 1$, we have $N_0 = \lceil (z(r_W + 1) + r_{\mathrm{lo}} + 1 - r^\dagger - \beta D)/D \rceil \le z + 1 \le (z + 1) A'_0$, so $N_0 - ((z + 1) A'_0 - 1) \le 1$, giving $k^\dagger \le \max(k_0, 1) \le c_K + \varepsilon$; moreover $R_{13}^\dagger - (z + 1) B'_0 \le (z + 1) A'_0 - 1$ gives $j^\dagger \ge R_{13}^\dagger - (z + 1) B'_0$ and $j^\dagger + k^\dagger \ge N_0$. Combining $F + g_2 = (\beta D + r_W) g_0 + (c_K + \varepsilon) g_4 + d_K g_5$, $-(z + 1)\mathcal{E}'_{\mathrm{UP}} = 0$, $M_1^\dagger g_1 - (r_{\mathrm{lo}} - r^\dagger) g_0 - R_{13}^\dagger g_3 - R_{15}^\dagger g_5 = 0$, $j^\dagger(D g_0 - g_1 - g_2 + g_3) = 0$, and $k^\dagger(D g_0 - g_1 - g_4 + g_5) = 0$ yields
\begin{align*}
F \;=\;& \bigl(\beta D + r_W + (j^\dagger + k^\dagger) D - (z + 1)(r_W + 1) - (r_{\mathrm{lo}} - r^\dagger)\bigr) g_0\\
&+ \bigl(M_1^\dagger - (z + 1)\beta - j^\dagger - k^\dagger\bigr) g_1 + \bigl((z + 1) A'_0 - 1 - j^\dagger\bigr) g_2\\
&+ \bigl((z + 1) B'_0 + j^\dagger - R_{13}^\dagger\bigr) g_3 + (c_K + \varepsilon - k^\dagger) g_4 + \bigl(d_K + k^\dagger - R_{15}^\dagger - (z + 1)(\varepsilon + 1)\bigr) g_5 \;\in\; H,
\end{align*}
every coefficient other than $g_1$ nonnegative by choice of $j^\dagger, k^\dagger$, and the $g_1$-coefficient nonnegative via~\eqref{eq:lw_m1_floor}, contradiction.
\item \emph{Regime~II-W wall:} Suppose $a_K + (b_1 + \varepsilon - 1) D \ge p D + r_{\mathrm{lo}} + z(\beta D + r_W + 1) + 1$. Set $j^\dagger := \max(0, R_{53}^{\dagger\dagger} - (z + 1) B'_0) \le (z + 1) A'_0 - 1$ and $k^\dagger := \max(0, R_{51}^{\dagger\dagger} + (z + 1)\beta - b_K)$. If $k^\dagger > 0$, set $m_2 = m_4 := 0$; then $R_{51}^{\dagger\dagger} \le \beta + p$ and $b_K = b_1 + \beta + \varepsilon - 1$ give $k^\dagger D \le (p + (z + 1)\beta - (b_1 + \varepsilon - 1)) D$, making the $g_0$-coefficient below $\ge r^{\dagger\dagger} \ge 0$. If $k^\dagger = 0$, set $N_0 := \lceil ((z + 1)(r_W + 1) + r_{\mathrm{lo}} - r^{\dagger\dagger} - a_K - \beta D - r_W)/D \rceil$, $m^\dagger := \max(0, N_0)$, $m_2 := \min(m^\dagger, (z + 1) A'_0 - 1 - j^\dagger) \ge 0$, and $m_4 := m^\dagger - m_2 \ge 0$; since $r_W + 1 \le D$, $r_{\mathrm{lo}} + 1 \le D$, $a_K \ge 1$, and $\beta \ge 3$, we have $N_0 \le z - 2$ (forcing $m_4 < j^\dagger$ whenever $m_4 > 0$), while the assumed wall failure gives $(b_K - R_{51}^{\dagger\dagger} - (z + 1)\beta) D \ge (z + 1)(r_W + 1) + r_{\mathrm{lo}} - r^{\dagger\dagger} - a_K - \beta D - r_W$, hence $m^\dagger \le b_K - R_{51}^{\dagger\dagger} - (z + 1)\beta$. Combining $F + g_2 = (a_K + \beta D + r_W) g_0 + b_K g_1 + \varepsilon g_4$, $-(z + 1)\mathcal{E}'_{\mathrm{UP}} = 0$, $M_5^{\dagger\dagger} g_5 - (r_{\mathrm{lo}} - r^{\dagger\dagger}) g_0 - R_{51}^{\dagger\dagger} g_1 - R_{53}^{\dagger\dagger} g_3 = 0$, $j^\dagger(-g_2 + g_3 + g_4 - g_5) = 0$, $k^\dagger(-D g_0 + g_1 + g_4 - g_5) = 0$, $m_2(D g_0 - g_1 - g_2 + g_3) = 0$, and $m_4(D g_0 - g_1 - g_4 + g_5) = 0$ yields
\begin{align*}
F \;=\;& \bigl(a_K + \beta D + r_W + (m_2 + m_4 - k^\dagger) D - (z + 1)(r_W + 1) - (r_{\mathrm{lo}} - r^{\dagger\dagger})\bigr) g_0\\
&+ \bigl(b_K + k^\dagger - m_2 - m_4 - R_{51}^{\dagger\dagger} - (z + 1)\beta\bigr) g_1 + \bigl((z + 1) A'_0 - 1 - j^\dagger - m_2\bigr) g_2\\
&+ \bigl((z + 1) B'_0 + j^\dagger + m_2 - R_{53}^{\dagger\dagger}\bigr) g_3 + (\varepsilon + j^\dagger + k^\dagger - m_4) g_4\\
&+ \bigl(M_5^{\dagger\dagger} - (z + 1)(\varepsilon + 1) - j^\dagger - k^\dagger + m_4\bigr) g_5 \;\in\; H,
\end{align*}
every coefficient other than $g_5$ nonnegative by the bounds above, and the $g_5$-coefficient nonnegative via~\eqref{eq:lw_m5_floor} (using $c_K \ge q + 3 \ge R_{53}^{\dagger\dagger} + 3$ whenever Branch~1 applies), contradiction.
\end{itemize}
Hence the $(z + 1)$-fold UP wall holds:
\begin{equation}\label{eq:lw_h2_walls}
c_K + d_1 + \beta \le s + z(\varepsilon + 1) + 1 \;\;(\text{II-U}), \qquad
a_K + (b_1 + \varepsilon - 1) D \le p D + r'' + r_W + z(\beta D + r_W + 1) \;\;(\text{II-W}).
\end{equation}
Adding $u'^* g_0 - \delta$ (II-U, $p = 0$) or $w'^{**} g_4 - \delta$ (II-W, $s = 0$) to $h_0 - h_K + K\delta + r_{\mathrm{up}}\,\mathcal{E}'_{\mathrm{UP}} = 0$ yields
\begin{align*}
u'^* g_0 - \delta \;=\;& \bigl(u'^* + r'' + r_{\mathrm{up}}(r_W + 1) - (K + c_K + r_{\mathrm{up}} A'_0 - 1) D\bigr) g_0\\
&+ \bigl(K + c_K + r_{\mathrm{up}}(\beta + A'_0) - 1\bigr) g_1 + (q + 1 - r_{\mathrm{up}} W_{X'}) g_3\\
&+ \bigl(s + 2 - c_K - d_1 - \beta + (r_{\mathrm{up}} - 1)(\varepsilon + 1)\bigr) g_5 && (\text{II-U}),\\
w'^{**} g_4 - \delta \;=\;& \bigl(p D + r'' + r_W + (r_{\mathrm{up}} - 1)(\beta D + r_W + 1) + 1 - a_K - (b_1 + \varepsilon - 1) D\bigr) g_0\\
&+ (q + 1 - r_{\mathrm{up}} W_{X'}) g_3 + \bigl(w'^{**} + b_1 - p - r_{\mathrm{up}}(\beta + A'_0)\bigr) g_4\\
&+ \bigl(r_{\mathrm{up}}(K + A'_0 + 1) + p - b_1\bigr) g_5 && (\text{II-W}).
\end{align*}
By~\eqref{eq:lw_m0_floor}--\eqref{eq:lw_m4_floor} (and $b_1 - p \le r_{\mathrm{up}}(\beta + 1) + 1$ from~\eqref{eq:lw_h2_walls} in II-W), every other coefficient is nonnegative while $u'^* g_0 - \delta \notin H$ and $w'^{**} g_4 - \delta \notin H$, forcing the $g_5$- (II-U) or $g_0$-coefficient (II-W) to be $\le -1$; chaining with~\eqref{eq:lw_h2_walls} locks $z = r_{\mathrm{up}}$ and $q \ge r_{\mathrm{up}} W_{X'}$. Combining $F = h_K + W_K - g_2$, $h_0 - h_K + K\delta = 0$, and $r_{\mathrm{up}}\,\mathcal{E}'_{\mathrm{UP}} = 0$ yields
\begin{align*}
F \;=\;& \bigl(a_K + r_W + r'' + r_{\mathrm{up}}(r_W + 1) - (c_K + r_{\mathrm{up}} A'_0 + 1) D\bigr) g_0\\
&+ \bigl(b_K + \beta + p + r_{\mathrm{up}}(\beta + A'_0) + c_K + 1\bigr) g_1 + (q - r_{\mathrm{up}} W_{X'}) g_3\\
&+ \bigl(s + r_{\mathrm{up}}(\varepsilon + 1) + 1 - c_K - d_1 - \beta\bigr) g_5 && (\text{II-U}),\\
F \;=\;& \bigl(p D + r'' + r_W + r_{\mathrm{up}}(\beta D + r_W + 1) - a_K - (b_1 + \varepsilon - 1) D\bigr) g_0 + (q - r_{\mathrm{up}} W_{X'}) g_3\\
&+ \bigl(c_K + b_1 - p + \varepsilon - 2 - r_{\mathrm{up}}(A'_0 + \beta)\bigr) g_4\\
&+ \bigl(d_K + s + r_{\mathrm{up}}(A'_0 + K + 1) + p - b_1 + 2\bigr) g_5 && (\text{II-W}).
\end{align*}
Every coefficient is nonnegative ($q - r_{\mathrm{up}} W_{X'} \ge 0$, and the $g_5$- (II-U) or $g_0$-coefficient (II-W) is $\ge 0$ by~\eqref{eq:lw_h2_walls} at $z = r_{\mathrm{up}}$):
\begin{itemize}
\item \emph{Regime~II-U:} By the Stage~2 Branch-1 root ceiling (applied at $z = r_{\mathrm{up}}$), either $\lceil a_K/D \rceil \ge q' + 2 + s'$ or $\lceil a_K/D \rceil \ge R_{13}^\dagger + R_{15}^\dagger + \beta + p + 2 \ge r_{\mathrm{up}} W_{X'} + c_K + K + \beta + 1$. Since $r_{\mathrm{up}} A'_0 \le q - K - 1$ and $c_K + \beta \le s' + 2$, both alternatives give $\lceil a_K/D \rceil \ge c_K + r_{\mathrm{up}} A'_0 + 2$, making the $g_0$-coefficient positive.
\item \emph{Regime~II-W:} We have $b_1 - p \ge 0$ while~\eqref{eq:lw_h2_walls} gives $b_1 - p \le r_{\mathrm{up}}(\beta + 1) + 1$, making the $g_5$-coefficient $\ge d_K + s + r_{\mathrm{up}}(A'_0 + \varepsilon) + 1 > 0$. By the Stage~2 Branch-1 root ceiling, either $c_K \ge q + 3$ or $c_K \ge R_{51}^{\dagger\dagger} + R_{53}^{\dagger\dagger} + \varepsilon + s + 2 \ge r_{\mathrm{up}} W_{X'} + 2$, while $r_{\mathrm{up}}(A'_0 + \beta) \le r_{\mathrm{up}}(W_{X'} - \varepsilon - 2) \le q - 1$, making the $g_4$-coefficient positive.
\end{itemize}
Thus $F \in H$ in both flavors.
\end{proof}

\begin{proposition}[Closure of All Surviving \textup{AA} Walks ($K_{\mathrm{AA}} \le 4$)]\label{prop:lw_aa_close}
Under~\eqref{eq:lw_step}, no \textup{AA} two-pair walk of length $K \ge 5$ exists in any of the three surviving configurations of Proposition~\ref{prop:lw_aa_setup}(3). Consequently, $K_{\mathrm{AA}}(H) \le 4$ unconditionally.
\end{proposition}

\begin{proof}
Any putative \textup{AA} walk of length $K \ge 5$ enters one of the three surviving configurations of Proposition~\ref{prop:lw_aa_setup}(3) and therefore falls into Half~1 or Half~2 of Lemma~\ref{lem:lw_aa_stage12}, excluded by Lemmas~\ref{lem:lw_aa_stage3} and~\ref{lem:lw_aa_stage4} respectively.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower_weighted}]
Part~(1) is Proposition~\ref{prop:lw_census}, Part~(2) is Proposition~\ref{prop:lw_m3}, and Part~(3) combines Propositions~\ref{prop:lw_c_axis}--\ref{prop:lw_ab} and~\ref{prop:lw_aa_close}, giving $K_{\max}(H) \le 4$. Substituting $K_{\max}(H) \le 4$ and $M_3(H) \le 8$ into Part~(1) yields
\[
\rho(H) \;\le\; 37 D + 104 + 54 \cdot 4 + 2 \cdot 8 \;=\; 37 D + 336.
\]
Finally, the infinite-in-$D$ sharp families of Theorem~\ref{thm:lower_weighted} are established in Proposition~\ref{prop:lw_sharp} below.
\end{proof}

\begin{proposition}[Infinite-in-$D$ Families Attaining \textup{BB} Length~$2$ and \textup{BA} Length~$3$]\label{prop:lw_sharp}
Consider the two symmetric constant-step base semigroups (ordered as $(g_0, g_1, g_2, g_3, g_4, g_5)$):
\begin{itemize}
\item $T_{\mathrm{BB}} := \langle 40, 79, 114, 153, 24, 63 \rangle$ ($\delta = 39$, $F = 323$), which has a length-$2$ \textup{BB} walk $\{159, 198\}$ on $\{0, 1\} \mid \{4, 5\}$ with neighbors $120 = 3 g_0 = 5 g_4$ and $237 = 3 g_1 = 2 g_4 + 3 g_5$;
\item $T_{\mathrm{BA}} := \langle 112, 125, 132, 145, 64, 77 \rangle$ ($\delta = 13$, $F = 707$), which has a length-$3$ \textup{BA} walk $\{461, 474, 487\}$ on $\{0, 1\} \mid \{4, 5\}$ with lower \textup{B}-stop $448 = 4 g_0 = 7 g_4$ and upper \textup{A}-stop $500 = g_0 + g_2 + 4 g_4$.
\end{itemize}
For either base tuple, fix $g_0$ and multiply the remaining five generators by any integer $D \ge 1$ coprime to $g_0$:
\[
H_{\mathrm{BB}}(D) := \langle 40, 79 D, 114 D, 153 D, 24 D, 63 D \rangle, \qquad
H_{\mathrm{BA}}(D) := \langle 112, 125 D, 132 D, 145 D, 64 D, 77 D \rangle.
\]
Then each lifted semigroup is minimally $6$-generated, symmetric with Frobenius number $D F + (D - 1) g_0$, satisfies~\eqref{eq:lw_step} with step $D\delta$, and attains a weighted \textup{BB} walk of length~$2$ (resp.\ weighted \textup{BA} walk of length~$3$) on $\{0, 1\} \mid \{4, 5\}$ at the scaled degrees $D h$.
\end{proposition}

\begin{proof}
The base tuples $T_{\mathrm{BB}}$ and $T_{\mathrm{BA}}$ are minimally $6$-generated and symmetric with Frobenius numbers $323$ and $707$ (directly verified from their finite Ap\'ery sets modulo $24$ and $64$; see also Table~\ref{tab:b_summary}), and their endpoint classifications follow directly by counting pair totals $(X, Y, Z)$ and upper count $u \le X + Y + Z$:
\begin{itemize}
\item In $T_{\mathrm{BB}}$, $120 + 39 j = 40 X + 114 Y + 24 Z + 39 u$ ($0 \le j \le 3$) forces $u \equiv j \pmod 2$ and $u < j + 2$ (as upper generators are $\ge 63$). At $u = j - 2$, $40 X + 114 Y + 24 Z = 198$ requires $Y \equiv 3 \pmod 4$ with $114 Y \le 198$, impossible. At $u = j$, reducing modulo $8$ gives $Y = 0$ and $5 X + 3 Z = 15$, yielding solely $(X, Z) \in \{(3, 0), (0, 5)\}$: thus $159, 198$ have exact binary factorizations $(2, 1)/(4, 1)$ and $(1, 2)/(3, 2)$, $120 = 3 g_0 = 5 g_4$ is a pure lower \textup{B}-stop, and $237 = 3 g_1 = 2 g_4 + 3 g_5$ is a pure upper \textup{B}-stop.
\item In $T_{\mathrm{BA}}$, $448 + 13 j = 112 X + 132 Y + 64 Z + 13 u$ ($0 \le j \le 4$) forces $u \equiv j \pmod 4$ and $u \le 7$. At $u = j$, $28 X + 33 Y + 16 Z = 112$ gives $Y = 0$ and $(X, Z) \in \{(4, 0), (0, 7)\}$; at $u = j + 4$, $28 X + 33 Y + 16 Z = 99$ forces $(X, Y, Z) = (0, 3, 0)$, contradicting $u \ge 4$; the sole remaining case $j = 4, u = 0$ gives $Y = 1, 7 X + 4 Z = 23$, hence $(X, Y, Z) = (1, 1, 4)$, i.e.\ $500 = g_0 + g_2 + 4 g_4$. Thus $\{461, 474, 487\}$ is a length-$3$ \textup{BA} walk.
\end{itemize}
For any $D \ge 1$ with $\gcd(D, g_0) = 1$, dividing out $D$ at the single generator $g_0$ is the classical single-divisor reduction (see Johnson~\cite{J60} for three generators, Brauer--Shockley~\cite{BS62}, \cite{RGS09}, and Morales~\cite{M91}; as in Theorem~\ref{thm:divisor_red}(2)--(3), here with one coordinate $g_0$): every integer writes uniquely as $D x + r g_0$ ($0 \le r < D$) and belongs to the lifted semigroup $H(D)$ if and only if $x$ belongs to the base semigroup $T$, giving $F(H(D)) = D F(T) + (D - 1) g_0$. Hence $H(D)$ is symmetric if and only if $T$ is (via the reflection $(x, r) \mapsto (F(T) - x, D - 1 - r)$), and dividing the $g_0$-exponent by $D$ yields a support-preserving bijection between $Z_{H(D)}(D h)$ and $Z_T(h)$ that preserves generator minimality, all interior walk degrees, and both neighboring stops.
\end{proof}

\section{Third Extension: Mirror Upper-Weighted Step Family ($g_1 - g_0 = g_3 - g_2 = D g_5 - g_4 = \delta$)}\label{sec:upper_weighted}

We now analyze the complementary one-weighted-pair deformation in which the integer weight $D \ge 1$ sits on the \emph{upper} generator of the third pair:
\begin{equation}\label{eq:uw_step}
g_1 - g_0 \;=\; g_3 - g_2 \;=\; D g_5 - g_4 \;=\; \delta \;>\; 0 \qquad (D \ge 1),
\end{equation}
with the three weighted four-sum identities
\begin{equation}\label{eq:uw_foursum}
g_0 + g_3 = g_1 + g_2, \qquad g_0 + D g_5 = g_1 + g_4, \qquad g_2 + D g_5 = g_3 + g_4.
\end{equation}
Exchanging the two ordinary pairs $\{0, 1\} \leftrightarrow \{2, 3\}$ (denoted $\sigma$) preserves~\eqref{eq:uw_step}. Because the weighted generator $g_5$ is now an \emph{upper} generator, the upper box partition on $\SUP = \langle g_1, g_3, g_5 \rangle$ is exact and single-slice, whereas the lower box partition on $\SDN = \langle g_0, g_2, g_4 \rangle$ splits into $D$ slices indexed by $r \in \{0, \dots, D - 1\}$ via remainder $r g_5$. Keeping the exact $D + 1$ boundary discard on the weighted pair-quadruple slot (rather than relaxing it to $2 D$) together with a sharper joint count for a regular matched pair against its four-vertex and three-vertex opposite components improves the linear coefficient by $1$ and the constant by $3$ compared with Theorem~\ref{thm:lower_weighted}.

\begin{theorem}[Linear Bound for the Mirror Upper-Weighted Family]\label{thm:upper_weighted}
Let $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle$ be any symmetric $6$-generated numerical semigroup satisfying~\eqref{eq:uw_step} for an integer $D \ge 1$. Let $M_3(H)$ be the number of Betti elements with partition $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$ and $K_{\max}(H)$ the maximum length of a contiguous step-$\delta$ two-pair walk across $\{0, 1\} \mid \{2, 3\}$, $\{0, 1\} \mid \{4, 5\}$, and $\{2, 3\} \mid \{4, 5\}$ (or $0$ if none exist). Then:
\begin{enumerate}
\item \textup{(Tightened 85-slot census)} $\rho(H) \le (36 D + 101) + 54 K_{\max}(H) + 2 M_3(H)$.
\item \textup{($D$-independent three-pair cap)} $M_3(H) \le 8$.
\item \textup{($D$-independent two-pair walk caps)} Every two-pair walk with a \textup{C}-stop satisfies $K \le 1$; every \textup{BB} walk satisfies $K \le 2$; every \textup{AB} walk satisfies $K \le 3$; every \textup{AA} walk satisfies $K \le 4$; and every \textup{BA} walk satisfies $K \le 3$ on $\{0, 1\} \mid \{2, 3\}$ and $K \le 4$ on $\{0, 1\} \mid \{4, 5\}$ and $\{2, 3\} \mid \{4, 5\}$. Thus $K_{\max}(H) \le 4$.
\item \textup{(Global linear bound)} Consequently,
\[
\rho(H) \;\le\; 36 D + 101 + 54 \cdot 4 + 2 \cdot 8 \;=\; 36 D + 333.
\]
Moreover, walk lengths $K_{\mathrm{BB}} = 2$ (sharp) and $K_{\mathrm{BA}} = 3$ on $\{0, 1\} \mid \{4, 5\}$ are attained for infinitely many integers $D \ge 1$.
\end{enumerate}
\end{theorem}

\subsection{Mirror Box Duality, Universal No-Wrap, and the Tightened 85-Slot Census}\label{subsec:uw_census}

\begin{proposition}[Mirror Box Duality, Unwrappedness, and Exterior Continuity]\label{prop:uw_prelim}
Assume~\eqref{eq:uw_step}.
\begin{enumerate}
\item \textup{(Single-slice UP vs.\ $D$-slice DOWN)} Setting $\IUP := \{x \in \N^3 : x \cdot (g_1, g_3, g_5) + \delta \in H\}$ and $\IDN := \{x \in \N^3 : x \cdot (g_0, g_2, g_4) - \delta \in H\}$, we have exact disjoint partitions
\[
\N^3 = \IUP \sqcup \bigcup_{P \in \ZUP(F - \delta)} [0, P], \qquad
\N^3 = \IDN \sqcup \bigcup_{r=0}^{D-1} \bigcup_{Q \in \ZDN(F + \delta - r g_5)} [0, Q].
\]
\item \textup{(Binary boundaries and zero $X$-jumps for $K \ge 2$)} Every Betti element having $\{0, 1\}$, $\{2, 3\}$, or $\{4, 5\}$ as an isolated component is unwrapped on that pair. Along every contiguous two-pair walk $h_1, \dots, h_K$ ($K \ge 2$), every occupied pair and every exterior dual ($X_r := F - h_r + g_0 + g_3 \in S_{45}$ on $\{0, 1\} \mid \{2, 3\}$, and $Y_r := F - h_r + g_0 + g_5 \in S_{23}$ on $\{0, 1\} \mid \{4, 5\}$) stays strictly inside both binary upper boundaries ($\le c_{2i, 2i+1} - 2$ and $\le c_{2i+1, 2i} - 2$ for the corresponding pair $\{2i, 2i+1\}$). Hence every two-pair walk of length $K \ge 2$ is jump-free, with linear exterior increments $(+1, -D)$ on $\{0, 1\} \mid \{2, 3\}$ and $(+1, -1)$ on $\{0, 1\} \mid \{4, 5\}$ and $\{2, 3\} \mid \{4, 5\}$.
\item \textup{(Walk-count collapse)} In each of the three two-pair slots, the Betti elements partition into at most $3$ same-orientation chains of whole maximal contiguous walks (each chain on a single step-$\delta$ line and carrying at most $3$ walks, with at most $2$ bottom-\textup{A}-stopped), contributing at most $27 K_{\max}(H)$ to $\rho(H)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Exact mirror of Proposition~\ref{prop:lw_box}: $W_{\mathrm{UP}}(x) + g_0, W_{\mathrm{UP}}(x) + g_2, W_{\mathrm{UP}}(x) + g_4 \in H$ excludes $g_0, g_2, g_4$ from $F - W_{\mathrm{UP}}(x)$ (single-slice $\ZUP(F - \delta)$), whereas $W_{\mathrm{DN}}(x) + g_1, W_{\mathrm{DN}}(x) + g_3, W_{\mathrm{DN}}(x) + D g_5 \in H$ excludes $g_1, g_3, D g_5$ from $F - W_{\mathrm{DN}}(x)$ ($D$-slice $\ZDN(F + \delta - r g_5)$).

(2)~By the binary residue principle (Proposition~\ref{prop:lw_nowrap}(1) applied to~\eqref{eq:uw_step}), a protected boundary $z = f + m$ ($m \in S \setminus \{0\}$) forces $F = f$ on $\{4, 5\}$ (since all four outside generators are ordinary and can be raised or lowered by $\delta$) and $F = f + t g_5$ ($0 \le t < D$) on $\{0, 1\}$ or $\{2, 3\}$. On $\{4, 5\}$: any wrap or occupied boundary $h = f + m$ gives $F = f$, whence $F - (h - g_4 - g_j)$ or $F - (h - g_5 - g_0)$ decomposes a minimal generator; on an exterior $X_r \in S_{45}$ we have $X_r \le F$ (as $2 h_r \ge (g_0 + g_1) + (g_2 + g_3) = 2(g_0 + g_3)$), contradicting $X_r = f + m > F$. On $\{0, 1\}$ (symmetrically $\{2, 3\}$): a wrap $h = f + g_0 + g_1 + u$ gives $Z := F - (h - g_0 - g_5) = (t + 1) g_5 - g_1 - u \in H$, yielding $g_4 = D g_5 - \delta = (D - t - 1) g_5 + Z + g_0 + u$ (contradicting minimal $g_4$); on an exterior $Y_r \in S_{23}$ along $\{0, 1\} \mid \{4, 5\}$ ($K \ge 2$), $Y_r = f + m$ gives $(t + 1) g_5 = (h_r - g_0) + m$, which substitutes into $h_K$ (writing $h_K = e_K g_4 + f_K g_5$ on $\{4, 5\}$, where $f_K \ge 1 + (K - 1) D \ge D + 1 > t + 1$) to introduce $\{g_2, g_3\}$; and on an occupied $\{0, 1\}$ pair with $K \ge 2$, $h_r = f + (l + 1) p$ ($p \in \{g_0, g_1\}$) gives $Z' := F - (h_r - p - g_5) = (t + 1) g_5 - l p \in H$, so $(t + 1) g_5 = l p + Z'$ substitutes into $h_K$ (on $\{0, 1\} \mid \{4, 5\}$) or into $X_r$ / $X_{K-1}$ (on $\{0, 1\} \mid \{2, 3\}$, where $\eta_i \ge D > t$ for $i < K$) to contradict purity or minimality. Strict interiority on both binary coordinates precludes every nonzero period adjustment, making every $K \ge 2$ walk jump-free.

(3)~On the ordinary slot $\{0, 1\} \mid \{2, 3\}$, Lemmas~\ref{lem:walklock}--\ref{lem:gaplock_dn} transfer directly (as in Proposition~\ref{prop:lw_3line}, using $g_1 - g_0 = g_3 - g_2 = \delta > 0$ and unwrappedness from~(2)). Fix now the weighted slot $\{0, 1\} \mid \{4, 5\}$ ($D g_5 - g_4 = \delta > 0$; slot $\{2, 3\} \mid \{4, 5\}$ follows by $\sigma$). Throughout, ``mixed'' means using generators from both $\{0, 1\}$ and $\{4, 5\}$, which is impossible at any degree in $\{0, 1\} \mid \{4, 5\}$.
\begin{itemize}
\item \emph{Step 1 (Same-orientation walk-lock):} Let $h = a g_0 + b g_1 = c g_4 + d g_5$ and $h' = a' g_0 + b' g_1 = c' g_4 + d' g_5$ satisfy $a > a' \ge 1$, $b < b'$, $c > c' \ge 1$, $d < d'$, and put $k_1 := a - a'$, $k_2 := b' - b$, $m_1 := c - c'$, $m_2 := d' - d \ge 1$. Then $h' - h = (k_2 - k_1) g_0 + k_2\delta = (m_2 - D m_1) g_5 + m_1\delta$.
  \begin{enumerate}
  \item[(i)] $k_2 > k_1$ and $m_2 > D m_1$: if $k_1 \le c$, then $h' = (h + k_1\delta) + (k_2 - k_1) g_1$ is mixed; if $m_1 \le a$, then $h' = (h + m_1\delta) + (m_2 - D m_1) g_5$ is mixed; otherwise $a > k_1 > c > m_1 > a$, impossible.
  \item[(ii)] $k_2 < k_1$ and $m_2 < D m_1$: if $m_1 \le b'$, then $h = (h' - m_1\delta) + (D m_1 - m_2) g_5$ is mixed; if $D k_2 \le d'$, then $h = (h' - k_2\delta) + (k_1 - k_2) g_0$ is mixed; otherwise $m_1 > b' > k_2$, $D k_2 > d' > m_2$, and $(k_1 - k_2) g_0 = (m_1 - k_2) g_4 + (D k_2 - m_2) g_5$ substitutes into $h$ (since $k_1 - k_2 < a$), mixing $h$.
  \item[(iii)] $k_2 \ge k_1$ and $m_2 \le D m_1$, not both equal: then $(m_1 - k_2)\delta = (k_2 - k_1) g_0 + (D m_1 - m_2) g_5 > 0$ gives $m_1 > k_2$ and $(m_2 - D k_2) g_5 = (m_1 - k_2) g_4 + (k_2 - k_1) g_0$ with $0 < m_2 - D k_2 < d'$, which substitutes into $h'$ to mix $h'$ (if $k_2 > k_1$) or contradict uniqueness of $(c', d')$ (if $k_2 = k_1$).
  \item[(iv)] $k_2 \le k_1$ and $m_2 \ge D m_1$, not both equal: then $k_2 > m_1$ and $(k_2 - m_1) g_1 = (k_1 - m_1) g_0 + (m_2 - D m_1) g_5$ with $0 < k_2 - m_1 < b'$, substituting into $h'$ to mix $h'$ (if $m_2 > D m_1$) or contradict uniqueness of $(a', b')$ (if $m_2 = D m_1$).
  \end{enumerate}
  Hence $k_1 = k_2 = m_1 =: k$, $m_2 = D k$, and $h' - h = k\delta$.
\item \emph{Step 2 (Opposite-orientation bound of $3$):} Let $a_i < a_j$, $b_i > b_j$, $c_i > c_j$, $d_i < d_j$, and set $A := a_j - a_i$, $B := b_i - b_j$, $C := c_i - c_j$, $E := d_j - d_i \ge 1$. Equating $h_j - h_i$ yields $(A - B) g_0 + (C D - E) g_5 = (B + C)\delta > 0$, giving three cases: Case~1 ($A > B, C D > E$), Case~2 ($A > B, C D \le E$), and Case~3 ($A \le B, C D > E$). Whenever $A > B$, we have $D B > d_i$ (else $h_j = (h_i - B\delta) + (A - B) g_0$ is mixed). Whenever $C D > E$, putting $q_E := \lceil E / D \rceil \in [1, C]$, we have $q_E > b_j$, hence $E > D b_j$ (else $h_i = (h_j - q_E\delta) + (C - q_E) g_4 + (q_E D - E) g_5$ is mixed). In Case~2, for every later $h_k$ ($a_k > a_j$), $(A + C) g_0 = (E - C D) g_5 + (B + C) g_1$ forces $A + C > a_k$, so $C > a_k - a_j = A_{jk}$. In Case~3, for every earlier $h_\ell$ ($c_\ell > c_i$), $(B + C) g_4 = (B - A) g_0 + (B D + E) g_5$ forces $B + C > c_\ell$, so $B > c_\ell - c_i = C_{\ell i}$. On any opposite-orientation triple $(h_1, h_2, h_3)$, eight of the nine pairs $(\text{case}(1, 2), \text{case}(2, 3))$ fail immediately:
  $(1, 1), (1, 2), (3, 1), (3, 2)$ give $E_{12} > D b_2 > D B_{23} > d_2 > E_{12}$;
  $(2, 1), (2, 2)$ give $C_{12} > A_{23} > B_{23} > d_2 / D > E_{12} / D$ against $C_{12} D \le E_{12}$;
  $(1, 3), (3, 3)$ give $E_{12} > D b_2 > D B_{23} > D C_{12}$ against $C_{12} D > E_{12}$.
  Only $(2, 3)$ survives, so antichains have size at most $3$. By Step~1 and Dilworth's theorem (as in Lemma~\ref{lem:opp3}), every slot partitions into at most $3$ same-orientation chains of whole maximal contiguous walks, each on a single step-$\delta$ line.
\item \emph{Step 3 ($\le 3$ walks per chain, $\le 2$ bottom-\textup{A}-stopped):} Setting $x_i := g_{5 - i}$ and $\tau_{\mathrm{rev}} := -\delta$ transforms~\eqref{eq:uw_step} into $x_1 - D x_0 = x_3 - x_2 = x_5 - x_4 = \tau_{\mathrm{rev}}$; Step~3 of Proposition~\ref{prop:lw_3line} uses only positivity of generators, unwrappedness, and the signed four-sum identities (never $\tau_{\mathrm{rev}} > 0$), so reversing the walk exchanges top and bottom ends and gives at most $2$ bottom-\textup{A}-stopped walks and at most $3$ walks per chain, contributing $\le 27 K_{\max}(H)$ across all three slots. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Tightened 85-Slot Census ($\rho(H) \le 36 D + 101 + 54 K_{\max}(H) + 2 M_3(H)$)]\label{prop:uw_census}
Under~\eqref{eq:uw_step}, $\rho(H) \le (36 D + 101) + 54 K_{\max}(H) + 2 M_3(H)$.
\end{proposition}

\begin{proof}
Set $x_i := g_{5 - i}$ ($0 \le i \le 5$) and $\tau_{\mathrm{rev}} := -\delta$ throughout this census proof, so that $x_1 - D x_0 = x_3 - x_2 = x_5 - x_4 = \tau_{\mathrm{rev}}$ and $D x_0 + x_3 = x_1 + x_2$, $D x_0 + x_5 = x_1 + x_4$, $x_2 + x_5 = x_3 + x_4$. Singletons contribute $\le 12$ and the at most $3$ singleton-free special sums $\{x_1 + x_2, x_1 + x_4, x_2 + x_5\}$ contribute $\le 6$ (total $18$). Outside these, the forbidden isolated edges are $F_{\mathrm{bad}} = \{(1, 2), (1, 4), (2, 5), (3, 4)\}$ and the admissible partition counts across $(2, 2, 2), (2, 2), (2, 3), (3, 3), (2, 4)$ are again $6 + 24 + 37 + 7 + 11 = 85$ (Lemma~\ref{lem:lw_4of6}). Let $\tau_x$ swap $(2, 3) \leftrightarrow (4, 5)$ in $x$-labels.

\begin{itemize}
\item \emph{First $50$ slots ($\Delta\rho \le 3D + 4$):} The $44$ unified witness slots around $(0, 3)$, $(0, 5)$, and $(2, 5)$ obey the exact sign-independent witness bounds of Proposition~\ref{prop:lw_census} Group~1 (using $W_{ij} := F - h + x_i + x_j$: edge $(0, 2)$ forbids $W_{03} - \tau_{\mathrm{rev}}$, edge $(1, 3)$ forbids $W_{03} + (D - 1) x_0 + \tau_{\mathrm{rev}}$; edge $(2, 4)$ forbids $W_{25} - \tau_{\mathrm{rev}}$, edge $(3, 5)$ forbids $W_{25} + \tau_{\mathrm{rev}}$ leaving $0 \le a \le D - 1$), giving $\Delta\rho \le D + 6$. The $6$ isolated $\{0, 3\}$ or $\{0, 5\}$ $(2, 2)$ slots satisfy $h = a x_0 + b x_3$ with $1 \le a \le D - 1$ (else $D x_0 + x_3 = x_1 + x_2$ creates forbidden edge $(1, 2)$), giving $\Delta\rho \le 2D - 2$.
\item \emph{Next $24$ two-per-slice antichain slots ($\Delta\rho \le 22 D + 14$):} The two-element-per-slice lemma of Proposition~\ref{prop:lw_census} Group~3 depends only on the algebraic sign of $C \in \{x_5, x_4, D x_0\}$ and $R \in \{0, r_0 x_0\}$ ($0 \le r_0 < D$), yielding the identical $9$-row $\tau_x$-paired table totaling $(10 D + 6) + (12 D + 8) = 22 D + 14$.
\item \emph{Tightened $7$-slot group: the $3$ pair-quadruple slots together with the $4$ adjoining pair-triple slots ($\Delta\rho \le 11 D + 65 + 27 K_{\max}(H)$):}
\begin{enumerate}
\item \emph{Weighted pair-quadruple $(\{0, 1\} \mid \{2, 3, 4, 5\}) \setminus \{x_2 + x_5\}$ (i.e.\ $(\{4, 5\} \mid \{0, 1, 2, 3\}) \setminus \{g_0 + g_3\}$ in original $g$-labels):} Write $h = a x_0 + b x_1$ (unwrapped) and discard $\le D + 1$ elements with $b = 1$ or $a \le D$. For $b \ge 2, a \ge D + 1$, the twin duals $H^*(h) := F - h + x_0 + x_2 + x_5$ and $H_*(h) := H^*(h) + \tau_{\mathrm{rev}}$ have zero $\{2, 3\}$--$\{4, 5\}$ cross-edges; exhausting $(e_{35}, e_{25}, e_{24})$ discards $\le 1 + 1 + 4 = 6$ pure-power hits and injects all remaining elements via the $3$-way split into $\mathcal{B}_{23;45}$ ($\le 9 K_{\max}(H) + 6$ by Proposition~\ref{prop:uw_prelim}(3)), giving $\le D + 13 + 9 K_{\max}(H)$.
\item \emph{Regular pair $\{2, 3\}$ jointly against the three slots $(\{2, 3\} \mid \{0, 1, 4, 5\}) \setminus \{x_1 + x_4\}$, $\{2, 3\} \mid \{0, 1, 5\}$, and $\{2, 3\} \mid \{0, 4, 5\}$ (and $\tau_x$-mirror; $\le 5 D + 26 + 9 K_{\max}(H)$ each):} Let $\mathcal{B}$ be the pure two-pair set $\{0, 1\} \mid \{4, 5\}$ in $x$-labels, and set $T(h) := F - h + x_0 + x_2 + x_5$ and $U(h) := T(h) + \tau_{\mathrm{rev}}$. Because $T$ is injective and $\mathcal{B}$ consists of at most $9$ contiguous walks (Proposition~\ref{prop:uw_prelim}(3)), the union $\mathcal{B} \cup (\mathcal{B} - \tau_{\mathrm{rev}})$ has cardinality at most $9 K_{\max}(H) + 9$ (each walk adds at most $1$ shifted element). Hence across all three slots \emph{combined}, at most $9 K_{\max}(H) + 9$ degrees have $T(h) \in \mathcal{B}$ or $U(h) \in \mathcal{B}$. It remains to bound the exceptions:
\begin{itemize}
\item On $(\{2, 3\} \mid \{0, 1, 4, 5\}) \setminus \{x_1 + x_4\}$: discarding $\le 2$ with $c = 1$ or $d = 1$ in $h = c x_2 + d x_3$, $\le D - 1$ with $v_0 \le D - 2$ in $X_{25}(h) := F - h + x_2 + x_5 = v_0 x_0 + v_1 x_1 \in S_{01}$, $\le D - 1$ in edge-pattern $(0, 1, 0)$, and $\le 1 + 1 + 4 = 6$ pure-power hits gives $\le 2D + 6$ exceptions.
\item On $\{2, 3\} \mid \{0, 1, 5\}$ and $\{2, 3\} \mid \{0, 4, 5\}$: if only edge $(0, 5)$ occurs among the three edges $(0, 5), (1, 5), (0, 4)$, then $h = \alpha x_0 + \beta x_5$ with $1 \le \alpha \le D - 1$ contributes $\le D - 1$ across \emph{both} slots combined; if only $(1, 5)$ occurs in $\{2, 3\} \mid \{0, 1, 5\}$, the two-per-slice lemma with $(x_1, x_5, x_3)$ and $C = x_4$ gives $\le 2D$; if only $(0, 4)$ occurs in $\{2, 3\} \mid \{0, 4, 5\}$, the two-per-slice lemma with $(x_4, x_0, x_2)$ and $C = x_0 + x_5$ ($R = 0$) gives $\le 2$. When both designated edges occur in either slot, discarding $\le 3$ elements with $c \le 2$ or $d = 1$ makes all four $\{0, 1\}$--$\{4, 5\}$ cross-edges vanish in $T$ and $U$, and excludes $2, 3$ from $U$ (on $\{0, 1, 5\}$) or $T$ (on $\{0, 4, 5\}$), leaving at most $2$ pure-power exceptions per slot ($2(3 + 2) = 10$ total).
\end{itemize}
Summing the regular group gives $(9 K_{\max} + 9) + (2D + 6) + (D - 1) + 2D + 2 + 10 = 5 D + 26 + 9 K_{\max}(H)$. Doubling for $\tau_x$ and adding the weighted slot yields $11 D + 65 + 27 K_{\max}(H)$.
\end{enumerate}
\item \emph{Remaining $4$ slots ($3$ two-pair slots and $1$ three-pair slot):} Contribute $\le 27 K_{\max}(H) + 2 M_3(H)$.
\end{itemize}
Summing all rows:
\[
\rho(H) \;\le\; 18 + (D + 6) + (2D - 2) + (22 D + 14) + (11 D + 65 + 27 K_{\max}) + 27 K_{\max} + 2 M_3
\]
\[
\;=\; (36 D + 101) + 54 K_{\max}(H) + 2 M_3(H). \qedhere
\]
\end{proof}

\subsection{Mirror Two-Pair Walk Bounds: \textup{C}-Stops, \textup{AB}, \textup{BB}, and \textup{BA}}\label{subsec:uw_walks}

Throughout Subsections~\ref{subsec:uw_walks}--\ref{subsec:uw_aa}, we work directly in the original generators $(g_0, g_1, g_2, g_3, g_4, g_5)$ satisfying $g_1 - g_0 = g_3 - g_2 = D g_5 - g_4 = \delta > 0$, and let $h_1, \dots, h_K$ ($K \ge 2$, $h_r = h_1 + (r - 1)\delta$) be a maximal contiguous two-pair walk on either the \emph{ordinary slot} $\{0, 1\} \mid \{2, 3\}$ ($h_r = a_r g_0 + b_r g_1 = c_r g_2 + d_r g_3$, $X_r := F - h_r + g_0 + g_3 = \gamma_r g_4 + \eta_r g_5$) or the \emph{weighted slot} $\{0, 1\} \mid \{4, 5\}$ ($h_r = a_r g_0 + b_r g_1 = e_r g_4 + f_r g_5$, $Y_r := F - h_r + g_0 + g_5 = \gamma_r g_2 + \eta_r g_3$; the third slot $\{2, 3\} \mid \{4, 5\}$ is the $\sigma$-mirror). By Proposition~\ref{prop:uw_prelim}(2), every walk with $K \ge 2$ is unwrapped and jump-free: on $\{0, 1\} \mid \{2, 3\}$, $(\gamma_r, \eta_r)$ shifts by $(+1, -D)$; on $\{0, 1\} \mid \{4, 5\}$, $(e_r, f_r)$ shifts by $(-1, +D)$ and $(\gamma_r, \eta_r)$ shifts by $(+1, -1)$. Set $h_0 := h_1 - \delta$ and $h_{K+1} := h_K + \delta$. Mirroring Subsection~\ref{subsec:lw_walks}, we classify each endpoint neighbor ($h_0$ at the lower end, $h_{K+1}$ at the upper end) into three mutually exclusive stop types: \emph{Type~\textup{A} (exterior stop)} if the absent pair enters the neighbor---that is, at $h_0$, $h_0 - g_5 \in H$ (on $\{0, 1\} \mid \{2, 3\}$) or $h_0 - g_3 \in H$ (on $\{0, 1\} \mid \{4, 5\}$), and at $h_{K+1}$, $h_{K+1} - g_4 \in H$ or the \emph{weak upper \textup{A}-stop} $h_{K+1} - g_5 \in H, h_{K+1} - g_4 \notin H$ (on $\{0, 1\} \mid \{2, 3\}$), or $h_{K+1} - g_2 \in H$ (on $\{0, 1\} \mid \{4, 5\}$); \emph{Type~\textup{C} (inter-pair edge stop)} if not Type~\textup{A} and an inter-pair edge joins the two occupied pairs at the neighbor; and \emph{Type~\textup{B} (pure-power boundary stop)} otherwise, so by maximality at least one occupied pair drops to a boundary pure power ($b_1 = 1$ or $d_1 = 1$ on $\{0, 1\} \mid \{2, 3\}$, and $b_1 = 1$ or $f_1 \le D$ on $\{0, 1\} \mid \{4, 5\}$, at $h_0$; $a_K = 1$ or $c_K = 1$, resp.\ $e_K = 1$, at $h_{K+1}$).

\begin{proposition}[Mirror Axis Lock, Weak Upper Stops, \textup{C}-Stops ($K \le 1$), and \textup{AB} Walks ($K \le 3$)]\label{prop:uw_c_ab}
Assume~\eqref{eq:uw_step} and $K \ge 2$.
\begin{enumerate}
\item \textup{(Two-sided axis lock)} At a lower \textup{A}-stop ($h_0 - g_5 = p g_1 + s g_3 + q g_5 \in \SUP$ on $\{0, 1\} \mid \{2, 3\}$, or $h_0 - g_3 = p g_1 + q g_3 + s g_5 \in \SUP$ on $\{0, 1\} \mid \{4, 5\}$), we have $p \le b_1$ and $s \le d_1$ (resp.\ $s \le f_1$). At an upper \textup{A}-stop ($h_{K+1} = p' g_0 + s' g_2 + m g_4 + l g_5$ with $0 \le l < D$ on $\{0, 1\} \mid \{2, 3\}$, or $h_{K+1} - g_2 = p' g_0 + q' g_2 + s' g_4 + l g_5$ with $0 \le l < D$ on $\{0, 1\} \mid \{4, 5\}$), we have $p' \le a_K$ and $s' \le c_K$ (resp.\ $s' \le e_K$).
\item \textup{(Weak upper \textup{A}-stop on $\{0, 1\} \mid \{2, 3\}$)} If $h_{K+1} - g_4 \notin H$ and $h_{K+1} - g_5 \in H$ on $\{0, 1\} \mid \{2, 3\}$, then $K \le 2$.
\item \textup{(\textup{C}-stops and \textup{AB} walks)} Across all three slots, every walk with a \textup{C}-stop satisfies $K \le 1$, and every \textup{AB} walk satisfies $K \le 3$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~On $\{0, 1\} \mid \{2, 3\}$: if $p \ge b_1 + 1$, then $T := F - h_1 + (b_1 + 1) g_1 \in H$ has $T \pm \delta \notin H$, forcing $T = t g_5$ ($0 \le t < D$), whence $T + g_2 = X_1 + b_1 g_1$ gives $g_2 = b_1 g_1 + \gamma_1 g_4 + (\eta_1 - t) g_5$ (using $\eta_1 \ge D > t$), contradicting minimal $g_2$; symmetrically $s \le d_1$. On the upper stop, $p' \ge a_K + 1$ gives $T := F - h_K + (a_K + 1) g_0 = t g_5$ ($0 \le t < D$) and $t g_5 + g_3 = a_K g_0 + \gamma_K g_4 + \eta_K g_5$, contradicting minimal $g_3$ (if $\eta_K \ge t$) or substituting $g_3 + \delta = a_K g_0 + \gamma_{K-1} g_4 + (\eta_{K-1} - t) g_5$ into $h_K$ (if $\eta_K < t$); symmetrically $s' \le c_K$. On $\{0, 1\} \mid \{4, 5\}$: $p \ge b_1 + 1$ yields $g_4 = Y_1 + b_1 g_1 + (D - 1 - t) g_5$ (minimal $g_4$); $s \ge f_1 + 1$ yields $t g_5 + g_0 = Y_1 + f_1 g_5$ (minimal $g_0$ if $f_1 \ge t$, else $F = h_1 + (t - f_1 - 1) g_5 \in H$); $p' \ge a_K + 1$ yields $(t + 1) g_5 = Y_K + a_K g_0$ inside $h_K$ ($f_K \ge D + 1 > t + 1$); and $s' \ge e_K + 1$ yields $g_1 = Y_K + e_K g_4 + (D - 1 - t) g_5$ (minimal $g_1$).

(2)~Here $h_{K+1} = p' g_0 + s' g_2 + r_5 g_5$ with $1 \le r_5 \le D - 1$, and $A_{\mathrm{mat}} := a_K - p' \ge 0, C_{\mathrm{mat}} := c_K - s' \ge 0$ by~(1). Note $\gamma_1 = 0 \implies \eta_1 \ge D$ (since $X_2 = \eta_1 g_5 - \delta \in S_{45}$). Substituting $2 h_K - h_{K+1} = h_{K-1}$ into $F = h_K - (K - 1)\delta + X_1 - g_0 - g_3$ gives
\[
F \;=\; A_{\mathrm{mat}} g_0 + (b_K - 1) g_1 + C_{\mathrm{mat}} g_2 + (d_K - 1) g_3 + \gamma_1 g_4 + (\eta_1 - r_5) g_5 - (K - 3)\delta.
\]
If $\gamma_1 \ge 1$, converting $g_4 = D g_5 - \delta$ and $(K - 2)$ copies of $g_1 - \delta = g_0$ gives $F \in H$ for all $K \ge 2$; if $\gamma_1 = 0$, $\eta_1 \ge D > r_5$ and $(K - 3)$ copies of $g_1 - \delta = g_0$ give $F \in H$ for all $K \ge 3$. Thus $K \le 2$.

(3)~Setting $x_i := g_{5 - i}$ and signed increment $\tau_{\mathrm{rev}} := -\delta$ reverses the walk order and swaps lower/upper \textup{B}-stops and \textup{C}-stops while preserving single-slice vs.\ $D$-slice box duality: the exact proofs of Proposition~\ref{prop:lw_c_axis}(3) (for \textup{C}-stops) and Proposition~\ref{prop:lw_ba} (for \textup{BA}, now reversed to \textup{AB}) transfer directly because every step uses only generator positivity, unwrappedness, $\pm\delta \notin H$, and box duality (with $x \ge 1$ in the mirror descent below forced by $\delta \notin H$ rather than positivity of $\delta$). Specifically, for \textup{AB} on $\{0, 1\} \mid \{4, 5\}$ with $e_K = 1, a_K \ge 2$ (where $h_{K+1} = (f_K + D) g_5$ and $h_{K+2} \in H$), choosing $Y_{\mathrm{top}} := F - h_{K+1} + g_4 = u_0 g_1 + v_0 g_3 + w_0 g_5 \in \SUP$ ($0 \le w_0 < D$) maximizing $v_0$ gives $q \le v_0$ against $P_{\mathrm{top}} = (u_0, v_0, f_K + w_0) \in \ZUP(F - \delta)$; if $q \ge \eta_K + 1$, the exact $D$-step mirror strong descent on $(E_m): (u_0 + 1) g_1 + t_m g_3 = \gamma_m g_2 + r_m g_5 - \delta$ (written out explicitly in Lemma~\ref{lem:uw_mirror_descent} below, with $r_0 := D - 1 - w_0$ strictly decreasing on every continuation and exit~3 yielding $F \in H$ in the upper identity for $F$) kills all $K \ge 4$. Hence $K_{\mathrm{AB}} \le 3$ on all three slots.
\end{proof}

\begin{lemma}[Mirror Upper Descent on $\{0, 1\} \mid \{4, 5\}$]\label{lem:uw_mirror_descent}
Under~\eqref{eq:uw_step}, let $h_1, \dots, h_K$ ($K \ge 3$) be a contiguous unwrapped jump-free step-$\delta$ walk on $\{0, 1\} \mid \{4, 5\}$ (possibly carrying an unmixed $\{2, 3\}$-component) with zero cross-edges at $h_0, \dots, h_{K+1}$, $Y_r := F - h_r + g_0 + g_5 = \gamma_r g_2 + \eta_r g_3 \in S_{23}$ shifting by $(+1, -1)$ per $+\delta$ step, and upper \textup{B}-stop $h_{K+1} = (f_K + D) g_5$ ($e_K = 1, a_K \ge 2$, so $h_{K+2} \in H$). Choose $Y_{\mathrm{top}} := F - h_{K+1} + g_4 = u_0 g_1 + v_0 g_3 + w_0 g_5 \in \SUP$ ($0 \le w_0 \le D - 1$) maximizing $v_0$, and set $r_0 := D - 1 - w_0 \in [0, D - 1]$. If $t_0 := v_0 - \eta_K \ge 1$, then there exist integers $r' \in [0, r_0 - 1]$, $y \in [0, \gamma_K - 2]$, $k \ge 1$, and $X_{\mathrm{tot}} \ge t_0$ satisfying
\begin{align}
(u_0 + 1) g_1 + \delta &\;=\; y g_2 + k g_3 + r' g_5 \;=\; (y + 1) g_2 + (k - 1) g_3 + r' g_5 + \delta, \label{eq:uw_md_1}\\
X_{\mathrm{tot}} g_3 &\;=\; (r_0 - r') g_5 + (\gamma_K - 1 - y) g_2 - \delta \qquad (p := \eta_K + X_{\mathrm{tot}} + 1 = v_0 + k \ge v_0 + 1), \label{eq:uw_md_2}\\
F + g_1 &\;=\; (f_K + w_0 + r') g_5 + y g_2 + p g_3. \label{eq:uw_md_3}
\end{align}
\end{lemma}

\begin{proof}
Since $h_{K+2} \in H$, $Y_{\mathrm{top}} - D g_5 = F - h_{K+2} \notin H$, so $0 \le w_0 \le D - 1$, $P_{\mathrm{top}} = (u_0, v_0, f_K + w_0) \in \ZUP(F - \delta)$, and every UP corner has $g_5$-coordinate $\le f_K + D - 1$. From $Y_{\mathrm{top}} + g_1 = Y_K + (D - 1) g_5 - \delta$ we obtain $(E_0)$ below; maintain for $m = 0, 1, \dots$ triples $(r_m, \gamma_m, t_m)$ with $0 \le r_m \le r_0$, $0 \le \gamma_m \le \gamma_K$, $0 \le t_m \le t_0$ satisfying
\[
(E_m):\; (u_0 + 1) g_1 + t_m g_3 = \gamma_m g_2 + r_m g_5 - \delta, \qquad
(A_m):\; (r_0 - r_m) g_5 + (\gamma_K - \gamma_m) g_2 = (t_0 - t_m) g_3.
\]
Note $Y_K + r_0 g_5 = F - h_K + g_0 + (r_0 + 1) g_5$ excludes $(r_0 + 1) g_5$ ($h_K - g_0 \in H$), $g_4$ ($h_{K-1} - g_0 + w_0 g_5 \in H$), $g_0$ ($h_K - (r_0 + 1) g_5 \in H$ as $f_K \ge 2 D + 1$), and $g_1$ ($h_{K+1} - (r_0 + 1) g_5 \in H$). At step $m$:
\begin{enumerate}
\item \emph{$\gamma_m = 0$:} Adding $(D - r_m) g_5$ to $(E_m)$ decomposes minimal $g_4 = (u_0 + 1) g_1 + t_m g_3 + (D - r_m) g_5$, impossible.
\item \emph{$t_m = 0, \gamma_m \ge 1$:} Only possible for $m \ge 1$ (where $\gamma_m \le \gamma_K - 2$); adding $g_3$ to $(E_m)$ gives $(u_0 + 1) g_1 + g_3 = (\gamma_m + 1) g_2 + r_m g_5$ inside $Y_K + r_0 g_5$, contradicting $g_1$-exclusion.
\item \emph{$t_m, \gamma_m \ge 1$ and $Z^{(m)} := (u_0 + 1) g_1 + (t_m - 1) g_3 + \delta = (\gamma_m - 1) g_2 + r_m g_5 - \delta \in H$:} Since $Z^{(m)} + (r_0 - r_m) g_5 + (\gamma_K - \gamma_m) g_2 + (\eta_K + 1) g_3 = Y_K + r_0 g_5$, we have $Z^{(m)} = r' g_5 + x g_3 + y g_2$ with $0 \le r' \le r_m$. Here $r' = r_m$ gives $(x + 1) g_3 + y g_2 = \gamma_m g_2$ contradicting unwrappedness of $Y_K$; $r' < r_m, y \ge \gamma_m - 1$ gives $g_4 = (D - r_m + r') g_5 + (y - \gamma_m + 1) g_2 + x g_3$ contradicting minimal $g_4$. Hence $r' < r_m$, $y \le \gamma_m - 2$, and $(r_m - r') g_5 + (\gamma_m - 1 - y) g_2 - \delta = x g_3$ ($x \ge 1$, as $\delta \notin H$). If $x \ge t_m$ (\emph{Exit~3}), setting $k := x - t_m + 1 \ge 1$ and $X_{\mathrm{tot}} := t_0 - t_m + x \ge t_0$ gives~\eqref{eq:uw_md_1} from $Z^{(m)}$, \eqref{eq:uw_md_2} by adding $(A_m)$, and~\eqref{eq:uw_md_3} by substituting~\eqref{eq:uw_md_1} into $F + g_1 = (u_0 + 1) g_1 + v_0 g_3 + (f_K + w_0) g_5 + \delta$. If $x \le t_m - 1$, setting $(r_{m+1}, \gamma_{m+1}, t_{m+1}) := (r', y, t_m - x - 1)$ restores $(E_{m+1}), (A_{m+1})$ with $r_{m+1} < r_m$ and $\gamma_{m+1} \le \gamma_m - 2$.
\item \emph{$t_m, \gamma_m \ge 1$ and $Z^{(m)} \notin H$:} Single-slice $\ZUP(F - \delta)$ supplies $Q = (u'', v'', w'')$ with $u'' \ge u_0 + 1$, $v'' \ge t_m - 1$, $w'' \le f_K + D - 1$. Comparing with $P_{\mathrm{top}}$: if $w'' \ge f_K + w_0$, then $(v_0 - v'') g_3 = (u'' - u_0) g_1 + (w'' - f_K - w_0) g_5$ with $v_0 - v'' \le \eta_K + t_0 - t_m + 1$ contradicts $g_1$- or $g_0$-exclusion of $Y_K + r_0 g_5 = \gamma_m g_2 + (\eta_K + t_0 - t_m) g_3 + r_m g_5$; if $w'' < f_K + w_0, v'' \ge v_0$, $(f_K + w_0 - w'') g_5 = (u'' - u_0) g_1 + (v'' - v_0) g_3$ creates a cross-edge at $h_K$ or $h_{K+1}$; if $w'' < f_K + w_0, v'' < v_0$, substituting $(f_K + w_0 - w'') g_5 + (v_0 - v'') g_3 = (u'' - u_0) g_1$ into $F + g_1 = (f_K + w_0 + r_m) g_5 + \gamma_m g_2 + (\eta_K + t_0 - t_m) g_3$ (converting one $g_2 = g_3 - \delta$ if $v'' = t_m - 1$) yields $F \in H$ or decomposes minimal $g_1$.
\end{enumerate}
Since $r_m \ge 0$ strictly decreases at every continuation, the descent terminates at Exit~3 in at most $D$ steps.
\end{proof}

\begin{proposition}[Sharp Mirror \textup{BB} Walk Bound ($K_{\mathrm{BB}} \le 2$)]\label{prop:uw_bb}
Under~\eqref{eq:uw_step}, every \textup{BB} two-pair walk across all three slots satisfies $K \le 2$.
\end{proposition}

\begin{proof}
Suppose $K \ge 3$ (jump-free by Proposition~\ref{prop:uw_prelim}(2), cross-free ends by Proposition~\ref{prop:uw_c_ab}(3)).

\emph{Case 1: Ordinary slot $\{0, 1\} \mid \{2, 3\}$.} Exchanging $\{0, 1\} \leftrightarrow \{2, 3\}$, assume $b_1 = 1$, so $h_0 = (a_1 + 1) g_0$ excludes $g_1$. Choose $Y_{\mathrm{bot}} := F - h_0 + g_1 = u'_0 g_0 + v'_0 g_2 + w'_0 g_4 + r_{\mathrm{bot}} g_5$ ($0 \le r_{\mathrm{bot}} < D$) maximizing $w'_0$, giving $P_{\mathrm{bot}} = (a_1 + u'_0, v'_0, w'_0) \in \ZDN(F + \delta - r_{\mathrm{bot}} g_5)$ and $Y_{\mathrm{bot}} + g_3 = X_1 + \delta$. At the upper \textup{B} stop $h_{K+1}$, either $a_K = 1$ ($h_{K+1} = (b_K + 1) g_1$ excludes $g_0$, with upper witness $Y_{\mathrm{top}} := F - h_{K+1} + g_0 = u_0 g_1 + v_0 g_3 + w_0 g_5 \in \SUP$ and UP corner $P_{\mathrm{top}} = (b_K + u_0, v_0, w_0) \in \ZUP(F - \delta)$, where $b_K = a_1 = K$) or $c_K = 1, a_K \ge 2$ ($h_{K+1} = (d_K + 1) g_3$ excludes $g_2$, with $Y_{\mathrm{top}} := F - h_{K+1} + g_2 = u_0 g_1 + w_0 g_5 \in \SUP$, zero $g_3$ since $h_{K+2} = (a_K - 2) g_0 + (b_K + 2) g_1 \in H \implies Y_{\mathrm{top}} - g_3 = F - h_{K+2} \notin H$, giving $P_{\mathrm{top}} = (u_0, d_K, w_0) \in \ZUP(F - \delta)$ and $(u_0 + 1) g_1 + w_0 g_5 = X_K - \delta$); in both branches, $w_0 \le \eta_K + D - 1$ (Proposition~\ref{prop:lw_ba}, Case~1, mirrored, exchanging $\{0, 1\}$ and $\{2, 3\}$ at the upper stop only if needed). Comparing $P_{\mathrm{bot}}$ with $\ZDN$ gives $w'_0 \le \gamma_1$ (using $\eta_1 \ge 2D$); comparing with $P_{\mathrm{top}}$ via single-slice $\ZUP(F - \delta)$ forces $m_5 g_5 + \delta \notin H$ (where $m_5 := \min\{m \ge 1 : m g_5 \in \langle g_1, g_3 \rangle\}$) and $j_{\mathrm{lo}} := \gamma_1 - w'_0 \ge 3$ (mirroring Proposition~\ref{prop:lw_bb}, Case~1). Then $Z_{\mathrm{lo}} := F - (Y_{\mathrm{bot}} - (w'_0 + 1) g_4) = h_0 - g_1 + (w'_0 + 1) g_4$ satisfies $Z_{\mathrm{lo}} + (j_{\mathrm{lo}} - 1) g_4 + \eta_1 g_5 = F + g_2 - \delta$ and excludes $g_2, g_3$ (via $\eta_1 \ge 2D$), $g_4$ (via $Y_{\mathrm{bot}} - w'_0 g_4 \in H$), and $D g_5$ (since $u'_0 g_0 + (v'_0 + 1) g_2 = j_{\mathrm{lo}} g_4 + (\eta_1 - r_{\mathrm{bot}}) g_5$ forces $u'_0 + v'_0 \ge 1$ by minimal $g_2$, so $Y_{\mathrm{bot}} - w'_0 g_4 + \delta \in H$), giving $Z_{\mathrm{lo}} = y_0 g_0 + y_1 g_1 + r_{\mathrm{lo}} g_5$ ($0 \le r_{\mathrm{lo}} < D$) with $y_0 \le a_1$ (else $X_1$ receives $g_1$). Setting $s_0 := a_1 - y_0 \in [0, a_1]$ yields the lower wall
\[
(y_1 + 1) g_1 + r_{\mathrm{lo}} g_5 \;=\; (s_0 + 1) g_0 + (w'_0 + 1) g_4,
\]
so $(y_1, 0, r_{\mathrm{lo}}) \in \IUP$, and adding $(D - r_{\mathrm{lo}}) g_5$ while canceling $g_4$ via $D g_5 = g_4 + \delta$ gives the shifted wall $(y_1 + 1) g_1 + \delta = (s_0 + 1) g_0 + w'_0 g_4 + (D - r_{\mathrm{lo}}) g_5$. Both upper branches now yield contradictions:
\begin{itemize}
\item \emph{Branch $a_K = 1$ ($a_1 = b_K = K$):} If $y_1 \ge s_0 + 1$, substituting $(w'_0 + 1) g_4 = (y_1 + 1) g_1 + r_{\mathrm{lo}} g_5 - (s_0 + 1) g_0$ into $F = c_1 g_2 + (d_1 - 1) g_3 - g_0 + \gamma_1 g_4 + \eta_1 g_5$ gives $F = c_1 g_2 + (d_1 - 1) g_3 + (j_{\mathrm{lo}} - 1) g_4 + (\eta_1 + r_{\mathrm{lo}}) g_5 + (y_1 - s_0 - 1) g_1 + (s_0 + 2)\delta$, so avoiding $F \in H$ by absorbing $(s_0 + 2)\delta$ into $g_2, g_4$ forces $s_0 \ge c_1 + j_{\mathrm{lo}} - 2 \ge c_1 + 1 \ge K + 1$, contradicting $s_0 \le a_1 = K$. If $y_1 = s_0$, rewriting the lower wall via $g_1 - g_0 = \delta = D g_5 - g_4$ gives $(w'_0 + s_0 + 2) g_4 = ((s_0 + 1) D + r_{\mathrm{lo}}) g_5$; since $w'_0 + s_0 + 2 \le (\gamma_1 - 3) + K + 2 = \gamma_K$, this substitutes into $X_K = \gamma_K g_4 + \eta_K g_5$ and contradicts unwrappedness of $X_K$ (Proposition~\ref{prop:uw_prelim}(2)). If $y_1 \le s_0 - 1 \le K - 1$, substituting the shifted wall directly into $F = (K + u_0) g_1 + v_0 g_3 + w_0 g_5 + \delta$ gives $F = (s_0 + 1) g_0 + (K + u_0 - y_1 - 1) g_1 + v_0 g_3 + w'_0 g_4 + (w_0 + D - r_{\mathrm{lo}}) g_5 \in H$, contradiction.
\item \emph{Branch $c_K = 1, a_K \ge 2$:} Comparing $(y_1, 0, r_{\mathrm{lo}}) \in \IUP$ with $P_{\mathrm{top}} = (u_0, d_K, w_0) \in \ZUP(F - \delta)$ forces either $u_0 \le y_1 - 1$ or ($u_0 \ge y_1$ and $w_0 < r_{\mathrm{lo}}$). If $u_0 \le y_1 - 1$, subtracting $(u_0 + 1) g_1 + w_0 g_5 = \gamma_K g_4 + \eta_K g_5 - \delta$ from the lower wall, lowering one of the $y_1 - u_0 \ge 1$ copies of $g_1 - \delta = g_0$, and canceling $g_0$ gives $s_0 g_0 = (y_1 - u_0 - 1) g_1 + (\gamma_K - w'_0 - 1) g_4 + (\eta_K - w_0 + r_{\mathrm{lo}}) g_5$ (with $\gamma_K - w'_0 - 1 = j_{\mathrm{lo}} + K - 2 \ge 4$): if $\eta_K - w_0 + r_{\mathrm{lo}} \ge 0$, substituting into $h_1 = a_1 g_0 + g_1$ ($s_0 \le a_1$) introduces $g_4$ into $h_1$; if $\eta_K - w_0 + r_{\mathrm{lo}} \in [-(D - 1), -1]$, converting one $g_4 = D g_5 - \delta$ and adding $(a_1 - s_0 + 1) g_0$ to both sides (via $g_0 + \delta = g_1$) gives $h_1 = (a_1 - s_0 + 1) g_0 + (y_1 - u_0 - 1) g_1 + (\gamma_K - w'_0 - 2) g_4 + (D + \eta_K - w_0 + r_{\mathrm{lo}}) g_5$, again mixing $h_1$. If $u_0 \ge y_1$, adding $g_3 - g_1 = g_2 - g_0$ to the shifted wall yields $y_1 g_1 + g_3 + \delta = s_0 g_0 + g_2 + w'_0 g_4 + (D - r_{\mathrm{lo}}) g_5$, and substituting into $F = u_0 g_1 + d_K g_3 + w_0 g_5 + \delta$ ($d_K \ge K \ge 3$) yields $F = s_0 g_0 + (u_0 - y_1) g_1 + g_2 + (d_K - 1) g_3 + w'_0 g_4 + (w_0 + D - r_{\mathrm{lo}}) g_5 \in H$, contradiction.
\end{itemize}

\emph{Case 2: Weighted slot $\{0, 1\} \mid \{4, 5\}$ (and $\sigma$-mirror) with $f_1 \le D$.} By unwrappedness, $h_0 - g_5 \notin H$ (when $f_1 = D$, $h_0 = (e_1 + 1) g_4$; when $f_1 < D$, any $S_{45}$-rep using $g_5$ contradicts $e_1 + 1 < c_{45}$). Choose $Z := F - h_0 + g_5 = u g_0 + v g_2 + w g_4 \in \SDN$ (zero $g_5$-remainder since $Z - \delta \notin H$ and $Z - g_5 \notin H$) maximizing $v$; comparing $F + \delta = u g_0 + v g_2 + (e_1 + w) g_4 + (f_1 - 1) g_5$ with a corner covering $(u + 1, v - \gamma_1 - 1, w)$ forces $v \le \gamma_1$, so $j := \gamma_1 - v \ge 0$ and $(u + 1) g_0 + w g_4 = j g_2 + \eta_1 g_3 + \delta = n g_3 + (1 - j)\delta$ ($n := \eta_1 + j$).
\begin{itemize}
\item If $0 \le j \le 2$, then $n g_3 + \delta \in H$, which forces $m_3 g_3 + \delta \in H$ (where $m_3 g_3 \in \langle g_1, g_5 \rangle$ is minimal: $m_3 \le \eta_1 + 1$ contradicts $Y_1 \in S_{23}$ or mixes $h_K$). If $a_K = 1$, comparing an UP corner $Q$ covering $(0, \eta_1 - 1, 0)$ with $P_{\mathrm{top}} = (b_K + u_0, v_0, w_0)$ forces $m_3 g_3 + \delta \notin H$, contradiction. If $e_K = 1, a_K \ge 2$, the same comparison forces $v_0 \ge \eta_1 - 1$, so Lemma~\ref{lem:uw_mirror_descent} runs with $t_0 := v_0 - \eta_K \ge K - 2 \ge 1$ and outputs~\eqref{eq:uw_md_2}--\eqref{eq:uw_md_3} with $p \ge v_0 + 1 \ge \eta_1$. Here $p + y \ge n = \eta_1 + j$: otherwise $X_{\mathrm{tot}} + 1 = p - \eta_1 + K - 1 \le K + j - 2 \le K \le b_K$ while $\gamma_K - 1 - y - X_{\mathrm{tot}} = \gamma_1 - (p - \eta_1 + y) \ge j - (j - 1) = 1$ (as $\gamma_1 = v + j \ge j$), so rewriting~\eqref{eq:uw_md_2} via $g_3 = g_2 + \delta$ gives $(X_{\mathrm{tot}} + 1)\delta = (r_0 - r') g_5 + (\gamma_K - 1 - y - X_{\mathrm{tot}}) g_2$, lowering $X_{\mathrm{tot}} + 1 \le b_K$ copies of $g_1$ in $h_K$ to create a cross-edge there. If $y \ge j$, substituting $j g_2 + \eta_1 g_3 = (u + 1) g_0 + w g_4 - \delta$ into~\eqref{eq:uw_md_3}, canceling $g_1 = g_0 + \delta$, and absorbing $-2\delta$ via two copies of $D g_5 - \delta = g_4$ ($f_K \ge 2 D + 1$) gives $F \in H$; if $y < j$ ($1 \le j - y \le 2$, $p \ge \eta_1 + j - y$), converting $j - y$ copies of $g_3 = g_2 + \delta$ in~\eqref{eq:uw_md_3}, substituting $j g_2 + \eta_1 g_3$, canceling $g_1 = g_0 + \delta$, and absorbing $(j - y - 2)\delta \in \{-\delta, 0\}$ via at most one $D g_5 - \delta = g_4$ gives $F \in H$.
\item If $j \ge 3$, then $T := F - (Z - (v + 1) g_2) = h_0 - g_5 + (v + 1) g_2$ excludes $g_2, g_3, g_0, g_1$, forcing $T = y g_4 + z g_5$ with $s := e_1 - y \in [0, e_1]$, $(z + D + 1 - f_1) g_5 = (s + 1) g_4 + (v + 1) g_2$, and every UP corner having $g_5$-coordinate $\le z - f_1$. If $a_K = 1$, subtracting from $Y_{\mathrm{top}}$ gives $s g_4$ mixing $h_1$; if $e_K = 1, a_K \ge 2$ ($e_1 = K$), here $z \ge f_1 + s D$ (since otherwise $(s + 1)\delta = (v + 1) g_2 + (f_1 + s D - z - 1) g_5$, and replacing $s + 1$ of the $b_K + 1 \ge K + 1$ copies of $g_1$ in $h_{K+1}$ creates a cross-edge there), so plugging $(v + 1) g_2 = (z + 1 - f_1 - s D) g_5 + (s + 1)\delta$ into $F = h_1 - g_0 - g_5 + Y_1$ absorbs $(s + 1)\delta$ into $a_1 + j - 2 \ge K + 1$ lower generators, giving $F \in H$.
\end{itemize}

\emph{Case 3: Weighted slot $\{0, 1\} \mid \{4, 5\}$ (and $\sigma$-mirror) with $f_1 > D$.} Then $b_1 = 1$, $h_0 = (a_1 + 1) g_0 = (e_1 + 1) g_4 + (f_1 - D) g_5$ excludes $g_1$, and we choose $Z := F - h_0 + g_1 = u g_0 + v g_2 + w g_4 + r g_5$ ($0 \le r < D$) maximizing $v$; set $j := \gamma_1 - v$, $R := D - 1 - r$. As in Proposition~\ref{prop:lw_bb} Case~3, every contradiction below yields $F \in H$, a minimal-generator decomposition, an outside term in $Y_i$, or a cross-edge at some $h_r$ ($0 \le r \le K + 1$), so the proof applies verbatim when $h_1, \dots, h_K$ carry an unmixed third component $\{2, 3\}$. Three ranges exhaust $j$:
\begin{itemize}
\item \emph{$0 \le j \le 2$ (and $j < 0$ with $u + w \ge 1$):} Setting $J := \max(j, 0), t := \max(-j, 0), n := \eta_1 + J$, the lower balance is $n g_3 + R g_5 = u g_0 + (w + 1) g_4 + t g_2 + (J - 1)\delta$, giving $n g_3 + R g_5 + \delta \in H$ (with $w + 1 \ge K$ if $u = 0, j \ge 0$, and $w + 1 \ge 2$ if $u = 0, j < 0$). When $e_K = 1, a_K \ge 2$, we have $v_0 \le \eta_K$: otherwise Lemma~\ref{lem:uw_mirror_descent} outputs~\eqref{eq:uw_md_2}--\eqref{eq:uw_md_3}, the exact same cross-edge kill in $h_K$ ($b_K = K$) forces $p + y \ge n = \eta_1 + J$, and setting $q := \max(0, n - p) \in [0, y]$ ($q \le K + J - 3$ as $p \ge \eta_K + 2$), converting $q$ copies of $g_2 = g_3 - \delta$ in~\eqref{eq:uw_md_3}, and substituting $n g_3 + R g_5$ ($f_K \ge K D + 1 > R$) yields $F + g_1 = (f_K + w_0 + r' - R) g_5 + (y - q + t) g_2 + (p + q - n) g_3 + u g_0 + (w + 1) g_4 + (J - 1 - q)\delta$, which gives $F \in H$ directly if $u \ge 1$ (canceling $g_1 = g_0 + \delta$ and absorbing $(J - 2 - q)\delta$ into $f_K + w_0 + r' - R \ge (K - 1) D + 2$) and also if $u = 0$ ($w + 1 \ge 2$, replacing $2 g_4 + (f_K - D) g_5 = h_{K-1} = (a_K + 1) g_0 + (b_K - 1) g_1$, canceling one $g_1$, and absorbing $(J - 1 - q)\delta \in [-(K - 2)\delta, +\delta]$ in $a_K + 1 \ge 3$ and $b_K - 2 = K - 2$). Thus $v_0 \le \eta_K$.

The same holds when $a_K = 1$, where $u_0 g_1 + v_0 g_3 + (w_0 + 1) g_5 = Y_K - \delta$ and $\gamma_K = \gamma_{K-1} + 1 \ge 1$: suppose $v_0 \ge \eta_K + 1$ and put $T := (u_0, v_0 - \eta_K - 1, w_0 + 1)$. Then $T \cdot (g_1, g_3, g_5) + \delta = \gamma_K g_2 - g_3 \notin H$ (as $Y_K$ is exclusively supported on $\{2, 3\}$ and $\gamma_K \le c_{23} - 2$ by Proposition~\ref{prop:uw_prelim}(2)), so some $Q = (u'', v'', w'') \in \ZUP(F - \delta)$ covers $T$. Compare $Q$ with $P_{\mathrm{top}} = (b_K + u_0, v_0, w_0)$. If $u'' \ge b_K + u_0$, then $(v_0 - v'') g_3 = (u'' - b_K - u_0) g_1 + (w'' - w_0) g_5$ with $v_0 - v'' \le \eta_K + 1$ puts $g_5$ into $Y_{K-1}$. If $u'' < b_K + u_0$ and $v'' \ge v_0$, then $(b_K + u_0 - u'') g_1 = (v'' - v_0) g_3 + (w'' - w_0) g_5$ mixes $h_K$. Otherwise $(b_K + u_0 - u'') g_1 + (v_0 - v'') g_3 = (w'' - w_0) g_5$ with $1 \le b_K + u_0 - u'' \le b_K$ and $1 \le v_0 - v'' \le \eta_K + 1$. If $v_0 - v'' \le \eta_K$, substituting into $F = b_K g_1 + \gamma_K g_2 + \eta_K g_3 - g_5$ gives $F \in H$. If $v_0 - v'' = \eta_K + 1$ and $u'' > u_0$, the same happens in $F = g_0 + (b_K - 1) g_1 + (\gamma_K - 1) g_2 + (\eta_K + 1) g_3 - g_5$. If $v_0 - v'' = \eta_K + 1$ and $u'' = u_0$, then $b_K g_1 + (\eta_K + 1) g_3 = (w'' - w_0) g_5$: for $w'' - w_0 \le f_K$ this mixes $h_K$, and for $w'' - w_0 \ge f_K + 1$ ($\ge D + 1$) it turns the last form of $F$ into $(\gamma_K - 1) g_2 + (w'' - w_0 - 1) g_5 - \delta$, which lies in $H$ since $D g_5 - \delta = g_4$.

Then $G := R g_5 + (v_0 + 1) g_3 + \delta$ is a gap: else $Y_{K-2} + R g_5 = G + (\eta_{K-2} - v_0 - 2) g_3 + (\gamma_{K-2} + 1) g_2$ excludes $(R + 1) g_5, g_4, g_0, g_1$, so writing $G = s_0 g_5 + x g_2 + y g_3$ ($0 \le s_0 \le R$) and $\lambda := R - s_0 \in [1, D - 1]$ yields $\lambda g_5 + (v_0 + 2 - y) g_3 = (x + 1) g_2$ ($x + 1 \ge \gamma_K + 1$), which adds to $(E_0)$ to give $(u_0 + 1) g_1 + (x - \gamma_K) g_2 = (\lambda + r_0) g_5 + (\eta_K + 1 - y) g_3$, yielding a cross-edge in $h_K$ if $y \ge \eta_K + 1$ and $F \in H$ via $F + g_1 = (f_K + D - 1) g_5 + Y_K$ if $y \le \eta_K$. (This is the case $e_K = 1, a_K \ge 2$; at $y = 0$ first convert one $g_2 = g_3 - \delta$ in $Y_K$ and absorb $-\delta$ by $D g_5 - \delta = g_4$.) If $a_K = 1$, where $(E_0)$ is not available ($b_K = K$, $P_{\mathrm{top}} = (b_K + u_0, v_0, w_0)$), put $P := v_0 + 2 - y$, so that $\lambda g_5 + P g_3 = (x + 1) g_2$ (if $P < 0$, substituting $\lambda g_5$ into $h_K$ gives a cross-edge). If $w_0 \ge \lambda$, put $M := b_K + u_0$ and $N := w_0 - \lambda$. If $w_0 < \lambda$ and $u_0 = 0$, then $(w_0 + 1 + D) g_5 = g_4 + \gamma_K g_2 + (\eta_K - v_0) g_3$ gives a cross-edge in $h_K$. If $w_0 < \lambda$ and $u_0 \ge 1$, then $h_{K+2} = (b_K + 1) g_1 + \delta \notin H$ precludes $e_K \ge 2$, so $e_K = 1$ and $F = (u_0 - 1) g_1 + v_0 g_3 + (w_0 + f_K + D) g_5 + \delta$; put $M := u_0 - 1$ and $N := w_0 + f_K + D - \lambda$. Now $F - \delta = M g_1 + v_0 g_3 + (N + \lambda) g_5$, and replacing $\lambda g_5 + P g_3$ by $(x + 1) g_2$ gives $F \in H$: through $g_2 + \delta = g_3$ if $P \le v_0$; as $F = M g_1 + N g_5 + x g_2$ if $P = v_0 + 1$; and if $P = v_0 + 2$ as $F = M g_1 + N g_5 + (x - 1) g_2 - \delta$, where $g_1 - \delta = g_0$ ($M \ge 1$) or $D g_5 - \delta = g_4$ ($M = 0$, $N \ge D$). So $G \notin H$ in every case, and an UP corner covers $G$, forcing $R g_5 + m_3 g_3 + \delta \notin H$, so $m_3 < n \le \eta_1 + 2$, contradicting $Y_1 \in S_{23}$ or purity of $h_K$.
\item \emph{$j \ge 3$:} Setting $T := F - (Z - (v + 1) g_2) = h_0 - g_1 + (v + 1) g_2$ excludes $g_2, g_3, g_4, g_5$, giving $T = y g_0 + z g_1$ with $s := a_1 - y \in [0, a_1]$, $(z + 1) g_1 = (s + 1) g_0 + (v + 1) g_2$, and every UP corner having $g_1$-coordinate $< z$. If $a_K = 1$ ($a_1 = K$), then $z \ge K + 1 > s$ (if $z \le K$, then $(z + 1) g_1 = (s + 1) g_0 + (v + 1) g_2$ fits into $h_{K+1} = (K + 1) g_1$, a cross-edge), and plugging $(v + 1) g_2 = (z - s) g_1 + (s + 1)\delta$ into $F$ absorbs $s + 2 \le K + 2$ shifts in $e_1 + j - 1 \ge K + 2$ lower terms. If $e_K = 1, a_K \ge 2$ ($z > u_0$), then either $v_0 \le \eta_K$---in which case $(E_0)$ gives $(u_0 + 1) g_1 = \gamma_K g_2 + (\eta_K - v_0) g_3 + r_0 g_5 - \delta$ with $\gamma_K > \gamma_1 - 2 \ge v + 1$, and subtracting from $(z + 1) g_1$ and lowering one $g_1 - \delta = g_0$ gives $s g_0 = (z - u_0 - 1) g_1 + (\gamma_K - v - 1) g_2 + (\eta_K - v_0) g_3 + r_0 g_5$, mixing $h_1$---or $v_0 \ge \eta_K + 1$, in which case~\eqref{eq:uw_md_1} gives $(u_0 + 1) g_1 = c g_2 + k' g_3 + r' g_5$ ($c := y + 1 \ge 1, k' := k - 1 \ge 0$), and subtracting from $(z + 1) g_1$ yields $(s + 1) g_0 + (v + 1 - c) g_2 = (z - u_0) g_1 + k' g_3 + r' g_5$, which mixes $h_0 = (a_1 + 1) g_0$ if $c \ge v + 1$ and substitutes into $F + g_1 = (a_1 + 1 + u) g_0 + v g_2 + w g_4 + r g_5$ to cancel $g_1$ and give $F \in H$ if $c \le v$.
\item \emph{$j = -t < 0$ with $u = w = 0$:} If $a_K = 1$, then $v_0 \le \eta_K$ holds and the shifted-gap proof above applies with $J = 0, n = \eta_1$. If $e_K = 1, a_K \ge 2$, then $(\eta_1 + 2) g_3 = (t + 2) g_2 + (r + 1) g_5$, so $v_0 \ge \eta_1 - 1$ would replace $(\eta_1 - 1) g_3 + 3 D g_5$ by $(t - 1) g_2 + (r + 1) g_5 + 3 g_4$ inside $F - \delta$ (contradiction); thus $v_0 \le \eta_1 - 2$, and running the shifted-gap argument at $i := K - 2 - \max(0, v_0 - \eta_K) \in [1, K - 2]$ again forces $m_3 < \eta_1$, contradicting $Y_1 \in S_{23}$. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Re-use for mirror three-pair walks]\label{rem:uw_bb_reuse}
In the proof of Proposition~\ref{prop:uw_bb}, Cases~2 and~3 (weighted slot $\{0, 1\} \mid \{4, 5\}$ with $f_1 \le D$, or with $h_0 = (a_1 + 1) g_0, h_{K+1} = (f_K + D) g_5, f_1 > D, a_K \ge 2$) use only zero cross-edges at $h_0, \dots, h_{K+1}$, unwrappedness on $\{0, 1\}$ and $\{4, 5\}$, and exclusive $\{2, 3\}$-support and linearity of $Y_r = F - h_r + g_0 + g_5$, so they exclude $K \ge 3$ even when $h_1, \dots, h_K$ carry an unmixed third component $\{2, 3\}$.
\end{remark}

\begin{proposition}[Mirror \textup{BA} Walk Bounds ($K_{\mathrm{BA}} \le 3$ Ordinary, $K_{\mathrm{BA}} \le 4$ Weighted)]\label{prop:uw_ba}
Under~\eqref{eq:uw_step}, every \textup{BA} two-pair walk satisfies $K \le 3$ on $\{0, 1\} \mid \{2, 3\}$ and $K \le 4$ on $\{0, 1\} \mid \{4, 5\}$ and $\{2, 3\} \mid \{4, 5\}$.
\end{proposition}

\begin{proof}
Suppose $K \ge 4$. By Proposition~\ref{prop:uw_c_ab}, the upper stop is $h_{K+1} - g_4 = p g_0 + s g_2 + q g_4 + l g_5$ ($0 \le l < D$, minimal $q$) on $\{0, 1\} \mid \{2, 3\}$ and $h_{K+1} - g_2 = p g_0 + q g_2 + s g_4 + l g_5$ ($0 \le l < D$, minimal $q$) on $\{0, 1\} \mid \{4, 5\}$; in both cases $p \le a_K$ and $s \le c_K$ (resp.\ $s \le e_K$), and writing $g_{\mathrm{abs,dn}}$ for the absent even generator ($g_4$ on $\{0, 1\} \mid \{2, 3\}$ and $g_2$ on $\{0, 1\} \mid \{4, 5\}$) and $g_{\mathrm{occ},1}, g_{\mathrm{occ},2}$ for the two occupied even generators ($g_0, g_2$ resp.\ $g_0, g_4$), adding $W := F - h_K + g_{\mathrm{abs,dn}} = \alpha g_0 + \gamma g_2 + r_W g_5$ (on $\{0, 1\} \mid \{2, 3\}$, or $\alpha g_0 + \gamma g_4 + r_W g_5$ on $\{0, 1\} \mid \{4, 5\}$, with $0 \le r_W < D$) yields an upper $\ZDN$-corner on slice $r_{\mathrm{hi}} := l + r_W < D$.

\emph{Step 1 (Lower witness ceiling and normalized positive crossing).} Let $w \le \gamma_1$ (on $\{0, 1\} \mid \{2, 3\}$, denoted $w'_0$ in $Y_{\mathrm{bot}}$ in Proposition~\ref{prop:uw_bb} Case~1) or $v \le \gamma_1$ (on $\{0, 1\} \mid \{4, 5\}$) be the maximized absent-lower coefficient in the lower \textup{B} witness $Z$ (proved in Proposition~\ref{prop:uw_bb} for $\{0, 1\} \mid \{2, 3\}$ and $f_1 \le D$). For $\{0, 1\} \mid \{4, 5\}$ with $f_1 > D$: first $G := R g_5 + (\eta_1 - 1) g_3 + \delta \notin H$ for every $0 \le R < D$: if $G \in H$, since $G + (\gamma_1 + 1) g_2 = Y_1 + R g_5$ excludes $(R + 1) g_5, g_4, g_0, g_1$, we get $G = s_0 g_5 + x g_2 + y g_3$ ($0 \le s_0 \le R$), forcing $\lambda := R - s_0 \in [1, D - 1]$, $P := \eta_1 - y \in [1, \eta_1]$, and $\lambda g_5 + P g_3 = (x + 1) g_2$; here $x \ge q + 1$ (else substituting $(x + 1) g_2$ into $h_{K+1}$ and lowering one $g_3 - \delta = g_2$ puts $g_2$ into $h_K$), so equating the two expressions for $h_{K+1} + (x - q) g_2$ gives $(l + \lambda) g_5 + s g_4 + P g_3 = (a_K - 1 - p) g_0 + (b_K + 1) g_1 + (x - q) g_2$ (replacing $(a_K - 1 - p) g_0 + (b_K + 1) g_1$ by $b_K g_1 + \delta$ if $p = a_K$), and substituting into $F + g_1 = (f_3 - 1) g_5 + e_3 g_4 + \gamma_3 g_2 + \eta_3 g_3 + \delta$ ($f_3 - 1 \ge 3 D > l + \lambda$, $e_3 > e_K \ge s$, converting $t_e := \max(0, P - \eta_3) \in \{0, 1, 2\}$ copies of $g_2 = g_3 - \delta$) and canceling $g_1$ leaves a shift in $[-\delta, 2\delta]$ absorbed by $b_K \ge 4$ copies of $g_1$ or $\gamma_3 - t_e + x - q \ge 2$ copies of $g_2$, giving $F \in H$. Next, $v \le \gamma_1$: if $v \ge \gamma_1 + 1$, then $u g_0 + (v - \gamma_1 - 1) g_2 + (w + 1) g_4 - \delta = G$ with $R := D - 1 - r$; as $G \notin H$, this puts $(u, v - \gamma_1 - 1, w + 1)$ under a DOWN corner $Q' = (x, y', z')$ on slice $r' < D$ ($z' > w$); repeatedly replacing $(a_1 + 1) g_0 = (e_1 + 1) g_4 + (f_1 - D) g_5$ while $x > a_1 + u$ normalizes $u \le x \le a_1 + u$ preserving $z' > w, y' \ge v - \gamma_1 - 1$. Comparing $Q'$ with $P_{\mathrm{bot}} = (a_1 + u, v, w)$: if $y' \ge v$, then $(a_1 + u - x) g_0 + (r - r') g_5 = (y' - v) g_2 + (z' - w) g_4$ mixes $h_1$ (directly if $r' \ge r$ or $x = a_1 + u$, and via adding $g_4 + \delta = D g_5$ if $r' < r, x < a_1 + u$); if $y' < v$, substituting $(a_1 + u - x) g_0 + (v - y') g_2 + (r - r') g_5 = (z' - w) g_4$ ($v - y' \le \gamma_1 + 1$) into $F + g_4 = a_1 g_0 + \gamma_1 g_2 + \eta_1 g_3 + (D - 1) g_5$ (converting one $g_3 = g_2 + \delta$ if $v - y' = \gamma_1 + 1$) gives $F \in H$, decomposes minimal $g_4$, or (when $z' - w = 1, x = u, r' > r$) substitutes $g_4 + (r' - r) g_5$ into $h_K$ to create a cross-edge.

Having $q \le w$ (resp.\ $q \le v$) gives $K \le 3$ directly via the lower identity for $F$. Otherwise $J := q - w \ge 1$ (resp.\ $q - v \ge 1$). Subtracting the upper $\ZDN$-corner $P'_{\mathrm{hi}}$ (slice $r_{\mathrm{hi}} = l + r_W < D$, normalized along the lower pure-power equality when needed so its occupied coordinates do not exceed those of $P_{\mathrm{bot}}$: at $f_1 > D$, swapping $(a_1 + 1) g_0 \to (e_1 + 1) g_4 + (f_1 - D) g_5$ inside $P'_{\mathrm{hi}}$ strictly increases its slice $r^*_{\mathrm{hi}}$ while staying $< D$, else $D g_5 - \delta = g_4$ gives $F \in H$; and at $f_1 \le D, b_1 = 1$, swapping $(e_1 + 1) g_4 \to (a_1 + 1) g_0 + (D - f_1) g_5$ likewise keeps $r^*_{\mathrm{hi}} < D$) from $P_{\mathrm{bot}}$ (slice $r_{\mathrm{bot}} < D$) gives a crossing
\[
J g_4 + \mu g_5 = i g_0 + k g_2 \quad (\text{on } \{0, 1\} \mid \{2, 3\}), \qquad
J g_2 + \mu g_5 = i g_0 + k g_4 \quad (\text{on } \{0, 1\} \mid \{4, 5\}),
\]
with $i, k \ge 0$ (any remaining negative coordinate moves to the left and mixes $h_1$, using one $g_4 = D g_5 - \delta$ if $r^*_{\mathrm{hi}} < r_{\mathrm{bot}}$), $i + k \ge 1$, and $\mu := r^*_{\mathrm{hi}} - r_{\mathrm{bot}} < D$. Here $\mu > l$: for any crossing with $\mu' \le l$, substituting into $h_{K+1} - g_{\mathrm{abs,dn}}$ yields $g_5$-coefficient $l - \mu' \ge 0$ and absent coefficient $w < q$ (resp.\ $v < q$), contradicting minimal $q$ if $l - \mu' < D$ and contradicting $h_{K+1} - g_{\mathrm{abs,dn}} - D g_5 = h_K - g_{\mathrm{abs,dn}} - g_4 \notin H$ if $l - \mu' \ge D$ (and before any crossing swap, $r^*_{\mathrm{hi}} \ge r_{\mathrm{hi}} \ge l$ already gives $l - \mu \le r_{\mathrm{bot}} < D$). Moreover we obtain $i, k \ge 1$ while keeping $l < \mu < D$ in every subcase:
\begin{itemize}
\item on $\{0, 1\} \mid \{2, 3\}$ ($b_1 = 1$): if $d_1 \ge 2$, then $h_0 - \delta = (c_1 + 2) g_2 + (d_1 - 2) g_3 \in H$ forces $F + \delta - (a_1 + 1) g_0 \notin H$, so $u'_0 = 0$ and $i \le a_1$, whence $k = 0$ mixes $h_1$, while $i = 0$ has $k \le w'_0$ and $r_{\mathrm{bot}} + \mu = r_{\mathrm{hi}} < D$, substituting into $Y_{\mathrm{bot}}$ to contradict maximality of $w'_0$; if $d_1 = 1$ (common power $(a_1 + 1) g_0 = (c_1 + 1) g_2$), $k = 0$ mixes $h_1$ ($i \le a_1$), puts $g_4$ in the \textup{B}-stop $h_0$ ($i = a_1 + 1$), or for $i \ge a_1 + 2$ replaces one $(a_1 + 1) g_0$ by $(c_1 + 1) g_2$ preserving $\mu$ (symmetrically for $i = 0$);
\item on $\{0, 1\} \mid \{4, 5\}$ with $f_1 \le D$: if $b_1 \ge 2$, $(e_1 + 1) g_4 - \delta \in H$ forces $w = 0$ and $k \le e_1$, ruling out $i = 0$ (mixing $h_1$) and $k = 0$ ($i \le u$, $r_{\mathrm{bot}} + \mu = r_{\mathrm{hi}} < D$, contradicting maximality of $v$ in $Z$); if $b_1 = 1$ (so $(e_1 + 1) g_4 = (a_1 + 1) g_0 + (D - f_1) g_5$), $k = 0$ has $i \le u$ and $r_{\mathrm{bot}} + \mu = r^*_{\mathrm{hi}} < D$ (contradicting maximality of $v$ in $Z$), while $i = 0$ mixes $h_1$ ($k \le e_1$), mixes $h_0$ ($k = e_1 + 1$), or for $k \ge e_1 + 2$ replaces one $(e_1 + 1) g_4$ by $(a_1 + 1) g_0 + (D - f_1) g_5$, yielding $i', k' \ge 1$ and $\mu' = \mu - (D - f_1) < D$ (with $\mu' > l$ by the argument above);
\item on $\{0, 1\} \mid \{4, 5\}$ with $f_1 > D$ (so $h_0 = (a_1 + 1) g_0 = (e_1 + 1) g_4 + (f_1 - D) g_5$): before any crossing swap, $i = 0$ has $k \le w$ and $r + \mu = r^*_{\mathrm{hi}} < D$, substituting into $Z$ to contradict maximality of $v$; while $k = 0$ mixes $h_1$ ($i \le a_1$), puts $g_2$ in the \textup{B}-stop $h_0$ ($i = a_1 + 1$), or for $i \ge a_1 + 2$ replaces one $(a_1 + 1) g_0$ by $(e_1 + 1) g_4 + (f_1 - D) g_5$, yielding $i' = i - a_1 - 1 \ge 1, k' = e_1 + 1 \ge 1$, and $\mu' = \mu - (f_1 - D) < \mu < D$ (with $\mu' > l$ by the argument above).
\end{itemize}
This yields the positive crossing ($i, k \ge 1, 0 \le l < \mu < D$).
Furthermore: on $\{0, 1\} \mid \{2, 3\}$, first $J \ge \gamma_K$ (otherwise $X_{K-1} = (\gamma_K - 1) g_4 + (\eta_K + D) g_5$ contains $J g_4 + \mu g_5 = i g_0 + k g_2$, as $\mu < D$), hence $q = J + w \ge \gamma_K$. From $W + g_0 + g_3 = X_K + g_4$ we obtain both $(\alpha + 1) g_0 + (\gamma + 1) g_2 + \delta = (\gamma_K + 1) g_4 + (\eta_K - r_W) g_5$ and $(\alpha + 1) g_0 + (\gamma + 1) g_2 + (D + r_W) g_5 = (\gamma_K + 2) g_4 + \eta_K g_5$: if $\eta_K \le r_{\mathrm{hi}} = l + r_W$, substituting the first identity into $h_{K+1}$ ($q \ge \gamma_K$) and subtracting $\delta$ mixes $g_0, g_2$ at $h_K$, so $\eta_K \ge r_{\mathrm{hi}} + 1$; then $\mu = r_{\mathrm{hi}} - r_{\mathrm{bot}} < \eta_K$ rules out $J = \gamma_K$ (which would put $J g_4 + \mu g_5$ inside $X_K$), giving $J \ge \gamma_K + 1$ and $q \ge \gamma_K + 1$; finally, if $\eta_K \le r_{\mathrm{hi}} + D$, substituting the second identity into $h_{K+1}$ ($q + 1 \ge \gamma_K + 2$) gives $h_{K+1} = (p + \alpha + 1) g_0 + (s + \gamma + 1) g_2 + (q - \gamma_K - 1) g_4 + (D + r_{\mathrm{hi}} - \eta_K) g_5$ with $0 \le D + r_{\mathrm{hi}} - \eta_K \le D - 1$, contradicting minimal $q$ (if $q \ge \gamma_K + 2$), Proposition~\ref{prop:uw_c_ab}(3) (if $q = \gamma_K + 1, \eta_K = r_{\mathrm{hi}} + D$), or the proof of Proposition~\ref{prop:uw_c_ab}(2) (if $q = \gamma_K + 1, \eta_K < r_{\mathrm{hi}} + D$, since $p + \alpha + 1 \le a_K$ and $s + \gamma + 1 \le c_K$), proving $\eta_K \ge r_{\mathrm{hi}} + D + 1$. On $\{0, 1\} \mid \{4, 5\}$, the terminal identity gives $\eta_K \ge 1$, and substituting into $F = h_{K+1} - \delta - g_0 - g_5 + Y_K$ yields $F = (p + i - 1) g_0 + (s + k - 1) g_4 + (\gamma_K + v + 1) g_2 + \eta_K g_3 + (D - 1 - \mu + l) g_5 - 2\delta$, forcing $\eta_K = 1$.

\emph{Step 2 (Upper-root substitution and two-step axis tests).} Set $z := D + l - \mu \in [1, D - 1]$.
\begin{itemize}
\item \emph{Ordinary slot $\{0, 1\} \mid \{2, 3\}$:} Substituting $J g_4 = i g_0 + k g_2 - \mu g_5$ into $h_{K+1} = p g_0 + s g_2 + (q + 1) g_4 + l g_5$ and converting one remaining $g_4 = D g_5 - \delta$ yields
\[
h_{K+2} \;=\; P g_0 + S g_2 + w g_4 + z g_5, \qquad P := p + i,\;\; S := s + k.
\]
We claim $P \le a_K$ and $S \le c_K$: if $P \ge a_K + 1$, then $T := F - h_K + (a_K + 1) g_0 \in H$ satisfies $T + \delta \notin H$ ($h_{K-1}$) and $T - 2\delta \notin H$ ($h_{K+2}$), so $T = u' g_1 + v' g_3 + z' g_5$ with $u' + v' + \lfloor z'/D \rfloor \le 1$; from $T + g_3 = X_K + a_K g_0$, we get $(u' + v' + 1) g_3 = (a_K - u') g_0 + u' g_2 + \gamma_K g_4 + (\eta_K - z') g_5$, which substitutes into $h_K = c_K g_2 + d_K g_3$ (converting one $g_4 = D g_5 - \delta$ if $z' > \eta_K$, where $u' = v' = 0$ and $z' - \eta_K < D$ since $\eta_K > D$) to introduce $g_4$; symmetrically $S \le c_K$. Subtracting $h_{K+2}$ from the sum of the two pure representations of $h_K$ gives $h_{K-2}$, and inserting into $F = h_{K-2} - (K - 3)\delta + X_1 - g_0 - g_3$ gives
\begin{align*}
F &\;=\; (a_K - P) g_0 + (b_K - 1) g_1 + (c_K - S) g_2 + (d_K - 1) g_3\\
  &\qquad + (\gamma_1 - w) g_4 + (\eta_1 - z) g_5 - (K - 4)\delta.
\end{align*}
Since $\eta_1 \ge (K - 1) D > z$, $w \le \gamma_1$, and $b_K \ge K$, lowering $(K - 4)$ copies of $g_1$ yields $F \in H$ for all $K \ge 4$. Hence $K \le 3$.
\item \emph{Weighted slot $\{0, 1\} \mid \{4, 5\}$ (and $\sigma$-mirror):} Substituting $J g_2 = i g_0 + k g_4 - \mu g_5$ into $h_{K+1} = p g_0 + (q + 1) g_2 + s g_4 + l g_5$ and converting one of the $s + k \ge 1$ copies of $g_4 = D g_5 - \delta$ yields
\[
h_{K+2} \;=\; P g_0 + (v + 1) g_2 + S g_4 + z g_5, \qquad P := p + i,\;\; S := s + k - 1.
\]
Again $P \le a_K$ and $S \le e_K$: if $P \ge a_K + 1$, then $T := F - h_K + (a_K + 1) g_0 = u' g_1 + v' g_3 + z' g_5$ ($u' + v' + \lfloor z'/D \rfloor \le 1$) gives $(z' + 1) g_5 = (a_K - u') g_0 + (\gamma_K + u') g_2 + (1 - u' - v') g_3$ (using $\eta_K = 1$), which fits into $h_K = e_K g_4 + f_K g_5$ ($z' + 1 \le 2D \le f_K$) and introduces $g_2$; if $S \ge e_K + 1$, $T := F - h_K + (e_K + 1) g_4 = u' g_1 + v' g_3 + z' g_5$ gives $(u' + 1) g_1 = e_K g_4 + \gamma_K g_2 + (1 - v') g_3 + (D - 1 - z') g_5$, which mixes $h_K$ (if $z' < D$) or decomposes minimal $g_1$ (if $z' \ge D$, where $u' = v' = 0$). Subtracting $h_{K+2}$ from $2 h_K$ and inserting into $F = h_{K-2} - (K - 3)\delta + Y_1 - g_0 - g_5$ gives
\begin{align*}
F &\;=\; (a_K - P) g_0 + (b_K - 1) g_1 + (\gamma_1 - v - 1) g_2 + \eta_1 g_3\\
  &\qquad + (e_K - S) g_4 + (f_K - z - 1) g_5 - (K - 4)\delta.
\end{align*}
If $v < \gamma_1$, lowering $(K - 4)$ copies of $g_1$ yields $F \in H$ for $K \ge 4$; if $v = \gamma_1$ and $K \ge 5$, converting one $g_3 = g_2 + \delta$ ($\eta_1 \ge 1$) cancels $-g_2$ and lowering $(K - 5)$ copies of $g_1$ yields $F \in H$. Hence $K \le 4$ on the two weighted slots. \qedhere
\end{itemize}
\end{proof}

\subsection{Three-Pair Multiplicity ($M_3(H) \le 8$)}\label{subsec:uw_m3}

\begin{proposition}[Uniform Mirror Three-Pair Cap $M_3(H) \le 8$]\label{prop:uw_m3}
Under~\eqref{eq:uw_step}, the set $\mathcal{B}_{123}$ of three-pair Betti elements satisfies $M_3(H) = |\mathcal{B}_{123}| \le 8$, uniformly in $D \ge 1$.
\end{proposition}

\begin{proof}
Define source/target pairs $(p_0, u_0) := (g_0, g_1)$, $(p_1, u_1) := (g_2, g_3)$, $(p_2, u_2) := (g_4, g_5)$ with weights $(w_0, w_1, w_2) := (1, 1, D)$, so that $p_i + \delta = w_i u_i$ with \emph{positive} step $\delta > 0$, and define the reflection
\[
R(h) := F + C_0 - h, \qquad C_0 := p_0 + u_1 + u_2 = u_0 + p_1 + u_2 = g_0 + g_3 + g_5.
\]
Step~1 of Proposition~\ref{prop:lw_m3} applies with $\tau_{\mathrm{rev}}$ replaced by $+\delta$, its appeals to Steps~1 and~2 of Proposition~\ref{prop:lw_3line} replaced by Steps~1 and~2 of Proposition~\ref{prop:uw_prelim}(3) (Lemmas~\ref{lem:walklock} and~\ref{lem:opp3} on $\{0, 1\} \mid \{2, 3\}$), and Proposition~\ref{prop:uw_prelim}(2) in place of Proposition~\ref{prop:lw_nowrap}(1)--(2). Hence $\mathcal{B}_{123}$ lies on a single step-$\delta$ line in at most $3$ contiguous runs. Steps~2--3 of Proposition~\ref{prop:lw_m3} apply with the same replacements, yielding:
\begin{enumerate}
\item $\mathcal{B}_{123}$ lies on a single step-$\delta$ line in at most $3$ contiguous runs;
\item every run $I$ of length $K \ge 3$ reflects via $R(h_2), \dots, R(h_K)$ into a partner run $J$ of length differing by at most $1$; any run with a mixed neighbor has $K \le 3$ and is self-paired at $K = 3$;
\item any run of length $K \ge 4$ must be self-paired with cross-free ends and center $R(h_1) = h_{K+1} = m^*_5 g_5$ (the unique minimal outside-representable pure power of $g_5$).
\end{enumerate}
It remains to exclude this unique self-paired palindrome $R(h_i) = h_{K + 2 - i}$ ($1 \le i \le K$, $K \ge 4$, $h_{K+1} = m^*_5 g_5$ forcing $e_K = 1$). Since $h_0$ is cross-free and $R(h_1) = h_{K+1} = (f_K + D) g_5$, at least one ordinary pair becomes a pure lower power at $h_0$, say $b_1 = 1$ on $\{0, 1\}$ (exchanging $\{0, 1\} \leftrightarrow \{2, 3\}$ if needed), so $h_0 = (a_1 + 1) g_0$ with $a_1 \ge K$, $f_1 > D$ (since $f_1 \le D$ already gives $K \le 2$ by Proposition~\ref{prop:uw_bb} Case~2), and $a_K \ge 2$ (as $h_{K+1} = m^*_5 g_5$ contains both ordinary edges by Step~2, excluding $a_K = 1$). Moreover, $Y_i := F - h_i + g_0 + g_5 = h_{K + 2 - i} - g_3 = \gamma_i g_2 + \eta_i g_3$ is exclusively supported on $\{2, 3\}$ and linear along $1 \le i \le K$. By Proposition~\ref{prop:uw_bb} (Case~3), no such palindrome exists for $K \ge 3$. Hence every run has length at most $3$, and as in Proposition~\ref{prop:lw_m3} Step~5, $M_3(H) \le 8$.
\end{proof}

\subsection{Mirror Double-Stopped (\textup{AA}) Walks ($K \le 4$), Proof of Theorem~\ref{thm:upper_weighted}, and Sharp Infinite Families}\label{subsec:uw_aa}

We close all mirror \textup{AA} walks ($K \ge 5$) in three modular lemmas (exact dual mirror of Proposition~\ref{prop:lw_aa_setup} and Lemmas~\ref{lem:lw_aa_stage12}--\ref{lem:lw_aa_stage4}, with single-slice $\ZUP(F - \delta)$ and $D$-slice $\ZDN(F + \delta - r g_5)$ exchanging roles). Write $m_1 g_1 = r_{13} g_3 + r_{15} g_5$, $m_3 g_3 = r_{31} g_1 + r_{35} g_5$, and $m_5 g_5 = r_{51} g_1 + r_{53} g_3$ for the minimal relations in $\SUP = \langle g_1, g_3, g_5 \rangle$. For a putative \textup{AA} walk $h_1, \dots, h_K$ ($K \ge 5$), write the minimized endpoint roots (Proposition~\ref{prop:uw_c_ab}(1)--(2)) as $h_0 - g_{\mathrm{abs,up}} = p g_{\mathrm{up},1} + s g_{\mathrm{up},2} + q g_{\mathrm{abs,up}} \in \SUP$ and $h_{K+1} - g_{\mathrm{abs,dn}} = p' g_{\mathrm{dn},1} + s' g_{\mathrm{dn},2} + q' g_{\mathrm{abs,dn}} + r'' g_5$ ($0 \le r'' < D$, where $r''$ is the $g_5$-remainder written $l$ in Propositions~\ref{prop:uw_c_ab} and~\ref{prop:uw_ba}), with endpoint witnesses $W_1 := F - h_1 + g_{\mathrm{abs,up}}$ and $W_K := F - h_K + g_{\mathrm{abs,dn}}$ (taking $(g_{\mathrm{abs,dn}}, g_{\mathrm{abs,up}}) = (g_4, g_5)$ on $\{0, 1\} \mid \{2, 3\}$ and $(g_2, g_3)$ on $\{0, 1\} \mid \{4, 5\}$). In both slots, call the first occupied pair $\{0, 1\}$ the \emph{$u$-axis} and the second occupied pair ($\{2, 3\}$ or $\{4, 5\}$) the \emph{$w$-axis}.

\begin{lemma}[Mirror \textup{AA} Rigidity, UP Herzog Floors, and Ordering Reduction]\label{lem:uw_aa_setup}
Let $h_1, \dots, h_K$ ($K \ge 5$) be a putative \textup{AA} two-pair walk under~\eqref{eq:uw_step}. Then:
\begin{enumerate}
\item \textup{(Rigidity, UP Herzog floors, and $\gamma_1, \eta_K \ge 1$)} On $\{0, 1\} \mid \{2, 3\}$: $r'' = 0$, $W_1 = \beta g_1 + \varepsilon g_3$, and $W_K = \beta g_0 + \varepsilon g_2 + (D - 1) g_5$ with $\beta + \varepsilon = K$. On $\{0, 1\} \mid \{4, 5\}$: there exists $0 \le r_W < D$ with $r_{\mathrm{hi}} := r'' + r_W < D$ such that $W_1 = \beta g_1 + (\varepsilon D + r_W) g_5$ and $W_K = \beta g_0 + \varepsilon g_4 + r_W g_5$ with $\beta + \varepsilon = K$. Both boxes admit absent-coordinate-dropping exceeding corners along the same occupied axis; on single-slice $\ZUP(F - \delta)$, the exceeding corner satisfies $P^* - P_2 = x(m_1, -r_{13}, -r_{15})$ ($u$-axis, $x \ge 1$) or $P^{**} - P_2 = x''(-r_{51}, -r_{53}, m_5)$ ($w$-axis, $x'' \ge 1$), obeying the sharp floors
\begin{align}
m_1 &\ge b_K + 1 + \min\bigl(a_K + \beta,\; r_{13} + \lceil r_{15}/D \rceil\bigr) && (\{0, 1\} \mid \{2, 3\},\; u\text{-axis}), \label{eq:uw_m1_ord}\\
m_1 &\ge b_K + 1 + \min\bigl(a_K + \beta,\; r_{13} + \lfloor (r_{15} + r_W)/D \rfloor\bigr) && (\{0, 1\} \mid \{4, 5\},\; u\text{-axis}), \label{eq:uw_m1_wgt}\\
m_5 &\ge f_K + 1 + D \cdot \min\bigl(e_K + \varepsilon,\; r_{51} + r_{53}\bigr) && (\{0, 1\} \mid \{4, 5\},\; w\text{-axis}), \label{eq:uw_m5_wgt}
\end{align}
(where as in Section~\ref{sec:lower_weighted} we call the first argument of $\min$ \emph{Branch~1} and the second \emph{Branch~2}), and $\gamma_1 \ge 1$ in every slot (and $\eta_K \ge 1$ on $\{0, 1\} \mid \{4, 5\}$).
\item \textup{(Unique surviving ordering and dual zero-sum identities)} The three upper packet values $g_1, g_3, D g_5$ are pairwise distinct, and the largest must belong to the non-exceeding occupied pair, leaving three surviving flavors:
\begin{itemize}
\item \emph{Regime~I ($\{0, 1\} \mid \{2, 3\}$, $u$-axis exceeding, $g_3 > \max(g_1, D g_5)$):} $B_{\mathrm{up}} := \gamma_1 - 1$, $A_{\mathrm{up}} := \eta_1 + D + 1$, $A_{\mathrm{dn}} := \eta_K - 2D + 1$, $B_{\mathrm{dn}} := \gamma_K + 2 = B_{\mathrm{up}} + K + 2$, common weight $W_X := A_{\mathrm{up}} + B_{\mathrm{up}} D = A_{\mathrm{dn}} + B_{\mathrm{dn}} D = \eta_K + \gamma_K D + 1$, and
\begin{align*}
\mathcal{F}_{\mathrm{UP}} &:= B_{\mathrm{up}} g_4 + A_{\mathrm{up}} g_5 - (\beta + 1) g_1 - (\varepsilon + 1) g_3 = 0,\\
\mathcal{F}_{\mathrm{DN}} &:= B_{\mathrm{dn}} g_4 + A_{\mathrm{dn}} g_5 - (\beta + 1) g_0 - (\varepsilon + 1) g_2 = 0.
\end{align*}
\item \emph{Regime~II-W ($\{0, 1\} \mid \{4, 5\}$, $w$-axis exceeding, $g_1 > \max(g_3, D g_5)$)} and \emph{Regime~II-U ($\{0, 1\} \mid \{4, 5\}$, $u$-axis exceeding, $D g_5 > \max(g_1, g_3)$):} $B_{\mathrm{up}} := \gamma_1 - 1$, $A_{\mathrm{up}} := \eta_1 + 2$, $B_{\mathrm{dn}} := \gamma_K + 1$, $A_{\mathrm{dn}} := \eta_K \ge 1$, common weight $W_Y := A_{\mathrm{up}} + B_{\mathrm{up}} = A_{\mathrm{dn}} + B_{\mathrm{dn}} = \gamma_K + \eta_K + 1$, and
\begin{align*}
\mathcal{F}'_{\mathrm{UP}} &:= B_{\mathrm{up}} g_2 + A_{\mathrm{up}} g_3 - (\beta + 1) g_1 - (\varepsilon D + r_W + 1) g_5 = 0,\\
\mathcal{F}'_{\mathrm{DN}} &:= B_{\mathrm{dn}} g_2 + A_{\mathrm{dn}} g_3 - (\beta + 1) g_0 - \varepsilon g_4 - (r_W + 1) g_5 = 0.
\end{align*}
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1 (Endpoint rigidity, same-axis corners, UP Herzog floors, and $\gamma_1, \eta_K \ge 1$).} By Proposition~\ref{prop:uw_c_ab}(1)--(2):
\begin{itemize}
\item On $\{0, 1\} \mid \{2, 3\}$: $h_0 - g_5 = p g_1 + s g_3 + q g_5 \in \SUP$ (minimal $q$, $q \ge \eta_3 \ge 2D$), $h_{K+1} - g_4 = p' g_0 + s' g_2 + q' g_4 + r'' g_5$ ($0 \le r'' < D$, minimal $q' \ge \gamma_{K-2} \ge 1$), and $h_0 - \delta, h_{K+1} + \delta \in H$. Comparing $W_1 := F - h_1 + g_5$ and $W_K := F - h_K + g_4$ (mirroring Proposition~\ref{prop:lw_aa_setup}(2)) forces $r'' = 0$, $W_1 = \beta g_1 + \varepsilon g_3$, and $W_K = \beta g_0 + \varepsilon g_2 + (D - 1) g_5$ with $\beta + \varepsilon = K$, giving reference corners $P_2 = (u_2, w_2, q) := (\beta + p, \varepsilon + s, q) \in \ZUP(F - \delta)$ and $P'_2 = (u'_2, w'_2, q') := (\beta + p', \varepsilon + s', q') \in \ZDN(F + \delta - (D - 1) g_5)$.
\item On $\{0, 1\} \mid \{4, 5\}$ (and $\sigma$-mirror $\{2, 3\} \mid \{4, 5\}$): $h_0 - g_3 = p g_1 + q g_3 + s g_5 \in \SUP$ (minimal $q \ge \eta_1 - 2$), $h_{K+1} - g_2 = p' g_0 + q' g_2 + s' g_4 + r'' g_5$ ($0 \le r'' < D$, minimal $q'$), and $h_0 - \delta, h_{K+1} + \delta \in H$. Comparing $W_1 := F - h_1 + g_3$ and $W_K := F - h_K + g_2$ forces $W_1 = \beta g_1 + (\varepsilon D + r_W) g_5$ and $W_K = \beta g_0 + \varepsilon g_4 + r_W g_5$ with $\beta + \varepsilon = K$, $0 \le r_W < D$, and $r_{\mathrm{hi}} := r'' + r_W < D$, giving $P_2 = (u_2, q, w_2) := (\beta + p, q, \varepsilon D + r_W + s) \in \ZUP(F - \delta)$ and $P'_2 = (u'_2, q', w'_2) := (\beta + p', q', \varepsilon + s') \in \ZDN(F + \delta - r_{\mathrm{hi}} g_5)$.
\end{itemize}
By the mirror of Proposition~\ref{prop:lw_aa_setup}(1), neither $\ZUP(F - \delta)$ nor $\bigcup_{r=0}^{D-1} \ZDN(F + \delta - r g_5)$ has an absent-coordinate-preserving exceeding corner. Covering the unwrapped pure-axis tests $(b_K - 1, 0, 0), (0, d_K - 1, 0) \in \DUP$ and $(a_1 - 1, 0, 0), (0, c_1 - 1, 0) \in \DDN$ on $\{0, 1\} \mid \{2, 3\}$ (resp.\ $(b_K - 1, 0, 0), (0, 0, f_K - D) \in \DUP$ and $(a_1 - 1, 0, 0), (0, 0, e_1 - 1) \in \DDN$ on $\{0, 1\} \mid \{4, 5\}$, noting $(f_K - D) g_5 + \delta = f_K g_5 - g_4 \notin H$) rules out covering either opposite pair of tests (forcing $\beta \le 2, \varepsilon \le 2 \implies K \le 4$), so both boxes possess absent-coordinate-dropping exceeding corners along the \emph{same} occupied axis.

On single-slice $\ZUP(F - \delta)$, elementary three-generator subtraction in $\SUP = \langle g_1, g_3, g_5 \rangle$ locks the exceeding UP corner to $P^* - P_2 = x(m_1, -r_{13}, -r_{15})$ ($u$-axis, $x \ge 1$) or $P^{**} - P_2 = x''(-r_{51}, -r_{53}, m_5)$ ($w$-axis, $x'' \ge 1$) with all $r_{ij} \ge 1$. Substituting $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ into $F + g_4 = (a_K + \beta) g_0 + b_K g_1 + \varepsilon g_2 + (D - 1) g_5$ (on $\{0, 1\} \mid \{2, 3\}$) or $F + g_2 = (a_K + \beta) g_0 + b_K g_1 + \varepsilon g_4 + r_W g_5$ (on $\{0, 1\} \mid \{4, 5\}$, $u$-axis), and $m_5 g_5 = r_{51} g_1 + r_{53} g_3$ into $F + g_2 = \beta g_0 + (e_K + \varepsilon) g_4 + (f_K + r_W) g_5$ (on $\{0, 1\} \mid \{4, 5\}$, $w$-axis), proves~\eqref{eq:uw_m1_ord}--\eqref{eq:uw_m5_wgt}. In particular $m_1 \ge b_K + 2$ (ruling out $a_K = 1$, where $h_{K+1} = (b_K + 1) g_1$ gives $W_{\mathrm{UP}}(b_K + 1, 0, 0) \in H$, hence $a_K \ge 2$) and $m_5 \ge f_K + 2D + 1$ (ruling out $e_K = 1$, where $W_{\mathrm{UP}}(0, 0, f_K + D) \in H$, hence $e_K \ge 2$). From~\eqref{eq:uw_m1_ord}--\eqref{eq:uw_m5_wgt}, assuming $\gamma_1 = 0$ forces the deficits $b_1 - p$ and $d_1 - s$ (resp.\ $f_1 - s$) to satisfy the exact mirror of Proposition~\ref{prop:lw_aa_setup}(2) (since $W_1 + g_1 + g_3$ or $W_1 + g_1 + g_5$ matches $X_1 + g_5$ or $Y_1 + g_3$ with zero $g_4$- or $g_2$-term), and rewriting $h_{K+1} = (F + \delta) - W_K + g_{\mathrm{abs,dn}}$ produces an $\IUP$-element strictly below $u^*$ or $w^{**}$, forcing $\gamma_1 \ge 1$ in every slot. Moreover, on $\{0, 1\} \mid \{4, 5\}$ we have $\eta_K \ge 1$: suppose $\eta_K = 0$. Then $(\gamma_K + 1) g_2 = (\beta + 1) g_0 + \varepsilon g_4 + (r_W + 1) g_5$, so $q' \le \gamma_K$ (if $q' \ge \gamma_K + 1$, substituting into $h_{K+1} - g_2$ either lowers $q'$ when $r_{\mathrm{hi}} \le D - 2$ or puts $g_2$ into $h_K$ via $D g_5 = g_4 + \delta$ when $r_{\mathrm{hi}} = D - 1$). Let $P'^* = (u'^*, v'^*, w'^*)$ on slice $r'^*$ ($u$-axis: $M' := u'^* - u'_2 \ge 1$, $R' := q' - v'^* \in [1, \gamma_K]$, $S' := w'_2 - w'^*$, $\mu := r_{\mathrm{hi}} - r'^* \le D - 1$, $M' g_0 = \mu g_5 + R' g_2 + S' g_4$) or $P'^{**} = (u'^{**}, v'^{**}, w'^{**})$ on slice $r'^{**}$ ($w$-axis: $M' := w'^{**} - w'_2 \ge 1$, $R' := q' - v'^{**} \in [1, \gamma_K]$, $S' := u'_2 - u'^{**}$, $\mu := r_{\mathrm{hi}} - r'^{**} \le D - 1$, $M' g_4 = \mu g_5 + S' g_0 + R' g_2$) be the same-axis exceeding DOWN corner. If $S' \le 0$, then $F = Y_K + h_K - g_0 - g_5$ yields $F = (\gamma_K - R') g_2 + (e_K - S') g_4 + (f_K - 1 - \mu) g_5 + (M' - 1) g_0 \in H$ ($u$-axis, as $f_K > (K - 1) D > \mu + 1$) or, converting one $g_4 = D g_5 - \delta$ and one $g_1 - \delta = g_0$, $F = (\gamma_K - R') g_2 + (a_K - S') g_0 + (b_K - 1) g_1 + (M' - 1) g_4 + (D - 1 - \mu) g_5 \in H$ ($w$-axis), contradiction. Now assume $S' \ge 1$:
\begin{itemize}
\item On the $u$-axis: $M' \ge a_1 + 1$ (if $M' \le a_1$, the corner relation mixes $g_2$ into $h_1$ when $\mu \ge 0$, and via $g_4 = D g_5 - \delta$ mixes $g_2$ into $h_2$ when $\mu < 0$). Combine $F + g_3 = \beta g_1 + e_1 g_4 + (f_1 + \varepsilon D + r_W) g_5$ with the $\eta_K = 0$ identity, the corner relation, $-g_3 = -g_2 - g_1 + g_0$, and $\ell(g_1 - g_0 + g_4 - D g_5) = 0$ for $\ell := \max(1 - \beta,\; S' + \varepsilon - e_1) \le \varepsilon - \beta + 1$ to obtain
\[
F \;=\; (M' - \beta - \ell) g_0 + (\beta - 1 + \ell) g_1 + (\gamma_K - R') g_2 + (e_1 - \varepsilon - S' + \ell) g_4 + \bigl(f_1 + (\varepsilon - \ell) D - \mu - 1\bigr) g_5.
\]
Here $M' - \beta - \ell \ge a_1 + 1 - \beta - (\varepsilon - \beta + 1) = a_1 - \varepsilon \ge a_K - 1 \ge 1$, and the $g_5$-coefficient is nonnegative whenever $\ell \le \varepsilon - 1$ or $f_1 \ge (\ell - \varepsilon) D + \mu + 1$, giving $F \in H$. The only remaining cases have $S' = e_1, f_1 \le \mu$ (where $h_1 = e_1 g_4 + f_1 g_5$ sits inside $M' g_0 = \mu g_5 + R' g_2 + e_1 g_4$, giving $(M' - a_1 - 1) g_0 - \delta \in H$ against $u'^* \ge M'$) or $\beta = 0, S' = e_1 + 1, f_1 \le D + \mu$ (where $(e_1 + 1) g_4 = h_1 + (D - f_1) g_5 - \delta$ gives $(M' - a_1) g_0 = b_1 g_1 + (D - f_1 + \mu) g_5 + R' g_2 - \delta$, forcing $M' \ge a_1 + 2$ and either $(M' - a_1 - 2) g_0 - \delta \in H$ when $b_1 \ge 2$, or $M' g_0 - \delta = (h_0 - \delta) + (D - f_1 + \mu) g_5 + R' g_2 \in H$ when $b_1 = 1$, contradicting $u'^* \ge M'$).
\item On the $w$-axis: $M' \ge e_1 + 1$ (if $M' \le e_1$, the corner relation mixes $g_2$ into $h_1$ when $\mu \ge -f_1$, mixes $g_2$ into $h_2$ when $M' \le e_1 - 1, \mu < -f_1$, or embeds $h_1$ inside $P'^{**}$ when $M' = e_1, \mu < -f_1$, giving $F \in H$ via $h_0$). Combine $F + g_3 = a_1 g_0 + (b_1 + \beta) g_1 + (\varepsilon D + r_W) g_5$ with the $\eta_K = 0$ identity, the corner relation, $-g_3 = -g_2 - g_1 + g_0$, and $k(g_0 - g_1 + D g_5 - g_4) = 0$ for $k := \max(1 - \varepsilon,\; S' + \beta - a_1)$ to obtain
\[
F \;=\; (a_1 - \beta - S' + k) g_0 + (b_1 + \beta - 1 - k) g_1 + (\gamma_K - R') g_2 + (M' - \varepsilon - k) g_4 + \bigl((\varepsilon + k) D - \mu - 1\bigr) g_5.
\]
Here $\varepsilon + k \ge 1$ makes the $g_5$-coefficient $\ge 0$, $\varepsilon + k \le \beta + 1 \le K + 1 < K + 2 \le M'$ makes the $g_4$-coefficient $> 0$, and $b_1 + \beta - 1 - k \ge 0$ holds unless $b_1 = 1$ and $S' = a_1 + 1$ ($\beta = K, \varepsilon = 0$), where $S' g_0 = h_0$ ($h_0 - \delta \in H$) gives $M' g_4 - \delta \in H$ (if $\mu \ge 0$, against $w'^{**} \ge M'$) or embeds $h_0$ inside $P'^{**}$ (if $\mu < 0$, giving $F \in H$).
\end{itemize}
Thus $\eta_K \ge 1$ on $\{0, 1\} \mid \{4, 5\}$.

\emph{Step 2 (Ordering reduction to largest non-exceeding upper packet).} The three upper packet values $g_1, g_3, D g_5$ are pairwise distinct (subtracting $\delta$ yields the distinct minimal generators $g_0, g_2, g_4$).
\begin{itemize}
\item \emph{Exceeding-axis upper packet is largest:} If $g_1 > \max(g_3, D g_5)$ on the $u$-axis,~\eqref{eq:uw_m1_ord}--\eqref{eq:uw_m1_wgt} force $m_1 \ge b_K + a_K + 1$, whereas $h_{K+1}$ gives $(b_K + a_K - p') g_1 + \delta \in H \implies u^* \le b_K + a_K - 1$, contradiction. If $D g_5 > \max(g_1, g_3)$ on the $w$-axis,~\eqref{eq:uw_m5_wgt} forces $m_5 \ge f_K + e_K D + 1$, whereas $h_{K+1}$ gives $(f_K + (e_K - s') D - r'') g_5 + \delta \in H \implies w^{**} \le f_K + e_K D - 1$, contradiction.
\item \emph{Absent-pair upper packet is largest:} On $\{0, 1\} \mid \{2, 3\}$ with $D g_5 > \max(g_1, g_3)$, converting one $g_4 + \delta = D g_5$ in $X_1 + g_5 + \delta = (\beta + 1) g_1 + (\varepsilon + 1) g_3$ gives $(\gamma_1 - 1) g_4 + (\eta_K + K D + 1) g_5 = (\beta + 1) g_1 + (\varepsilon + 1) g_3 < (K + 2) D g_5$, forcing $0 \le \eta_K \le 2D - 2$. Let $P'^* = (u'^*, w'^*, v'^*) \in \ZDN(F + \delta - r'^* g_5)$ be the $u'$-exceeding DOWN corner ($\mu := D - 1 - r'^* \in [0, D - 1]$, $M'_0 := u'^* - u'_2 \ge 1$, $R'_{04} := q' - v'^* \in [1, q']$, $R'_{02} := w'_2 - w'^*$), so $M'_0 g_0 = \mu g_5 + R'_{04} g_4 + R'_{02} g_2$. From $X_K + g_4 - \delta = (D - 1) g_5 + (\beta + 1) g_0 + (\varepsilon + 1) g_2$:
  \begin{itemize}
  \item if $0 \le \eta_K \le D - 1$, set $\sigma_5 := D - 1 - \eta_K \in [0, D - 1]$; then $(\gamma_K + 1) g_4 - \delta = \sigma_5 g_5 + (\beta + 1) g_0 + (\varepsilon + 1) g_2 \in H$ forces $q' \le \gamma_K - 1$ ($q' = \gamma_K$ puts $(g_0, g_2)$ in $h_K$). If $w'^* \ge w'_2$ ($S := -R'_{02} \ge 0$), choosing $r \in [1, K - 1]$ with $\gamma_r \ge R'_{04}$ ($\eta_r \ge D > \mu$) puts $\mu g_5 + R'_{04} g_4$ into $X_r$ ($X_r - g_0 \in H$). If $w'^* < w'_2$ ($R'_{02} \ge 1$), purity of $h_1$ gives $M'_0 \ge a_1 + 1 \ge K + 2$ (as $a_K \ge 2$). Set $C_0 := \sigma_5 + \mu \in [0, 2D - 2]$, $j := \lfloor C_0/D \rfloor + 1 \in \{1, 2\} \le G_4 := \gamma_K + 1 - R'_{04}$, and $n := R'_{02} + \varepsilon + 1$. Adding $(\gamma_K + 1) g_4 - \delta$ to $P'^* - P'_2$ gives $G_4 g_4 + (M'_0 - \beta - 1) g_0 - \delta = C_0 g_5 + n g_2$. If $d_1 = 1$, $\beta = 0$, and $R'_{02} = c_1 + 1$, then $R'_{02} g_2 = h_0$ with $h_0 - \delta \in H$ (as $h_0 - g_5$ contains $q g_5$ with $q \ge 2D$), giving $M'_0 g_0 - \delta \in H$, contradicting $M'_0 \le u'^*$. Otherwise set $N := \max(j + 1, n - c_1)$, $k := \max(0, n - c_1, N - \beta)$, $m := N - k$, and $L := N - j - 1$; then $0 \le m \le \beta$, $0 \le k \le d_1 + \varepsilon$, and $0 \le L \le \varepsilon + 1 \le M'_0 - \beta - 1$, and combining with $F + g_5 = \beta g_1 + c_1 g_2 + (d_1 + \varepsilon) g_3$ yields $F = (j D - C_0 - 1) g_5 + (G_4 - j) g_4 + (\beta - m + L) g_1 + (m + M'_0 - \beta - 1 - L) g_0 + (c_1 + k - n) g_2 + (d_1 + \varepsilon - k) g_3 \in H$, contradiction;
  \item if $D \le \eta_K \le 2D - 2$, converting one $D g_5 - \delta = g_4$ gives $(\gamma_K + 2) g_4 = \sigma g_5 + (\beta + 1) g_0 + (\varepsilon + 1) g_2$ ($\sigma := 2D - 1 - \eta_K \in [1, D - 1]$), forcing $q' \le \gamma_K$ ($q' = \gamma_K + 1$ puts $F \in H$ via $F + D g_5 = W_K + h_{K+1}$), and the exact same $w'^* \ge w'_2$ ($X_r - g_0 \in H$) and $w'^* < w'_2$ steps (with $G_4 := \gamma_K + 2 - R'_{04} \ge 2$, $C_0 := \sigma + \mu$, $j := \lfloor C_0/D \rfloor + 1 \in \{1, 2\}$, $N := \max(j, n - c_1)$, $k := \max(0, n - c_1, N - \beta)$, $m := N - k$, and $L := N - j$, plus the same corner exclusion $d_1 = 1, \beta = 0, R'_{02} = c_1 + 1$) yield contradictions.
  \end{itemize}
On $\{0, 1\} \mid \{4, 5\}$ with $g_3 > \max(g_1, D g_5)$, converting one $g_2 + \delta = g_3$ in $Y_1 + g_3 + \delta < (K + 2) g_3$ forces $\eta_K = 0$, contradicting Step~1.
\end{itemize}
Thus the non-exceeding occupied upper packet is strictly largest, leaving the three surviving flavors and dual zero-sum identities stated in~(2).
\end{proof}

For quick reference across Lemmas~\ref{lem:uw_aa_stage12}--\ref{lem:uw_aa_stage34} (including the exact mirror dictionary to Section~\ref{sec:lower_weighted}, Lemmas~\ref{lem:lw_aa_stage12}--\ref{lem:lw_aa_stage4}):
\begin{center}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Sec.~\ref{sec:upper_weighted} symbol} & \textbf{Meaning (Lemmas~\ref{lem:uw_aa_stage12}--\ref{lem:uw_aa_stage34})} & \textbf{Mirror (Sec.~\ref{sec:lower_weighted})} & \textbf{Role} \\
\midrule
$(g_0, g_1; g_2, g_3; g_4, g_5)$ & $D g_5 - g_4 = \delta$ (upper-wgt.) & $(g_5, g_4; g_3, g_2; g_1, g_0)$ & reversal $h \leftrightarrow F - h$, $\pm\delta$ \\
$\ZUP(F - \delta)$, $\ZDN(F + \delta - r' g_5)$ & single-slice UP, $D$-slice DN & $\ZDN(F + \delta)$, $\ZUP(F - \delta - r g_0)$ & single- vs.\ $D$-slice boxes \\
$(m_j, r_{jk})$, $(P'^\dagger, P'^{\dagger\dagger})$ & $\SUP$-rels., step-down DN & $(m'_j, r'_{jk})$, $(P^\dagger, P^{\dagger\dagger})$ & single-slice vs.\ step-down \\
${M'_0}^\dagger, {M'_4}^{\dagger\dagger}; {R'_{ij}}^\dagger, {R'_{ij}}^{\dagger\dagger}$ & DN corner excess \& drops & $M_u^\dagger, M_1^\dagger, M_5^{\dagger\dagger}; R_{ij}^\dagger, R_{ij}^{\dagger\dagger}$ & step-down excess \& drops \\
$\mathcal{F}_{\mathrm{UP}}, \mathcal{F}_{\mathrm{DN}}$ ($A_{\mathrm{up}}, B_{\mathrm{up}}; A_{\mathrm{dn}}, B_{\mathrm{dn}}$) & dual sums, weights $W_X, W_Y$ & $\mathcal{E}_{\mathrm{DN}}, \mathcal{E}_{\mathrm{UP}}$ ($A, B; A', B'$) & Half~1 UP $\leftrightarrow$ Half~1 DN \\
Regime~I / II-W / II-U & ord.\ / wgt.-exc.\ / ord.-exc. & Regime~I / II-U / II-W & wgt.-exc.\ $\leftrightarrow$ wgt.-exc. \\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[Mirror \textup{AA} Stages~1--2: UP Collapse, DOWN Step-Down Floors, Dichotomy, and Branch-1 Ceilings]\label{lem:uw_aa_stage12}
In each of the three surviving flavors of Lemma~\ref{lem:uw_aa_setup}(2) ($K \ge 5$):
\begin{enumerate}
\item \textup{(Collapse and step-down DOWN floor)} The non-exceeding axis collapses ($d_1 + \beta \le s + 2, \beta \le 2, \varepsilon \ge 3$ in Regime~I; $b_1 + \varepsilon \le p + 2, \varepsilon \le 2, \beta \ge 3$ in Regime~II-W; $(f_1 - s) + (\beta - 2) D \le r_W, \beta \le 2, \varepsilon \ge 3$ in Regime~II-U), $B_{\mathrm{up}} \ge 1$, $\min(p, s) = 0$, and the DOWN box admits a step-down corner $P'^\dagger = (u'^\dagger, w'^\dagger, v'^\dagger)$ (Regime~I) or $(u'^\dagger, v'^\dagger, w'^\dagger)$ (Regime~II-U) on slice $r'^\dagger$ with $w'^\dagger \le \varepsilon$---setting ${M'_0}^\dagger := u'^\dagger - u'_2 \ge 1$, ${R'_{02}}^\dagger := w'_2 - w'^\dagger$, ${R'_{04}}^\dagger := q' - v'^\dagger$ (Regime~I) and ${M'_0}^\dagger := u'^\dagger - u'_2 \ge 1$, ${R'_{02}}^\dagger := q' - v'^\dagger$, ${R'_{04}}^\dagger := w'_2 - w'^\dagger$ (Regime~II-U)---or $P'^{\dagger\dagger} = (u'^{\dagger\dagger}, v'^{\dagger\dagger}, w'^{\dagger\dagger})$ on slice $r'^{\dagger\dagger}$ with $u'^{\dagger\dagger} \le \beta$ in Regime~II-W---setting ${M'_4}^{\dagger\dagger} := w'^{\dagger\dagger} - w'_2 \ge 1$, ${R'_{40}}^{\dagger\dagger} := u'_2 - u'^{\dagger\dagger}$, ${R'_{42}}^{\dagger\dagger} := q' - v'^{\dagger\dagger}$---obeying:
\begin{align}
{M'_0}^\dagger &\ge a_1 + 1 + \min\bigl(b_1 + \beta,\; {R'_{04}}^\dagger + {R'_{02}}^\dagger\bigr) && (\text{Regime~I}), \label{eq:uw_m0_ord}\\
{M'_4}^{\dagger\dagger} &\ge e_1 + 1 + \min\bigl(\lfloor (f_1 + \varepsilon D + 2 r_W + r'' - r'^{\dagger\dagger})/D \rfloor,\; {R'_{40}}^{\dagger\dagger} + {R'_{42}}^{\dagger\dagger}\bigr) && (\text{Regime~II-W}), \label{eq:uw_m4_wgt_dn}\\
{M'_0}^\dagger &\ge a_1 + 1 + \min\bigl(b_1 + \beta,\; {R'_{04}}^\dagger + {R'_{02}}^\dagger\bigr) && (\text{Regime~II-U}), \label{eq:uw_m0_wgt_dn}
\end{align}
with $q \ge r_{15} \ge A_{\mathrm{up}}$ and $q' \ge {R'_{04}}^\dagger \ge B_{\mathrm{dn}}$ (Regime~I), $q \ge r_{53} \ge A_{\mathrm{up}}$ and $q' \ge {R'_{42}}^{\dagger\dagger} \ge B_{\mathrm{dn}} + 1$ (Regime~II-W), or $q \ge r_{13} \ge A_{\mathrm{up}}$ and $q' \ge {R'_{02}}^\dagger \ge B_{\mathrm{dn}} + 1$ (Regime~II-U).
\item \textup{(Signed-excess dichotomy)} Putting $\tilde{q} := \lfloor (q + 1)/D \rfloor$ and $\tilde{r}_{15} := \lfloor r_{15}/D \rfloor$, every surviving walk lies in one of two exhaustive halves:
\begin{itemize}
\item \emph{Half~1 (UP-heavy):} $r_{13} \ge \varepsilon + s' + 1$ ($s \ge s' + 1 \ge 1, p = 0, x = 1$) and $q' \ge \tilde{q}$ (Regime~I); $q' \ge q + 1$ with $s = 0, x'' = 1$ (Regime~II-W) or $p = 0, x = 1$ (Regime~II-U).
\item \emph{Half~2 (DOWN-heavy):} ${R'_{02}}^\dagger \ge \varepsilon + s + 1$ ($s' \ge s + 1 \ge 1, p' = 0$) and $\tilde{q} \ge \tilde{r}_{15} \ge q' + 1$ (Regime~I); or $q \ge q' + 1$ (Regimes~II-W and~II-U, with $s' = 0$ in II-W and $p' = 0$ in II-U).
\end{itemize}
\item \textup{(Branch-1 root ceilings for Regimes~II-W and~II-U)} In Half~1, Branch~1 of~\eqref{eq:uw_m5_wgt} (II-W) implies $e_K \ge q' + 2 \ge q + 3 \ge r_{53} + 3$, and Branch~1 of~\eqref{eq:uw_m1_wgt} (II-U) implies $a_K \ge q' + 2 \ge q + 3 \ge r_{13} + 3$. In Half~2, in II-W either Branch~2 of~\eqref{eq:uw_m4_wgt_dn} gives $\lceil f_1/D \rceil \ge {R'_{42}}^{\dagger\dagger} + {R'_{40}}^{\dagger\dagger} + \varepsilon + s' + 2$ or Branch~1 gives $\lceil f_1/D \rceil \ge p + q + 2 \ge q' + 3 \ge {R'_{42}}^{\dagger\dagger} + 3$; in II-U either Branch~2 of~\eqref{eq:uw_m0_wgt_dn} gives $b_1 \ge {R'_{02}}^\dagger + {R'_{04}}^\dagger + \beta + p' + 2$ or Branch~1 gives $b_1 \ge q' + 3 \ge {R'_{02}}^\dagger + 3$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Stage 1 (UP collapse, DOWN step-down, and sharp DOWN floor).} In Regime~I, $g_3 > \max(g_1, D g_5)$ eliminates UP $w$-exceeding corners (as in Lemma~\ref{lem:uw_aa_setup}), so $P_2$ covers $(0, d_K - 1, 0) \in \DUP$, forcing $d_1 + \beta \le s + 2$ ($\beta \le 2, \varepsilon \ge 3$); from $h_0$ this excludes any DOWN corner with $(w' > w'_2, u' \le u'_2)$. Adding $\mathcal{F}_{\mathrm{UP}} = 0$ to $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ and substituting into $F + g_4$ (with $k := r_{13} + \varepsilon + 1 - d_K \le c_K + \varepsilon$, ruling out the corner $c_K = 1, \beta = 0, r_{13} = d_K + 1$ where $h_{K+1} = (d_K + 1) g_3$ puts $(m_1 - b_K - 2) g_1 + \delta \in H$ via $a_K \ge 2$ against $u^* \ge m_1$) kills $r_{15} \le A_{\mathrm{up}} - 1$, giving $q \ge r_{15} \ge A_{\mathrm{up}}$ and $B_{\mathrm{up}} \ge 1$ ($\gamma_1 \ge 2$; the equality case $B_{\mathrm{up}} = 0, A_{\mathrm{up}} = m_5$ adds to $m_1 g_1$ to force $c_K = 1, \beta = 0, s = d_1$, putting $(0, d_K + 1, 0)$ below $P_2$ while $h_{K+1} + \delta \in H$ via $a_K \ge 2$), hence $\min(p, s) = 0$; at $P^{(1)} = P_2 + (m_1, -r_{13}, -r_{15})$ we get $s \le r_{13} \le \varepsilon + s$, with $r_{13} \ge \varepsilon + 1 \implies x = 1, p = 0$.

On DOWN, testing $\mathcal{F}_{\mathrm{DN}} = 0$ against the $u'$-exceeding corner $P'^*$ covering $(a_1 - 1, 0, 0)$ proves $\eta_K \ge 2D$ ($A_{\mathrm{dn}} \ge 1$), $\min(p', s') = 0$, and $q' \ge R'_{04} \ge B_{\mathrm{dn}}$ by the exact mirror of Lemma~\ref{lem:lw_aa_stage12} (Stage~1): first, $\mathcal{F}_{\mathrm{DN}} = 0$ and $P'_2$ give $q' \le \gamma_K$ if $\eta_K \le 2D - 2$, and $q' \le \gamma_K - 1$ if $\eta_K \le D - 2$; if $w'^* \ge w'_2$, $X_K$ and $X_{K-1}$ force $\eta_K \ge 2D - 1$, and then $X_K - \delta$ forces $R'_{04} \ge B_{\mathrm{dn}}$; if $w'^* < w'_2$ and either $\eta_K \le 2D - 2$ or $R'_{04} \le B_{\mathrm{dn}} - 1$, set $\kappa := \mu - A_{\mathrm{dn}}$, $n := B_{\mathrm{dn}} - R'_{04}$, and $t_0 := \max(1, \lfloor \kappa/D \rfloor + 1) \le n$, exclude the corner $d_1 = 1, \beta = 0, R'_{02} = c_1 + 1$ via $q \ge 2D$, and otherwise take $N := \max(t_0, R'_{02} + \varepsilon + 1 - c_1)$, $k := \max(0, R'_{02} + \varepsilon + 1 - c_1, N - \beta)$, $m := N - k$, and $L := N - t_0$ to get $F = (t_0 D - \kappa - 1) g_5 + (n - t_0) g_4 + (\beta - m + L) g_1 + (m + M'_0 - \beta - 1 - L) g_0 + (c_1 + k - R'_{02} - \varepsilon - 1) g_2 + (d_1 + \varepsilon - k) g_3 \in H$; then $A_{\mathrm{dn}} = 0$ would lower $q'$ in $h_{K+1} - g_4$, giving $A_{\mathrm{dn}} \ge 1$. Stepping $P'^*$ down by $(-(\beta + 1), -(\varepsilon + 1), +B_{\mathrm{dn}})$ on slice $r' + A_{\mathrm{dn}} \le D - 1$ (cannot stop at $u'^{(t)} \le u'_2$, which via $h_{K+1}$ contradicts~\eqref{eq:uw_m1_ord}) yields a DOWN corner $P'^\dagger = (u'^\dagger, w'^\dagger, v'^\dagger) \in \ZDN(F + \delta - r'^\dagger g_5)$ with $w'^\dagger \le \varepsilon$, $\mu^\dagger := D - 1 - r'^\dagger \in [0, D - 1]$, ${M'_0}^\dagger := u'^\dagger - u'_2 \ge 1$, ${R'_{02}}^\dagger := w'_2 - w'^\dagger \in [s', \varepsilon + s']$, and ${R'_{04}}^\dagger := q' - v'^\dagger \in [B_{\mathrm{dn}}, q']$, satisfying ${M'_0}^\dagger g_0 = \mu^\dagger g_5 + {R'_{04}}^\dagger g_4 + {R'_{02}}^\dagger g_2$ and (by substituting into $F + g_5 = a_1 g_0 + (b_1 + \beta) g_1 + \varepsilon g_3$) proving~\eqref{eq:uw_m0_ord}.
For the two weighted-slot flavors on $\{0, 1\} \mid \{4, 5\}$ (where $\{4, 5\}$ is the weighted pair $D g_5 - g_4 = \delta$), the UP collapse and DOWN step-down run directly as follows:
\begin{itemize}
\item \emph{Regime~II-W (weighted $w$-axis $\{4, 5\}$ exceeding, $g_1 > \max(g_3, D g_5)$):} The UP collapse eliminates $u$-exceeding UP corners (excluding $B_{\mathrm{up}} = 0$ by the mirror of the weighted-exceeding flavor \textup{II-U} in Lemma~\ref{lem:lw_aa_stage12}), giving $b_1 + \varepsilon \le p + 2$ ($\varepsilon \le 2, \beta \ge 3$), $\gamma_1 \ge 2$, $\min(p, s) = 0$, and $q \ge r_{53} \ge A_{\mathrm{up}}$. On DOWN, let $P'^{**}$ on slice $r'^{**}$ be the $w'$-exceeding DOWN corner ($M' := w'^{**} - w'_2$, $R' := q' - v'^{**}$, $S' := u'_2 - u'^{**}$, $\mu := r_{\mathrm{hi}} - r'^{**}$, $M' g_4 = \mu g_5 + S' g_0 + R' g_2$). Since Lemma~\ref{lem:uw_aa_setup}(1) already gives $\eta_K \ge 1$, testing $Y_K - \delta$ and $h_{K+1}$ (for $S' \le 0$) or combining $F + g_3 = a_1 g_0 + (b_1 + \beta) g_1 + (\varepsilon D + r_W) g_5$ with $P'^{**} - P'_2$ and $\mathcal{F}'_{\mathrm{DN}}$ (for $S' \ge 1$, with $n := \gamma_K + 2 - R'$) proves $q' \ge R' \ge \gamma_K + 2 = B_{\mathrm{dn}} + 1$. Rewriting $\mathcal{F}'_{\mathrm{DN}} = 0$ via $g_4 = D g_5 - \delta$ and $g_3 - \delta = g_2$ as $(\beta + 1) g_0 + (\varepsilon + 1) g_4 = (D - 1 - r_W) g_5 + (\gamma_K + 2) g_2 + (\eta_K - 1) g_3$: when $\eta_K \ge 2$, no DOWN point has both coordinates above $(\beta, \varepsilon)$; when $\eta_K = 1$, $r_W \le D - 2$ and $\Delta r := D - 1 - r_W \ge 1$, and stepping down by $(-(\beta + 1), +(\gamma_K + 2), -(\varepsilon + 1))$ on slice $r' + \Delta r$ (keeping $v' \le q'$ via $q' - v' \ge \gamma_K + 2$; the loop cannot stop at $w'^{(t)} \le w'_2$, which via $h_{K+1}$ gives $(f_K + D) g_5 + \delta \in H$ against $m_5 \ge f_K + 2D + 1$) produces $P'^{\dagger\dagger} = (u'^{\dagger\dagger}, v'^{\dagger\dagger}, w'^{\dagger\dagger})$ on slice $r'^{\dagger\dagger}$ with $u'^{\dagger\dagger} \le \beta$, ${M'_4}^{\dagger\dagger} g_4 = (r_{\mathrm{hi}} - r'^{\dagger\dagger}) g_5 + {R'_{40}}^{\dagger\dagger} g_0 + {R'_{42}}^{\dagger\dagger} g_2$, ${R'_{40}}^{\dagger\dagger} \in [p', \beta + p']$, and ${R'_{42}}^{\dagger\dagger} \in [B_{\mathrm{dn}} + 1, q']$. If $k := {M'_4}^{\dagger\dagger} - e_1$ did not exceed the minimum in~\eqref{eq:uw_m4_wgt_dn}, picking $1 \le k_2 \le {R'_{42}}^{\dagger\dagger}$ and $0 \le k_0 \le {R'_{40}}^{\dagger\dagger}$ with $k_0 + k_2 = k$ and substituting ${M'_4}^{\dagger\dagger} g_4$ into $F + g_3 = \beta g_1 + e_1 g_4 + (f_1 + \varepsilon D + r_W) g_5$ (via $k(g_4 - D g_5 + \delta) = 0$, $k_2(g_3 - g_2 - \delta) = 0$, $k_0(g_1 - g_0 - \delta) = 0$) would yield
\begin{align*}
F &\;=\; ({R'_{40}}^{\dagger\dagger} - k_0) g_0 + (\beta + k_0) g_1 + ({R'_{42}}^{\dagger\dagger} - k_2) g_2\\
  &\qquad + (k_2 - 1) g_3 + \bigl(f_1 + \varepsilon D + 2 r_W + r'' - r'^{\dagger\dagger} - k D\bigr) g_5 \;\in\; H,
\end{align*}
proving~\eqref{eq:uw_m4_wgt_dn}.
\item \emph{Regime~II-U (ordinary $u$-axis $\{0, 1\}$ exceeding, $D g_5 > \max(g_1, g_3)$):} The UP collapse eliminates $w$-exceeding UP corners (excluding $B_{\mathrm{up}} = 0$ via the $F + g_2$ substitution, valid for every $A_{\mathrm{up}} \ge m_3$, mirroring the ordinary-exceeding flavor \textup{II-W} in Lemma~\ref{lem:lw_aa_stage12}), giving $(f_1 - s) + (\beta - 2) D \le r_W$ ($\beta \le 2, \varepsilon \ge 3$), $\gamma_1 \ge 2$, $\min(p, s) = 0$, and $q \ge r_{13} \ge A_{\mathrm{up}}$. On DOWN, for the $u'$-exceeding corner $P'^*$ on slice $r'^*$, testing $Y_K - \delta$ (for $S' \le 0$) or combining $F + g_2$ with $P'^* - P'_2$ and $\mathcal{F}'_{\mathrm{DN}}$ (for $S' \ge 1$) proves $q' \ge R' \ge \gamma_K + 2 = B_{\mathrm{dn}} + 1$, and the same step-down loop from $P'^*$ (which cannot stop at $u'^{(t)} \le u'_2$, else $h_{K+1}$ gives $(b_K + 1) g_1 + \delta \in H$ against $m_1 \ge b_K + 2$) produces $P'^\dagger = (u'^\dagger, v'^\dagger, w'^\dagger)$ on slice $r'^\dagger$ with $w'^\dagger \le \varepsilon$, ${M'_0}^\dagger g_0 = (r_{\mathrm{hi}} - r'^\dagger) g_5 + {R'_{02}}^\dagger g_2 + {R'_{04}}^\dagger g_4$, ${R'_{04}}^\dagger \in [s', \varepsilon + s']$, and ${R'_{02}}^\dagger \in [B_{\mathrm{dn}} + 1, q']$. If $k := {M'_0}^\dagger - a_1$ did not exceed the minimum in~\eqref{eq:uw_m0_wgt_dn}, picking $1 \le k_2 \le {R'_{02}}^\dagger$ and $0 \le k_4 \le {R'_{04}}^\dagger$ with $k_2 + k_4 = k$ and substituting ${M'_0}^\dagger g_0$ into $F + g_3 = a_1 g_0 + (b_1 + \beta) g_1 + (\varepsilon D + r_W) g_5$ (via $k(g_0 - g_1 + \delta) = 0$, $k_2(g_3 - g_2 - \delta) = 0$, $k_4(D g_5 - g_4 - \delta) = 0$) would yield
\begin{align*}
F &\;=\; (b_1 + \beta - k) g_1 + ({R'_{02}}^\dagger - k_2) g_2 + (k_2 - 1) g_3\\
  &\qquad + ({R'_{04}}^\dagger - k_4) g_4 + \bigl(\varepsilon D + 2 r_W + r'' - r'^\dagger + k_4 D\bigr) g_5 \;\in\; H
\end{align*}
(where $\varepsilon \ge 3$ ensures $\varepsilon D + 2 r_W + r'' - r'^\dagger \ge 2 D + 1 > 0$), proving~\eqref{eq:uw_m0_wgt_dn}.
\end{itemize}

\emph{Stage 2 (Signed-excess dichotomy and Branch-1 root ceilings).} In Regime~I, set $\tilde{q} := \lfloor (q + 1)/D \rfloor$, $\tilde{r}_{15} := \lfloor r_{15}/D \rfloor$, $\Delta_{\mathrm{DN}} := {R'_{04}}^\dagger + {R'_{02}}^\dagger - {M'_0}^\dagger$, and $\Delta_{\mathrm{UP}} := \tilde{r}_{15} + r_{13} - m_1$. By~\eqref{eq:uw_m0_ord} and~\eqref{eq:uw_m1_ord} against $h_0$ and $h_{K+1}$, $\Delta_{\mathrm{DN}} \ge 0 \implies b_1 - p \ge \tilde{q} + 1 + s$ and $\Delta_{\mathrm{UP}} \ge 0 \implies a_K - p' \ge q' + 2 + s'$, so $(\Delta_{\mathrm{DN}} \ge 0, \Delta_{\mathrm{UP}} \ge 0)$ contradicts $q' + \varepsilon + s' \ge {M'_0}^\dagger \ge a_1 + b_1 + \beta + 1$. Mirroring Lemma~\ref{lem:lw_aa_stage12} (Stage~2), all survivors partition into:
\begin{itemize}
\item \emph{Half~1 (UP-heavy):} $r_{13} \ge \varepsilon + s' + 1$ ($s \ge s' + 1 \ge 1, p = 0, x = 1$) and $q' \ge \tilde{q}$ (with $\Delta_{\mathrm{DN}} \ge 0$ or ${R'_{04}}^\dagger \ge \tilde{q}$);
\item \emph{Half~2 (DOWN-heavy):} ${R'_{02}}^\dagger \ge \varepsilon + s + 1$ ($s' \ge s + 1 \ge 1, p' = 0$) and $\tilde{q} \ge \tilde{r}_{15} \ge q' + 1$ (with $\Delta_{\mathrm{UP}} \ge 0$ or $\tilde{r}_{15} \ge q' + 1$).
\end{itemize}
In Regimes~II-W and~II-U, defining $(\Delta_{\mathrm{DN}}, \Delta_{\mathrm{UP}}) := ({R'_{40}}^{\dagger\dagger} + {R'_{42}}^{\dagger\dagger} - {M'_4}^{\dagger\dagger},\; r_{51} + r_{53} - \lfloor m_5/D \rfloor)$ (II-W) and $({R'_{04}}^\dagger + {R'_{02}}^\dagger - {M'_0}^\dagger,\; \lceil r_{15}/D \rceil + r_{13} - m_1)$ (II-U) yields the same partition into Half~1 ($q' \ge q + 1$; $s = 0, x'' = 1$ in II-W and $p = 0, x = 1$ in II-U) and Half~2 ($q \ge q' + 1$). Explicitly, in Regime~II-W: when $\Delta_{\mathrm{DN}} \le -1$, adding $({R'_{40}}^{\dagger\dagger} + {R'_{42}}^{\dagger\dagger} + 1)\delta$ to ${M'_4}^{\dagger\dagger} g_4$ gives ${R'_{40}}^{\dagger\dagger} g_1 + {R'_{42}}^{\dagger\dagger} g_3 + \delta = ({M'_4}^{\dagger\dagger} - {R'_{40}}^{\dagger\dagger} - {R'_{42}}^{\dagger\dagger} - 1) g_4 + (({R'_{40}}^{\dagger\dagger} + {R'_{42}}^{\dagger\dagger} + 1) D - r_{\mathrm{hi}} + r'^{\dagger\dagger}) g_5 \in H$, which against $P_2$ forces ${R'_{42}}^{\dagger\dagger} \ge q + 1$ or ${R'_{40}}^{\dagger\dagger} \ge \beta + p + 1$; when $\Delta_{\mathrm{UP}} \le -1$, subtracting $(r_{51} + r_{53} + 1)\delta$ from $m_5 g_5 = r_{51} g_1 + r_{53} g_3$ gives $r_{51} g_0 + r_{53} g_2 - \delta \in H$, which against $P'_2$ forces $r_{53} \ge q' + 1$ or $r_{51} \ge \beta + p' + 1$. In Regime~II-U, the DOWN half is identical (adding $({R'_{04}}^\dagger + {R'_{02}}^\dagger + 1)\delta$ to ${M'_0}^\dagger g_0$), while on the UP half when $\Delta_{\mathrm{UP}} \le -1$ we have $r_{13} \ge q' + 1$ or $r_{15} \ge (\varepsilon + s') D + r_{\mathrm{hi}} + 1$: suppose neither. If $r_{15} \le (\varepsilon + s') D$, put $k := \lceil r_{15}/D \rceil$ and $r_e := kD - r_{15}$; subtracting $(k + r_{13})\delta$ from $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ gives $(m_1 - k - r_{13}) g_1 + (k + r_{13}) g_0 + r_e g_5 = r_{13} g_2 + k g_4$ with $m_1 - k - r_{13} \ge 1$, and replacing the right side at $P'_2$ puts a $g_1$ into $F + \delta$, so $F \in H$. Otherwise $\lfloor r_{15}/D \rfloor = \varepsilon + s'$ and $r_{15} \bmod D \le r_{\mathrm{hi}}$, and $(r_{15} \bmod D) g_5 + \lfloor r_{15}/D \rfloor g_4 + r_{13} g_2 - \delta \in H$ fits under $P'_2$, so again $F \in H$.

\emph{Branch-1 root ceilings (for Regimes~II-W and~II-U):} Exactly mirroring Stage~2 of Lemma~\ref{lem:lw_aa_stage12}:
\begin{itemize}
\item \emph{Half~1 ($q' \ge q + 1$):} From $h_{K+1}$, if $e_K - s' \le p' + q' + 1$ (II-W) then $(f_K + (e_K - s') D - r'') g_5 + \delta \in H$ rules out Branch~1 of~\eqref{eq:uw_m5_wgt}, so Branch~1 implies $e_K \ge q' + 2 \ge q + 3 \ge r_{53} + 3$; symmetrically in II-U, $a_K - p' \le s' + q' + 1$ rules out Branch~1 of~\eqref{eq:uw_m1_wgt}, so Branch~1 implies $a_K \ge q' + 2 \ge q + 3 \ge r_{13} + 3$.
\item \emph{Half~2 ($q \ge q' + 1$):} From $h_0$, in II-W put $t_1 := \lceil (f_1 - r'^{\dagger\dagger})/D \rceil$; if $t_1 \le p + q + 1$, subtracting $t_1\delta$ and adding $(t_1 D + r'^{\dagger\dagger} - f_1) g_5$ to $h_0 = (e_1 + 1) g_4 + (f_1 - D) g_5 = p g_1 + (q + 1) g_3 + s g_5$ gives $(e_1 + t_1) g_4 + r'^{\dagger\dagger} g_5 - \delta \in H$, forcing $w'^{\dagger\dagger} \le e_1 + t_1 - 1$ and ruling out Branch~1 of~\eqref{eq:uw_m4_wgt_dn} (since $1 + \lfloor (f_1 - r'^{\dagger\dagger})/D \rfloor \ge t_1$). Hence either Branch~2 of~\eqref{eq:uw_m4_wgt_dn} gives $\lceil f_1/D \rceil \ge t_1 \ge {R'_{42}}^{\dagger\dagger} + {R'_{40}}^{\dagger\dagger} + \varepsilon + s' + 2$, or Branch~1 gives $\lceil f_1/D \rceil \ge t_1 \ge p + q + 2 \ge q' + 3 \ge {R'_{42}}^{\dagger\dagger} + 3$. Symmetrically in II-U, $b_1 - p \le \lfloor s/D \rfloor + q + 1$ yields $(a_1 + b_1 - p) g_0 - \delta \in H$, ruling out Branch~1 of~\eqref{eq:uw_m0_wgt_dn}, so either Branch~2 gives $b_1 \ge {R'_{02}}^\dagger + {R'_{04}}^\dagger + \beta + p' + 2$, or Branch~1 gives $b_1 \ge q + 2 \ge q' + 3 \ge {R'_{02}}^\dagger + 3$.
\end{itemize}
\end{proof}

\begin{lemma}[Mirror \textup{AA} Stages~3--4: Elimination of Half~1 and Half~2]\label{lem:uw_aa_stage34}
No surviving configuration of Lemma~\ref{lem:uw_aa_stage12} can lie in \textup{Half~1} (UP-heavy) or \textup{Half~2} (DOWN-heavy).
\end{lemma}

\begin{proof}
\emph{Stage 3 (Elimination of Half~1, UP-heavy).} In Regime~I, $b_1 \ge \tilde{q} + 2$ forces $q + 1 \ge W_X$ (else converting $t := \lceil (q + 1 - \eta_1)/D \rceil \le \gamma_1$ copies of $g_4 = D g_5 - \delta$ in $F = (2 h_1 - h_0) - \delta + X_1 - g_1 - g_2$ yields $F \in H$), so $r := \lfloor (q + 1)/W_X \rfloor \ge 1$. Set $r' := \lfloor r_{15}/W_X \rfloor \in [0, r]$. Assuming $r_{13} + r'(\varepsilon + 1) \le d_K + c_K - 1$, setting $j' := \max(0, \lfloor (r_{15} - (r' + 1) A_{\mathrm{up}})/D \rfloor) \le (r' + 1) B_{\mathrm{up}} - 1$ and $k := \max(0, r_{13} + (r' + 1)(\varepsilon + 1) - d_K) \le c_K + \varepsilon$ in $F + g_4 + (r' + 1)\mathcal{F}_{\mathrm{UP}} + (m_1 g_1 - r_{13} g_3 - r_{15} g_5) + j'(g_0 - g_1 - g_4 + D g_5) + k(g_0 - g_1 - g_2 + g_3)$ yields $F \in H$ via~\eqref{eq:uw_m1_ord}. Thus $d_1 + c_K + \beta \le s + r'(\varepsilon + 1) + 1$. Testing $u'^\dagger g_0 - \delta \notin H$ via $h_0 - h_K + K\delta = 0$ and $-r\,\mathcal{F}_{\mathrm{UP}} = 0$ gives
\begin{align*}
u'^\dagger g_0 - \delta \;=\;& (q + 1 - r W_X) g_5 + (u'^\dagger - K - c_K + 1 - r B_{\mathrm{up}}) g_0\\
&+ \bigl(K + c_K - 1 + r(\beta + 1 + B_{\mathrm{up}})\bigr) g_1 + \bigl(s + 2 - d_1 - \beta + (r - 1)(\varepsilon + 1) - c_K\bigr) g_3,
\end{align*}
forcing the $g_3$-coefficient $\le -1$, hence $r' = r$ and $q \ge r_{15} \ge r W_X$. Combining $F = h_1 + W_1 - g_5$, $h_0 - h_K + K\delta = 0$, and $-r\,\mathcal{F}_{\mathrm{UP}} = 0$ now yields the nonnegative representation
\begin{align*}
F \;=\;& (q - r W_X) g_5 + (a_K - c_K - r B_{\mathrm{up}} - 1) g_0\\
&+ \bigl(b_K + \beta + c_K + 1 + r(\beta + 1 + B_{\mathrm{up}})\bigr) g_1 + \bigl(s + r(\varepsilon + 1) + 1 - d_1 - c_K - \beta\bigr) g_3 \in H,
\end{align*}
contradiction. In Regimes~II-W and~II-U (Half~1), set $r := \lfloor (q + 1)/W_Y \rfloor \ge 1$ (since $\lceil f_1/D \rceil$ or $b_1$ exceeds $q - \eta_1 + 2$, forcing $q \ge W_Y - 1$) and $r' := \lfloor r_{53}/W_Y \rfloor$ (II-W) or $\lfloor r_{13}/W_Y \rfloor$ (II-U) in $[0, r]$. We prove the $(r' + 1)$-fold UP wall~\eqref{eq:uw_h1_walls} separately in each flavor:
\begin{itemize}
\item \emph{Regime~II-W wall:} Suppose $a_K + b_1 + \varepsilon \ge p + r'(\beta + 1) + 2$, so $k := \max(0, r_{51} + (r' + 1)(\beta + 1) - b_K) \le a_K + \beta$ (using $r_{51} \le \beta + p$ and $b_K = b_1 + \beta + \varepsilon - 1$). Set $j' := \max(0, r_{53} - (r' + 1) A_{\mathrm{up}}) \le (r' + 1) B_{\mathrm{up}} - 1$. Combining $F + g_2 = (a_K + \beta) g_0 + b_K g_1 + \varepsilon g_4 + r_W g_5$, $(r' + 1)\mathcal{F}'_{\mathrm{UP}} = 0$, $m_5 g_5 - r_{51} g_1 - r_{53} g_3 = 0$, $j'(-g_2 + g_3 + g_4 - D g_5) = 0$, and $k(-g_0 + g_1 + g_4 - D g_5) = 0$ yields
\begin{align*}
F \;=\;& (a_K + \beta - k) g_0 + \bigl(b_K + k - r_{51} - (r' + 1)(\beta + 1)\bigr) g_1\\
&+ \bigl((r' + 1) B_{\mathrm{up}} - 1 - j'\bigr) g_2 + \bigl((r' + 1) A_{\mathrm{up}} + j' - r_{53}\bigr) g_3\\
&+ (\varepsilon + j' + k) g_4 + \bigl(m_5 + r_W - (r' + 1)(\varepsilon D + r_W + 1) - (j' + k) D\bigr) g_5 \;\in\; H,
\end{align*}
every coefficient other than $g_5$ nonnegative by definition of $j', k$, and the $g_5$-coefficient nonnegative via~\eqref{eq:uw_m5_wgt}, contradiction.
\item \emph{Regime~II-U wall:} Suppose $f_1 + (e_K + \beta - 1) D \ge s + r_W + r'(\varepsilon D + r_W + 1) + 1$, so $k := \max(0, \lceil (r_{15} + (r' + 1)(\varepsilon D + r_W + 1) - f_K - r_W)/D \rceil) \le e_K + \varepsilon$ (using $r_{15} \le \varepsilon D + r_W + s$ and $f_K = f_1 + (\beta + \varepsilon - 1) D$). Set $j' := \max(0, r_{13} - (r' + 1) A_{\mathrm{up}}) \le (r' + 1) B_{\mathrm{up}} - 1$. Combining $F + g_2 = \beta g_0 + (e_K + \varepsilon) g_4 + (f_K + r_W) g_5$, $(r' + 1)\mathcal{F}'_{\mathrm{UP}} = 0$, $m_1 g_1 - r_{13} g_3 - r_{15} g_5 = 0$, $j'(g_0 - g_1 - g_2 + g_3) = 0$, and $k(g_0 - g_1 - g_4 + D g_5) = 0$ yields
\begin{align*}
F \;=\;& (\beta + j' + k) g_0 + \bigl(m_1 - (r' + 1)(\beta + 1) - j' - k\bigr) g_1\\
&+ \bigl((r' + 1) B_{\mathrm{up}} - 1 - j'\bigr) g_2 + \bigl((r' + 1) A_{\mathrm{up}} + j' - r_{13}\bigr) g_3\\
&+ (e_K + \varepsilon - k) g_4 + \bigl(f_K + r_W + k D - r_{15} - (r' + 1)(\varepsilon D + r_W + 1)\bigr) g_5 \;\in\; H,
\end{align*}
every coefficient other than $g_1$ nonnegative by definition of $j', k$, and the $g_1$-coefficient nonnegative via~\eqref{eq:uw_m1_wgt}, contradiction.
\end{itemize}
Hence the $(r' + 1)$-fold UP wall holds:
\begin{equation}\label{eq:uw_h1_walls}
a_K + b_1 + \varepsilon \le p + r'(\beta + 1) + 1 \;\;(\text{II-W}), \qquad
f_1 + (e_K + \beta - 1) D \le s + r_W + r'(\varepsilon D + r_W + 1) \;\;(\text{II-U}).
\end{equation}
Adding $w'^{\dagger\dagger} g_4 - \delta$ (II-W, $s = 0$) or $u'^\dagger g_0 - \delta$ (II-U, $p = 0$) to $h_0 - h_K + K\delta - r\,\mathcal{F}'_{\mathrm{UP}} = 0$ yields
\begin{align*}
w'^{\dagger\dagger} g_4 - \delta \;=\;& \bigl(p + 2 - a_K - b_1 - \varepsilon + (r - 1)(\beta + 1)\bigr) g_1 + (q + 1 - r W_Y) g_3\\
&+ (w'^{\dagger\dagger} - K - a_K - r B_{\mathrm{up}} + 1) g_4 + \bigl(r(\varepsilon D + r_W + 1) + (K + a_K + r B_{\mathrm{up}} - 1) D\bigr) g_5 && (\text{II-W}),\\
u'^\dagger g_0 - \delta \;=\;& (u'^\dagger - K - e_K - r B_{\mathrm{up}} + 1) g_0 + \bigl(K + e_K + r(\beta + B_{\mathrm{up}} + 1) - 1\bigr) g_1 + (q + 1 - r W_Y) g_3\\
&+ \bigl(s + r_W + (r - 1)(\varepsilon D + r_W + 1) + 1 - f_1 - (e_K + \beta - 1) D\bigr) g_5 && (\text{II-U}).
\end{align*}
By the DOWN floors of Lemma~\ref{lem:uw_aa_stage12}(1), every other coefficient is nonnegative while $w'^{\dagger\dagger} g_4 - \delta \notin H$ and $u'^\dagger g_0 - \delta \notin H$, forcing the $g_1$- (II-W) or $g_5$-coefficient (II-U) to be $\le -1$; chaining with~\eqref{eq:uw_h1_walls} locks $r' = r$ and $q \ge r W_Y$. Combining $F = h_1 + W_1 - g_3$, $h_0 - h_K + K\delta = 0$, and $-r\,\mathcal{F}'_{\mathrm{UP}} = 0$ then yields
\begin{align*}
F \;=\;& \bigl(p + r(\beta + 1) + 1 - a_K - b_1 - \varepsilon\bigr) g_1 + (q - r W_Y) g_3 + (e_K - a_K - r B_{\mathrm{up}} - 1) g_4\\
&+ \bigl(f_K + r_W + \varepsilon D + r(\varepsilon D + r_W + 1 + B_{\mathrm{up}} D) + (a_K + 1) D\bigr) g_5 && (\text{II-W}),\\
F \;=\;& (a_K - e_K - r B_{\mathrm{up}} - 1) g_0 + \bigl(b_K + \beta + r(\beta + B_{\mathrm{up}} + 1) + e_K + 1\bigr) g_1\\
&+ (q - r W_Y) g_3 + \bigl(s + r_W + r(\varepsilon D + r_W + 1) - f_1 - (e_K + \beta - 1) D\bigr) g_5 && (\text{II-U}).
\end{align*}
Every coefficient is nonnegative: $q - r W_Y \ge 0$ and the $g_1$- (II-W) or $g_5$-coefficient (II-U) is $\ge 0$ by~\eqref{eq:uw_h1_walls} at $r' = r$; in II-W, $a_K + \varepsilon \le r(\beta + 1) + 1$ (from~\eqref{eq:uw_h1_walls} with $p \le b_1$) while either $e_K - s' \ge p' + q' + 2 \implies e_K \ge r(B_{\mathrm{up}} + K + 2) + 2$ or~\eqref{eq:uw_m5_wgt} gives $e_K \ge r_{51} + r_{53} + 1 \ge r W_Y + \beta + p' + 2$, both giving $e_K \ge a_K + r B_{\mathrm{up}} + 1$; symmetrically in II-U, $e_K + \beta \le r(\varepsilon + 1) + 1$ while $a_K - p' \ge s' + q' + 2$ or~\eqref{eq:uw_m1_wgt} gives $a_K \ge e_K + r B_{\mathrm{up}} + 1$. Thus $F \in H$ in both flavors.

\emph{Stage 4 (Elimination of Half~2, DOWN-heavy).} In Regime~I, $a_K \ge q' + 3$ forces $(q' + 1) D \ge W_X$, so $r_{\mathrm{dn}} := \lfloor (q' + 1) D / W_X \rfloor \ge 1$. Set $z := \lfloor (\mu^\dagger + {R'_{04}}^\dagger D) / W_X \rfloor \in [0, r_{\mathrm{dn}}]$. Suppose ${R'_{02}}^\dagger + z(\varepsilon + 1) \le c_1 + d_1 - 1$. Set $j^\dagger := \max(0, {R'_{04}}^\dagger - (z + 1) B_{\mathrm{dn}})$, $i^\dagger := 1$ if $j^\dagger = 0$ and $(z + 1) A_{\mathrm{dn}} \le \mu^\dagger$ (else $i^\dagger := 0$), and $k^\dagger := \max(0, {R'_{02}}^\dagger + (z + 1)(\varepsilon + 1) - c_1 - i^\dagger) \le d_1 + \varepsilon - i^\dagger$. Combining $F + g_5 = \beta g_1 + c_1 g_2 + (d_1 + \varepsilon) g_3$, $(z + 1)\mathcal{F}_{\mathrm{DN}} = 0$, ${M'_0}^\dagger g_0 - \mu^\dagger g_5 - {R'_{04}}^\dagger g_4 - {R'_{02}}^\dagger g_2 = 0$, $j^\dagger(g_1 - g_0 + g_4 - D g_5) = 0$, $i^\dagger(g_2 - g_3 - g_4 + D g_5) = 0$, and $k^\dagger(g_1 - g_0 + g_2 - g_3) = 0$ yields
\begin{align*}
F \;=\;& \bigl({M'_0}^\dagger - (z + 1)(\beta + 1) - j^\dagger - k^\dagger\bigr) g_0 + (\beta + j^\dagger + k^\dagger) g_1\\
&+ \bigl(c_1 + i^\dagger + k^\dagger - {R'_{02}}^\dagger - (z + 1)(\varepsilon + 1)\bigr) g_2 + (d_1 + \varepsilon - i^\dagger - k^\dagger) g_3\\
&+ \bigl((z + 1) B_{\mathrm{dn}} - {R'_{04}}^\dagger + j^\dagger - i^\dagger\bigr) g_4 + \bigl((z + 1) A_{\mathrm{dn}} - \mu^\dagger - 1 - (j^\dagger - i^\dagger) D\bigr) g_5 \in H,
\end{align*}
all coefficients nonnegative by choice of $j^\dagger, i^\dagger, k^\dagger$ and~\eqref{eq:uw_m0_ord}, contradiction. Thus $d_1 + c_K + \beta \le s' + z(\varepsilon + 1) + 1$. Setting $n_0 := \lceil r_{\mathrm{dn}} A_{\mathrm{dn}}/D \rceil \le q' - K - 2$, testing $u^* g_1 + \delta \notin H$ via $h_{K+1} - h_1 - K\delta = 0$ and $-r_{\mathrm{dn}}\,\mathcal{F}_{\mathrm{DN}} = 0$ forces $z = r_{\mathrm{dn}}$ and $(q' + 1) D \ge r_{\mathrm{dn}} W_X + 1$. From $(q' + 1) D \ge r_{\mathrm{dn}}(A_{\mathrm{dn}} + B_{\mathrm{dn}} D) + 1$, $m_0 := \lceil (1 + r_{\mathrm{dn}} A_{\mathrm{dn}})/D \rceil$ satisfies $q' + 1 - r_{\mathrm{dn}} B_{\mathrm{dn}} - m_0 \ge 0$ (and $m_0 \le q' - K - 2$ since $B_{\mathrm{dn}} \ge K + 3$); combining $F = h_K + W_K - g_4$, $h_{K+1} - h_1 - K\delta = 0$, and $-r_{\mathrm{dn}}\,\mathcal{F}_{\mathrm{DN}} = 0$ yields the nonnegative representation
\begin{align*}
F \;=\;& (m_0 D - 1 - r_{\mathrm{dn}} A_{\mathrm{dn}}) g_5 + (q' + 1 - r_{\mathrm{dn}} B_{\mathrm{dn}} - m_0) g_4\\
&+ \bigl(a_1 + \beta + d_1 + m_0 + r_{\mathrm{dn}}(\beta + 1)\bigr) g_0 + (b_1 - d_1 - m_0) g_1\\
&+ \bigl(s' + r_{\mathrm{dn}}(\varepsilon + 1) + 1 - d_1 - c_K - \beta\bigr) g_2 \in H,
\end{align*}
contradiction. In Regimes~II-W and~II-U (Half~2), set $r_{\mathrm{dn}} := \lfloor (q' + 1)/W_Y \rfloor \ge 1$ and $z := \lfloor {R'_{42}}^{\dagger\dagger}/W_Y \rfloor$ (II-W) or $\lfloor {R'_{02}}^\dagger/W_Y \rfloor$ (II-U) in $[0, r_{\mathrm{dn}}]$. We prove the $(z + 1)$-fold DOWN wall~\eqref{eq:uw_h2_walls} separately in each flavor:
\begin{itemize}
\item \emph{Regime~II-W wall:} Suppose $a_K + b_1 + \varepsilon \ge p' + z(\beta + 1) + 2$, so $k_0 := \max(0, {R'_{40}}^{\dagger\dagger} + (z + 1)(\beta + 1) - a_1) \le b_1 + \beta$ (using ${R'_{40}}^{\dagger\dagger} \le \beta + p'$). Set $N_0 := \lceil ((z + 1)(r_W + 1) + r_{\mathrm{hi}} - r'^{\dagger\dagger} - \varepsilon D - r_W)/D \rceil$, $j^\dagger := \min((z + 1) A_{\mathrm{dn}} - 1,\; \max(0, {R'_{42}}^{\dagger\dagger} - (z + 1) B_{\mathrm{dn}}, N_0 - k_0))$, and $k^\dagger := \max(k_0, N_0 - j^\dagger)$. Since $r_W + 1 \le D$, $r_{\mathrm{hi}} \le D - 1$, and $A_{\mathrm{dn}} = \eta_K \ge 1$, we have $N_0 = \lceil (z(r_W + 1) + r_{\mathrm{hi}} + 1 - r'^{\dagger\dagger} - \varepsilon D)/D \rceil \le z + 1 \le (z + 1) A_{\mathrm{dn}}$, so $N_0 - ((z + 1) A_{\mathrm{dn}} - 1) \le 1$, giving $k^\dagger \le \max(k_0, 1) \le b_1 + \beta$; moreover $j^\dagger \ge {R'_{42}}^{\dagger\dagger} - (z + 1) B_{\mathrm{dn}}$ and $j^\dagger + k^\dagger \ge N_0$. Combining $F + g_3 = a_1 g_0 + (b_1 + \beta) g_1 + (\varepsilon D + r_W) g_5$, $(z + 1)\mathcal{F}'_{\mathrm{DN}} = 0$, ${M'_4}^{\dagger\dagger} g_4 - (r_{\mathrm{hi}} - r'^{\dagger\dagger}) g_5 - {R'_{40}}^{\dagger\dagger} g_0 - {R'_{42}}^{\dagger\dagger} g_2 = 0$, $j^\dagger(g_2 - g_3 - g_4 + D g_5) = 0$, and $k^\dagger(g_0 - g_1 - g_4 + D g_5) = 0$ yields
\begin{align*}
F \;=\;& \bigl(a_1 + k^\dagger - {R'_{40}}^{\dagger\dagger} - (z + 1)(\beta + 1)\bigr) g_0 + (b_1 + \beta - k^\dagger) g_1\\
&+ \bigl((z + 1) B_{\mathrm{dn}} + j^\dagger - {R'_{42}}^{\dagger\dagger}\bigr) g_2 + \bigl((z + 1) A_{\mathrm{dn}} - 1 - j^\dagger\bigr) g_3\\
&+ \bigl({M'_4}^{\dagger\dagger} - (z + 1)\varepsilon - j^\dagger - k^\dagger\bigr) g_4\\
&+ \bigl(\varepsilon D + r_W + (j^\dagger + k^\dagger) D - (z + 1)(r_W + 1) - (r_{\mathrm{hi}} - r'^{\dagger\dagger})\bigr) g_5 \;\in\; H,
\end{align*}
every coefficient other than $g_4$ nonnegative by choice of $j^\dagger, k^\dagger$, and the $g_4$-coefficient nonnegative via~\eqref{eq:uw_m4_wgt_dn}, contradiction.
\item \emph{Regime~II-U wall:} Suppose $f_1 + (e_K + \beta - 1) D \ge s' D + r_{\mathrm{hi}} + z(\varepsilon D + r_W + 1) + 1$. Set $j^\dagger := \max(0, {R'_{02}}^\dagger - (z + 1) B_{\mathrm{dn}}) \le (z + 1) A_{\mathrm{dn}} - 1$ and $k^\dagger := \max(0, {R'_{04}}^\dagger + (z + 1)\varepsilon - e_1)$. If $k^\dagger > 0$, set $n_3 = n_1 := 0$; then ${R'_{04}}^\dagger \le \varepsilon + s'$ and $e_1 = e_K + \beta + \varepsilon - 1$ give $k^\dagger D \le (s' + (z + 1)\varepsilon - (e_K + \beta - 1)) D$, making the $g_5$-coefficient below $\ge r'^\dagger \ge 0$. If $k^\dagger = 0$, set $N_0 := \lceil ((z + 1)(r_W + 1) + r_{\mathrm{hi}} - r'^\dagger - f_1 - \varepsilon D - r_W)/D \rceil$, $m^\dagger := \max(0, N_0)$, $n_3 := \min(m^\dagger, (z + 1) A_{\mathrm{dn}} - 1 - j^\dagger) \ge 0$, and $n_1 := m^\dagger - n_3 \ge 0$; since $r_W + 1 \le D$, $r_{\mathrm{hi}} + 1 \le D$, $f_1 \ge 1$, and $\varepsilon \ge 3$, we have $N_0 \le z - 2$ (forcing $n_1 < j^\dagger$ whenever $n_1 > 0$), while the assumed wall failure gives $(e_1 - {R'_{04}}^\dagger - (z + 1)\varepsilon) D \ge (z + 1)(r_W + 1) + r_{\mathrm{hi}} - r'^\dagger - f_1 - \varepsilon D - r_W$, hence $m^\dagger \le e_1 - {R'_{04}}^\dagger - (z + 1)\varepsilon$. Combining $F + g_3 = \beta g_1 + e_1 g_4 + (f_1 + \varepsilon D + r_W) g_5$, $(z + 1)\mathcal{F}'_{\mathrm{DN}} = 0$, ${M'_0}^\dagger g_0 - (r_{\mathrm{hi}} - r'^\dagger) g_5 - {R'_{02}}^\dagger g_2 - {R'_{04}}^\dagger g_4 = 0$, $j^\dagger(-g_0 + g_1 + g_2 - g_3) = 0$, $k^\dagger(-g_0 + g_1 + g_4 - D g_5) = 0$, $n_3(g_2 - g_3 - g_4 + D g_5) = 0$, and $n_1(g_0 - g_1 - g_4 + D g_5) = 0$ yields
\begin{align*}
F \;=\;& \bigl({M'_0}^\dagger - (z + 1)(\beta + 1) - j^\dagger - k^\dagger + n_1\bigr) g_0 + (\beta + j^\dagger + k^\dagger - n_1) g_1\\
&+ \bigl((z + 1) B_{\mathrm{dn}} + j^\dagger + n_3 - {R'_{02}}^\dagger\bigr) g_2 + \bigl((z + 1) A_{\mathrm{dn}} - 1 - j^\dagger - n_3\bigr) g_3\\
&+ \bigl(e_1 + k^\dagger - n_3 - n_1 - {R'_{04}}^\dagger - (z + 1)\varepsilon\bigr) g_4\\
&+ \bigl(f_1 + \varepsilon D + r_W + (n_3 + n_1 - k^\dagger) D - (z + 1)(r_W + 1) - (r_{\mathrm{hi}} - r'^\dagger)\bigr) g_5 \;\in\; H,
\end{align*}
every coefficient other than $g_0$ nonnegative by the bounds above, and the $g_0$-coefficient nonnegative via~\eqref{eq:uw_m0_wgt_dn} (using $b_1 \ge q' + 3 \ge {R'_{02}}^\dagger + 3$ from Lemma~\ref{lem:uw_aa_stage12} whenever Branch~1 applies), contradiction.
\end{itemize}
Hence the $(z + 1)$-fold DOWN wall holds:
\begin{equation}\label{eq:uw_h2_walls}
a_K + b_1 + \varepsilon \le p' + z(\beta + 1) + 1 \;\;(\text{II-W}), \qquad
f_1 + (e_K + \beta - 1) D \le s' D + r'' + r_W + z(\varepsilon D + r_W + 1) \;\;(\text{II-U}).
\end{equation}
Adding $w^{**} g_5 + \delta$ (II-W, $s' = 0$) or $u^* g_1 + \delta$ (II-U, $p' = 0$) to $h_{K+1} - h_1 - K\delta - r_{\mathrm{dn}}\,\mathcal{F}'_{\mathrm{DN}} = 0$ yields
\begin{align*}
w^{**} g_5 + \delta \;=\;& \bigl(p' + 2 - a_K - b_1 - \varepsilon + (r_{\mathrm{dn}} - 1)(\beta + 1)\bigr) g_0 + (q' + 1 - r_{\mathrm{dn}} W_Y) g_2\\
&+ \bigl(K + b_1 + r_{\mathrm{dn}}(\varepsilon + A_{\mathrm{dn}}) - 1\bigr) g_4\\
&+ \bigl(w^{**} + r'' + r_{\mathrm{dn}}(r_W + 1) - (K + b_1 + r_{\mathrm{dn}} A_{\mathrm{dn}} - 1) D\bigr) g_5 && (\text{II-W}),\\
u^* g_1 + \delta \;=\;& \bigl(r_{\mathrm{dn}}(K + A_{\mathrm{dn}} + 1) + s' - e_K\bigr) g_0 + \bigl(u^* + e_K - s' - r_{\mathrm{dn}}(\varepsilon + A_{\mathrm{dn}})\bigr) g_1\\
&+ (q' + 1 - r_{\mathrm{dn}} W_Y) g_2\\
&+ \bigl(s' D + r'' + r_W + (r_{\mathrm{dn}} - 1)(\varepsilon D + r_W + 1) + 1 - f_1 - (e_K + \beta - 1) D\bigr) g_5 && (\text{II-U}).
\end{align*}
By~\eqref{eq:uw_m1_wgt}--\eqref{eq:uw_m5_wgt} (and $e_K - s' \le r_{\mathrm{dn}}(\varepsilon + 1) + 1$ from~\eqref{eq:uw_h2_walls} in II-U), every other coefficient is nonnegative while $w^{**} g_5 + \delta \notin H$ and $u^* g_1 + \delta \notin H$, forcing the $g_0$- (II-W) or $g_5$-coefficient (II-U) to be $\le -1$; chaining with~\eqref{eq:uw_h2_walls} locks $z = r_{\mathrm{dn}}$ and $q' \ge r_{\mathrm{dn}} W_Y$. Combining $F = h_K + W_K - g_2$, $h_{K+1} - h_1 - K\delta = 0$, and $-r_{\mathrm{dn}}\,\mathcal{F}'_{\mathrm{DN}} = 0$ yields
\begin{align*}
F \;=\;& \bigl(p' + r_{\mathrm{dn}}(\beta + 1) + 1 - a_K - b_1 - \varepsilon\bigr) g_0 + (q' - r_{\mathrm{dn}} W_Y) g_2\\
&+ \bigl(e_1 + \varepsilon + s' + r_{\mathrm{dn}}(\varepsilon + A_{\mathrm{dn}}) + b_1 + 1\bigr) g_4\\
&+ \bigl(f_1 + r_W + r'' + r_{\mathrm{dn}}(r_W + 1) - (b_1 + r_{\mathrm{dn}} A_{\mathrm{dn}} + 1) D\bigr) g_5 && (\text{II-W}),\\
F \;=\;& \bigl(a_1 + p' + r_{\mathrm{dn}}(A_{\mathrm{dn}} + K + 1) + s' - e_K + 2\bigr) g_0\\
&+ \bigl(b_1 + e_K - s' + \beta - 2 - r_{\mathrm{dn}}(A_{\mathrm{dn}} + \varepsilon)\bigr) g_1 + (q' - r_{\mathrm{dn}} W_Y) g_2\\
&+ \bigl(s' D + r'' + r_W + r_{\mathrm{dn}}(\varepsilon D + r_W + 1) - f_1 - (e_K + \beta - 1) D\bigr) g_5 && (\text{II-U}).
\end{align*}
Every coefficient is nonnegative ($q' - r_{\mathrm{dn}} W_Y \ge 0$, and the $g_0$- (II-W) or $g_5$-coefficient (II-U) is $\ge 0$ by~\eqref{eq:uw_h2_walls} at $z = r_{\mathrm{dn}}$):
\begin{itemize}
\item \emph{Regime~II-W:} By the Branch-1 root ceiling of Lemma~\ref{lem:uw_aa_stage12} (at $z = r_{\mathrm{dn}}$), either $\lceil f_1/D \rceil \ge p + q + 2$ or $\lceil f_1/D \rceil \ge {R'_{42}}^{\dagger\dagger} + {R'_{40}}^{\dagger\dagger} + \varepsilon + s' + 2 \ge r_{\mathrm{dn}} W_Y + b_1 + K + \varepsilon + 1$. Since $r_{\mathrm{dn}} A_{\mathrm{dn}} \le q' - K - 1$ and $b_1 + \varepsilon \le p + 2$, both alternatives give $\lceil f_1/D \rceil \ge b_1 + r_{\mathrm{dn}} A_{\mathrm{dn}} + 2$, making the $g_5$-coefficient positive.
\item \emph{Regime~II-U:} We have $e_K - s' \ge 0$ while~\eqref{eq:uw_h2_walls} gives $e_K - s' \le r_{\mathrm{dn}}(\varepsilon + 1) + 1$, making the $g_0$-coefficient $\ge a_1 + p' + r_{\mathrm{dn}}(A_{\mathrm{dn}} + \beta) + 1 > 0$. By the Branch-1 root ceiling of Lemma~\ref{lem:uw_aa_stage12}, either $b_1 \ge q' + 3$ or $b_1 \ge r_{\mathrm{dn}} W_Y + 2$, while $W_Y - (A_{\mathrm{dn}} + \varepsilon) = \gamma_1 + \beta \ge \beta + 2 \implies r_{\mathrm{dn}}(A_{\mathrm{dn}} + \varepsilon) \le q' - 2$, making the $g_1$-coefficient positive.
\end{itemize}
Thus $F \in H$ in both flavors.
\end{proof}

\begin{proposition}[Mirror \textup{AA} Walks ($K_{\mathrm{AA}} \le 4$)]\label{prop:uw_aa}
Under~\eqref{eq:uw_step}, every \textup{AA} two-pair walk across all three slots satisfies $K \le 4$, uniformly in $D \ge 1$.
\end{proposition}

\begin{proof}
Any putative \textup{AA} walk of length $K \ge 5$ enters one of the three surviving flavors of Lemma~\ref{lem:uw_aa_setup}(2) and therefore falls into Half~1 or Half~2 of Lemma~\ref{lem:uw_aa_stage12}, excluded by Lemma~\ref{lem:uw_aa_stage34}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper_weighted}]
Part~(1) is Proposition~\ref{prop:uw_census}, Part~(2) is Proposition~\ref{prop:uw_m3}, and Part~(3) combines Propositions~\ref{prop:uw_c_ab}, \ref{prop:uw_bb}, \ref{prop:uw_ba}, and~\ref{prop:uw_aa}, giving $K_{\max}(H) \le 4$. Substituting into Part~(1) yields
\[
\rho(H) \;\le\; 36 D + 101 + 54 \cdot 4 + 2 \cdot 8 \;=\; 36 D + 333.
\]
Finally, to exhibit infinite-in-$D$ families attaining \textup{BB} length~$2$ and \textup{BA} length~$3$ on the weighted slot $\{0, 1\} \mid \{4, 5\}$, take the same two base tuples $T_{\mathrm{BB}} = \langle 40, 79, 114, 153, 24, 63 \rangle$ and $T_{\mathrm{BA}} = \langle 112, 125, 132, 145, 64, 77 \rangle$ of Proposition~\ref{prop:lw_sharp} (ordered as $(g_0, g_1, g_2, g_3, g_4, g_5)$). Fix the last generator $g_5$ and multiply the first five generators by any integer $D \ge 1$ coprime to $g_5$:
\[
H^{\mathrm{up}}_{\mathrm{BB}}(D) := \langle 40 D, 79 D, 114 D, 153 D, 24 D, 63 \rangle, \qquad
H^{\mathrm{up}}_{\mathrm{BA}}(D) := \langle 112 D, 125 D, 132 D, 145 D, 64 D, 77 \rangle.
\]
Then $g_1 - g_0 = g_3 - g_2 = D g_5 - g_4 = D\delta$. By the identical one-coordinate residue bijection $n = D x + r g_5$ ($0 \le r < D$) of Proposition~\ref{prop:lw_sharp}, each lifted semigroup is minimally $6$-generated, symmetric with Frobenius number $D F + (D - 1) g_5$, and preserves all interior walk factorizations and both endpoint stops at the scaled degrees $D h$.
\end{proof}

\section{Fourth Extension: General Single Four-Sum ($g_0 + g_3 = g_1 + g_2$) with Arbitrary $g_4, g_5$}\label{sec:general_4sum}

In our final extension, we drop \emph{all} step hypotheses on the third pair $\{g_4, g_5\}$ and retain only symmetry and Bresinsky's (1979) single four-sum relation~\cite{B79} among four of the six minimal generators:
\begin{equation}\label{eq:g4s_step}
B - A \;=\; E - C \;=\; \delta \;>\; 0, \qquad W := A + E = B + C,
\end{equation}
writing $(A, B, C, E, U, V) := (g_0, g_1, g_2, g_3, g_4, g_5)$ with $U, V$ completely arbitrary positive integers (subject only to minimal generation and symmetry of $H = \langle A, B, C, E, U, V \rangle$). To avoid confusion between the italic generator letters $A, B, C, E, U, V$ and the endpoint stop types, we write stop types in upright roman throughout (\textup{AA}, \textup{BA}, \textup{AB}, \textup{BB}, \textup{C}-stop). Even with arbitrary exterior generators $U, V$ (where multi-generator relations $P U + \delta = Q V$ between $U$ and $V$ replace the single-step identities of Sections~\ref{sec:prelim}--\ref{sec:upper_weighted}), we establish universal, parameter-free walk-length ceilings for straight, pure, unwrapped walks across all endpoint types and unconditional absolute degree caps for the paired slots of $A, B, C, E$.

\begin{theorem}[Walk and Paired-Slot Bounds Under a Single Four-Sum]\label{thm:general_4sum}
Let $H = \langle A, B, C, E, U, V \rangle$ be any symmetric $6$-generated numerical semigroup satisfying $B - A = E - C = \delta > 0$, with $U, V$ arbitrary. Define the \emph{paired slot} $\mathcal{S}_{AB\mid CE}$ as the set of degrees $h \in H$ whose Rosales graph $G_h$ has $\{A, B\}$ and $\{C, E\}$ as two separate connected components (each containing its edge), allowing arbitrary additional vertices or components on $\{U, V\}$, and define $\mathcal{S}_{AC\mid BE}$ and $\mathcal{S}_{AE\mid BC}$ analogously for the other two pairings of $\{A, B, C, E\}$ into two pairs; call $h \in \mathcal{S}_{AB\mid CE}$ \emph{pure} if $V_h = \{A, B, C, E\}$. Call a contiguous step-$\delta$ sequence $h_1, \dots, h_K \in \mathcal{S}_{AB\mid CE}$ ($h_i = h_1 + (i - 1)\delta$) of pure unwrapped degrees ($h_i = a_i A + b_i B = c_i C + d_i E$) \emph{straight} if both ordinary exponent pairs advance linearly by $(-1, +1)$ per $+\delta$ step, i.e.\ $(a_i, b_i) = (a_1 - (i - 1), b_1 + (i - 1))$ and $(c_i, d_i) = (c_1 - (i - 1), d_1 + (i - 1))$ (by Lemma~\ref{lem:walklock}, every same-orientation unwrapped step-$\delta$ sequence in $\mathcal{S}_{AB\mid CE}$ is automatically straight). Then:
\begin{enumerate}
\item \textup{(Uniform walk-length ceilings)} Along every maximal contiguous straight, pure, unwrapped step-$\delta$ walk $h_1, \dots, h_K \in \mathcal{S}_{AB\mid CE}$:
\begin{itemize}
\item if both neighboring degrees $h_0, h_{K+1}$ admit exterior factorizations (double-exterior-stopped, \textup{AA}), then $K \le 4$ (symmetry is essential: explicit non-symmetric $6$-generated semigroups attain $K = 5$);
\item if one neighbor is exterior and the other is a pure ordinary power (half-stopped, \textup{BA} or \textup{AB}), then $K \le 3$;
\item if both neighbors are pure ordinary powers (double-power-stopped, \textup{BB}), then $K \le 3$;
\item if either neighbor admits an ordinary-only mixed factorization (edge-stopped, \textup{C}-stop), then $K \le 3$.
\end{itemize}
\item \textup{(Absolute paired-slot degree caps)} Independently of all generator sizes and exterior packet parameters $(P, Q)$:
\begin{itemize}
\item $\mathcal{S}_{AB\mid CE}$ contains at most $64$ pure degrees (including wrapped degrees);
\item $\mathcal{S}_{AB\mid CE}$ contains at most $72$ total degrees (including exterior singletons and three-component degrees $AB \mid CE \mid UV$);
\item the two competing pairings $\mathcal{S}_{AB\mid CE} \cup \mathcal{S}_{AC\mid BE}$ contain at most $91$ degrees combined;
\item all three ordinary pairings $\mathcal{S}_{AB\mid CE} \cup \mathcal{S}_{AC\mid BE} \cup \mathcal{S}_{AE\mid BC}$ contain at most $92$ degrees combined.
\end{itemize}
\end{enumerate}
\end{theorem}

\subsection{One Exterior Direction, Occupied Binary Boundaries, and Axis Caps}\label{subsec:g4s_dir}

Throughout Section~\ref{sec:general_4sum}, set $G := \gcd(U, V)$. For every $h \in \mathcal{S}_{AB\mid CE}$, the missing cross-edges $AE, BC$ give $X_h := F - h + W \in H$, which excludes all four ordinary generators $A, B, C, E$ and therefore lies exclusively in $\langle U, V \rangle$. Distinct paired degrees have strictly incomparable exterior exponent vectors $(\gamma_h, \eta_h)$ (a nonnegative nonzero exterior difference would introduce an exterior generator at the larger degree), and $2(F - X_h) = (h - A - B) + (h - C - E) \in H$ forces $2 X_h - F \notin H$.

\begin{proposition}[One Exterior Direction and Occupied Binary Boundary Collapse]\label{prop:g4s_dir}
Assume~\eqref{eq:g4s_step}.
\begin{enumerate}
\item \textup{(Nondivisibility)} If $G \nmid \delta$, then $|\mathcal{S}_{AB\mid CE}| \le 2$ (allowing wrapped representations and exterior components).
\item \textup{(One exterior direction)} If $G \mid \delta$, let $\delta = \bar{P} U - \bar{Q} V = Q V - P U$ ($\bar{P} + P = V/G$, $\bar{Q} + Q = U/G$, $\bar{P}, P, \bar{Q}, Q \ge 1$) be the two reduced positive exterior relations (all four positive by Sylvester symmetry on $G\Z$, as $\delta \notin \langle U, V \rangle$). Then every $h \in \mathcal{S}_{AB\mid CE}$ has unique unwrapped exterior dual $X_h = \gamma_h U + \eta_h V$ with $\gamma_h < \max(\bar{P}, P)$ and $\eta_h < \max(\bar{Q}, Q)$. Consequently $|\mathcal{S}_{AB\mid CE}| \le \min(\max(\bar{P}, P), \max(\bar{Q}, Q))$, and consecutive paired degrees $h, h + \delta$ can exist only when $(P < \bar{P},\, Q < \bar{Q})$ or $(\bar{P} < P,\, \bar{Q} < Q)$; in that case, relabeling $U \leftrightarrow V$ so that $P < \bar{P}$ and $Q < \bar{Q}$, every contiguous string of length $K$ advances $X_h$ by $(+P, -Q)$ per step and obeys $(K - 1) P < \bar{P}$ and $(K - 1) Q < \bar{Q}$.
\item \textup{(Occupied ordinary binary boundary)} If any $h^* \in \mathcal{S}_{AB\mid CE}$ reaches an ordinary binary boundary on $AB$ or $CE$ (i.e.\ $h^* = \operatorname{lcm}(A, B) - J + w$ with $J \in \{A, B\}, w \in \langle A, B \rangle \setminus \{0\}$, or symmetrically on $CE$), then $|\mathcal{S}_{AB\mid CE}| \le 2$.
\item \textup{(Neighboring and two-step axis caps)} Along any straight, pure, unwrapped walk $h_1, \dots, h_K$ ($h_i = a_i A + b_i B = c_i C + d_i E$), for $j \in \{1, 2\}$, $K \ge j + 2$, and $a_K \ge j - 1$, every factorization of $h_{K + j}$ uses at most $a_K$ copies of $A$ (and symmetrically $\le c_K$ copies of $C$; by reversal, every factorization of $h_{1 - j}$ uses $\le b_1$ copies of $B$ and $\le d_1$ copies of $E$). In particular, an ordinary-only mixed representation at $h_0$ or $h_{K+1}$ forces $K \le 3$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~At any $h \in \mathcal{S}_{AB\mid CE}$, $X_h + \delta = F - h + B + E \in H$ excludes $B, E$, and excludes $A$ whenever $d \ge 2$ and $C$ whenever $b \ge 2$; hence $b, d \ge 2$ puts $X_h, X_h + \delta \in \langle U, V \rangle$, forcing $G \mid \delta$. Thus $G \nmid \delta$ forces $\min(b, d) = 1$ (and symmetrically $\min(a, c) = 1$). At most one degree has $b = 1$ (two differ by a positive multiple of $A$, mixing $CE$ at the larger) and at most one has $d = 1$, giving $|\mathcal{S}_{AB\mid CE}| \le 2$.

(2)~Set $M := \max(\bar{Q}, Q)$ and suppose $\eta_h \ge M$. Then $M V - U \notin H$ (an exterior rep violates binary period $U/G = \bar{Q} + Q > M$; an ordinary term enters $X_h$), whereas $(M V - U) \pm \delta \in H$ via $(M - \bar{Q}) V + (\bar{P} - 1) U$ and $(M - Q) V + (P - 1) U$. Thus $F - (M V - U) \in H$ excludes $A, B, C, E, U$, forcing $F + U = n V$ with $n < U/G = \bar{Q} + Q$. Yet $2 X_h - F = (2\gamma_h + 1) U + (2\eta_h - n) V \notin H$ forces $n \ge 2\eta_h + 1 > \bar{Q} + Q$, contradiction. Swapping $U \leftrightarrow V$ gives $\gamma_h < \max(\bar{P}, P)$. Both coordinates lie below their binary periods, giving uniqueness, strict incomparability, and the unique possible step $(+P, -Q)$ when $P < \bar{P}, Q < \bar{Q}$ (ties or opposite inequalities preclude consecutive degrees).

(3)~Say $h^* = L - J + w$ on $AB$, with $g := \gcd(A, B), S := \langle A, B \rangle, L := \operatorname{lcm}(A, B), f := L - A - B$, and $\{J, J'\} = \{A, B\}$. Binary symmetry on $g\Z$ forces $H \cap g\Z = S$ (else $x \in (H \cap g\Z) \setminus S$ mixes $h^* = x + (f - x) + J' + w$) and $L - J$ has no outside factorization. Setting $\omega_0 := g/\gcd(g, C)$, every $h \in \mathcal{S}_{AB\mid CE}$ has a positive $CE$ word of length divisible by $\omega_0$, forced to equal $\omega_0$ (a length $\ge 2\omega_0$ replaces an $\omega_0$-block by $S$, mixing), so $h = \omega_0 C + d_h \delta$ ($1 \le d_h < \omega_0$). Global and binary symmetry give $H \cap (y + g\Z) = y + S$ with $y := F - f \in H$; since $y \pm \delta \notin H$ and $y$ is minimal in its residue, $y = r U + s V \in \langle U, V \rangle$. Writing $W = J' + T$ ($T \in \{C, E\}$), we have $(X_h - y) + (h - T) = L - J \implies X_h - y \notin H$, and $y - X_h \notin H$ (else $h = (L - J) + T + (y - X_h)$ mixes). Hence each $(\gamma_h, \eta_h)$ lies in one of two strips: $(\gamma_h < r, \eta_h > s)$ or $(\gamma_h > r, \eta_h < s)$. For $h_1 < h_2$ in the same strip, $h_2 - h_1 = k\delta \notin S \implies y \pm k\delta \notin H$, whereas adding the nonnegative-$V$ (or nonnegative-$U$) difference of their incomparable duals to $(r, s)$ represents $y + k\delta$ or $y - k\delta$, contradiction. Thus each strip holds at most one degree, giving $|\mathcal{S}_{AB\mid CE}| \le 2$.

(4)~Suppose $h_{K+j}$ uses $\ge a_K + 1$ copies of $A$. Then $Y := F - h_K + (a_K + 1) A \in H$ (by unwrappedness of $h_K$) satisfies $Y + \delta \notin H$ ($h_{K-1}$) and $Y - j\delta \notin H$ ($h_{K+j}$), forcing $Y = b B + s E + x U + y V$ with $x < P$ and $b + s + \lfloor y/Q \rfloor \le j - 1$. Setting $l := \max(0, \lceil (y - \eta_K)/Q \rceil)$ gives $b + s + l \le j$, and $Y + E = X_K + a_K A$ yields
\[
(s + 1) E + (l + b)\delta \;=\; (a_K - b) A + (\gamma_K - x - l P) U + (\eta_K - y + l Q) V.
\]
All right-hand coefficients are nonnegative with $U$-coefficient $\ge (K - 2 - j) P + 1 \ge 1$. At $i := K - l - b \ge 2$, the $CE$-representation of $h_i$ has $d_i \ge i \ge s + 1$; substituting into $h_K = h_i + (l + b)\delta$ puts $U$ into $h_K$, contradiction. Already for $K \ge 3$ (hence in particular for $K \ge 4$), an ordinary-only mixed representation at $h_0$ uses only $B, E$ (raising a lower mixes $h_1$); the $j = 1$ caps allow subtracting it from $2 h_1$ to mix $A, C$ at $h_2$, forcing $K \le 2 \le 3$.
\end{proof}

\subsection{Universal Double-Exterior-Stopped Bound ($K_{\mathrm{AA}} \le 4$) and Non-Symmetric $K = 5$ Counterexamples}\label{subsec:g4s_aa}

We first isolate the ordering-free elimination of simultaneous suitable corners; this is used twice in Proposition~\ref{prop:g4s_aa_chain} below (both to exclude the high quadrants and to force exact chains). Throughout Section~\ref{subsec:g4s_aa}, $P, Q$ denote exclusively the exterior packet sizes $P U + \delta = Q V$, while box corners are denoted $\mathbf{K}_2, \mathbf{K}'_2, \mathbf{K}^*, \mathbf{L}_{\mathrm{UP}}, \mathbf{L}_{\mathrm{DN}}$, etc.

\begin{lemma}[No Simultaneous Suitable Corners for $K_{\mathrm{AA}} \ge 5$]\label{lem:g4s_no_sim_corners}
Let $h_1, \dots, h_K$ ($K \ge 5$) be a straight, pure, unwrapped \textup{AA} walk under~\eqref{eq:g4s_step} with $P U + \delta = Q V$ ($P < \bar{P}, Q < \bar{Q}$), minimal roots $h_0 = p B + s E + (q + 1) V$ and $h_{K+1} = p' A + s' C + (q' + 1) U$, lower witness $W_l^{(1)} := F - h_1 + V = \beta B + \varepsilon E + (P - 1) U$ ($\beta, \varepsilon \ge 0$, $\beta + \varepsilon = K$, $\beta \le \varepsilon$), reference corners $\mathbf{K}_2 = (u_2, w_2, q) := (\beta + p, \varepsilon + s, q)$ on $U$-slice $P - 1$ and $\mathbf{K}'_2 = (u'_2, w'_2, q') := (\beta + p', \varepsilon + s', q')$ on $V$-slice $Q - 1$, and $\gamma_1 \ge 2P, \eta_K \ge 2Q$ (with $r_0 := \gamma_1 - 2P + 1 \ge 1$, $s_0 := \eta_K - 2Q + 1 \ge 1$, $H_0 := (K + 2) Q + s_0$, $H_1 := (K + 2) P + r_0$, and dual identities $(\beta + 1) B + (\varepsilon + 1) E = r_0 U + H_0 V$ and $(\beta + 1) A + (\varepsilon + 1) C = H_1 U + s_0 V$, requiring no upper bound on $r_0$ or $s_0$). Call a $B$-exceeding UP corner $(u, w, v)$ \emph{suitable} if $w \le w_2$ (and an $A$-exceeding DOWN corner $(u', w', v')$ \emph{suitable} if $w' \le w'_2$). If every suitable UP corner obeys the sharp floor
\begin{equation}\label{eq:g4s_m1_floor}
M_B \;\ge\; b_K + 1 + \min\bigl(a_K + \beta,\; R_E + \lceil R_V/Q \rceil\bigr)
\end{equation}
($M_B := u - u_2 \ge 1, R_E := w_2 - w \ge 0, R_V := q - v \ge H_0$) and every suitable DOWN corner obeys
\begin{equation}\label{eq:g4s_m0_floor}
M'_A \;\ge\; a_1 + 1 + \min\bigl(b_1 + \beta,\; R'_C + \lceil R'_U/P \rceil\bigr)
\end{equation}
($M'_A := u' - u'_2 \ge 1, R'_C := w'_2 - w' \ge 0, R'_U := q' - v' \ge H_1$), then suitable corners cannot exist simultaneously on both sides.
\end{lemma}

\begin{proof}
Suppose a suitable UP corner $\mathbf{L}_{\mathrm{UP}} = (u, w, v)$ on $U$-slice $r^* \in [0, P - 1]$ ($\rho^* := P - 1 - r^*, M := u - u_2 \ge 1, I := w_2 - w \in [0, \varepsilon + s], J := q - v \in [H_0, q]$) and a suitable DOWN corner $\mathbf{L}_{\mathrm{DN}} = (u', w', v')$ on $V$-slice $r'^* \in [0, Q - 1]$ ($\mu^* := Q - 1 - r'^*, M' := u' - u'_2 \ge 1, I' := w'_2 - w' \in [0, \varepsilon + s'], J' := q' - v' \in [H_1, q']$) both exist, giving $M B = \rho^* U + I E + J V$ and $M' A = \mu^* V + I' C + J' U$. Set $f := \lfloor (q + 1)/Q \rfloor$, $g := \lfloor (q' + 1)/P \rfloor$, $t_V := \lfloor J/Q \rfloor \le f$, $t_U := \lfloor J'/P \rfloor \le g$, $\Delta_{\mathrm{UP}} := I + t_V - M$, and $\Delta'_{\mathrm{DN}} := I' + t_U - M'$.
\begin{itemize}
\item \emph{Root ceilings:} Canceling $p' A$ from $h_{K+1} = (a_K - 1) A + (b_K + 1) B = p' A + s' C + (q' + 1) U$ and adding $(a_K - p')\delta$ gives $(a_K + b_K - p') B + \delta = s' C + (q' + 1) U + (a_K - p')\delta$. Whenever $a_K - p' \le g + s'$, raising at most $s'$ copies of $C \to E$ and converting at most $g$ packets $P U + \delta = Q V$ puts $(a_K + b_K - p') B + \delta \in H$, forcing $u = \beta + p + M \le a_K + b_K - p' - 1$. Plugging~\eqref{eq:g4s_m1_floor} into this ceiling rules out the first branch ($2\beta + p + p' + 2 \le 0$) and leaves
\begin{equation}\label{eq:g4s_ak_floor}
a_K - p' \;\le\; g + s' \;\implies\; a_K - p' \;\ge\; \beta + p + I + \lceil J/Q \rceil + 2.
\end{equation}
In particular, $\Delta_{\mathrm{UP}} \ge 0$ (which forces the first branch $M \ge a_K + b_K + \beta + 1$ in~\eqref{eq:g4s_m1_floor}) implies $a_K - p' \ge g + 1 + s'$; symmetrically, $\Delta'_{\mathrm{DN}} \ge 0$ implies $b_1 - p \ge f + 1 + s$, and both cannot hold simultaneously (else $f + \varepsilon + s \ge t_V + I \ge M \ge a_1 + b_1 + \beta + 1 \ge K + f + s + p + \beta + 2 = f + \varepsilon + s + 2\beta + p + 2$).
\item \emph{Dichotomy:} If $\Delta_{\mathrm{UP}} \le -1$, then $I + t_V + 1 \le M$, so subtracting $(I + t_V + 1)\delta$ from $M B = \rho^* U + I E + J V$ gives $(\rho^* + t_V P) U + I C + (J \bmod Q) V - \delta \in H$; against $\mathbf{K}'_2 = (\beta + p', \varepsilon + s', q')$ on $V$-slice $Q - 1$, either $\rho^* + t_V P \ge q' + 1$ (giving $f \ge t_V \ge g$, and by~\eqref{eq:g4s_ak_floor} also $a_K - p' \ge g + 1$ whether $a_K - p' \ge g + 1 + s'$ or $\le g + s'$) or $I \ge \varepsilon + s' + 1$ (giving $s \ge s' + 1$). Symmetrically, if $\Delta'_{\mathrm{DN}} \le -1$, then either $g \ge t_U \ge f$ (and $b_1 - p \ge f + 1$) or $I' \ge \varepsilon + s + 1$ (giving $s' \ge s + 1$). Since $s > s'$ and $s' > s$ cannot both hold, if $\Delta_{\mathrm{UP}}, \Delta'_{\mathrm{DN}} \le -1$ then at least one of ($g \ge f, b_1 - p \ge f + 1$) or ($f \ge g, a_K - p' \ge g + 1$) holds. If instead $\Delta_{\mathrm{UP}} \ge 0$ (so $\Delta'_{\mathrm{DN}} \le -1$ and $a_K - p' \ge g + 1 + s'$) and $I' \ge \varepsilon + s + 1$ ($s' \ge s + 1$), then $\varepsilon + s + f \ge I + t_V \ge M \ge a_K + b_K + \beta + 1 \ge (g + 1 + s' + p') + (\beta + \varepsilon) + \beta + 1$ gives $f > g$; symmetrically $\Delta'_{\mathrm{DN}} \ge 0$ and $I \ge \varepsilon + s' + 1$ gives $g > f$.
\end{itemize}
Thus either ($g \ge f$ and $b_1 - p \ge f + 1$) or ($f \ge g$ and $a_K - p' \ge g + 1$). Assume the first (the second reverses the walk). Define
\[
z \;:=\; \max\left\{\, r \ge 0 \;:\; r H_0 + \left\lfloor \frac{r r_0 + r^*}{P} \right\rfloor Q \;\le\; J \,\right\} \;\ge\; 0.
\]
Set $z_1 := z + 1$, $j := \max(0, \lfloor (J - z_1 H_0)/Q \rfloor)$, $i := 1$ if $z_1 r_0 \le \rho^*$ (else $i := 0$), and $k := \max(0, I + z_1(\varepsilon + 1) - d_K - i)$. If $d_1 + c_K + \beta \ge s + z(\varepsilon + 1) + 2$, then $k \le c_K + \varepsilon - i$, and combining $F + U = \beta A + (c_K + \varepsilon) C + d_K E + (Q - 1) V$, $z_1(r_0 U + H_0 V - (\beta + 1) B - (\varepsilon + 1) E) = 0$, $M B - \rho^* U - I E - J V = 0$, $j(A - B - P U + Q V) = 0$, $i(E - C + P U - Q V) = 0$, and $k(A - B - C + E) = 0$ yields
\begin{align*}
F \;=\;& (\beta + j + k) A + \bigl(M - z_1(\beta + 1) - j - k\bigr) B + (c_K + \varepsilon - i - k) C\\
&+ \bigl(d_K - I - z_1(\varepsilon + 1) + i + k\bigr) E + (z_1 r_0 - \rho^* - 1 - j P + i P) U\\
&+ (Q - 1 + z_1 H_0 - J + j Q - i Q) V \in H.
\end{align*}
Every coefficient is nonnegative (the $U$- and $V$-coefficients by the choice of $i, j$ and the maximality of $z$; for the $B$-coefficient, using $z(K + 2) \le t_V \le f \le b_1 - p - 1$ and $I - d_K \le \varepsilon + s - (d_1 + K - 1) \le 1 - \beta$, when $k = 0$ we have $z_1(\beta + 1) + j \le \min(t_V + K, f + K) \le \min(b_K + 1 + I + \lceil J/Q \rceil,\; b_K + 1 + a_K + \beta) \le M$ by~\eqref{eq:g4s_m1_floor}, and when $k > 0$ we have $z_1(\beta + 1) + j + k = z_1(K + 2) + I + j - d_K - i \le \min(\lceil J/Q \rceil + I + 2,\; f + \varepsilon + 3) \le M$ likewise; here $a_K \ge 2$, since $g \ge 1$ (as $q' + 1 \ge P$) and either $a_K - p' \ge g + 1 + s'$ or, by~\eqref{eq:g4s_ak_floor}, $a_K - p' \ge \lceil J/Q \rceil + 2$), contradiction. Thus $d_1 + c_K + \beta \le s + z(\varepsilon + 1) + 1$, so $c_K \le z(\varepsilon + 1) + 1 - \beta$. Setting $m_z := \lfloor z r_0 / P \rfloor$, combining $F = h_1 + W_l^{(1)} - V$, $h_0 - h_K + K\delta = 0$, $z((\beta + 1) B + (\varepsilon + 1) E - r_0 U - H_0 V) = 0$, $m_z(P U - Q V + B - A) = 0$, and $c_K(C - E + B - A) = 0$ now yields
\begin{align*}
F \;=\;& (a_K - 1 - c_K - m_z) A + \bigl(b_1 + \beta + p + K + z(\beta + 1) + m_z + c_K\bigr) B\\
&+ \bigl(s + z(\varepsilon + 1) + 1 - d_1 - c_K - \beta\bigr) E + \bigl(P - 1 - (z r_0 \bmod P)\bigr) U\\
&+ (q - z H_0 - m_z Q) V \in H.
\end{align*}
The $A$-coefficient is nonnegative in both cases: if $a_K - p' \ge g + 1 + s'$, then $a_K \ge g + 1 \ge f + 1 \ge \lfloor J/Q \rfloor + 1 \ge c_K + m_z + 1$, since $\lfloor J/Q \rfloor \ge K + 2$ (as $J \ge H_0$) and $\lfloor J/Q \rfloor \ge z(K + 2) + m_z$ (definition of $z$), while $c_K \le 1$ if $z = 0$ and $c_K \le z(K + 2)$ if $z \ge 1$; if $a_K - p' \le g + s'$, then~\eqref{eq:g4s_ak_floor} together with $\lceil J/Q \rceil \ge z H_0/Q + \lfloor (z r_0 + r^*)/P \rfloor \ge z(K + 2) + m_z$ gives $a_K \ge \beta + z(K + 2) + m_z + 2 \ge c_K + m_z + 1$. Thus $F \in H$, contradiction.
\end{proof}

\begin{proposition}[Necessary Exact-Chain Equations and Full $4$-Generator Kernel for $K_{\mathrm{AA}} \ge 5$]\label{prop:g4s_aa_chain}
Suppose $h_1, \dots, h_K$ ($K \ge 5$) is a straight, pure, unwrapped \textup{AA} walk under~\eqref{eq:g4s_step}, oriented so that $P U + \delta = Q V$ ($P < \bar{P}, Q < \bar{Q}$, $\gamma_i = \gamma_1 + (i - 1) P$, $\eta_i = \eta_K + (K - i) Q$). Then:
\begin{enumerate}
\item $P, Q \ge 2$, and the two exterior remainders $r_0 := \gamma_1 - 2 P + 1 \in [1, P - 1]$ and $s_0 := \eta_K - 2 Q + 1 \in [1, Q - 1]$ lie strictly inside their open intervals.
\item Minimizing the exterior counts in the endpoint roots gives $h_0 = p B + s E + (q + 1) V$ (zero $U$) and $h_{K+1} = p' A + s' C + (q' + 1) U$ (zero $V$) with $\min(p, s) = \min(p', s') = 0$, $p \le b_1, s \le d_1, p' \le a_K, s' \le c_K$. There exist nonnegative integers $\beta, \varepsilon$ (the $B, E$-coefficients of $F - h_1 + V$) with $\beta + \varepsilon = K$ satisfying the dual identities
\[
(\beta + 1) B + (\varepsilon + 1) E = r_0 U + H_0 V, \qquad
(\beta + 1) A + (\varepsilon + 1) C = H_1 U + s_0 V,
\]
where $H_0 := (K + 2) Q + s_0$ and $H_1 := (K + 2) P + r_0$.
\item \textup{(Exact chains)} There exist positive integers $n, m \ge 1$ with $R := n r_0 < P$, $S := m s_0 < Q$, $q = n H_0 + S - 1$, $q' = m H_1 + R - 1$, and nonnegative reduced deficits $L := b_1 - p - (n - 1)(\beta + 1)$, $T := d_1 - s - (n - 1)(\varepsilon + 1)$, $L' := a_K - p' - (m - 1)(\beta + 1)$, $T' := c_K - s' - (m - 1)(\varepsilon + 1)$ satisfying $L + T = L' + T' = 3$, $L + L' = \beta - \varepsilon + 3$, and $T + T' = \varepsilon - \beta + 3$ (so $|\beta - \varepsilon| \le 3$ and $\beta, \varepsilon \ge 1$).
\item \textup{(Full $4$-generator integer kernel)} Eliminating $B = A + \delta$, $E = C + \delta$, and $\delta = Q V - P U$, the three integer rows obtained from the two roots and the lower dual,
\begin{align*}
(a_1 + 1) A + (b_1 - 1 - p) B &= s E + (q + 1) V,\\
(a_K - 1 - p') A + (b_K + 1) B &= s' C + (q' + 1) U,\\
(\beta + 1) A + (\varepsilon + 1) C &= H_1 U + s_0 V,
\end{align*}
generate the \emph{entire} rank-$3$ integer kernel of $(A, C, U, V)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)--(2)~Any exterior factorization of $h_0$ has the form $h_0 = p B + s E + u_0 U + v_0 V$ ($u_0 + v_0 \ge 1$; no $A$ or $C$ since $h_1 = h_0 + \delta$ is pure), with $p \le b_1$ and $s \le d_1$ by Proposition~\ref{prop:g4s_dir}(4). If $v_0 = 0$, then $1 \le u_0 < P$ (since $P U + \delta = Q V$ would insert $V$ into $h_1$); then $h_3 + u_0 U = 2 h_1 - h_0 + \delta + u_0 U = (a_1 - 1) A + (b_1 - p + 1) B + c_1 C + (d_1 - s) E$ contains $B + C$ (as $a_1, c_1 \ge K \ge 5$) while $\gamma_3 = \gamma_1 + 2 P > u_0$ gives $X_3 - u_0 U \in H$, yielding $F \in H$. Hence $h_0 - V \in H$. If in addition $u_0 = 0$ and $1 \le v_0 < Q$, the same identity $h_3 + v_0 V - B - C \in H$ combines with $X_3 - v_0 V \in H$ ($\eta_3 \ge 2 Q > v_0$) to give $F \in H$; thus either $h_0 - U \in H$ or $v_0 \ge Q$ (making $h_{-1} = (h_0 - Q V) + P U$ satisfy $h_{-1} - U \in H$). By walk reversal, $h_{K+1} - U \in H$, and either $h_{K+1} - V \in H$ or $h_{K+2} - V \in H$.

Since $h_1$ is pure, $W_l^{(1)} := F - h_1 + V \in H$; it avoids $V$ ($W_l^{(1)} - V = F - h_1 \notin H$), and because $h_0 - V \in H$ gives $W_l^{(1)} + \delta = F - (h_0 - V) \notin H$, it also avoids $A$ ($+B - A$), avoids $C$ ($+E - C$), and uses $r_l < P$ copies of $U$ ($+Q V - P U$). Thus $W_l^{(1)} = \beta B + \varepsilon E + r_l U$ ($0 \le r_l < P$), and $\beta + \varepsilon \le K$ (otherwise lowering $K$ and $K + 1$ upper terms puts both $F - h_{K+1} + V$ and $F - h_{K+2} + V$ in $H$, contradicting $h_{K+1} - V \in H$ or $h_{K+2} - V \in H$). Symmetrically, $W_h^{(1)} := F - h_K + U = \alpha A + \gamma C + s_h V$ with $0 \le s_h < Q$ and $\alpha + \gamma \le K$.

Setting $R_U := P - 1 - r_l \in [0, P - 1]$, $R_V := Q - 1 - s_h \in [0, Q - 1]$, $m_{\mathrm{def}} := K - \beta - \varepsilon \ge 0$, and $m'_{\mathrm{def}} := K - \alpha - \gamma \ge 0$, the identity $W_l^{(1)} + (Q - 1) V - (W_h^{(1)} + (P - 1) U) = K\delta$ rearranges to both
\begin{align*}
(\beta - \alpha) A + (\varepsilon - \gamma) C + (m_{\mathrm{def}} P - R_U) U &= (m_{\mathrm{def}} Q - R_V) V,\\
(\beta - \alpha) B + (\varepsilon - \gamma) E + (m'_{\mathrm{def}} P - R_U) U &= (m'_{\mathrm{def}} Q - R_V) V.
\end{align*}
Whenever $(\alpha, \gamma, m_{\mathrm{def}}, R_U, R_V) \ne (\beta, \varepsilon, 0, 0, 0)$, any same-sign pair $(\beta - \alpha, \varepsilon - \gamma)$ inserts an ordinary term into $X_1, X_2$, or $X_K$ (or violates the binary period $V/G > K P$ when $\alpha = \beta, \gamma = \varepsilon$), while opposite signs mix $h_1$ (at $m_{\mathrm{def}} = 0$, via $X_1 - R_V V \in H$) or $h_K$ (at $m_{\mathrm{def}}, m'_{\mathrm{def}} \in [1, K - 1]$, via $X_K - (m'_{\mathrm{def}} P - R_U) U \in H$; the case $m'_{\mathrm{def}} = 0 < m_{\mathrm{def}}$ is the mirror of $m_{\mathrm{def}} = 0$ under walk reversal, via $X_K - R_U U \in H$). Hence $\alpha = \beta$, $\gamma = \varepsilon$, $\beta + \varepsilon = K$, $r_l = P - 1$, and $s_h = Q - 1$. Adding $W_l^{(1)}$ to $h_0 - V$ forces $h_0 - V$ to have zero $U$ (else $F - \delta - P U = F - Q V \in H$), and adding $W_h^{(1)}$ to $h_{K+1} - U$ forces $h_{K+1} - U$ to have zero $V$. Thus $h_0 = p B + s E + (q + 1) V$ and $h_{K+1} = p' A + s' C + (q' + 1) U$ (minimal $q, q'$), giving UP reference corner $\mathbf{K}_2 = (\beta + p, \varepsilon + s, q)$ on $(B, E, V)$ with $U$-slice $P - 1$, DOWN reference corner $\mathbf{K}'_2 = (\beta + p', \varepsilon + s', q')$ on $(A, C, U)$ with $V$-slice $Q - 1$, and the two dual identities from $X_1 + V + \delta = W_l^{(1)} + B + E$ and $X_K + U - \delta = W_h^{(1)} + A + C$.

Every factorization of $F - \delta$ lies in $\bigcup_{r=0}^{P-1} \ZUP(F - \delta - r U)$ and every factorization of $F + \delta$ lies in $\bigcup_{r'=0}^{Q-1} \ZDN(F + \delta - r' V)$. Here a corner is a factorization $F - \delta = r U + u B + w E + v V$ ($0 \le r \le P - 1$) on UP, and similarly on DOWN. We claim that no UP corner exceeds $\mathbf{K}_2$ on an ordinary axis with $v \ge q$ (say $u > \beta + p$; for the $E$-axis exchange the pairs):
\begin{itemize}
\item if $v > q$, then $\delta + p B + s E + (q + 1) V = h_1 = c_1 C + d_1 E$ yields $F = c_1 C + (d_1 - s) E + r U + (u - p) B + w E + (v - q - 1) V \in H$;
\item if $v = q$, then $M B = \rho U + D_0 E$ with $M := u - \beta - p \ge 1$, $\rho := P - 1 - r$, and $D_0 := \varepsilon + s - w$. Here $D_0 \le 0$ puts $B$ into $X_K$ ($\gamma_K \ge \rho$), so $D_0 \ge 1$. Using $F = X_K + h_K - B - C$ and $X_K - \rho U \in H$: if $D_0 \le d_K$, then $F = (X_K - \rho U) + (M - 1) B + (c_K - 1) C + (d_K - D_0) E \in H$; if $D_0 = d_K + 1$ ($\varepsilon = K, s = d_1, w = 0$), then $M \ge 2$ (minimal $B$), so $c_K \ge 2$ gives $F = (X_K - \rho U) + (M - 2) B + A + (c_K - 2) C \in H$, while $c_K = 1$ gives $(d_K + 1) E = h_{K+1}$ and $q' + 1 \ge P$ (by the reversed first paragraph, else $h_{K-2} + (q' + 1) U - A - E \in H$ and $X_{K-2} - (q' + 1) U \in H$ put $F \in H$), whence $h_{K+2} = p' A + s' C + (q' + 1 - P) U + Q V \in H$ sits inside $F$ at $\mathbf{K}_2$, contradiction.
\end{itemize}
DOWN is the mirror. By unwrappedness the points $(b_K - 1, 0, 0), (0, d_K - 1, 0)$ lie under UP corners and $(a_1 - 1, 0, 0), (0, c_1 - 1, 0)$ under DOWN corners; neither $\mathbf{K}_2$ nor $\mathbf{K}'_2$ can cover both of its points (else $K \le 4$), so each side has a corner exceeding on some axis with $v < q$ (resp.\ $v' < q'$). If the two sides had no common axis (say UP none on $E$ and DOWN none on $A$), then $\varepsilon \ge K - 2$ and $\beta \ge K - 2$, impossible; say the common axis is the $u$-axis $\{A, B\}$. Moreover, for any $B$-exceeding UP corner $\mathbf{L}_{\mathrm{UP}} = (u, w, v)$ on slice $r^*$ with $w \le w_2$ ($M_B := u - u_2 \ge 1, R_E := w_2 - w \ge 0, R_V := q - v \ge 1$, $\rho^* := P - 1 - r^*$), substituting $M_B B = \rho^* U + R_E E + R_V V$ into $F + P U = (a_K + \beta) A + b_K B + \varepsilon C + (P - 1) U + (Q - 1) V$ proves the sharp UP floor~\eqref{eq:g4s_m1_floor}, and symmetrically on DOWN ($M'_A := u' - u'_2, R'_C := w'_2 - w', R'_U := q' - v'$) proves~\eqref{eq:g4s_m0_floor}.

Whenever $\gamma_1 \ge 2P - 1$, testing the upper dual against any $B$-exceeding UP corner (and, exchanging pairs, any $E$-exceeding UP corner) forces $q - v \ge H_0$. Indeed, if $q - v \le H_0 - 1$, substituting the upper dual and then $\delta + p B + (q + 1) V = h_1 - s E$ gives $F = c_1 C + (d_1 - s) E + (r + r_0) U + (u - \beta - 1 - p) B + (w - \varepsilon - 1) E + (v + H_0 - q - 1) V$, which lies in $H$ if $w \ge \varepsilon + 1$; if $w \le \varepsilon$, then~\eqref{eq:g4s_m1_floor} gives $M_B \ge b_K + 2$ (as $a_K + \beta \ge 1$ and $R_E + \lceil R_V/Q \rceil \ge 1$), leaving at least $b_K + 1 \ge K + 1$ copies of $B$, so the $D_E := \max(0, \varepsilon + 1 - w - (d_1 - s)) \le \varepsilon + 1$ missing copies of $E$ are paid by $D_E$ copies of $B - E = A - C$ (here $c_1 \ge D_E$, since $D_E = K + 1$ forces $\varepsilon = K, s = d_1$, and then $c_K = 1$ is impossible as above). This rules out $\gamma_1 = 2P - 1$ (since $r_0 = 0$ would lower $q$ in $h_0 - V$), forcing $\gamma_1 \ge 2P$ ($r_0 \ge 1$) and $\min(p, s) = 0$; symmetrically $\eta_K \ge 2Q - 1 \implies \eta_K \ge 2Q$ ($s_0 \ge 1$) and $\min(p', s') = 0$.

Now we confine $(\gamma_1, \eta_K)$ to $[2P, 3P - 2] \times [2Q, 3Q - 2]$:
\begin{itemize}
\item \emph{Excluding the two small boundary bands ($\gamma_1 \le 2P - 2$ or $\eta_K \le 2Q - 2$):}
Set $x_{\mathrm{hi}} := a_K - p'$, $y_{\mathrm{hi}} := c_K - s'$, $x_{\mathrm{lo}} := b_1 - p$, $y_{\mathrm{lo}} := d_1 - s$.
Assume $\eta_K = a Q + b \le 2Q - 2$ ($a \in \{0, 1\}$, $0 \le b < Q$, with $b \le Q - 2$ if $a = 1$).
Substituting $2 h_K - h_{K+1}$ into $F - \delta = h_K + X_K - A - E - \delta$ and converting $a$ packets $Q V = P U + \delta$ gives
\[
F - \delta \;=\; (b_K - 1 + x_{\mathrm{hi}}) B + (d_K - 1 + y_{\mathrm{hi}}) E + d_{\mathrm{up}} U + b V + \Delta\,\delta,
\]
where $\Delta := 1 + a - x_{\mathrm{hi}} - y_{\mathrm{hi}}$ and $d_{\mathrm{up}} := \gamma_K + a P - q' - 1$.
Here $d_{\mathrm{up}} \ge 0$: otherwise comparing $F + \delta = X_K + h_K - A - C$ with $\mathbf{K}'_2$ gives $h_{K + a} = (\beta + p' + 1) A + (\varepsilon + s' + 1) C + (q' - \gamma_K - a P) U + (Q - 1 - b) V$, which mixes $A, C$ at $h_K$ if $a = 0$, and inserts $V$ into $h_{K+1}$ if $a = 1$ (since $b \le Q - 2$, contradicting $F - h_{K+1} + V = W_l^{(1)} - K\delta = \beta A + \varepsilon C + (P - 1) U \in H$).
Thus $\Delta \ge 0$ (i.e.\ $x_{\mathrm{hi}} + y_{\mathrm{hi}} \le 1 + a \le 2$; otherwise lowering $-\Delta - 1$ upper terms in $F = (F - \delta) + \delta$ gives $F \in H$) and $d_{\mathrm{up}} \le (\Delta + 1) P - 1$ (else converting $\Delta + 1$ packets $P U + \delta = Q V$ puts $F \in H$).
Moreover, every UP corner $(u, w, v)$ on $U$-slice $r^* \in [0, P - 1]$ satisfies $u \le b_K + x_{\mathrm{hi}} - 1$ and $w \le d_K + y_{\mathrm{hi}} - 1$, since $(b_K + x_{\mathrm{hi}}) B + \delta = s' C + (q' + 1) U + x_{\mathrm{hi}}\delta \in H$ (using $q' + 1 \ge P$, whose proof above does not use $c_K = 1$, for one $\delta$ and, if $x_{\mathrm{hi}} = 2$, where $y_{\mathrm{hi}} = 0$ and $s' = c_K \ge 1$, $C + \delta = E$ for the other), and symmetrically on $E$.
By~\eqref{eq:g4s_m1_floor}, any one-axis $B$-exceeding UP corner has $u \ge u_2 + b_K + 2 \ge b_K + 2$, contradicting $u \le b_K + x_{\mathrm{hi}} - 1 \le b_K + 1$; symmetrically on $E$. Hence no one-axis exceeding UP corner exists, and every exceeding UP corner exceeds $\mathbf{K}_2$ on both ordinary axes.

We next show $d_{\mathrm{up}} \ge \Delta P$. For $\Delta = 0$ this is $d_{\mathrm{up}} \ge 0$. If $\Delta \ge 1$, then $x_{\mathrm{hi}} + y_{\mathrm{hi}} = 1 + a - \Delta \le 1$, so after exchanging ordinary pairs if needed we have $y_{\mathrm{hi}} = 0$ and $x_{\mathrm{hi}} \in \{0, 1\}$. Let $\mathbf{L}_{\mathrm{c}} = (u_{\mathrm{c}}, w_{\mathrm{c}}, v_{\mathrm{c}})$ on $U$-slice $r_{\mathrm{c}} \in [0, P - 1]$ be an UP corner covering $(0, d_K - 1, 0)$. Since $d_K - 1 \le w_{\mathrm{c}} \le d_K + y_{\mathrm{hi}} - 1 = d_K - 1$, we have $w_{\mathrm{c}} = d_K - 1$ and $D_B := b_K - 1 + x_{\mathrm{hi}} - u_{\mathrm{c}} \in [0, b_K]$. Subtracting $\mathbf{L}_{\mathrm{c}}$ from the $F - \delta$ display (with $\Delta\,\delta = \Delta Q V - \Delta P U$) yields
\[
D_B B + (d_{\mathrm{up}} - \Delta P - r_{\mathrm{c}}) U \;=\; (v_{\mathrm{c}} - b - \Delta Q) V.
\]
If $v_{\mathrm{c}} < b + \Delta Q$, then $D_B B + (b + \Delta Q - v_{\mathrm{c}}) V = (\Delta P + r_{\mathrm{c}} - d_{\mathrm{up}}) U$ with $1 \le \Delta P + r_{\mathrm{c}} - d_{\mathrm{up}} \le 3 P - 1 < 4 P \le \gamma_K$ inserts $B$ into $X_K$ or violates the binary period $V/G > 3 P$ of $\langle U, V \rangle$. Thus $v_{\mathrm{c}} \ge b + \Delta Q$; if $d_{\mathrm{up}} < \Delta P$, then $\Delta P + r_{\mathrm{c}} - d_{\mathrm{up}} \ge 1$ makes $D_B B = (\Delta P + r_{\mathrm{c}} - d_{\mathrm{up}}) U + (v_{\mathrm{c}} - b - \Delta Q) V$ ($1 \le D_B \le b_K$) insert $U$ into $h_K$, contradiction. Hence $r_{\max} := d_{\mathrm{up}} - \Delta P \in [0, P - 1]$.

Converting $\Delta$ packets $\delta = Q V - P U$ in the $F - \delta$ display therefore exhibits the valid UP corner $\mathbf{L}_{\max} := (b_K - 1 + x_{\mathrm{hi}},\; d_K - 1 + y_{\mathrm{hi}},\; b + \Delta Q)$ on $U$-slice $r_{\max} \in [0, P - 1]$, which dominates every UP corner on both ordinary axes and strictly exceeds $\mathbf{K}_2$ on both axes, since some UP corner exceeds $\mathbf{K}_2$ and every such corner does so on both ($M := \varepsilon - 2 + x_{\mathrm{hi}} + x_{\mathrm{lo}} \ge 1$, $N := \beta - 2 + y_{\mathrm{hi}} + y_{\mathrm{lo}} \ge 1$). Moreover $r_{\max} \le P - 2$ (setting $r_U := P - 1 - r_{\max} \in [1, P - 1]$): if $r_{\max} = P - 1$, subtracting $\mathbf{K}_2$ from $\mathbf{L}_{\max}$ gives $(q - b - \Delta Q) V = M B + N E$ with $(p + M) + (s + N) = b_1 + d_1 + K - 4 + x_{\mathrm{hi}} + y_{\mathrm{hi}} > b_1 + d_1$, which substitutes into $h_0$ to contradict Proposition~\ref{prop:g4s_dir}(4).

If $\gamma_1 = l P + c' \le 2P - 2$ ($l \in \{0, 1\}$, $0 \le c' < P$) also holds, walk reversal gives the simultaneous DOWN maximum $\mathbf{L}'_{\max} := (a_1 - 1 + x_{\mathrm{lo}}, c_1 - 1 + y_{\mathrm{lo}}, c' + \Delta' P)$ on $V$-slice $s_{\max} = d_{\mathrm{dn}} - \Delta' Q \in [0, Q - 2]$ ($d_{\mathrm{dn}} := \eta_1 + l Q - q - 1$, $\Delta' := 1 + l - x_{\mathrm{lo}} - y_{\mathrm{lo}} \ge 0$, $s'_V := Q - 1 - s_{\max} \in [1, Q - 1]$), sharing the same ordinary increases $(M, N)$ over $\mathbf{K}'_2$ with $k_{\mathrm{tot}} := M + N = K - 2 + a + l - \Delta - \Delta' \le K$ and $q' - (c' + \Delta' P) = k_{\mathrm{tot}} P + r_U$. Subtracting $\mathbf{L}'_{\max}$ from $\mathbf{K}'_2$ gives $M A + N C = (k_{\mathrm{tot}} P + r_U) U + s'_V V$. Exchanging pairs so $N \le \varepsilon$ (valid since $M + N \le K = \beta + \varepsilon$) and subtracting from the lower dual $(\beta + 1) A + (\varepsilon + 1) C = ((K + l) P + c' + 1) U + (a Q + b - 2 Q + 1) V$ yields
\[
(M - \beta - 1) A + z U \;=\; (\varepsilon + 1 - N) C + w V,
\]
with $z := (2 - a + \Delta + \Delta') P - r_U + c' + 1 \ge 2$ and $w := (2 - a) Q + s'_V - b - 1 \ge 2$. Setting $i := 3 - a - l + \Delta + \Delta' = 5 - (x_{\mathrm{hi}} + y_{\mathrm{hi}} + x_{\mathrm{lo}} + y_{\mathrm{lo}}) \in [1, 5] \subseteq [1, K]$, we have $z \le (l + i - 1) P + c' = \gamma_i$ (as $r_U \ge 1$) and $a_i - (M - \beta - 1) = p' + 2\beta - 2 + x_{\mathrm{hi}} + y_{\mathrm{hi}} + y_{\mathrm{lo}} \ge p' + \beta + x_{\mathrm{hi}} + 1 \ge 1$ (since $N = \beta - 2 + y_{\mathrm{hi}} + y_{\mathrm{lo}} \ge 1$). Adding $z U$ to $h_i$ therefore represents $h_i + z U$ with $B + C$, contradicting $X_i - z U \in H$.

Hence at most one end lies in a small band. If $\eta_K \le 2Q - 2$ and $\gamma_1 \ge 2P$, stepping from $\mathbf{L}_{\max}$ by $(-(\beta + 1), -(\varepsilon + 1), +H_0)$ on slice $r + r_0 \le P - 1$ must terminate at $\mathbf{K}_2$ after $n \ge 1$ steps (as no one-axis exceeding corner exists, the last step keeps $u \ge p, w \ge s$ so $v > q$ would put $F - h_1 \in H$, and $v < q$ is impossible: since also $u \le u_2$ and $w \le w_2$, every coordinate of $\mathbf{K}_2$, slice included, would then be at least that of the endpoint, one strictly larger, although both represent $F - \delta$), giving $q = n H_0 + b + \Delta Q$ and $n r_0 = r_U \le P - 1$. If $\Delta \ge 1$ or $(a, b) = (0, Q - 1)$, then $q + 1 \ge n H_0 + Q$, so converting one packet $Q V - \delta = P U$ and $n$ copies of the upper dual in $h_{-1} = h_0 - \delta$ yields
\[
h_{-1} \;=\; \bigl(p + n(\beta + 1)\bigr) B + \bigl(s + n(\varepsilon + 1)\bigr) E + (P - n r_0) U + (b + \Delta Q + 1 - Q) V,
\]
whose ordinary sum is $(p + M) + (s + N) = b_1 + d_1 + K - 4 + x_{\mathrm{hi}} + y_{\mathrm{hi}} > b_1 + d_1$, contradicting Proposition~\ref{prop:g4s_dir}(4). Thus $\Delta = 0$ and $b \le Q - 2$, and substituting $n - 1$ copies of the upper dual and two packets $P U = Q V - \delta$ into $F = (a_1 - 1) A + (c_1 - 1) C + x_{\mathrm{lo}} B + y_{\mathrm{lo}} E + \gamma_1 U + (\eta_1 - q - 1) V - 2\delta$ gives
\[
F \;=\; (a_1 - 1) A + (c_1 - 1) C + L_0 B + T_0 E + (n r_0 - 1) U + (Q - b - 2) V - 4\delta \;\in\; H
\]
($L_0 := \beta - \varepsilon + 3 - x_{\mathrm{hi}}, T_0 := \varepsilon - \beta + 3 - y_{\mathrm{hi}}, L_0 + T_0 = 5 - a \ge 4$: lower $4$ upper ordinary terms; if $L_0 < 0$, first write $L_0 B + T_0 E = (-L_0)(C - A) + (L_0 + T_0) E$, where $a_1 - 1 \ge -L_0$, and similarly if $T_0 < 0$), contradiction. Reversal excludes $\gamma_1 \le 2P - 2$. Thus $\gamma_1 \ge 2P$ and $\eta_K \ge 2Q$ ($r_0 \ge 1, s_0 \ge 1$).
\item \emph{Excluding the two high quadrants ($\gamma_1 \ge 3P - 1$ or $\eta_K \ge 3Q - 1$):}
Suppose $\gamma_1 \ge 3P - 1$, so $r_0 \ge P$ (walk reversal treats $\eta_K \ge 3Q - 1$). Exchange ordinary pairs if needed so that $\beta \le \varepsilon$ (whence $\varepsilon \ge 3$ and $\beta \le K - 3$). Because $r_0 \ge P$, no UP corner can satisfy $(u \ge \beta + 1, w \ge \varepsilon + 1)$ (substituting the upper dual puts $r + r_0 \ge P$ copies of $U$ into $F - \delta$, yielding $F \in H$ via $P U + \delta = Q V$). Hence every $B$-exceeding UP corner satisfies $w \le \varepsilon \le w_2$ (and every $E$-exceeding UP corner satisfies $u \le \beta \le u_2$), so every exceeding UP corner is automatically \emph{suitable} in the sense of Lemma~\ref{lem:g4s_no_sim_corners}.

Since $\beta \le K - 3$, we have $u_2 = \beta + p \le b_1 + K - 3 = b_K - 2 < b_K - 1$ and $u'_2 = \beta + p' \le a_K + K - 3 = a_1 - 2 < a_1 - 1$. By unwrappedness, $(b_K - 1, 0, 0)$ lies under a (necessarily suitable) $B$-exceeding UP corner $\mathbf{K}^*$, and $(a_1 - 1, 0, 0)$ lies under an $A$-exceeding DOWN corner $\mathbf{K}'_A = (u'_0, w'_0, v'_0)$ on $V$-slice $r'_0 \in [0, Q - 1]$ ($u'_0 \ge a_1 - 1 > u'_2$). Repeatedly replacing $(\beta + 1) A + (\varepsilon + 1) C = H_1 U + s_0 V$ starting from $\mathbf{K}'_A$ while both ordinary coordinates exceed $\mathbf{K}'_2$ (each step keeps $r' + s_0 \le Q - 1$, else $Q V - \delta = P U$ puts $F \in H$) terminates after $m \ge 0$ steps at a DOWN corner $\mathbf{K}'^\dagger = (u'^\dagger, w'^\dagger, v'^\dagger)$ on $V$-slice $r'^\dagger = r'_0 + m s_0 \le Q - 1$ with $\min(u'^\dagger - u'_2, w'^\dagger - w'_2) \le 0$. All three outcomes yield contradictions:
\begin{enumerate}
\item[\textup{(a)}] \emph{$u'^\dagger > u'_2$ and $w'^\dagger \le w'_2$:} $\mathbf{K}'^\dagger$ is a suitable $A$-exceeding DOWN corner alongside the suitable $B$-exceeding UP corner $\mathbf{K}^*$, contradicting Lemma~\ref{lem:g4s_no_sim_corners}.
\item[\textup{(b)}] \emph{$u'^\dagger \le u'_2$ and $w'^\dagger \le w'_2$ ($m \ge 1$):} Since the preceding step had $u' > u'_2$ and $w' > w'_2$, we have $u'^\dagger \ge p'$ and $w'^\dagger \ge s'$; thus $v'^\dagger > q'$ would put $F - h_K \in H$, while $v'^\dagger < q'$ is impossible, since every coordinate of $\mathbf{K}'_2$, slice included, would then be at least that of $\mathbf{K}'^\dagger$, one strictly larger, although both represent $F + \delta$. Hence $\mathbf{K}'^\dagger = \mathbf{K}'_2$, giving $q' = m H_1 + v'_0$ ($v'_0 \ge 0$), $m s_0 \le Q - 1$, and $u'_0 = \beta + p' + m(\beta + 1)$. If $v'_0 \ge P - 1$, substituting $m$ copies of the lower dual and one packet $P U + \delta = Q V$ into $h_{K+2} = h_{K+1} + \delta$ gives $h_{K+2}$ with $A$-count $p' + m(\beta + 1) = u'_0 - \beta \ge a_1 - 1 - \beta = a_K + \varepsilon - 2 \ge a_K + 1$, contradicting Proposition~\ref{prop:g4s_dir}(4). Thus $0 \le v'_0 \le P - 2$. Set $L' := a_K - p' - (m - 1)(\beta + 1)$ and $T' := c_K - s' - (m - 1)(\varepsilon + 1)$. Substituting $m - 1$ copies of the lower dual and one packet $P U + \delta = Q V$ into $h_{K+2}$ forces $L', T' \ge 0$ (Proposition~\ref{prop:g4s_dir}(4)), and substituting $m - 1$ copies of the lower dual and two packets $Q V = P U + \delta$ into $F = (2 h_K - h_{K+1}) + X_K - A - E + \delta$ yields $F = (L' - 1) A + b_K B + T' C + (d_K - 1) E + (P - 2 - v'_0) U + (m s_0 - 1) V + 3\delta$, forcing $L' + T' \le 3$. Canceling $A$ in $h_{K+1} = (a_K - 1) A + (b_K + 1) B = (a_K - L') A + (c_K - T') C + (H_1 + v'_0 + 1) U - (m - 1) s_0 V$ and converting $\max(1, L')$ packets $P U + \delta = Q V$ (using $H_1 > 7 P$ and $Q - (m - 1) s_0 \ge 1$) yields $(b_K + \max(1, L')) B + \delta \in H$, so every UP corner has $u \le b_K + \max(1, L') - 1$. Yet~\eqref{eq:g4s_m1_floor} gives $u^* \ge b_K + 1 + \beta + p + \min(a_K + \beta, K + 3)$, which exceeds $b_K + 2$ whenever $\beta + p \ge 1$ or $a_K \ge 2$, and is $\ge b_K + 2 > b_K = b_K + \max(1, L') - 1$ when $\beta = p = 0, a_K = 1$ (where $L' \le 1$), contradiction.
\item[\textup{(c)}] \emph{$u'^\dagger \le u'_2$ and $w'^\dagger > w'_2$:} Now $\mathbf{K}'^\dagger$ is a suitable $C$-exceeding DOWN corner. If an $E$-exceeding UP corner exists, it is automatically suitable (as $r_0 \ge P$), so Lemma~\ref{lem:g4s_no_sim_corners} on the $\{C, E\}$ axis yields a contradiction. Otherwise no $E$-exceeding UP corner exists, so $\mathbf{K}_2$ covers $(0, d_K - 1, 0)$, giving $\varepsilon + s \ge d_K - 1 = d_1 + K - 2$ and hence $d_1 - s \le 2 - \beta \le 2$. Since $q + 1 \ge H_0 + 1 > (K + 2) Q \ge 7 Q > (d_1 - s) Q$, canceling $s E$ in $h_0 = p B + s E + (q + 1) V = (c_1 + 1) C + (d_1 - 1) E$ and converting $d_1 - s$ packets $Q V - \delta = P U$ gives
\[
(c_1 + d_1 - s) C - \delta \;=\; p B + (d_1 - s) P U + \bigl(q + 1 - (d_1 - s) Q\bigr) V \;\in\; H,
\]
forcing every DOWN corner to satisfy $w' \le c_1 + d_1 - s - 1 \le c_1 + 1$. Yet~\eqref{eq:g4s_m0_floor} on the $C$-axis gives $w'^\dagger \ge \varepsilon + s' + c_1 + 1 + \min(d_1 + \varepsilon, K + 3) \ge c_1 + 8$, contradiction.
\end{enumerate}
Hence $r_0 \le P - 1$ and $s_0 \le Q - 1$, forcing $P, Q \ge 2$.
\end{itemize}

(3)~Exchange pairs so $\beta \le \varepsilon$ ($\varepsilon \ge 3$). By Lemma~\ref{lem:g4s_no_sim_corners}, at least one side has no suitable corner---say UP (DOWN follows by walk reversal).
\begin{itemize}
\item \emph{Step-down to $\mathbf{K}_2$ and $\mathbf{K}'_2$:} Starting at an UP corner covering $(b_K - 1, 0, 0)$ (exceeding $\mathbf{K}_2$ since $\varepsilon \ge 3$) and stepping by $(-(\beta + 1), -(\varepsilon + 1), +H_0)$ on $U$-slice $r + r_0 \le P - 1$ while both ordinary coordinates exceed $\mathbf{K}_2$ must stop in $n \ge 1$ steps with the $B$-coordinate $\le u_2$ (else a suitable UP corner exists). By the two-step cap Proposition~\ref{prop:g4s_dir}(4), $q + 1 - n H_0 < Q$, forcing the final point to equal $\mathbf{K}_2$ identically (since $q - v < Q < H_0$ rules out exceeding either ordinary axis, and $v > q$ would put $F - h_1 \in H$), with $q = n H_0 + v$ ($0 \le v \le Q - 2$) and $n r_0 \le P - 1$. Performing $n - 1$ substitutions in $h_0 - \delta$ yields $h_{-1}$ with ordinary coefficients $b_1 - L$ and $d_1 - T$, forcing $L, T \ge 0$ (Proposition~\ref{prop:g4s_dir}(4)) and $L + T \le 3$ (else lowering $4$ upper terms in $F$ gives $F \in H$). Also, if $u \ge b_K - 1$ is the $B$-coordinate of the starting corner, then $n(\beta + 1) \ge u - u_2 \ge b_1 - p + \varepsilon - 2$, so $L \ge 0$ gives $\varepsilon \le \beta + 3$; hence $\beta \ge 1$.
\item \emph{Reversed step-down and reduced-deficit lock:} The same substitutions bound every DOWN corner's $A$-coordinate by $a_1 - 1 + \max(1, L) \le a_1 + 2$, which excludes any suitable DOWN corner (which requires $u' \ge a_1 + 3$ by~\eqref{eq:g4s_m0_floor}). Reversal then gives $m \ge 1$, $v' := q' - m H_1 \in [0, P - 2]$, $m s_0 \le Q - 1$, $L', T' \ge 0$, and $L' + T' \le 3$. Comparing the $(n - 1)$-st lower-root identity for $F + \delta$ with the $m$-step reversed corner for $F + \delta$ gives
\[
D_0 A + D_2 C - I_0 U - J_0 V \;=\; (3 - L - T)\delta,
\]
where $D_0 := \varepsilon - \beta - 3 + L + L'$, $D_2 := \beta - \varepsilon - 3 + T + T'$, $I_0 := v' - n r_0 + 1$, and $J_0 := v + 1 - m s_0$ ($|I_0| < P, |J_0| < Q$). Neither $D_0 < 0$ nor $D_2 < 0$ can occur (substituting into $F = h_2 + X_2 - B - C$ gives $F \in H$), while $D_0 + D_2 = (L + T) + (L' + T') - 6 \le 0$. Thus $D_0 = D_2 = 3 - L - T = 0$, $L' + T' = 3$, and $I_0 = J_0 = 0$, yielding $R = n r_0 < P$, $S = m s_0 < Q$, $q = n H_0 + S - 1$, $q' = m H_1 + R - 1$, and all four reduced-deficit equations.
\end{itemize}

(4)~Set $Q_0 := q + 1$, $Q_1 := q' + 1$, $x := a_1 + 1$, $y := b_1 - 1 - p$, $x' := a_K - 1 - p'$, $y' := b_K + 1$, $b := \beta + 1$, $e_0 := \varepsilon + 1$. Exchange pairs initially so $s = 0$ (using $\min(p, s) = 0$; swapping pairs applies a unimodular integer transformation to the three rows and preserves their lattice index). Eliminating $B = A + \delta, E = C + \delta, \delta = Q V - P U$ turns the two root equations $x A + y B = Q_0 V$ and $x' A + y' B = s' C + Q_1 U$ into the first two rows, whose $(A, U, V)$ projections are the integer columns
\[
w_0 := (x + y,\; y P,\; Q_0 - y Q), \qquad w_1 := (x' + y',\; Q_1 + y' P,\; -y' Q),
\]
with $C$-coordinates $0$ and $-s'$ respectively.
\begin{itemize}
\item \emph{Primitivity of each root row:} If $\ell \mid w_0$, taking $\alpha := \lfloor \ell/2 \rfloor/\ell \in [1/3, 1/2]$ and rounding $k := \lfloor \alpha y \rfloor, f := \alpha y - k$ writes $\lceil \alpha x \rceil A + k B = f P U + (\alpha Q_0 - f Q) V$ inside $h_1$ (if $y \ge 0$) or writes $\alpha(x - 1) A + \alpha P U = \alpha(Q_0 + Q) V$ putting $A$ in $X_1$ (if $y = -1$, which forces $b_1 = p$ and hence $n = 1$ by~(3), giving $\alpha(Q_0 + Q) < (K + 5) Q / 2 < (K + 1) Q \le \eta_1$ for $K \ge 5$); symmetrically for $(w_1, -s')$.
\item \emph{First two rows independent modulo every prime $\ell$:} If the two rows were dependent modulo $\ell$, scale the nonzero null vector $(\alpha, \lambda) \in (\frac{1}{\ell}\Z/\Z)^2$ so that $\alpha = \lfloor \ell/2 \rfloor/\ell \in [1/3, 1/2]$, and if $\alpha + \lambda > 1$ replace $(\alpha, \lambda)$ by $(1 - \alpha, 1 - \lambda)$; then $\alpha, \lambda \in (0, 1)$, $\alpha + \lambda \le 1$, and $\alpha \ge 1/3$ (so $\alpha Q_0 - f Q > (7\alpha - 1) Q > 0$ for $K \ge 5$). Setting $X := \alpha x + \lambda x', Y := \alpha y + \lambda y', k := \lfloor Y \rfloor, f := Y - k$ gives
\[
\lceil X \rceil A + k B \;=\; \lambda s' C + (\lambda Q_1 + f P) U + (\alpha Q_0 - f Q) V,
\]
which fits inside $h_i$ ($b_i = \max(b_1, k)$, noting $X + Y \in \Z$ gives $\lceil X \rceil + k = X + Y \le a_1 + b_1$, while for $k < b_1$ we have $X \le (\alpha + \lambda) a_1 + \alpha - 5\lambda \le a_1$ since either $\lambda \ge 1/5$ or $\alpha \le 3/5$ and $\alpha + \lambda < 4/5$ with $a_1 \ge 5$) with positive exterior part, contradicting purity.
\item \emph{All three rows independent modulo every prime $\ell$:} Suppose weights $\alpha, \lambda, -\tau \in \frac{1}{\ell}\Z$ ($0 < \tau < 1$, $0 \le \alpha, \lambda < 1$) give an integer combination. If $\alpha = \lambda = 0$ (choose $\tau \le 1/2$), then $\tau b A + \tau e_0 C = \tau H_1 U + \tau s_0 V$ fits inside $X_K$, contradiction. Otherwise first scale modulo $\ell$ so $\tau_0 = 1/\ell$; if $\ell = 2$ take $c := 1$, and if $\ell \ge 3$ pick $c \in \{(\ell - 1)/2, (\ell + 1)/2\}$ so that $\alpha + \lambda \le 1$ (since the two choices sum to $\le 2$). Then $\tau = c/\ell \le 2/3$ and $\alpha + \lambda \le 1$; reverse the walk if needed so $\alpha \le \lambda$ (after reversal, the lower root may carry a nonnegative $E$-coefficient $s \ge 0$, swapped from $s'$). Setting $T_0 := \alpha x + \lambda x' + \alpha y + \lambda y' - \tau b$, $W_0 := \alpha s + \lambda s' + \tau e_0$, $j := \lfloor \alpha s \rfloor$, $z := \alpha s - j \in [0, 1)$, $k := \lfloor \alpha y + \lambda y' - z \rfloor$, $f := \alpha y + \lambda y' - z - k \in [0, 1)$, and $a^* := T_0 - k = \alpha(a_K + K) + \lambda(a_K - 1 - p') - \tau b + z + f$, forming $\alpha$ times the lower root row plus $\lambda$ times the upper root row minus $\tau$ times the lower dual row (substituting $B = A + \delta$, $E = C + \delta$, and $\delta = Q V - P U$) yields the integral signed identity
\[
a^* A + k B = (W_0 - j) C + j E + (\lambda Q_1 - \tau H_1 + f P) U + (\alpha Q_0 - \tau s_0 - f Q) V.
\]
Choosing $i := \min(K, K + a_K - \max(a^*, 0)) \in [1, K]$ gives $a_i \ge a^*$ (if $a^* < 0$, then $|a^*| A$ moves to the right-hand side as a nonnegative multiple of $A$). If $i < K$, then $a_i = a^*$ and $a^* + k = T_0 < a_1 + b_1$ give $b_i \ge k + 1$. If $i = K$, then $\alpha y + \lambda y' \le (\alpha + \lambda) b_K - \alpha K + \lambda < b_K + 1$ gives $k \le b_K$; when $k = b_K$, we have $a^* = T_0 - b_K < a_K$, so $h_K$ has a spare $A$, and canceling the extra $B$ as $-B = -A - \delta = -A + P U - Q V$ adds $+P$ to the $U$-coefficient below and subtracts $Q$ from the $V$-coefficient, which still remains $\ge (1 - f) Q + (1 - \tau) s_0 + \alpha Q_0 - 1 > -1$ (hence $\ge 0$ by integrality). Substituting into $F = h_i + X_i - B - C$ cancels $B$ and $C$ (as $W_0 - j \ge 1$) and leaves nonnegative $U$- and $V$-coefficients (using $Q_1 \ge H_1 + r_0$, $Q_0 \ge (K + 2) Q + 2 s_0$, $\alpha \le \lambda$, $\tau \le 2/3$, $b \ge 2$, $K \ge 5$, $P, Q \ge 2$, $r_0, s_0 \ge 1$):
\begin{itemize}
\item if $a^* \le a_K$ ($i = K$), the $U$-coefficient is $\gamma_K + \lambda Q_1 - \tau H_1 + f P \ge [(K + 1) + (\lambda - \tau)(K + 2)] P + (1 + 2\lambda - \tau) r_0 - 1 \ge \frac{4}{3} P + \frac{1}{3} r_0 - 1 > 0$;
\item if $a^* > a_K$ ($i = K - (a^* - a_K)$), since $a^* - a_K \le \alpha K - \lambda - 2\tau + z + f$, the $-f P$ and $+f P$ terms and the $+2\tau P$ and $-2\tau P$ terms cancel identically, giving $U$-coefficient $\gamma_i + \lambda Q_1 - \tau H_1 + f P \ge [(1 - \alpha + \lambda - \tau) K + (1 - z) + 3\lambda] P + (1 + 2\lambda - \tau) r_0 - 1 > \frac{5}{3} P + \frac{1}{3} r_0 - 1 > 0$;
\item in both cases, the $V$-coefficient is $\eta_i + \alpha Q_0 - \tau s_0 - f Q \ge (2 - f) Q + \alpha(K + 2) Q + (1 + 2\alpha - \tau) s_0 - 1 > Q + \frac{1}{3} s_0 - 1 > 0$.
\end{itemize}
Thus $F \in H$, contradiction.
\end{itemize}
Having full rank~$3$ over $\mathbb{F}_\ell$ for every prime $\ell$ makes the gcd of the $3 \times 3$ minors equal to $1$, so by Smith normal form the three rows generate the full integer kernel of $(A, C, U, V)$.
\end{proof}

\begin{proposition}[Universal $K_{\mathrm{AA}} \le 4$ via Two Complementary Gaps]\label{prop:g4s_aa_kill}
Under~\eqref{eq:g4s_step}, every straight, pure, unwrapped \textup{AA} walk satisfies $K \le 4$. Moreover, symmetry is essential: the two explicit non-symmetric $6$-generated semigroups
\begin{align*}
H_{(2,4)} &:= \langle 5332,\; 7564,\; 3813,\; 6045,\; 1980,\; 1548 \rangle && (\delta = 2232 = 4 V - 2 U,\; F = 83915),\\
H_{(2,3)} &:= \langle 2760,\; 3008,\; 3105,\; 3353,\; 1316,\; 960 \rangle && (\delta = 248 = 3 V - 2 U,\; F = 41767)
\end{align*}
each realize a straight, pure, unwrapped \textup{AA} walk of length $K = 5$.
\end{proposition}

\begin{proof}
Assume for contradiction that a symmetric semigroup $H$ has a straight, pure, unwrapped \textup{AA} walk of length $K \ge 5$. Exchange the ordinary pairs so that the lower root has $p = 0$ (now $b := \beta + 1 \ge 2$, $e_0 := \varepsilon + 1 \ge 2$, $b + e_0 = K + 2$, either may be larger). Set
\[
x := n b, \quad y := s + n e_0, \quad x' := p' + m b, \quad y' := s' + m e_0, \quad \Omega := R U - S V,
\]
where $R = n r_0 < P$, $S = m s_0 < Q$ from Proposition~\ref{prop:g4s_aa_chain}(3). The two mixed endpoint identities read $h_0 + \Omega = x B + y E$ and $h_{K+1} - \Omega = x' A + y' C$, giving $x' A - y C = D_1 \delta - \Omega$ and $-x A + y' C = D_2 \delta - \Omega$, where $D_1 := d_1 + K = y + b + T - 2$, $D_2 := b_1 + K = x + e_0 + L - 2$, $D_1 + D_2 = x + y + K + 1$, and $f_1 := D_1 + x' - y \ge 2$, $f_2 := D_2 + y' - x \ge 2$. Stepping $n - 1$ times from the upper reference using $b B + e_0 E = r_0 U + H_0 V$ gives
\[
F - \delta = (x - 1) B + (y - 1) E + a_* U + c_* V, \qquad a_* := P - 1 - (n - 1) r_0,\;\; c_* := H_0 + S - 1.
\]
Define the two complementary integers (summing to $F$):
\[
Z := x B + a_* U + \delta, \qquad F - Z = -B + (y - 1) E + c_* V.
\]
We prove that \emph{both} $Z$ and $F - Z$ are gaps of $H$, contradicting symmetry.

Represent any element $I A + J C + k\delta + u U + v V$ by signed coordinates $(I, J, k, u, v)$; membership in $H$ is equivalent to $I, J, u, v \ge 0$ and $0 \le k \le I + J$. The starting coordinates are $(x, 0, x + 1, a_*, 0)$ for $Z$ and $(-1, y - 1, y - 2, 0, c_*)$ for $F - Z$. Subtracting $n$ upper dual rows from the lower root row and $m$ lower dual rows from the upper root row preserves the full integer kernel of Proposition~\ref{prop:g4s_aa_chain}(4), so \emph{every} integer representation of $Z$ or $F - Z$ has the form ($i, j, l, t \in \Z$):
\begin{align*}
I &= I_0 + x' i - x j - b l, & J &= J_0 - y i + y' j - e_0 l, & k &= k_0 - D_1 i - D_2 j + t,\\
u &= u_0 + R(i + j) + H_1 l + P t, & v &= v_0 - S(i + j) + s_0 l - Q t.
\end{align*}
Put $\alpha := R/P$, $\omega := S/Q$, $r_1 := r_0/P$, $s_1 := s_0/Q \in (0, 1)$ and $H_* := K + 2 + r_1 + s_1 > 7$. Eliminating $t$ via $u/P + v/Q \ge 0$, bounding $t$ from $v \ge 0$ in $k \ge 0$, and bounding $t$ from $u \ge 0$ in $k \le I + J$ yield three necessary inequalities:
\begin{align}
0 &\le u_0/P + v_0/Q + (\alpha - \omega)(i + j) + H_* l, \label{eq:aa_ineq1}\\
0 &\le k_0 + v_0/Q - (D_1 + \omega) i - (D_2 + \omega) j + s_1 l, \label{eq:aa_ineq2}\\
0 &\ge k_0 - I_0 - J_0 - u_0/P - (f_1 + \alpha) i - (f_2 + \alpha) j - r_1 l, \label{eq:aa_ineq3}
\end{align}
where $u_0/P + v_0/Q < 1$ for $Z$ and $< H_* + 1$ for $F - Z$. We exhaust all four sign quadrants of $(i, j) \in \Z^2$:
\begin{itemize}
\item \emph{Both positive ($i, j \ge 1$):} Since $\min(p', s') = 0$, either $p' = 0$ ($I \ge 0, x' = m b, I_0 \le x$) or $s' = 0$ ($J \ge 0, y' = m e_0, J_0 \le y - 1$) forces $l \le m(i + j)$, hence $s_1 l \le \omega(i + j)$. In~\eqref{eq:aa_ineq2}, the RHS is $\le x + 1 - D_1 - D_2 < 0$ for $Z$, and $\le y - 2 + c_*/Q - D_1 - D_2 = -x - 1 + \omega + s_1 - 1/Q < 0$ for $F - Z$.
\item \emph{Both nonpositive ($i, j \le 0$):} For $Z$, $I \ge 0$ gives $l \le n(1 - j)$, making the RHS of~\eqref{eq:aa_ineq3} $\ge (1 - r_0)/P - (f_1 + \alpha) i - f_2 j > 0$ whenever $i + j < 0$ (since $(1 - r_0)/P > -1$ and $f_1, f_2 \ge 2$); at $(0, 0)$, $J \ge 0$ gives $l \le 0$ and~\eqref{eq:aa_ineq3} fails since $1 - a_*/P > 0$. For $F - Z$, $I \ge 0$ gives $l \le -n j - 1$, making the RHS of~\eqref{eq:aa_ineq3} $\ge r_1 - (f_1 + \alpha) i - f_2 j > 0$ (including at $(0, 0)$).
\item \emph{Mixed signs ($w := |i| + |j| \ge 1$):} For $Z$: if $i \ge 1, j \le 0$, then $J \ge 0 \implies l \le -w$, violating~\eqref{eq:aa_ineq1}; if $i \le 0, j \ge 1$, then $I \ge 0 \implies l \le 1 - w$, violating~\eqref{eq:aa_ineq1} for $w \ge 2$ (RHS $< 1 + w - H_*(w - 1) < 0$), and at $(0, 1)$ forcing $l = 0$, where~\eqref{eq:aa_ineq2} gives RHS $= 3 - e_0 - L - \omega < 0$ (note $e_0 + L \ge 3$, since $e_0 = 2 \implies b = K \ge 5 \implies L + L' = b - e_0 + 3 \ge 6 \implies L = 3$). For $F - Z$: if $i \le 0, j \ge 1$, then $I \ge 0 \implies l \le -1 - w$, violating~\eqref{eq:aa_ineq1}; if $i \ge 1, j \le 0$, then $J \ge 0 \implies l \le -w$, violating~\eqref{eq:aa_ineq1} for $w \ge 2$ (RHS $< H_* + 1 + w - H_* w < 0$), and at $(1, 0)$ forcing $l = -1$, where $u \ge 0$ and $v \ge 0$ demand $t \ge (H_1 - R)/P > K + 1$ and $t \le (c_* - S - s_0)/Q = K + 2 - 1/Q < K + 2$, leaving no integer $t$.
\end{itemize}
Thus neither $Z$ nor $F - Z$ belongs to $H$, proving $K \le 4$.

\emph{Verification of the two non-symmetric $K = 5$ examples:}
\begin{itemize}
\item For $H_{(2,4)} = \langle 5332, 7564, 3813, 6045, 1980, 1548 \rangle$, along $h_i = 47988 + 2232 i$ ($1 \le i \le 5$), reduction modulo $3$ and $4$ forces $3 X$ terms from $AB$ and $4 Y$ from $CE$; dividing by $12$ gives $3999 + 186 i = 1333 X + 1271 Y + 186 k + 165 u + 129 v$, whose only solutions for $1 \le i \le 5$ are $(X, Y) \in \{(3, 0), (0, 3)\}$ with $u = v = 0$, giving unique factorizations $(9 - i) A + i B = (11 - i) C + (1 + i) E$, while $h_0 = 31 V$ and $h_6 = 31 U$. By the first half of the proposition, the existence of this length-$5$ walk immediately implies that $H_{(2,4)}$ is non-symmetric (directly, $F = 83915$ and the complementary pair $17664 + 66251 = 83915$ both fail membership modulo $12$ and $31$).
\item For $H_{(2,3)} = \langle 2760, 3008, 3105, 3353, 1316, 960 \rangle$, note that $4 \mid A, B, U, V$ with $\{A/4, B/4, U/4, V/4\} = \{690, 752, 329, 240\}$ generating $T := 30\langle 23, 8 \rangle + 47\langle 16, 7 \rangle$, whereas $C = 3105 \equiv E = 3353 \equiv 1 \pmod 4$. After removing the least mod-$4$ residue count of $\{C, E\}$-terms and dividing by $4$, each additional block of four $\{C, E\}$-terms contributes $3105 + 62 j$ ($0 \le j \le 4$) and the remaining generators lie in $T$. Along $h_i = 25088 + 248 i$ ($1 \le i \le 5$), this mod-$4$ reduction yields unique ordinary factorizations $(8 - i) A + (1 + i) B = (7 - i) C + (1 + i) E$, while $h_0 = B + 23 V$ and $h_6 = 2 A + 16 U$. Again, the first half of the proposition immediately forces $H_{(2,3)}$ to be non-symmetric (with $F = 41767$, both $13240$ and $28527 = 41767 - 13240$ are gaps: at $13240 \equiv 0 \pmod 4$, dividing by $4$ gives $3310$, where zero $CE$-blocks requires $3310 = 30 X + 47 Y$ with $Y \in \{20, 50\} \not\subseteq \langle 16, 7 \rangle$ and one $CE$-block leaves $205 < 240 = \min(T \setminus \{0\})$ with $62 \nmid 205$; at $28527 \equiv 3 \pmod 4$, removing three $C$-terms ($9315$) and dividing by $4$ leaves $4803 - 62 j$ ($0 \le j \le 3$) or $1698 - 62 j$ ($0 \le j \le 7$), all excluded from $T$ since $10183 = 30 \cdot 153 + 47 \cdot 89 + 30 \cdot 47 \notin T$ while all twelve complements in $10183$ lie in $T$ via $\pm 62$ shifts from $5380, 5566, 8485, 8919 \in T$). \qedhere
\end{itemize}
\end{proof}

\subsection{Uniform One-Ended and Two-Power Walk Bounds ($K_{\mathrm{BA}}, K_{\mathrm{AB}}, K_{\mathrm{BB}} \le 3$)}\label{subsec:g4s_babb}

We now prove that every straight, pure, unwrapped \textup{BA}, \textup{AB}, or \textup{BB} walk under~\eqref{eq:g4s_step} has length at most $3$ for all exterior packet sizes $(P, Q)$ ($P U + \delta = Q V$, $P < \bar{P}, Q < \bar{Q}$), all ordinary gcds, and all relation indices. At a lower pure-power stop $h_0$ (say on $A$, so $b_1 = 1$), we call $h_0$ a \emph{common power} if $d_1 = 1$ as well (so $h_0 = (a_1 + 1) A = (c_1 + 1) C$) and a \emph{single power} if $d_1 \ge 2$ (so $h_0$ is a pure power on one occupied pair only), and symmetrically at an upper pure-power stop $h_{K+1}$.

\begin{proposition}[Common-Power and Proportional Walk Bounds ($K \le 3$)]\label{prop:g4s_comm_prop}
Assume~\eqref{eq:g4s_step} and let $h_1, \dots, h_K$ ($K \ge 4$) be a straight, pure, unwrapped walk with a lower pure-power stop $h_0$ (say on $A$, so $b_1 = 1$). Set $Z_{\mathrm{lo}} := F - h_0 + B = t A + v C + w U + r V$ ($0 \le r < Q$, $t = 0$ at a single power $d_1 \ge 2$). Then:
\begin{enumerate}
\item \textup{(Lower witness ceiling and unit-packet kill)} $w \le \gamma_1$, $X_1 - (w U + r V)$ has a nonzero exterior representation, and at a single lower power $v \ge c_1$ with $Z_{\mathrm{lo}}$ unique. At a \textup{BA} walk ($K \ge 4$), $w \le P - 2$, every factorization of $F - h_K + U = \beta A + \lambda C + y V$ has $y > r$ and $y < Q$, and $P = 1$ or $Q = 1$ is impossible.
\item \textup{(Common-power walks)} Neither a common-power \textup{BA}/\textup{AB} walk nor a common-power \textup{BB} walk can have $K \ge 4$.
\item \textup{(Proportional remainders)} For a single-power \textup{BA} walk (with upper witness $F - h_K + U = \beta A + \lambda C + y V$) or a single-power \textup{BB} walk (with unique upper witness $Z_h := F - h_{K+1} + C = u B + r' U + s V$ on opposite pairs or $F - h_{K+1} + A = u E + r' U + s V$ on same pair, where $u \ge K, r' < P, s \le \eta_K$), neither $(w + 1) Q = (y - r) P$ (\textup{BA}) nor $(w - r') Q = (s - r) P$ (\textup{BB}) can hold at $K \ge 4$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~If $w > \gamma_1$, then $J := (\eta_1 - r) V - U \notin H$ (by unwrappedness of $X_1$) while $J + \delta = t A + (v + 1) C + (w - \gamma_1 - 1) U \in H$ and $J - \delta = (\eta_1 - r - Q) V + (P - 1) U \in H$, so $F - J$ excludes $A, B, C, E, U$ and $Q V$, forcing $F + U = (\eta_1 - r + s) V$ ($s < Q$), contradicting $2 X_1 - F \notin H$. At a single power, $(v + 1) C - \delta = X_1 - w U - r V \in H$ forces $v \ge c_1$ and fixes $v, r, w$ uniquely. At a \textup{BA} walk ($K \ge 4$), every exterior upper root $h_{K+1} = p_0 A + s_0 C + n U + l V$ ($0 \le l < Q$) obeys $p_0 \le a_K, s_0 \le c_K$ (Proposition~\ref{prop:g4s_dir}(4)) and $n \ge \gamma_{K-2} + 1$ (otherwise $X_{K-2} - n U - l V \in H$ since $\eta_{K-2} \ge 2 Q > l$, while $h_{K-2} + n U + l V = (a_K - p_0) A + b_K B + (c_K - s_0 + 1) C + (d_K - 1) E$ contains $B + C$, giving $F \in H$). Write $q_1 := n - 1$ (so $q_1 \ge \gamma_{K-2}$) and let $F - h_K + U = \beta A + \lambda C + y V$ ($0 \le y < Q$ automatically, as $y \ge Q$ would give $F - h_{K+1} \in H$) be any factorization of the upper witness, and set $\Theta := Z_{\mathrm{lo}} - w U - r V = t A + v C$ and $\Theta' := (\beta + p_0) A + (\lambda + s_0) C$. Comparing $F + \delta = \Theta' + q_1 U + (y + l) V$ with $F + \delta = \Theta + a_1 A + w U + r V$ gives $y + l \le Q - 1$ (else $Q V - \delta = P U$ puts $F \in H$) and $D := (\Theta + a_1 A) - \Theta' = (q_1 - w) U + \nu V$ with $\nu := y + l - r \le Q - 1 - r$. We claim $D = I A + J_1 C$ with $0 \le I \le a_1$ and $J_1 \ge 0$:
\begin{itemize}
\item at a single lower power ($d_1 \ge 2, t = 0$), take $I := a_1 - \beta - p_0 \le a_1$ and $J_1 := v - \lambda - s_0$: here $I \ge 0$ because $\beta + p_0 \ge a_1 + 1$ would give $F - (h_0 - \delta) = F + \delta - (a_1 + 1) A \in H$ while $h_0 - \delta = (c_1 + 2) C + (d_1 - 2) E \in H$, and $J_1 \ge 0$ because $\lambda + s_0 \ge v + 1$ would give $F - ((v + 1) C - \delta) \in H$ while $(v + 1) C - \delta = X_1 - w U - r V \in H$;
\item at a common lower power ($b_1 = d_1 = 1$, $h_0 = (a_1 + 1) A = (c_1 + 1) C$, $g := \gcd(A, C)$, binary Frobenius number $g f = h_0 - A - C = a_1 A - C$), we have $D \in g\Z$ and $g f - D = \Theta' - (\Theta + C)$; if $D \notin \langle A, C \rangle$, binary symmetry of $\langle A, C \rangle$ yields $\Theta' = \Theta + C + O$ ($O \in \langle A, C \rangle$), putting $F = (\Theta + C - \delta) + O + q_1 U + (y + l) V = (X_1 - w U - r V) + O + q_1 U + (y + l) V \in H$, contradiction. Thus $D \in \langle A, C \rangle$, and reducing its $A$-coefficient modulo $a_1 + 1$ via $(a_1 + 1) A = (c_1 + 1) C$ writes $D = I A + J_1 C$ with $0 \le I \le a_1$ and $J_1 \ge 0$.
\end{itemize}
Consequently $I A + J_1 C = (q_1 - w) U + \nu V$ with $0 \le I \le a_1, J_1 \ge 0$. If $y \le r$ (i.e.\ $\nu \le l$, so $0 \le r - y < Q$), subtracting $(q_1 - w) U + \nu V = I A + J_1 C$ from $h_{K+1} = p_0 A + s_0 C + (q_1 + 1) U + l V$ yields the exterior factorization $h_{K+1} = (p_0 + I) A + (s_0 + J_1) C + (w + 1) U + (r - y) V$ with $U$-count $w + 1 \le \gamma_1 + 1 \le \gamma_{K-2}$ (since $K \ge 4$), contradicting $n \ge \gamma_{K-2} + 1$. Thus $y > r$ ($\nu > l$), whence $r < y \le Q - 1 - l \le Q - 1$, $r \le Q - 2$, and $Q \ge 2$. If $w + 1 \ge P$, adding $\delta$ to $h_{K+1}$ gives $h_{K+2} = (p_0 + I) A + (s_0 + J_1) C + (w + 1 - P) U + (Q + l - \nu) V$, whose two-step caps (Proposition~\ref{prop:g4s_dir}(4)) yield $F \in H$ via $2 h_K - h_{K+2} - B - E + X_1 = F + (K - 4)\delta$. Thus $w \le P - 2$ ($P \ge 2$).

(2)~At a common lower power $h_0 = c_0 A = a_0 C$ ($b_1 = d_1 = 1$, $g := \gcd(A, C)$, $a_0 := A/g, c_0 := C/g, \omega_0 := g/\gcd(g, \delta)$, binary Frobenius number $f := a_0 c_0 - a_0 - c_0$), binary symmetry gives $H \cap g\Z = \langle A, C \rangle$ and $H \cap (X_1 + g\Z) = X_1 + g\langle a_0, c_0 \rangle$. Define $X_i := F - h_i + W$ for $1 \le i \le K + 1$. Every $X_i$ ($1 \le i \le K + 1$) is least in its residue modulo $g$: indeed $F - (X_i - k g) = g f + k g + (i - 1)\delta$ for $k \ge 1$, and $g f + k g = \alpha A + \gamma C$ has $(\alpha + \gamma)\max(a_0, c_0) \ge a_0 c_0 - a_0 - c_0 + 1 > (\min(a_0, c_0) - 2)\max(a_0, c_0)$, so $\alpha + \gamma \ge \min(a_0, c_0) - 1 \ge K \ge i - 1$; raising $i - 1$ of these terms puts $F - (X_i - k g)$ in $H$, so $X_i - k g \notin H$. Consequently the union of exterior rectangles $\bigcup_{i=1}^K [0, \gamma_i] \times [0, \eta_i]$ injects into $\Z/g\Z$ via $\phi(x_1, x_2) := x_1 U + x_2 V$. \needspace{4\baselineskip}
We also use two immediate consequences of the full $X_1$-fiber (\emph{binary-fiber replacement}):
\begin{itemize}
\item \emph{$X_1$-fiber replacement:} if $X_1 - z \in H$ and $n \in H$ satisfies $n \equiv z \pmod g$, then $n + (X_1 - z) \in H \cap (X_1 + g\Z) = X_1 + \langle A, C \rangle$, so $n - z \in \langle A, C \rangle$ (in particular $n$ admits a factorization containing $z$).
\item \emph{$X_2$-fiber replacement:} if $X_2 - z \in H$ and $n \in H$ satisfies $n \equiv z \pmod g$, then $n \ge z$ by leastness and $n + (X_2 - z) + B \in H \cap (X_1 + g\Z)$ (since $X_2 + B = X_1 + A$), so $n - z + A \in \langle A, C \rangle$ is positive; raising one term by $\delta$ gives $n + B - z \in H$, and symmetrically $n + E - z \in H$ (using $C, E$). Moreover, if $(n - z)/g \notin \langle a_0, c_0 \rangle$, binary symmetry puts $f - (n - z)/g \in \langle a_0, c_0 \rangle$; if positive, removing an $a_0$ or $c_0$ from $f - (n - z)/g$ and adding $(n - z)/g + a_0, (n - z)/g + c_0 \in \langle a_0, c_0 \rangle$ would represent $f$, so the sole exception to $n - z \in \langle A, C \rangle$ is $n - z = g f$.
\end{itemize}
\begin{itemize}
\item \emph{Common-power \textup{BA}:} Since the upper root supplies at least $P$ copies of $U$ (by~(1)), $h_{K+2} - Q V \in H$. In $F - h_K + V$, no $V$ occurs, the $U$-count $k_0$ satisfies $k_0 < P$ (raising $P U$ puts $V$ in $F - h_{K-1} + V$), and the upper ordinary count $t_0$ satisfies $t_0 \le 1$ (lowering two upper terms represents $F - (h_{K+2} - V)$). Comparing $F - h_K + V$ with $F - h_K + U = O + y V$ ($O \in \langle A, C \rangle$) modulo $g$ gives $(k_0 + 1) U + t_0 \delta \equiv (y + 1) V \pmod g$: at $t_0 = 0$ the distinct pure-axis points $(k_0 + 1, 0)$ and $(0, y + 1)$ collide inside the rectangle union; at $t_0 = 1$, $\phi(P - 1 - k_0, y + 1) \equiv \phi(0, Q) \pmod g$ inside the rectangle union forces $k_0 = P - 1$ and $y = Q - 1$ (so $l = 0$ in every upper root).

Similarly, in any factorization of $F - h_i + m V$ ($1 \le i \le K, 1 \le m \le Q$) with $U$-count $k_1 < P$, $V$-count $j_1 < m$, and upper ordinary count $t_1 \le K + 1 - i$, comparing with the saturated terminal witness gives $(P - 1 - k_1) U + (m - 1 - j_1) V \equiv -\Delta_1\delta \pmod g$ ($\Delta_1 := K + 1 - i - t_1 \ge 0$); adding $(w, r)$ yields a point in the rectangle at $X_2$ (since $w + P - 1 < \gamma_2$ and $r + Q - 1 < 2 Q \le \eta_2$) with the residue of $X_{\Delta_1}$ if $\Delta_1 \ge 1$ (contradicting injectivity), forcing $\Delta_1 = 0, k_1 = P - 1, j_1 = m - 1$. The identical comparison on $F - h_i + m U$ ($0 \le i \le K, 1 \le m \le P$) locks exact exterior counts $(m - 1, Q - 1)$.

Moreover, every factorization of $Y := F - h_0 + V$ (which excludes $V$) contains at least $P - 1 \ge w + 1$ copies of $U$: if $Y$ has an upper ordinary term, lowering it into $F - h_1 + V$ gives $U$-count $P - 1$ by the $i = 1, m = 1$ $V$-test; if $Y$ has only lower ordinary terms and $k' \le w + P - 1$ copies of $U$, then $(w + P - k') U \equiv (Q - 1 - r) V \pmod g$ collides two positive pure-axis points inside the rectangle union, contradiction, so $k' \ge w + P > P - 1$.

In $Z_{\mathrm{lo}} = F - h_0 + B = \Theta_B + w U + r V$ (writing $\Theta_B := t A + v C \in \langle A, C \rangle$), the exterior pair $(w, r) \le (\gamma_1, \eta_1)$ (componentwise, so $X_1 - (w U + r V) \in \langle U, V \rangle$) is uniquely fixed across all factorizations by rectangle injectivity (as ordinary terms vanish modulo $g$), so $\Theta_B - V \notin H$ and $\Theta_B - U \notin H$; by symmetry,
\[
T_V := F - (\Theta_B - V) = h_0 - B + w U + (r + 1) V, \qquad T_U := F - (\Theta_B - U) = h_0 - B + (w + 1) U + r V
\]
both belong to $H$. By cancellation against $Z_{\mathrm{lo}}$, $T_V$ excludes $V$ and $T_U$ excludes $U$. Also $T_V$ has $U$-count $k \le w$ (else $(F - h_0 + U - (r + 1) V) + (T_V - (w + 1) U) + B = F \in H$, using the $U$-test at $i = 0$ which supplies $Q - 1 \ge r + 1$ copies of $V$) and $T_U$ has $V$-count $j \le r$ (else $(Y - (w + 1) U) + (T_U - (r + 1) V) + B = F \in H$, using the $\ge w + 1$ copies of $U$ in $Y$). This yields distinct exterior summands $z_V := \phi(w - k, r + 1)$ (with $X_1 - z_V \in \langle U, V \rangle$) and $z_U := \phi(w + 1, r - j)$ (with $X_2 - z_U \in \langle U, V \rangle$). Since each vector has the residue of $1$ plus the upper ordinary count of $T_V$ (resp.\ $T_U$) in units of $\delta$ modulo $g$, their distinct residue indices $s_V, s_U \in [1, \omega_0 - 1]$ in $\langle \delta \rangle \bmod g$ exist and $T_V, T_U$ have at least $s_V - 1, s_U - 1$ upper ordinary terms respectively. If $s_V < s_U$, the sum of $s_V$ upper ordinary terms of $T_U$ has residue $z_V \pmod g$, so $X_1$-fiber replacement supplies a factorization containing $z_V$ (putting $r + 1$ copies of $V$ into $T_U$, contradicting $j \le r$). If $s_U \le s_V - 2$, selecting $s_U$ upper ordinary terms of $T_V$ and reserving one more upper term gives, by $X_2$-fiber replacement, a factorization of their sum containing $z_U$ (putting $w + 1$ copies of $U$ into $T_V$, contradicting $k \le w$). Hence $s_V = s_U + 1$, whence $(P - k - 1) U \equiv (Q - j - 1) V \pmod g$: these two positive pure-axis points fit at $X_2$ and $X_1$, contradicting rectangle injectivity.

\item \emph{Common-power \textup{BB}:} Both ends cannot be common (else $a_0 = c_0 = K + 1$, impossible); say $h_{K+1} = (K + 1) E$ with unique upper witness $Z_h := F - h_{K+1} + C = u B + r' U + s V$ ($u \ge K, r' < P, s \le \eta_K$). Consider the two upper complements
\[
Y := h_{K+1} - C + (s + 1) V, \qquad T := h_{K+1} - C + (r' + 1) U.
\]
Here $Y$ excludes $V$ with $U$-count $k \le P - 1 - r'$ (via $B + P U = A + Q V$), and $T$ excludes $U$ with $V$-count $v < Q$ (since lowering $Q V \to P U$ into $T - \delta = K E + (r' + 1) U$ leaves $P - r' - 1 \ge 1$ copies of $U$ in $K E$, noting $r' \le P - 2$ because the $Y$ half below gives $k \ge w + 1$ without using $T$, and $k \le P - 1 - r'$). Both have upper ordinary counts $t', t \le K$: if $t' \ge K + 1$ (resp.\ $t \ge K + 1$) and $A$ or $B$ occurs, adjoining $C$ and lowering two upper terms (resp.\ one upper term) yields a cross-sum at $h_{K-1} + (s + 1) V - k U$ (resp.\ $h_K + (r' + 1) U - v V$), representing $F$; if only $C, E$ occur, an ordinary term enters the exterior summand $(s + 1) V$ of $X_1$ (resp.\ $(r' + 1) U$ of $X_K$), contradiction.

Setting $d := K + 1 - t$ and $d' := K + 1 - t'$, the two complements satisfy
\[
(r' + 1) U - v V \;\equiv\; -d\delta \pmod g, \qquad (s + 1) V - k U \;\equiv\; -d'\delta \pmod g.
\]
If $d \le K - 1$, then $(d P - r' - 1) U \equiv (d Q - v) V \pmod g$ collides two positive pure-axis points inside the rectangle union, so $d \in \{K, K + 1\}$; likewise $d' \le K - 2$ collides $(d' P + k) U \equiv (d' Q + s + 1) V \pmod g$, so $d' \in \{K - 1, K, K + 1\}$. Moreover $k \ge w + 1$ (else $\phi(w - k, r + s + 1) \le X_1$ collides with $X_{d'}$) and $v \ge r + 1$ (else $\phi(w + r' + 1, r - v) \le X_2$ collides with $X_d$). Setting $x := r' + 1 + k \in [1, P]$, $z := s + 1 + v \in [1, s + Q]$, and $n_0 := d' - d \in [-2, 1]$, subtracting the two congruences gives $(x + n_0 P) U \equiv (z + n_0 Q) V \pmod g$: for $n_0 \in \{0, 1\}$, both positive pure-axis points fit $X_K$ and $X_1$; for $n_0 = -m_0$ ($m_0 \in \{1, 2\}$), if $m_0 Q \ge z$ then $(m_0 P - x) U \equiv (m_0 Q - z) V \pmod g$ fits inside the rectangle union and forces both coefficients to vanish ($m_0 = 1, x = P, z = Q$), whereas $m_0 Q < z$ puts the nonzero vector $(m_0 P - x, z - m_0 Q)$ inside $X_3$ with residue $0$. Thus $d' = d - 1$, $k = P - 1 - r'$, $v = Q - 1 - s$, and $w + r' \le P - 2, r + s \le Q - 2$.

Finally, set $R := (2 r' + 2 - P, 2 s + 2 - Q)$, $M := 2 d - 1 \le 2 K + 1$, and $D_0 := (r', s) - R = (P - 2 - r', Q - 2 - s) \le (\gamma_2, \eta_2)$. Doubling the first congruence and adding $\delta$ gives $\phi(R) \equiv -M\delta \pmod g$. Splitting $R = R^+ - R^-$ into nonnegative coordinate parts gives $R^+ \le (r', s)$ and $R^- \le (\gamma_2, \eta_2)$ (so $X_2 - \phi(R^-) \in \langle U, V \rangle$): if $u \ge M$, then $n := M B + \phi(R^+)$ satisfies $Z_h - n \in H$ and $n \equiv \phi(R^-) \pmod g$, so $X_2$-fiber replacement either gives $n - \phi(R^-) \in \langle A, C \rangle$ (removing $M > 0$ copies of $B$ from the unique representation of $Z_h$, contradiction) or falls into the sole binary-gap exception $n - \phi(R^-) = g f$, yielding $Z_h = (u - M) B + \phi(D_0) + g f$, which gives $F \in H$ since $g f + h_{K+1} - C = (c_0 - 3) A + 2 B + (K - 1) E \in H$. Thus $u < M$. Then $\phi(D_0)$ has the residue of $X_j$ for $j := K + u + 2 - M \in [1, K + 1]$, contradicting injectivity (for $j \le K$) or inserting $B$ into $X_2$ (for $j = K + 1$).
\end{itemize}

(3)~The proof builds a lattice vector $(s_1, j_1) \in \Lambda$ of weight $\theta G_\Lambda$ with $\theta \in [1/3, 2/3]$, lifts its rational $(A, C, \delta_0)$-representative of $F - (w + s_1) U - (r + j_1) V$ into $\Z^3$ modulo $\mathbb{Q} R_0 \oplus \mathbb{Q} R_1$ (choosing the complementary side with $\theta + z \le 1$), and converts exterior $\delta_0$-packets via $p_0 U + \delta_0 = q_0 V$ so that the residual $\delta_0$-shift becomes a nonnegative multiple of $k$ at most $k(X + Y)$, yielding $F \in H$. By~(2), the lower pure-power stop is single, so $t = 0$ in $Z_{\mathrm{lo}} = v C + w U + r V$ ($M := a_1 + 1 \ge K + 1$, $N := c_1 + d_1$, $m := d_1 - 1 \ge 1$, $N - m \ge K + 1$, $v \ge c_1 \ge K$). Let $D_o := \gcd(A, B, C, E)$, $k := \gcd(P, Q)$, $P = k p_0, Q = k q_0$, $\delta_0 := q_0 V - p_0 U$ ($\delta = k\delta_0$), and $g_{\delta_0} := \gcd(A, C, \delta_0)$. Put $\Theta := Z_{\mathrm{lo}} - w U - r V = v C$, $Y_V := F - h_0 + V \in H$ (excluding $V$), and $T_U := F - \Theta + U \in H$ (excluding $U$). If $Y_V$ contained $w + 1$ copies of $U$ and $T_U$ contained $r + 1$ copies of $V$, then $B + (Y_V - (w + 1) U) + (T_U - (r + 1) V) = F \in H$, impossible; thus either $Y_V$ has $j \le w$ copies of $U$ or $T_U$ has $i \le r$ copies of $V$. Reducing modulo $D_o$ (using $F \equiv w U + r V \pmod{D_o}$) places a nonzero nonnegative vector $(u_0, v'_0)$ of the form $(j, r + 1)$ ($0 \le j \le w$) or $(w + 1, i)$ ($0 \le i \le r$) in the mod-$D_o$ exterior residue kernel (hence also in $\Lambda := \{(s_1, j_1) \in \Z^2 : g_{\delta_0} \mid s_1 U + j_1 V\}$).

Under proportionality, subtracting the two endpoint expressions for $F$ (using the upper witness $F - h_K + U = \beta A + \lambda C + y V$ in \textup{BA}, and the unique upper witness $Z_h = u B + r' U + s V$ or $u E + r' U + s V$ with $u \ge K, r' < P, s \le \eta_K$ in \textup{BB}, obtained by signed reversal of~(1)) yields two independent integer relation rows on $(A, C, \delta_0)$: $R_0 = (M, -N, -k m)$ and $R_1$, namely $(\beta + 1, \lambda - v, L)$ in \textup{BA} ($L = k(K + 1) + t_0$, $w + 1 = t_0 p_0, y - r = t_0 q_0$), $(u + 1, -v - 1, L)$ in opposite-pair \textup{BB}, or $(0, u - v, L)$ in same-pair \textup{BB} ($L = k(K + u + 2) + \rho_0$, $w - r' = \rho_0 p_0, s - r = \rho_0 q_0$, $\rho_0 \ge 1 - k$). Equip $\Lambda$ with the linear weight $\omega(s_1, j_1) := s_1/p_0 + j_1/q_0 \in \frac{1}{p_0 q_0}\Z$, and let $H_\Lambda > 0$ be the generator of its positive weight image $\omega(\Lambda) \cap \mathbb{Q}_{>0}$. Since $(u_0, v'_0) \in \Lambda$ has $u_0 \le w + 1, v'_0 \le r + 1$ (with at least one strictly below), $H_\Lambda \le \omega(u_0, v'_0) \le w/p_0 + r/q_0 + \max(1/p_0, 1/q_0)$; in \textup{BA}, $w + 1 = t_0 p_0 \le k p_0 - 1$ and $r < Q - (y - r) = (k - t_0) q_0$ give $\omega(u_0, v'_0) \le (t_0 p_0)/p_0 + ((k - t_0) q_0 - 1)/q_0 < k$, while in \textup{BB} ($r' < P, s \le \eta_K$), $w = r' + \rho_0 p_0 < (k + \rho_0) p_0$ and $r < k q_0$ give $\omega(u_0, v'_0) \le \rho_0 + 2 k - \min(1/p_0, 1/q_0)$. By contrast, the lower-witness vector $(\gamma_1 - w - k p_0, \eta_1 - r + k q_0) \in \Lambda$ (matching $Z_{\mathrm{lo}}$ against $X_1$) has weight
\[
G_\Lambda \;=\; \frac{\gamma_1 - w}{p_0} + \frac{\eta_1 - r}{q_0} \;\ge\; (K - 1) k + \frac{\eta_K - r}{q_0}.
\]
In \textup{BB}, $\eta_K \ge s = r + \rho_0 q_0$ and $K \ge 4$ give $G_\Lambda \ge 3 k + \rho_0 > 2 k + \rho_0 > H_\Lambda$; in \textup{BA}, $(K - 1) k \ge 3 k$ and $r \le (k - t_0) q_0 - 1$ give $G_\Lambda \ge (K - 2) k + t_0 + 1/q_0 \ge 2 k + t_0 + 1/q_0 > 2 k > 2 H_\Lambda$. Since $G_\Lambda \in \omega(\Lambda)$, $n := G_\Lambda / H_\Lambda \ge 2$ is an integer. Set $V_0 := (\gamma_1 - w - k p_0,\; \eta_1 - r + k q_0) \in \Lambda$ (note $V_0 \cdot (U, V) = (v + 1) C$) and pick a lattice vector $(s_1, j_1) \in \Lambda$ of weight $\theta G_\Lambda = H_\Lambda \lfloor n/2 \rfloor$ or its complement $(s'_1, j'_1) := V_0 - (s_1, j_1) \in \Lambda$ of weight $(1 - \theta) G_\Lambda$ (so both $\theta$ and $1 - \theta$ lie in $[1/3, 2/3]$), normalizing $0 \le r + j_1 < q_0$ via multiples of $(p_0, -q_0) \in \Lambda$. Because $F - w U - r V = (M - 1) A + v C - k\delta_0$ and $(s_1, j_1) \in \Lambda$, the integer $F - (w + s_1) U - (r + j_1) V$ is divisible by $g_{\delta_0} = \gcd(A, C, \delta_0)$ and therefore admits an integral $(A, C, \delta_0)$-representation. Comparing that integral representation with the rational $(A, C, \delta_0)$-representative $r(\theta) := (M - 1,\; (1 - \theta) v - \theta,\; -k + \lambda_\theta)$ of $F - (w + s_1) U - (r + j_1) V$ (obtained by subtracting $\theta$ times $(v + 1) C - k\delta_0 = (\gamma_1 - w) U + (\eta_1 - r) V$ from $F - w U - r V = (M - 1) A + v C - k\delta_0$ and eliminating $U$ via $p_0 U = q_0 V - \delta_0$ using $s_1/p_0 + j_1/q_0 = \theta G_\Lambda$, where $\lambda_\theta := \theta((\eta_1 - r)/q_0 + k) - j_1/q_0$) produces a difference in $\ker_{\mathbb{Q}}(A, C, \delta_0) = \mathbb{Q} R_0 \oplus \mathbb{Q} R_1$, which defines $a, z \in [0, 1)$ uniquely modulo $\Z$ such that $r(\theta) - a R_0 + z R_1 \in \Z^3$. Moreover, $r(\theta) + r(1 - \theta) \in \Z^3$ (up to an integer multiple of $(0, 0, 1)$ from $(p_0, -q_0)$-normalization), so replacing $(s_1, j_1)$ by its complement $V_0 - (s_1, j_1)$ sends $\theta \mapsto 1 - \theta$ and flips the correction vector modulo $\Z R_0 + \Z R_1$ to $+(a R_0 - z R_1)$, mapping $z \mapsto 1 - z$ whenever $z > 0$ (while $z = 0$ already obeys $\theta + z < 1$); hence at least one of the two complementary vectors satisfies $\theta + z \le 1$. Choosing that side (and taking $a = 1$ at the opposite-\textup{BB} boundary $a = 0, \theta + z = 1$ where $z > 0$), $r(\theta) - a R_0 + z R_1$ yields integral counts $X, Y, \zeta$:
\begin{align*}
\zeta &= \lambda_\theta - k + k a m + z L, &
(X, Y) &= \begin{cases}
\bigl((1 - a) M - 1 + z(\beta + 1),\; (1 - \theta - z) v - \theta + a N + z\lambda\bigr) & (\text{\textup{BA}}),\\
\bigl((1 - a) M - 1 + z(u + 1),\; (1 - \theta - z) v - (\theta + z) + a N\bigr) & (\text{opp.\ \textup{BB}}),\\
\bigl((1 - a) M - 1,\; (1 - \theta - z) v - \theta + a N + z u\bigr) & (\text{same \textup{BB}}).
\end{cases}
\end{align*}
In all three cases $X, Y > -1$, and since $(\eta_1 - r)/q_0 + k \ge K k - r/q_0$ and $j_1 \le q_0 - 1 - r$, we have $\zeta \ge k(K\theta - 1) - 1 + (1 + (1 - \theta) r)/q_0 > -1$, so $X, Y, \zeta \ge 0$ and $F = X A + Y C + \zeta\delta_0 + (w + s_1) U + (r + j_1) V$. Set $B_+ := \lfloor (w + s_1)/p_0 \rfloor$ and $B_- := \lfloor (r + j_1)/q_0 \rfloor$; every net exchange count $i \in [-B_-, B_+]$ is realizable via $p_0 U + \delta_0 = q_0 V$ and shifts the remaining $\delta_0$-count to $\zeta - i$. Since $(w + s_1)/p_0 + (r + j_1)/q_0 \ge \theta(K - 1) k \ge k$, we have $B_+ + B_- \ge k - 1$. Using $(w + s_1)/p_0 = w/p_0 + \theta G_\Lambda - j_1/q_0$ with $G_\Lambda = (\gamma_1 - w)/p_0 + (\eta_1 - r)/q_0$ and substituting $\zeta = \theta((\eta_1 - r)/q_0 + k) - j_1/q_0 - k + k a m + z L$ cancels $\theta(\eta_1 - r)/q_0 - j_1/q_0$ directly (and in \textup{BB}, the $k z u$ term in $k(X + Y)$ cancels the $k z u$ term inside $z L = z(k(K + u + 2) + \rho_0)$), yielding
\[
k(X + Y) - \zeta + \frac{w + s_1}{p_0} \;\ge\;
\begin{cases}
k - t_0 + [k(K - 2) + t_0]\theta \;\ge\; k + \frac{2}{3}(k - t_0) > k & (\text{\textup{BA}}),\\
k(K\theta - 1) + (1 - \theta)\frac{w}{p_0} - \rho_0 z \;\ge\; k(K\theta - 1) > 0 & (\text{\textup{BB}}),
\end{cases}
\]
where $(1 - \theta) w/p_0 - \rho_0 z \ge 0$ holds for either sign of $\rho_0$ (using $w/p_0 \ge \rho_0$ and $1 - \theta \ge z$ when $\rho_0 > 0$). Taking floors gives $\zeta - B_+ \le k(X + Y)$ (indeed $\le k(X + Y) - k$ in \textup{BA}). If $\zeta \le B_+$, take $i := \zeta$; otherwise the $k$ consecutive positive integers $[\zeta - B_+,\; \zeta - B_+ + k - 1]$ are all attainable as $\zeta - i$ ($i \in [-B_-, B_+]$) and their unique multiple of $k$ lies at most at $k(X + Y)$ (itself a multiple of $k$), so converting $i$ exterior $\delta_0$-packets and raising $(\zeta - i)/k$ ordinary terms by $\delta$ represents $F \in H$, contradiction.
\end{proof}

We now close all remaining nonproportional single-power walks in three modular steps: first the integral relation lattice and index bounds (Proposition~\ref{prop:g4s_lattice}), then one-ended \textup{BA}/\textup{AB} walks (Proposition~\ref{prop:g4s_single_ba}), and finally two-power \textup{BB} walks (Proposition~\ref{prop:g4s_single_bb}).

For Propositions~\ref{prop:g4s_lattice}--\ref{prop:g4s_single_bb}, suppose $K \ge 4$ and orient from a single lower pure $A$-power $h_0 = M A = (N - m) C + m E$ ($M := a_1 + 1$, $N := c_1 + d_1$, $m := d_1 - 1 \ge 1$, so $M, N - m \ge K + 1$) with unique lower witness $Z_{\mathrm{lo}} := F - h_0 + B = v C + w U + r V$ ($v \ge c_1 \ge K$, $w \le \gamma_1$, $0 \le r < Q$). Represent five-coordinate vectors $(x, y, z, l, j)$ on $(A, C, U, V, \delta)$, so $F$ has signed start $F_0 := (M - 1, v, w, r, -1)$, and eliminate $\delta = Q V - P U$ via $\pi(x, y, z, l, j) := (x, y, z - P j, l + Q j)$ onto $(A, C, U, V)$. Define the three independent five-coordinate relation rows
\[
R_0 := (M, -N, 0, 0, -m), \qquad R_2 := (0, v + 1, -(\gamma_1 - w), -(\eta_1 - r), -1),
\]
and $R_1$ obtained by subtracting the two endpoint expressions for $F$:
\begin{itemize}
\item in \textup{BA} (upper witness $F - h_K + U = \beta A + \lambda C + y V$): $R_1 := (\beta + 1, \lambda - v, -(w + 1), y - r, K + 1)$;
\item in opposite-pair \textup{BB} (upper witness $F - h_{K+1} + C = u B + r' U + s V$, $u \ge K, r' < P, s \le \eta_K$): $R_1 := (u + 1, -v - 1, r' - w, s - r, K + u + 2)$;
\item in same-pair \textup{BB} ($h_{K+1} = M B, M = K + 1$, upper witness $F - h_{K+1} + A = u E + r' U + s V$): $R_1 := (0, u - v, r' - w, s - r, K + u + 2)$.
\end{itemize}
Write $(-b_1^*, e_1^*, L_1)$ for the last three entries of $R_1$, with nonproportionality $\Delta := Q b_1^* - P e_1^* \ne 0$, and set $\bar{R}_i := \pi(R_i)$ ($i = 0, 1, 2$; projected relation rows in $\mathcal{L}$). Let $\mathcal{L}$ be the full integer relation lattice on $(A, C, U, V)$, and set $G_1 := \gamma_1 - w \ge 0$, $S_1 := \eta_1 - r$, and $W_0 := Q G_1 + P S_1$. For quick reference across Propositions~\ref{prop:g4s_lattice}--\ref{prop:g4s_single_bb}:
\begin{center}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning (Props.~\ref{prop:g4s_lattice}--\ref{prop:g4s_single_bb})} & \textbf{Symbol} & \textbf{Meaning} \\
\midrule
$R_0, R_1, R_2$ & $5$-coord.\ relation rows on $(A, C, U, V, \delta)$ & $\bar{R}_0, \bar{R}_1, \bar{R}_2$ & projected rows $\pi(R_i) \in \mathcal{L}$ \\
$I$ & index $[\operatorname{sat}(\Z\bar{R}_0+\Z\bar{R}_1) : \Z\bar{R}_0+\Z\bar{R}_1]$ & $L_1$ & $\delta$-entry of $R_1$ ($K+1$ or $K+u+2$) \\
$b_1^*, e_1^*, \Delta$ & exterior entries of $R_1$; $\Delta = Q b_1^* - P e_1^*$ & $G_1, S_1, W_0$ & $\gamma_1 - w$, $\eta_1 - r$, $Q G_1 + P S_1$ \\
$T, T_U, T_V$ & auxiliary ordinary test degrees & $\xi$ & upper count ($B + E$) of test degree \\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}[Single-Power Integral Relation Lattice and Index Bounds]\label{prop:g4s_lattice}
In the nonproportional single-power setting above ($K \ge 4$, $\Delta \ne 0$):
\begin{enumerate}
\item $\bar{R}_0$ is primitive, and $\mathcal{L} = \operatorname{sat}(\Z \bar{R}_0 + \Z \bar{R}_1) \oplus \Z \bar{R}_2$ with cyclic quotient $\operatorname{sat}(\Z \bar{R}_0 + \Z \bar{R}_1)/(\Z \bar{R}_0 + \Z \bar{R}_1) \cong \Z/I\Z$ of order $I \mid |\Delta|$.
\item The signed shift $\chi := m a + L_1 t \bmod 1$ on integral lifts $-a \bar{R}_0 + t \bar{R}_1 \in \mathcal{L}$ is injective on $\Z/I\Z$. Whenever $I > 1$, letting $t = j/I$ ($\gcd(j, I) = 1$) be the unique class with $\chi = 1/I$, we have
\begin{equation}\label{eq:g4s_index_bounds}
\begin{cases}
(I - j) w + j r' \le P - I,\quad j r + (I - j) s \le Q - I & (\text{\textup{BB}}),\\
(I - j)(w + 1) \le P,\quad j r + (I - j) y \le Q - I & (\text{\textup{BA}}).
\end{cases}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~If a prime $\ell$ divides $\bar{R}_0 = (M, -N, m P, -m Q)$: $\ell \mid m$ mixes $h_1$ via $(M/\ell) A = ((N - m)/\ell) C + (m/\ell) E$; $\ell \nmid m$ implies $\ell \mid P, Q$, so choosing $1 \le k < \ell$ with $\ell \mid m + k$ gives $k\delta/\ell = ((m + k)/\ell)\delta - (M/\ell) A + (N/\ell) C$ and hence $h_1 + k\delta/\ell - W = (M - 1 - M/\ell) A + (N/\ell - 1) C + ((m + k)/\ell)\delta \in H$ (since $(m + k)/\ell \le N/\ell$, raising at most $N/\ell - 1$ copies of $C \to E$ and, if equal, one of the $M - 1 - M/\ell \ge 1$ copies of $A \to B$), yielding $F = (h_1 + k\delta/\ell - W) + (X_1 - k\delta/\ell) \in H$. Thus $\bar{R}_0$ is primitive. Next, if $-a \bar{R}_0 + t \bar{R}_1 - \theta \bar{R}_2 \in \mathcal{L}$ ($a, t, \theta \in \mathbb{Q}$) had $\theta \notin \Z$, scaling and reflecting would give $\theta \in [1/3, 2/3]$, $a, t \in [0, 1)$, and $\theta + t \le 1$. Adding $-a R_0 + t R_1 - \theta R_2$ to $F_0$ yields $(X, Y, \alpha, \beta_0, \zeta)$ with
\[
\alpha := (1 - \theta) w + \theta \gamma_1 - t b_1^*, \qquad
\beta_0 := (1 - \theta) r + \theta \eta_1 + t e_1^*, \qquad
\zeta := -1 + a m + t L_1 + \theta,
\]
nonnegative integer ordinary counts $X, Y$ (taking $a = 1$ at the opposite-\textup{BB} boundary $\theta + t = 1, a = 0$), and integral projected exterior counts $\alpha - P\zeta + P\xi, \beta_0 + Q\zeta - Q\xi$ for every $\xi \in \Z$. Since $\alpha \ge -t$ (in \textup{BA}) or $\ge 0$ (in \textup{BB}) and $\beta_0/Q \ge \theta(K - 1)$, the interval $[\zeta - \alpha/P,\; \zeta + \beta_0/Q]$ has width $> 1 - 1/P$ and lower endpoint on $\frac{1}{P}\Z$ (so its ceiling exceeds the lower endpoint by at most $1 - 1/P$ and therefore lies strictly inside the interval), with lower endpoint below $X + Y$ (as $X + Y - \zeta + \alpha/P \ge K + 1 - (K + 2) t - 2\theta > 0$) and positive upper endpoint $\ge -1 + K\theta > 0$. Pick an integer $\xi_0 \in [\zeta - \alpha/P,\; \zeta + \beta_0/Q]$ (so $\alpha - P\zeta + P\xi_0 \ge 0$ and $\beta_0 + Q\zeta - Q\xi_0 \ge 0$) and clamp it into $[0, X + Y]$ by setting $\xi := \min(\max(\xi_0, 0), X + Y)$: if $\xi_0 < 0$ then raising $\xi_0$ to $\xi = 0$ increases the $U$-count $\alpha - P\zeta + P\xi > 0$ while the positive upper endpoint $\zeta + \beta_0/Q > 0$ keeps the $V$-count $\beta_0 + Q\zeta > 0$; if $\xi_0 > X + Y$ then lowering $\xi_0$ to $\xi = X + Y$ increases the $V$-count $\beta_0 + Q\zeta - Q\xi > 0$ while the lower-endpoint bound $\zeta - \alpha/P < X + Y$ keeps the $U$-count $\alpha - P\zeta + P(X + Y) > 0$. Hence $\xi \in [0, X + Y]$ gives $F \in H$. Hence $\theta \in \Z$, giving the direct sum, and combining the exterior columns with weights $(Q, P)$ shows $I \mid \gcd(M\Delta, N\Delta, m P\Delta, m Q\Delta) = |\Delta|$ (as $\bar{R}_0$ is primitive).

(2)~If $\chi = 0$ on a nonzero class, scaling to $t \in [1/3, 2/3]$ gives $\zeta \in \Z$ at $\theta = 0$ with $0 < \zeta < X + Y$ and nonnegative exterior counts, yielding $F \in H$; hence $\chi$ is injective. For $I > 1$, at $t = j/I$ ($\chi = 1/I$), $\lfloor \zeta \rfloor \in [0, X + Y]$ leaves a nonnegative $V$-count, forcing its integral $U$-count $\alpha - P/I \le -1$; at the negative class $1 - j/I$, $\lceil \zeta' \rceil$ leaves a nonnegative $U$-count, forcing $\beta'_0 - Q/I \le -1$. Expanding $\alpha, \beta'_0$ gives~\eqref{eq:g4s_index_bounds}.
\end{proof}

\begin{proposition}[Single-Power Nonproportional \textup{BA} and \textup{AB} Closure ($K \le 3$)]\label{prop:g4s_single_ba}
Every straight, pure, unwrapped nonproportional single-power \textup{BA} or \textup{AB} walk under~\eqref{eq:g4s_step} satisfies $K \le 3$.
\end{proposition}

\begin{proof}
Suppose $K \ge 4$, oriented with the pure power at $h_0$ (signed reversal treats \textup{AB}). Case~1 eliminates index $I \ge 2$ directly by lifting $-\bar{R}_1/I$; Case~2 ($I = 1$) uses an upper root to force $\eta_K \ge Q + y + 1$, locks $(t, z) = (1, 0)$ on all shifted complements to pin $y = Q - 1$, and eliminates the resulting purely ordinary test degree $T_V = h_0 - B + (r + 1) V$ according to whether $z \ne 0$ or $z = 0$. Set $B_0 := \beta + 1$, $n := v - \lambda$, $b_1^* = w + 1 \in [1, P - 1]$, and $e_1^* = y - r \in [1, Q - 1]$. Deleting one $U$ from an upper root $h_{K+1} = p_0 A + s_0 C + (q_1 + 1) U + l V$ ($q_1 > w$), adding $F - h_K + U$, and comparing with $F + \delta$ gives $(M - 1 - p_0 - \beta) A + (v - s_0 - \lambda) C = (q_1 - w) U + (l + e_1^*) V$, forcing $B_0 < M$ (else an exterior term enters a multiple $\le v C$) and $n > 0$ (else an exterior term enters a summand in $H$ of $h_0$); these hold for every index~$I$.

\emph{Case 1 ($I \ge 2$).} Put $\lambda_I := 1/I \le 1/2$ and let $-a \bar{R}_0 - \lambda_I \bar{R}_1$ ($0 \le a \le 1 - \lambda_I$) be the integral lift of $-\lambda_I$. Adding $-a R_0 - \lambda_I R_1 - R_2$ to $F_0$ yields five coordinates
\[
X = (1 - a) M - 1 - \lambda_I B_0, \quad Y = a N + \lambda_I n - 1, \quad u = \gamma_1 + \lambda_I b_1^*, \quad j_0 = \eta_1 - \lambda_I e_1^*, \quad \sigma = a m - \lambda_I(K + 1).
\]
Here $X, Y > -1$ are nonnegative integers, and $[\sigma - u/P,\; \sigma + j_0/Q]$ has width $\ge K - 1 - \lambda_I e_1^*/Q > 1$, positive right endpoint $> K - 1 - \lambda_I(K + 2) \ge 0$, and left endpoint below $X + Y$ (since $X + Y - \sigma + u/P \ge K - 1$). Clamping an integer into $[0, X + Y]$ gives $F \in H$ (by the clamping check of Proposition~\ref{prop:g4s_lattice}(1)).

\emph{Case 2 ($I = 1$).} Here $\mathcal{L} = \Z \bar{R}_0 \oplus \Z \bar{R}_1 \oplus \Z \bar{R}_2$. First, adding $-a \bar{R}_0 + t \bar{R}_1 - \theta \bar{R}_2$ ($a, t, \theta \in \Z$) to $\pi(M, 0, 0, 0, K + 1)$ to reach an upper root $h_{K+1} = p_0 A + c_0 C + n_U U + l V$ (with $p_0 \le M - B_0, c_0 \le v - \lambda, l + y < Q$ from $F + \delta$) gives $p_0 = (1 - a) M + t B_0$, $c_0 = a N - t n - \theta(v + 1)$, $l = Q J_0 + t e_1^* + \theta(K Q + \eta_K - r)$, and $n_U = -P J_0 - t b_1^* + \theta(G_1 - P)$, where $J_0 := (t + 1)(K + 1) + a m$. Having $t \ge 0$ forces $a \ge 1, \theta < 0$, and $n_U < 0$; hence $t = -T_u \le -2$, $a = -d_u \le 0$, $1 \le \theta \le T_u - 1$, and $(T_u - 1)(\eta_K - r - Q) \ge l + Q d_u m + T_u e_1^* > (T_u - 1) e_1^*$, proving $\eta_K \ge Q + y + 1$ (so $S_1 > K Q$ and $W_0 > K P Q$).

Second, for every shifted complement $F - h_i + k V$ ($0 \le i \le K, 1 \le k \le Q$) or $F - h_i + k U$ ($0 \le i \le K, 1 \le k \le P$), write $(u_0, v_0) := (w, r + k)$ or $(w + k, r)$, $(p_u, j_v)$ for the actual $U, V$ counts ($j_v < k, p_u < P$ for the $V$-test; $p_u < k, j_v < Q$ for the $U$-test), and $\xi \le M_* - i$ ($M_* = K + 1$ or $K$) for the upper ordinary count. Adding $-a \bar{R}_0 + t \bar{R}_1 - z \bar{R}_2$ ($a, t, z \in \Z$) to $\pi(-1, v, u_0, v_0, -(1 + i))$ yields, for $\xi^* := \xi + i - m a$,
\begin{align*}
X &= -1 - a M + t B_0, & Y &= (1 - z) v - z + a N - t n,\\
\xi^* &= -1 + t(K + 1) + z + (v_0 - j_v + z S_1 + t e_1^*)/Q, & z W_0 &= Q(t b_1^* - u_0 + p_u) + P(j_v - v_0 - t e_1^*).
\end{align*}
Dividing the last equation by $P Q$ gives $|z| \cdot W_0/(P Q) < |t| \cdot |b_1^*/P - e_1^*/Q| + |(p_u - u_0)/P + (j_v - v_0)/Q| < |t| + 3$; since $W_0/(P Q) > K$, this forces $|z| < (|t| + 3)/K$. At $t \le 0$, $X \ge 0$ forces $a \le -1$ and hence $\xi^* \ge m \ge 1$: for $t = 0$, $z = 0$ gives $\xi^* = -1 + (v_0 - j_v)/Q < 1$, contradicting $\xi^* \ge 1$; for $t < 0$, using the $V$-expression at $z \le 0$ or the $U$-expression $(t b_1^* - u_0 + p_u - z G_1)/P < 1$ at $z > 0$ gives $\xi^* < 0$, also contradicting $\xi^* \ge 1$. At $t \ge 2$, the $V$-expression ($z \ge 0$) or $U$-expression ($z < 0$, using $t b_1^* - u_0 \ge 1 - P$) exceeds $-1$, so $\xi^* > t(K + 1) - 2 - (t + 3)/K > K + 1$, contradicting $\xi^* \le M_*$ (if $a < 0$, replacing $(-a)$ blocks of $M A$ inside $X = -1 - a M + t B_0 \ge (-a) M + 1$ by $(N - m) C + m E$ yields a valid factorization of the same shifted complement with $a = 0$ and unchanged exterior counts). Hence $t = 1$ and $z = 0$ identically. Evaluating at $i = 0, k = 1$ in the $V$-test ($j_v = 0$) gives $\xi^* = K + (y + 1)/Q \in \Z$, locking $y = Q - 1$, $\beta + \lambda \ge K + 1$, and exact exterior counts $(P - 1, k - 1)$ on $F - h_i + k V$ and $(k - 1, Q - 1)$ on $F - h_i + k U$.

Consequently $T_V := h_0 - B + (r + 1) V$ excludes $V$ (by $Z_{\mathrm{lo}}$) and excludes $U$ (combining $T_V - U$ with $B$ and $F - h_0 + U - (r + 1) V$ gives $F$), so $T_V$ has an entirely ordinary factorization $O = (X, Y, 0, 0, \xi)$ ($L_0 := X + Y - \xi \ge 0$). Writing $T_0 := (M - 1, 0, 0, r + 1, -1)$, the projected difference satisfies $O - T_0 = -a R_0 + t R_1 - z R_2$ ($a, t, z \in \Z$) with weight equation $t\Delta = z W_0 + P(r + 1)$.
\begin{itemize}
\item If $z \ne 0$: since $W_0 > K P Q > |\Delta|$ and $0 < P(r + 1) < P Q$, we have $|t| > |z| \ge 1$. Hence the reduced denominator $d_0 := |t|/\gcd(|t|, |z|) \ge 2$ admits an integer $l$ ($0 < l < |t|$) such that $\theta := l/|t|$ satisfies $\zeta_z := \lceil \theta z \rceil - \theta z \in [1/3, 2/3]$. Reflecting $\theta \mapsto 1 - \theta$ maps $\zeta_z \mapsto 1 - \zeta_z \in [1/3, 2/3]$ and (whenever $\theta a \notin \Z$) obeys $\alpha_a(\theta) + \alpha_a(1 - \theta) = 1 = (1 - \theta) + \theta$, where $\alpha_a := \lceil \theta a \rceil - \theta a$; replacing $\theta$ by $1 - \theta$ if needed therefore yields $\alpha_a \le 1 - \theta$. Then $F_0 + \theta(O - T_0) - \alpha_a R_0 - \zeta_z R_2$ has integral projection and five coordinates
\begin{align*}
X' &= \theta X + (1 - \theta - \alpha_a) M - (1 - \theta), & Y' &= \theta Y + (1 - \zeta_z) v + \alpha_a N - \zeta_z,\\
u &= w + \zeta_z G_1, & j_0 &= r - \theta(r + 1) + \zeta_z S_1, \quad \sigma = \theta \xi - (1 - \theta) + \alpha_a m + \zeta_z.
\end{align*}
Here $X', Y' > -1$ are nonnegative integers, and $[\sigma - u/P,\; \sigma + j_0/Q]$ has right endpoint on $\frac{1}{Q}\Z$, width $\ge (\zeta_z S_1 - \theta)/Q > 1 - 1/Q$, positive upper endpoint, and lower endpoint below $X' + Y'$ (since $(1 - \zeta_z) v \ge 2\zeta_z$ for $v \ge K \ge 4$), giving $F \in H$ (by the clamping check of Proposition~\ref{prop:g4s_lattice}(1)).
\item If $z = 0$: $t\Delta = P(r + 1)$ rules out $t \le 0$ (forces $\xi < 0$) and $t = 1$ (forces $b_1^* = P$), so $t \ge 2$. Setting $\theta := 1/t$, every integer $a$ automatically satisfies $\alpha_a := \lceil \theta a \rceil - \theta a \le (t - 1)/t = 1 - \theta$. The combination $F_0 + \theta(O - T_0) - \alpha_a R_0 + R_1 = F_0 - \lceil \theta a \rceil R_0 + 2 R_1$ has integral nonnegative ordinary totals $X' = \theta X + (1 - \theta - \alpha_a) M - (1 - \theta) + B_0 > 0$ and $Y' = \theta Y + v + \alpha_a N - n \ge 0$, and shift $H' = \theta\xi - (1 - \theta) + \alpha_a m + K + 1 > K$. Using $\xi + 1 = a m + t(K + 2) + (1 - t)(r + 1)/Q$ (from $y = Q - 1$), the integer $k := \lceil \theta a \rceil m + 2(K + 1) > K$ satisfies $k - H' = (1 - \theta)(r + 1)/Q \in (0, 1)$, so
\[
X' + Y' - k \;=\; \theta L_0 + (1 - \theta - \alpha_a) M + \alpha_a(N - m) + (\beta + \lambda - K) - (k - H') \;>\; 0
\]
(as $\beta + \lambda \ge K + 1$ and $k - H' < 1$). At shift $k$, the residual exterior counts in $F_0 - \lceil \theta a \rceil R_0 + 2 R_1$ are $P - w - 2 \ge 0$ and $Q - r - 2 \ge 0$, representing $F \in H$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Single-Power Nonproportional \textup{BB} Closure ($K \le 3$)]\label{prop:g4s_single_bb}
Every straight, pure, unwrapped nonproportional single-power \textup{BB} walk under~\eqref{eq:g4s_step} satisfies $K \le 3$.
\end{proposition}

\begin{proof}
Suppose $K \ge 4$, with $L_1 := K + u + 2$, $c_0 := w/P + r/Q$, $c_1^* := r'/P + s/Q$, and $\mu := \gamma_1/P + \eta_1/Q$ (noting $\mu - c_0 > 2$ and $\mu - c_1^* > 2$). Case~1 eliminates index $I = 1$; for $I \ge 2$, Case~2 pins $0 < t < 1, z = 0$ on the lower complements $J_U, J_V$ to saturate both index bounds~\eqref{eq:g4s_index_bounds} and force the upper test degrees $T_U, T_V$ to be purely ordinary with tight $\xi$-caps; Case~3 closes $I = 2$ via the lower test degree $T$; and Case~4 closes $I \ge 3$ by testing $T_U$ or $T_V$ against the four sign cases of the $J_U, J_V$ lifts. On opposite-pair powers ($h_{K+1} = N E$), $N - m = c_1 + 1 = K + 1 < M$ and $u, v \ge K$; on same-pair powers ($h_{K+1} = M B$), $M = K + 1 < N - m$, $m' := N - m - M \ge 1$, and Proposition~\ref{prop:g4s_comm_prop}(1) with signed reversal gives $v \ge c_1 = K + m'$ and $u \ge K + m$. Throughout, $\xi$ denotes the upper ordinary count of the test factorization.

\emph{Case 1 ($I = 1$).} On same-pair powers ($h_0 = M A, h_{K+1} = M B, M = K + 1$), for every index $I \ge 1$ any generator lift $-a \bar{R}_0 + \bar{R}_1/I$ has $\bar{R}_0$-denominator $d_a \mid \gcd(M, I)$ and $\gcd(C, U, V) = M/d_a$; if $d_a = 1$ (in particular when $I = 1$, or whenever $I \mid \bar{R}_1$), then $M \mid \gcd(C, U, V)$, so $\delta = Q V - P U \equiv 0 \pmod M$, $B \equiv A \pmod M$, $C, E, U, V \equiv 0 \pmod M$, and $\gcd(A, M) = 1$. Since $\eta_1 V - U \notin H$ (by unwrappedness of $X_1$), symmetry gives $F - \eta_1 V + U = (K - 1) A + B - E + (\gamma_1 + 1) U \in H$, whose $\{A, B\}$-count $x + y$ in any factorization $x A + y B + R'$ ($R' \in \langle C, E, U, V \rangle$) satisfies $x + y \equiv K \pmod M$, hence $x + y \ge K$. Setting $k := \min(y, K) \in [0, K]$ and $R := (x - (K - k)) A + (y - k) B + R' \in H$ writes $F - \eta_1 V + U = (K - k) A + k B + R = (h_{k+1} - B) + R$. For $0 \le k \le K - 1$, using $\eta_1 V - U = (P - 1) U + (\eta_1 - Q) V + \delta$ and $C + \delta = E$ expresses $X_{k+1} = F - h_{k+1} + B + C = E + (P - 1) U + (\eta_1 - Q) V + R$, putting $E$ in $X_{k+1}$; for $k = K$, subtracting $\delta = Q V - P U$ expresses $Z_h = F - K B - \delta = (P - 1) U + (\eta_1 - Q) V + R$, putting $\eta_1 - Q > \eta_K$ copies of $V$ into the unique upper witness $Z_h$. Thus $I \ge 2$ and $d_a \ge 2$ (excluding $I \mid \bar{R}_1$ for every~$I$). On opposite pairs ($h_{K+1} = N E, N = K + 1 + m$), orient by signed reversal so $\Delta = Q(w - r') - P(s - r) > 0$. Then $T' := h_{K+1} - C + (s + 1) V = F - u B - r' U + V$ excludes $V$ and has $U$-count $i \le P - 1 - r'$. Writing $T' = X A + Y C + \xi\delta + i U$, we prove $\xi \le m + 2$:
\begin{itemize}
\item if $X > 0$ and $\xi \ge 3$, adjoining $C$ and lowering two upper terms gives $h_{K-1} + (s + 1) V - i U$ with both ordinary pairs present and at least one upper and one lower term; redistributing upper terms yields a cross-sum $W$, and removing $W$ and adding $X_{K-1} - (s + 1) V + i U \in H$ represents $F$;
\item if $X = 0$ and $\xi \ge N$, then $(s + 1) V = (Y - \xi + 1) C + (\xi - N) E + i U$ puts $C$ in the exterior summand $(s + 1) V$ of $X_1$;
\item if $X = 0$ and $m + 3 \le \xi < N$, put $j_0 := N - \xi \in [1, K - 2]$; then $(Y - N + 1) C + (i + j_0 P) U = (j_0 Q + s + 1) V$, where both positive exterior multiples satisfy $X_K - (i + j_0 P) U \in \langle U, V \rangle$ and $X_1 - (j_0 Q + s + 1) V \in \langle U, V \rangle$ (as $i + j_0 P < (K - 1) P$ and $j_0 Q + s + 1 \le \eta_1$), contradicting exterior exclusivity (if $Y \ne N - 1$) or exterior binary uniqueness (if $Y = N - 1$).
\end{itemize}
Correcting $(0, N - 1, 0, s + 1, N)$ by $a \bar{R}_0 + t \bar{R}_1 + z \bar{R}_2$ ($a, t, z \in \Z$) gives $X = a M + t(u + 1)$, $Y = N - 1 - a N + (z - t)(v + 1)$, $t\Delta + z W_0 = P(s + 1) - Q i$ ($|P(s + 1) - Q i| < W_0$), and $Q \xi = s + 1 + Q(K + 1) + Q(1 - a) m + t(Q L_1 + s - r) - z(S_1 + Q)$: $t < 0$ forces $z \ge 0, a \ge 1 \implies \xi < 0$; $t \ge 0$ forces $z \le 0, a \le 0 \implies \xi > m + 2$, contradiction.

\emph{Case 2 ($I \ge 2$: lower-complement saturation and upper-count caps).} Recall $j \in [1, I - 1]$ ($\gcd(j, I) = 1$) from Proposition~\ref{prop:g4s_lattice}(2) (the unique class with $t = j/I$ and $\chi = 1/I$). For either lower complement $J_U := F - h_0 + U$ or $J_V := F - h_0 + V$ (with actual exterior counts $(p_u, j_v)$: $p_u = 0, j_v < Q$ on $J_U$, or $j_v = 0, p_u < P$ on $J_V$; set $(u_0, v_0) := (w + 1, r)$ on $J_U$ and $(w, r + 1)$ on $J_V$, $x_{\mathrm{ext}} := p_u/P + j_v/Q < 1$, and $\rho_{\mathrm{ext}} := 1/P$ on $J_U$ or $1/Q$ on $J_V$), correcting $\pi(-1, v, u_0, v_0, -1)$ by $-a \bar{R}_0 + t \bar{R}_1 - z \bar{R}_2$ ($I a, I t, z \in \Z$) gives $X = -1 - a M + t(u + 1), Y = v + a N - (t + z)(v + 1)$ (opposite pair) or $X = -1 - a M, Y = v + a N + t(u - v) - z(v + 1)$ (same pair), together with (forming $Q(\text{$U$-coord}) + P(\text{$V$-coord})$ divided by $P Q$ to eliminate $\xi$, and reading $\xi^*$ from either exterior coordinate)
\[
z(\mu - c_0) = t(c_0 - c_1^*) + x_{\mathrm{ext}} - c_0 - \rho_{\mathrm{ext}}, \qquad \xi^* := \xi - a m = -1 + t L_1 + z + f,
\]
where $f = (v_0 - j_v + t(s - r) + z S_1)/Q = (p_u - u_0 - t(r' - w) - z G_1)/P$. By~\eqref{eq:g4s_index_bounds}, $c_0 + \rho_{\mathrm{ext}}, c_1^* + \rho_{\mathrm{ext}} < 2$. We pin $t$ to $(0, 1)$ by eliminating the three complementary ranges:
\begin{itemize}
\item \emph{$t = 0$:} The weight equation gives $z = 0$ and $X \ge 0$ forces $a < 0$, so $\xi^* > 0$, contradicting $\xi^* = -1 + (v_0 - j_v)/Q < 0$ (noting $r \le Q - 2$ by~\eqref{eq:g4s_index_bounds}, so $v_0 - j_v < Q$ on both $J_U$ and $J_V$).
\item \emph{$t < 0$:} Again $X \ge 0$ forces $a < 0$ and $\xi^* > 0$. If $z \le 0$, the $V$-formula gives $f < 1 + |t|$, hence $\xi^* < 0$; if $z \ge 1$, the weight equation gives $2 z < 2|t| + 1$ (so $|t| > 1/2$), and the $U$-formula gives $f < 1 + |t|$, hence $\xi^* < 1/2 - |t|(L_1 - 2) < 0$.
\item \emph{$t \ge 1$:} Here $t + z \ge 1$ (if $z = -n_0 < 0$, the weight equation gives $n_0(\mu - c_0) \le c_0 + \rho_{\mathrm{ext}} < 2$ when $c_1^* \le c_0$, impossible, and when $c_1^* > c_0$ and $t < n_0 + 1$ it gives $n_0(\mu - c_1^*) < c_1^* + \rho_{\mathrm{ext}} < 2$, also impossible); the $V$-formula ($z \ge 0$) or $U$-formula ($z < 0$) gives $f > -1 - t$, hence $\xi^* > t(L_1 - 2) - 1 > t(u + 1)$. In both arrangements the spare ordinary capacity is
\[
X + Y - \xi \;=\; v - 1 + a(N - m - M) + t(u + 1) - (t + z)(v + 1) - \xi^* \;<\; 0,
\]
because $v - 1 - (t + z)(v + 1) \le -2$, $t(u + 1) - \xi^* < 0$, and $a(N - m - M) < 0$ (on opposite pairs $Y \ge 0$ forces $a > 0$ while $N - m < M$; on same-pair powers $X \ge 0$ forces $a < 0$ while $N - m > M$).
\end{itemize}
Thus $0 < t < 1$, whence the weight right side lies in $(-2, 1)$ and forces $z = 0$. Writing $t = k/I$ with shift character $\kappa/I$ ($1 \le k, \kappa < I$, $k \equiv \kappa j \pmod I$, $f \equiv -\kappa/I \pmod 1$): at $J_U$, $f \in (-1, 0)$ gives $(I - k) w + k r' = \kappa P - I \le \kappa(P - I)$ by~\eqref{eq:g4s_index_bounds}, forcing $\kappa = 1, k = j, f = -1/I$; at $J_V$, $\nu := I - \kappa$ gives $(I - k) r + k s = \nu Q - I \le \nu(Q - I)$, forcing $\nu = 1, k = I - j, f = 1/I$. Thus both inequalities of~\eqref{eq:g4s_index_bounds} are equalities:
\begin{equation}\label{eq:g4s_bb_sat}
(I - j) w + j r' = P - I, \qquad j r + (I - j) s = Q - I,
\end{equation}
with exact exterior counts $(0, r + s + 1)$ on $J_U$ and $(w + r' + 1, 0)$ on $J_V$.

For the two upper test degrees $T_U := h_{K+1} - D_* + (r' + 1) U$ and $T_V := h_{K+1} - D_* + (s + 1) V$ ($D_* := A$ on same pair, $C$ on opposite pair), uniqueness of $Z_h$ makes $T_U, T_V \in H$ and excludes $U$ from $T_U$ and $V$ from $T_V$; signed reversal (which preserves $I$ and swaps $(w, r) \leftrightarrow (s, r')$, $(P, Q) \leftrightarrow (Q, P)$) applies the saturation above to $F - h_{K+1} + V$ (supplying $w + r' + 1 \ge r' + 1$ copies of $U$, excluding $V$ from $T_U$) and $F - h_{K+1} + U$ (supplying $r + s + 1 \ge s + 1$ copies of $V$, excluding $U$ from $T_V$). Hence $T_U, T_V$ are entirely ordinary. Moreover, writing $h_{K+1} = n_*(D_* + \delta)$ ($n_* = M = K + 1$ on same pair, $n_* = N = K + 1 + m$ on opposite pairs) and $E^* \in \{(r' + 1) U, (s + 1) V\}$, any factorization $T_* = X A + Y C + \xi\delta$ obeys the upper-count caps $\xi \le 2$ (same pair, or opposite pair with $X > 0$) and $\xi \le m + 2$ (opposite pair with $X = 0$):
\begin{itemize}
\item if the non-upper-power pair occurs and $\xi \ge 3$, adjoining $D_*$ and lowering two upper terms gives $h_{K-1} + E^*$ with both pairs present and a strictly intermediate upper count; redistributing uppers produces a cross-sum $W$, and removing $W$ and adding $X_{K-1} - E^* \in H$ represents $F$;
\item if only the upper-power pair occurs (say total $\ell$), then $\xi \ge n_*$ gives $E^* = (\ell - \xi + 1) D_* + (\xi - n_*)(D_* + \delta)$ (putting an ordinary term in an exterior summand of $X_1$ or $X_K$), while $n_* - (K - 2) \le \xi < n_*$ sets $d_0 := n_* - \xi \in [1, K - 2]$ and gives $(\ell - n_* + 1) D_* + d_0 P U = d_0 Q V + E^*$ (moving $E^*$ left if $E^* = (r' + 1) U$), where both pure exterior multiples are summands in $\langle U, V \rangle$ of $X_K$ and $X_1$ ($r' + 1 < P, s \le \eta_K, d_0 \le K - 2$), contradicting exterior exclusivity or binary uniqueness.
\end{itemize}

\emph{Case 3 ($I = 2$).} First note $2 \nmid \bar{R}_1$: on same-pair powers this follows from $d_a \ge 2$ in Case~1; on opposite pairs (orienting $\Delta > 0$ for this check, since $2 \mid \bar{R}_1$ is reversal-invariant), if $2 \mid \bar{R}_1$ then correcting $T_U = (0, N - 1, r' + 1, 0, N)$ by $a \bar{R}_0 + t \bar{R}_1 + z \bar{R}_2$ ($a, z \in \Z, 2 t \in \Z$) gives $t\Delta + z W_0 = Q(r' + 1) \in (0, W_0)$ and $Q\xi = Q(K + 1) + Q(1 - a) m + t(Q L_1 + s - r) - z(S_1 + Q)$: here $z \le 0$ forces $t > 0$, $Y \ge 0 \implies a \le 0$, and $\xi > K + 1 + m > m + 2$, whereas $z \ge 1$ forces $t \le -1/2$, $X \ge 0 \implies a \ge 1$, and $Q\xi \le \frac{1}{2}(Q(K - u) + r - s) - S_1 - Q < 0$, impossible. Hence on opposite pairs, in $J_V$ ($t = 1/2, z = 0, f = 1/2$), $q := 2 a$ is an odd integer with $2 X = u - 1 - q M$, $2 Y = v - 1 + q N$, and $2 \xi = q m + K + u + 1$. Thus if $v \le N$, then $Y \ge 0$ forces $q \ge 1$, and $X + Y - \xi \ge 0$ gives $v \ge K + 3 + q(M - K - 1) \ge M + 2$; signed reversal (exchanging $M \leftrightarrow N$ and $u \leftrightarrow v$) yields the mirrored implication $u \le M \implies u \ge N + 2$.

Since $c_1^* - c_0 = -\Delta/(P Q) \ne 0$, orient by signed reversal so $D' := c_1^* - c_0 > 0$. The lower degree $T := h_0 - B + (r + 1) V$ is entirely ordinary (excluding $U$ via $J_U$, which supplies $r + s + 1 = Q - 1 \ge r + 1$ copies of $V$); correcting $(M - 1, 0, 0, r + 1, -1)$ by $-a \bar{R}_0 + t \bar{R}_1 - z \bar{R}_2$ ($2 a, 2 t, z \in \Z$) gives $z(\mu - c_0) = -t D' - (r + 1)/Q$ and $\xi^* := \xi - a m = -1 + t L_1 + z + f$ with $f := (-t(r' - w) - z G_1)/P$.
\begin{itemize}
\item If $z \ge 0$: then $t < 0$, $z < |t|$, and $f < |t|$, so $\xi^* < -1 - |t|(L_1 - 2) < 0$. Hence $\xi \ge 0$ forces $a > 0$, while $X \ge 0$ forces $a < 1$, giving $a = 1/2$ and $m > L_1 = K + u + 2$. On same-pair powers this contradicts $u \ge K + m$; on opposite pairs $X = M/2 - 1 + t(u + 1) \ge 0$ gives $M \ge u + 3 > u$, so the reversed $J_V$ implication forces $u \ge N + 2 > m$, contradicting $m > K + u + 2$.
\item If $z = -n_1 < 0$ ($n_1 \ge 1$):~\eqref{eq:g4s_bb_sat} at $I = 2, j = 1$ gives $c_0 + c_1^* = 2 - 2/P - 2/Q < 2$ (so $D' < 2$), whence $(t - n_1) D' = n_1(\mu - c_1^*) - (r + 1)/Q > 1$ forces $t - n_1 > 1/2$ and hence $t - n_1 \ge 1$ (since $2 t \in \Z$). Also $f > -t$, so $\xi^* > t(L_1 - 2) = t(K + u)$. On opposite pairs, $Y = a N - (t - n_1)(v + 1) \ge 0$ forces $a \ge 1/2$, and
\[
X + Y - \xi \;=\; (1 - a) M - 1 + a(K + 1) + t(u + 1) - (t - n_1)(v + 1) - \xi^* \;<\; 0
\]
(for $a \ge 1$, the first three terms are $\le K < v + 1$; for $a = 1/2$, $Y \ge 0$ gives $N \ge 2(v + 1)$, so $v \ge M + 2$ by the $J_V$ implication, and the first three terms are $< M < v + 1$). On same-pair powers, $X = (1 - a) M - 1 \ge 0$ forces $a \le 1/2$, and
\[
X + Y - \xi \;=\; K + a m' + t(u + 1) - (t - n_1)(v + 1) - \xi^* \;\le\; K + \tfrac{1}{2} m' - (v + 1) + t(u + 1) - \xi^* \;<\; 0
\]
since $v + 1 \ge K + m' + 1 > K + m'/2$ and $t(u + 1) < \xi^*$.
\end{itemize}

\emph{Case 4 ($I \ge 3$).} Orient so $\Delta = Q(w - r') + P(r - s) > 0$, recall $j$ from Proposition~\ref{prop:g4s_lattice}(2), set $d_j := I - j$ and $B_I := 1/d_j + 1/j$, and choose $\alpha_0 \in [0, 1)$ so $-\alpha_0 \bar{R}_0 + (j/I) \bar{R}_1 \in \mathcal{L}$. Apply the lattice equations to the ordinary factorization of $T_U$ (if $j \ge 2$) or $T_V$ (if $j = 1$) via $a \bar{R}_0 + t \bar{R}_1 + z \bar{R}_2$ ($I a, I t, z \in \Z$), with $(E_0, \sigma_0) := (Q(r' + 1), 0)$ (if $j \ge 2$) or $(P(s + 1), s + 1)$ (if $j = 1$): $t\Delta + z W_0 = E_0$, and
\begin{align*}
\text{Same pair:}\quad & X = M - 1 + a M, \quad Y = -a N + t(u - v) + z(v + 1),\\
& Q\xi = Q(K + 1) + \sigma_0 - Q a m + t L' - z(S_1 + Q);\\
\text{Opposite pair:}\quad & X = a M + t(u + 1), \quad Y = N - 1 - a N + (z - t)(v + 1),\\
& Q\xi = Q(K + 1) + \sigma_0 + Q(1 - a) m + t L' - z(S_1 + Q),
\end{align*}
where $L' := Q L_1 + s - r > Q(K + u + 1)$. If $z \le 0$, then $t > 0$: on opposite pairs, $Y \ge 0$ forces $a < 1$, so $a > 0$ gives $X > 0$ and $\xi > K + 1 > 2$, while $a \le 0$ gives $\xi > K + 1 + m > m + 2$; on same-pair powers, $a \le 0$ gives $\xi > K + 1 > 2$, while $a > 0$ gives $a N \le t(u - v) < t u$ (from $Y \ge 0$) and $a m > t(K + u + 1) > t u$ (from $\xi \le 2$), contradicting $N > m$. Hence $z \ge 1$. From~\eqref{eq:g4s_bb_sat}, $w < P/d_j$, $r < Q/j$, $r' + 1 < P/j$, and $s + 1 < Q/d_j$, giving $\Delta < (1/d_j + 1/j) P Q = B_I P Q$, $W_0 \ge P(\eta_1 - r) > (3 - 1/j) P Q$, and $E_0 < P Q/j$ (for $j \ge 2$) or $E_0 < P Q/d_j$ (for $j = 1$). Setting $\lambda := -t > 0$, we have $\lambda B_I P Q > \lambda\Delta = z W_0 - E_0 \ge W_0 - E_0$, hence
\[
\lambda B_I > 3 - 2/j \quad (j \ge 2), \qquad \lambda B_I > 2 - 1/d_j \quad (j = 1).
\]
Since $I\lambda \in \Z$, this forces $\lambda \ge 3/2$ except possibly at $(I, j, \lambda) = (3, 1, 4/3)$ (where $a \equiv \alpha_0 \pmod 1$): indeed, when $j \ge 2$ we have either $d_j \ge 2$ (so $B_I \le 1$ and $\lambda > 3 - 2/j \ge 2$) or $d_j = 1$ (so $B_I = I/(I - 1)$ and $\lambda > (3 I - 5)/I$, giving $\lambda \ge 5/3$ for $I = 3$ and $\lambda > 7/4$ for $I \ge 4$); when $j = 1$, $B_I = I/(I - 1)$ gives $\lambda > (2 I - 3)/I$, forcing $\lambda \ge 3/2$ for all $I \ge 4$ and leaving only $\lambda = 4/3$ at $I = 3$.

Put $T_1 := K + u + 1$. From $\xi \ge 0$ (using $S_1 + Q > 3 Q$, $\sigma_0 < Q$, and $L' > Q T_1$) we obtain $-1 < a < 0$ and $(-a) m > \lambda T_1 - K + 1$ on the same pair, and $0 < a < 1$, $a M \ge \lambda(u + 1)$, and $(1 - a) m > \lambda T_1 - K + 1 > (\lambda - 1/2) T_1$ on opposite pairs (in particular $a \notin \Z$, forcing $\alpha_0 \in (0, 1)$ by primitivity of $\bar{R}_0$ in Proposition~\ref{prop:g4s_lattice}(1)); eliminating $a$ gives
\begin{equation}\label{eq:g4s_bb_sum}
1 \;>\; \frac{\lambda(u + 1)}{M} + \frac{(\lambda - 1/2) T_1}{m}.
\end{equation}
Let $-a_U, -a_V$ be the $\bar{R}_0$-coefficients of $J_U, J_V$ from Case~2 (with $t_U = j/I, a_U \equiv \alpha_0 \pmod 1$ and $t_V = d_j/I, a_V \equiv -\alpha_0 \pmod 1$, so $a_U \in \{\alpha_0, \alpha_0 - 1\}$ and $a_V \in \{1 - \alpha_0, -\alpha_0\}$ by $0 \le X, \xi$). On the same pair, $a_U, a_V < 0$ and $a_U + a_V = -1$, so the two nonnegative upper counts $a_U m - 1 + (j/I) L_1 - 1/I \ge 0$ and $a_V m - 1 + (d_j/I) L_1 + 1/I \ge 0$ sum to $K + u - m \ge 0$; hence $m \le K + u$, contradicting $m > \lambda T_1 - K + 1 > K + u$ (for $\lambda \ge 3/2$) and $(1 - \alpha_0) m < L_1/3$ (at $(3, 1, 4/3)$, where $-a = 1 - \alpha_0$ gives $(1 - \alpha_0) m > (4/3) T_1 - K + 1 > L_1/3$). On opposite pairs, reading $X = -1 - a_U M + (j/I)(u + 1) \ge 0$ and $\xi = -1 + a_U m + (j/I) L_1 - 1/I \ge 0$ (and symmetrically for $J_V$ with $d_j/I$ and $+1/I$) gives:
\begin{align*}
a_V > 0 &\implies (1 - \alpha_0) M < (d_j/I)(u + 1), & a_V < 0 &\implies \alpha_0 m \le (d_j/I) T_1,\\
a_U > 0 &\implies \alpha_0 M < (j/I)(u + 1), & a_U < 0 &\implies (1 - \alpha_0) m < (j/I) T_1.
\end{align*}
Every sign pair of $(a_V, a_U)$ contradicts~\eqref{eq:g4s_bb_sum}:
\begin{itemize}
\item $(a_V > 0, a_U > 0)$: adding gives $M < u + 1$, making $\lambda(u + 1)/M > \lambda > 1$;
\item $(a_V < 0, a_U < 0)$: adding gives $m \le K + u$, contradicting $m > (1 - a) m > \lambda T_1 - K + 1 > K + u$ (for $\lambda \ge 3/2$), while at $(3, 1, 4/3)$ we have $a = \alpha_0$ (since $0 < a < 1$ and $a \equiv \alpha_0 \pmod 1$), giving $(1 - \alpha_0) m = (1 - a) m > \frac{4}{3} T_1 - K + 1 > T_1/3$ against $a_U < 0$;
\item $(a_V > 0, a_U < 0)$: if $j = 1$, $I(1 - \alpha_0) \ge 1$ gives $m < T_1$ (killed as in $(-,-)$); if $j \ge 2$, using $I(1 - \alpha_0) \ge 1$ in~\eqref{eq:g4s_bb_sum} gives $1 > \lambda(1 - \alpha_0) I/d_j + (\lambda - 1/2)(1 - \alpha_0) I/j \ge \lambda B_I - 1/(2 j) > 3 - 5/(2 j) > 1$;
\item $(a_V < 0, a_U > 0)$: similarly $I \alpha_0 \ge 1$ gives $1 > \lambda B_I - 1/(2 d_j)$, which exceeds $3 - 2/j - 1/(2 d_j) \ge 3/2$ (for $j \ge 2$) and exceeds $2 - 3/(2 d_j) \ge 5/4$ (for $j = 1$). \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Non-symmetric $K = 5$ \textup{BA} and \textup{BB} examples]\label{rem:g4s_nonsym_babb}
As with Proposition~\ref{prop:g4s_aa_kill}, symmetry is essential for the one-ended and two-power bounds of Propositions~\ref{prop:g4s_single_ba}--\ref{prop:g4s_single_bb} (whose conclusions immediately force both semigroups below to be non-symmetric). Direct finite computation verifies the following two examples:
\begin{itemize}
\item $\langle 1781, 1859, 1170, 1248, 678, 717 \rangle$ ($\delta = 78$, $F = 17017$, genus $9019$) realizes a length-$5$ \textup{BA} walk $h_i = 10686 + 78 i$ ($1 \le i \le 5$, $h_0 = 6 A$, $h_6 = 2 C + 13 U$; complementary gaps $78 + 16939 = 17017$).
\item $\langle 702, 828, 819, 945, 658, 721 \rangle$ ($\delta = 126$, $F = 9819$, genus $5350$) realizes a length-$5$ \textup{BB} walk $h_i = 4914 + 126 i$ ($1 \le i \le 5$, $h_0 = 7 A = 6 C$, $h_6 = 6 E = A + 6 B$; complementary gaps $5012 + 4807 = 9819$).
\end{itemize}
\end{remark}

\subsection{Unconditional Paired-Slot Degree Caps ($\le 64, 72, 91, 92$)}\label{subsec:g4s_caps}

We now turn the uniform walk ceilings ($K_{\mathrm{AA}} \le 4$ and $K_{\mathrm{BA}}, K_{\mathrm{AB}}, K_{\mathrm{BB}} \le 3$) into absolute, parameter-free degree counts for the pure slot, the full slot (including exterior singletons and three-component degrees $AB \mid CE \mid UV$), and all three pairings of $\{A, B, C, E\}$. Outside the two-degree alternatives of Proposition~\ref{prop:g4s_dir}(1),(3), every degree in $\mathcal{S}_{AB\mid CE}$ is unwrapped on both $AB$ and $CE$, and by the $3$-line collapse (Lemma~\ref{lem:opp3}, which uses only $B - A = E - C = \delta$ and unwrappedness) all of $\mathcal{S}_{AB\mid CE}$ lies on $c \le 3$ straight step-$\delta$ chains.

\begin{proposition}[Absolute Pure-Slot Cap ($\le 64$ Degrees)]\label{prop:g4s_64}
Under~\eqref{eq:g4s_step}, the paired slot $\mathcal{S}_{AB\mid CE}$ contains at most $64$ pure degrees (including wrapped degrees).
\end{proposition}

\begin{proof}
If $G \nmid \delta$ or an ordinary binary boundary occurs, Proposition~\ref{prop:g4s_dir}(1),(3) gives $|\mathcal{S}_{AB\mid CE}| \le 2$. Otherwise all pure degrees lie on $c \le 3$ straight chains. On any nonempty chain indexed $h_i = h_0 + i\delta$, no missing degree $h_j$ between two pure degrees $h_l < h_j < h_r$ can admit an ordinary-only mixed factorization $h_j = a A + b B + c C + d E$ ($a + b \ge 1, c + d \ge 1$): indeed, writing $L_0 := a + c$ (lower terms) and $U_0 := b + d$ (upper terms), purity of $h_r$ forces $L_0 \le r - j - 1$ (else raising $r - j$ lowers mixes $h_r$) and purity of $h_l$ forces $U_0 \le j - l - 1$ (else lowering $j - l$ uppers mixes $h_l$). Setting $m := j + L_0 \in [j, r - 1]$ and choosing the pair attaining $\max(B, E)$ (say $B \ge E$; the case $E \ge B$ uses $CE$ identically), along the straight chain $h_m = a_m A + b_m B$ has $a_m = a_r + (r - m) \ge 2$ and $b_m = b_l + (m - l) \ge 1 + (j - l) + L_0 \ge U_0 + L_0 + 2$, whereas raising all $L_0$ lower terms of $h_j$ gives $h_m = (a + b) B + (c + d) E \le (L_0 + U_0) B < b_m B < h_m$, contradiction. Hence every run start $h_i$ after the first on a chain has a missing predecessor $h_{i-1}$ containing an exterior generator $g \in \{U, V\}$, which we assign to $h_i$ as its \emph{tag} (an \emph{incidence} is a pair $(h_i, g)$). Write $g'$ for the other exterior generator and choose
\[
Y_i := F - h_i + g = b'_i B + d'_i E + s_i g', \qquad X_i = \alpha_i g + \nu_i g'.
\]
For two starts $i < j$ of tag $g$, $Y_i - (j - i - 1)\delta = Y_j + \delta \notin H$ forces $b'_i + d'_i \le j - i - 2$. Call $h_i$ \emph{exceptional} if $s_i > \nu_i$; then $(\alpha_i + 1) g = W + b'_i B + d'_i E + (s_i - \nu_i) g'$, so no other pure degree anywhere across all $c$ chains can have a larger $g$-coordinate in its dual $X$, giving at most $1$ exceptional start per exterior generator $g \in \{U, V\}$ \emph{globally}. At regular starts ($s_i \le \nu_i$), $X_i - s_i g' = W - g + b'_i B + d'_i E$ forces the pairs $(b'_i, d'_i)$ to form a strict antichain (comparing two comparable pairs inserts $B$ or $E$ into $X_j$, violates the binary period of $\langle U, V \rangle$, or puts $Y_j - g \in H$).

Now suppose $i < j < k$ are starts of the same tag $g$ on one chain, with $i, j$ regular; exchange $AB \leftrightarrow CE$ so $L' := b'_i - b'_j > 0, D' := d'_j - d'_i > 0$. Setting $t := j - i$, we have $t\delta = Y_i - Y_j = L' B - D' E + (s_i - s_j) g'$: if $s_i < s_j$, $L' \le b'_i \le t - 2$ gives $h_i = (h_j - L' B) + D' E + (s_j - s_i) g'$ (violating purity); if $s_i \ge s_j$, $(D' + t) E = L' B + t C + (s_i - s_j) g'$ mixes $h_k$ since $D' + t \le (k - j - 2) + (j - i) = k - i - 2 < k \le d_k$. Thus each tag has at most $2$ regular starts per chain, so across $c \le 3$ chains the total number of pure runs satisfies $R \le 5 c + 2 \le 17$.

Let $R_{\mathrm{B}}$ count pure runs with at least one pure-power stop. By Propositions~\ref{prop:g4s_aa_kill}--\ref{prop:g4s_single_bb}, the number of pure degrees is at most $4(R - R_{\mathrm{B}}) + 3 R_{\mathrm{B}} = 4 R - R_{\mathrm{B}}$. If $R \le 5 c + 1$, this is $\le 20 c + 4 \le 64$. If $R = 5 c + 2$, both global coordinate maxima are exceptional starts; reversing the chain direction ($\delta \mapsto -\delta$, $A \leftrightarrow B, C \leftrightarrow E$) preserves $W$ and the same two dual coordinate maxima, so since the reverse-direction count $R \le 5 c + 2$ must also saturate, both exceptional starts must also be exceptional ends, hence singleton runs of length~$1$ (saving $3$ each against their allowance of $4$). This gives $\le 4(5 c + 2) - 6 = 20 c + 2 \le 62 < 64$.
\end{proof}

\begin{proposition}[Three-Component Structure and Endpoint Length Caps]\label{prop:g4s_triple}
Assume~\eqref{eq:g4s_step} with $G \mid \delta$ and no ordinary binary boundary, and call $h \in \mathcal{S}_{AB\mid CE}$ a \emph{triple degree} if $G_h$ has exact partition $AB \mid CE \mid UV$. Then:
\begin{enumerate}
\item \textup{(No exterior boundary and no $F = f_{UV}$)} No triple degree reaches a binary boundary on $UV$, and $F \ne \operatorname{lcm}(U, V) - U - V$ whenever a triple degree exists (indeed if $F = f_{UV}$, then $|\mathcal{S}_{AB\mid CE}| \le 2$ when $G \mid W$, else every degree of $\mathcal{S}_{AB\mid CE}$ is pure). Consequently, along every maximal contiguous triple run $h_1, \dots, h_L$ ($h_i = u_i U + v_i V$), $(u_i, v_i)$ advances by $(-P, +Q)$ while $(\gamma_i, \eta_i)$ advances by $(+P, -Q)$.
\item \textup{(Short ordinary sums)} On a triple run of length $L \ge 3$, no sum of at most $L - 2$ ordinary generators (or $L - 1$ ordinary generators with both a lower and an upper term) lies in $H + U$ or $H + V$.
\item \textup{(Triple run endpoint lengths)} No maximal triple run has both neighbors in $\mathcal{S}_{AB\mid CE}$. A triple run with two mixed neighbors has $L \le 2$; with one mixed neighbor, $L \le 2$ if the other neighbor lies in $\mathcal{S}_{AB\mid CE}$ or is a single (not common) ordinary power, and $L \le 3$ in all cases (attaining $L = 3$ requires a common ordinary power at the unmixed end). Every direct triple run between two unmixed ordinary powers has $L \le 3$; a triple run at a single ordinary marker extending into $\mathcal{S}_{AB\mid CE}$ has $L \le 4$; and at a common ordinary power has $L \le 5$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Set $U = G u$, $V = G v$, $\delta = G d_0$, $S := \langle u, v \rangle$, $f := u v - u - v$, and $f_{UV} := \operatorname{lcm}(U, V) - U - V = G f$. An exterior binary boundary $h^* = \operatorname{lcm}(U, V) - J + w_0$ ($J \in \{U, V\}, w_0 \in \langle U, V \rangle \setminus \{0\}$) forces $H \cap G\Z = G S$ and $y := F - f_{UV} = 0$ (since $y \pm \delta, y - U, y - V \notin H$), giving $A - w_0 \in H$, contradicting minimal $A$.

Now suppose $F = f_{UV} = G f$. By binary symmetry of $S$, $H \cap G\Z = G S$ (any $G x \in H \setminus G S$ gives $F = G x + G(f - x) \in H$). If a triple degree $h$ exists, then both $h$ and $X_h$ lie in $G S$, so $G \mid W$. Hence the residues of $\{A, B\}$ and $\{C, E\}$ modulo $G$ are opposite units $a, -a \pmod G$, with $G \ge 3$ odd ($G = 1$ contradicts minimal generation and $F$ is odd), and both ordinary words of $h$ have length exactly $G$ (a longer word contains a proper block of $G$ terms, divisible by $G$, hence in $G S$, mixing components). Exchanging pairs so $C > A$, write $h = G A + b\delta = G C + k\delta$ with $1 \le k < b \le G - 1$, and set $r := (A + C)/G$. Since $A + C$, $W = A + E = B + C$, and $B + E$ all lie in $H \cap G\Z = G S$, all three numbers $r, r + d_0, r + 2 d_0$ lie in $S$; likewise $h + \delta = (G - k - 1) C + (k + 1) E \in H \cap G\Z = G S$ puts $h/G + d_0 \in S$. Choose $w \in \{u, v\}$ with $(h/G + d_0) - w \in S$ (i.e.\ $h + \delta - G w \in H$). Because $C$ and $G w$ lie in separate components of $G_h$, the reflection $F - h + C + G w$ lies in $H$, and excludes both $C$ and $E$ (via $h - G w \in H$ and $h + \delta - G w \in H$). Modulo $G$, its $AB$-word length is congruent to $G - 1 \pmod G$; replacing full $G$-blocks of $AB$-terms by elements of $G S$ leaves $G - 1$ terms from $\{A, B\}$ (say $j$ copies of $B$ and $G - 1 - j$ copies of $A$, with $0 \le j \le G - 1$) plus an element of $G S$ equal to
\[
F - h + C + G w - \bigl((G - 1) A + j\delta\bigr) \;=\; G\Bigl(f - \bigl[(G - 1) r + (k + j) d_0 - w\bigr]\Bigr).
\]
By binary symmetry of $S$, $(G - 1) r + (k + j) d_0 - w \notin S$. For any decomposition $k + j = \sum_{m=1}^{G-1} \ell_m$ with digits $\ell_m \in \{0, 1, 2\}$ and any digit $\ell$ occurring in it, $r + \ell d_0 - w \notin S$ (else adding the remaining $G - 2$ summands $r + \ell_m d_0 \in S$ puts $(G - 1) r + (k + j) d_0 - w \in S$). Since $1 \le k + j \le (G - 2) + (G - 1) = 2(G - 1) - 1$: if $k + j < G - 1$, taking $(k + j)$ ones and $(G - 1 - k - j)$ zeros excludes $w$ from both $r$ and $r + d_0$; if $k + j > G - 1$, taking $(k + j - G + 1)$ twos and $(2 G - 2 - k - j)$ ones excludes $w$ from both $r + d_0$ and $r + 2 d_0$; and if $k + j = G - 1$ (where $G - 1 \ge 2$), taking all ones excludes $w$ from $r + d_0$ while replacing two ones by $(0, 2)$ excludes $w$ from $r$ (and $r + 2 d_0$). In every case, two consecutive summands $r + \ell d_0, r + (\ell + 1) d_0$ must both be multiples of the other generator $w' \in \{u, v\} \setminus \{w\}$, putting $d_0 \in S$ and $\delta = G d_0 \in \langle U, V \rangle$, contradicting minimal $B = A + \delta$. Thus no triple degree exists when $F = f_{UV}$. Moreover, every $h \in \mathcal{S}_{AB\mid CE}$ satisfies $X_h \in G S \implies h \equiv W \pmod G$: if $G \mid W$, then $h \in H \cap G\Z = G S$ carries an exterior vertex, which (without triple degrees) must be an isolated singleton $U$ or $V$, giving $|\mathcal{S}_{AB\mid CE}| \le 2$; if $G \nmid W$, then $G \nmid h$, so no exterior vertex can occur and every degree of $\mathcal{S}_{AB\mid CE}$ is pure. Finally, the only alternative exterior step $(+\bar{P}, -\bar{Q})$ along a triple run would force $u_h \ge \bar{P}$ and $v_h \ge \bar{Q}$, giving $F + V = n' U$ and $F + U = n V$, hence $F = f_{UV}$, now excluded.

(2)~For each interior index $2 \le i \le L - 1$, the missing $C U$ edge at $h_{i-1}$ puts $A$ in $X_i + U = F - h_{i-1} + A + C + U$; excluding $C, E, U$ and $Q V$ gives a reflected factorization $X_i + U = \alpha A + \beta B + r V$ with $\alpha \ge 1$ and $0 \le r < Q$. Its ordinary part $\alpha A + \beta B$ has an exterior representation (as $\gamma_i \ge P, \eta_i \ge Q$) and therefore has length $\alpha + \beta \ge L + 1$ (any shorter word fits inside the $AB$-word at $h_{\max(1, \beta)}$ leaving an ordinary term, contradicting isolation). Symmetrically, $X_i + V = \alpha' A + \beta' B + r' U$ has $\beta' \ge 1$, $0 \le r' < P$, and $\alpha' + \beta' \ge L + 1$. For any stated short ordinary word $T$ of length $s$ with $k$ upper terms, choosing $2 \le i \le L - 1$ with $i \ge k + 1$ and $L + 1 - i \ge s + 1 - k$ and combining the reflected $AB$-word with the $CE$-word of $h_i$ allows subtracting $W + T$ from $F + W + g$ ($g \in \{U, V\}$), making $T - g$ a gap. At $L = 3$ the word $A + C$ is covered as well: take $i = 2$ (so $c_2 \ge 2$) and remove $W + A + C$ from the two words as $A + B + 2C$ if $\beta \ge 1$, and as $2A + C + E$ if $\beta = 0$ (then $\alpha \ge 4$); the mirrored word is treated in the same way.

(3)~If both neighbors $h_0, h_{L+1}$ lie in $\mathcal{S}_{AB\mid CE}$, then maximality forces $v_1 \le Q, u_L \le P$ while $\gamma_1 \ge P, \eta_L \ge Q$, so $X_1 - h_L \in H$ whereas its complement $(h_1 - A) + (h_L - E) \in H$, impossible. For $L \ge 3$ and $1 \le i, j \le L$ one cannot have both $u_i > \gamma_j$ and $v_i > \eta_j$: put $R := h_i - X_j$, which then contains $U$ and $V$; if $2 \le j \le L - 1$, then $h_i = (X_j + U) + (R - U)$ puts $A$ and $V$ in one factorization, if $j = 1$, then $h_i = (X_2 + U) + \delta + (R - U)$ and raising an $A$ to $B$ puts $B$ and $V$ together, and if $j = L$, then $h_i = (X_{L-1} + V) - \delta + (R - V)$ and lowering a $B$ to $A$ puts $A$ and $U$ together, each giving a cross-edge in $G_{h_i}$. At a mixed neighbor ($L \ge 3$), any mixed factorization at $h_0$ has the form $y_B B + y_E E + r_U U + y_V V$ ($r_U < P$), and at $h_{L+1}$ has the form $x_A A + x_C C + x_U U + s_V V$ ($s_V < Q$). One-step ordinary caps (Proposition~\ref{prop:g4s_dir}(4), whose proof uses no purity and applies equally to triple degrees) give $y_B \le b_1, y_E \le d_1, x_A \le a_L, x_C \le c_L$, and exterior caps give $y_V \le v_1$ and $x_U \le u_L$ (if $y_V > v_1$, then $F - (h_1 - (v_1 + 1) V) = z U$ with $z < P$ represents $A + C - U$, contradicting the reflected gap $W - \delta - U$ from~(2); the same cap excludes $V$ from an unmixed lower neighbor $h_0$ since if $V$ were a vertex of $h_0$ it would be isolated, $h_0 = y V$ with $y \le v_1$, giving $\delta = h_1 - y V \in H$, and symmetrically excludes $U$ from $h_{L+1}$ in an extending run). Subtracting the mixed neighbor from $h_{L-1} + h_L = h_{L-2} + h_{L+1}$ (resp.\ $h_1 + h_2 = h_0 + h_3$) gives $u_L \ge x_U > \gamma_{L-2}$ at $h_{L+1}$ (if $x_U \le \gamma_{L-2}$, then $X_{L-2} - x_U U - s_V V \in H$ since $\eta_{L-2} \ge 2 Q > s_V$, while $h_{L-2} + h_{L+1} - A - E - x_A A - x_C C = (a_L - x_A) A + (b_L - 1) B + (c_L - x_C) C + (d_L - 1) E \in H$, putting $F \in H$) and symmetrically $v_1 \ge y_V > \eta_3$ at $h_0$; together these give $u_1 > \gamma_3$ and $v_1 > \eta_3$, contradicting $u_i > \gamma_j \implies v_i \le \eta_j$, so two mixed neighbors force $L \le 2$.

With one mixed upper neighbor $h_{L+1} = x_A A + x_C C + x_U U + s_V V$ and a lower neighbor $h_0 \in \mathcal{S}_{AB\mid CE}$, the witness $Z' := F - h_0 + V = \alpha' A + \lambda' C + t' U$ ($t' < P$) substitutes into $F = h_0 + Z' - V = h_1 + h_L - h_{L+1} + Z' - V$ (using $h_L = u_L U + v_L V$ with $u_L \ge x_U, v_L \ge Q > s_V$ and $h_1 = c_1 C + d_1 E$ resp.\ $a_1 A + b_1 B$ with $c_1 > c_L \ge x_C, a_1 > a_L \ge x_A$) to force $\alpha' < x_A$ and $\lambda' < x_C$ (in particular $x_A, x_C \ge 1$). Since $X_1 + V = (\alpha' + 1) A + (\lambda' + 1) C + t' U$, substituting $(\alpha' + 1) A + (\lambda' + 1) C = \gamma_1 U + (\eta_1 + 1) V - t' U$ into $h_L = h_{L+1} - \delta$ yields $h_L = (x_A - \alpha' - 1) A + (x_C - \lambda' - 1) C + (x_U + \gamma_1 - t' + P) U + (\eta_1 + 1 + s_V - Q) V$; both exterior coefficients are positive and the triple degree $h_L$ has no ordinary--exterior edge, so $x_A = \alpha' + 1, x_C = \lambda' + 1$, and uniqueness of $h_L = u_L U + v_L V$ gives $u_L = x_U + \gamma_1 - t' + P > \gamma_{L-1}$ (as $x_U > \gamma_{L-2}$ and $\gamma_1 \ge P > t'$; hence $u_{L-1} = u_L + P > \gamma_L$) and $v_L = \eta_1 + 1 + s_V - Q$, whence $\eta_L = v_1 + Q - 1 - s_V < v_1 + (L - 2) Q = v_{L-1}$ for $L \ge 3$, contradicting $u_i > \gamma_j \implies v_i \le \eta_j$ and forcing $L \le 2$.

At a lower unmixed ordinary marker (say $b_1 = 1$), the witness $Z_{\mathrm{lo}} := F - h_0 + B = a A + c C + w U + r V$ ($0 \le r < Q$, $w \le \gamma_1$, $a = 0$ at a single power) substitutes into $F = (h_1 - B) + h_L - h_{L+1} + Z_{\mathrm{lo}}$ with $h_1 - B = a_1 A$ and $h_L = u_L U + v_L V$ to force $c < x_C \le c_L < c_1$; at a single power ($d_1 \ge 2$), the argument of Proposition~\ref{prop:g4s_comm_prop}(1) (whose first assertions use only that $h_0$ is unmixed, $X_1$ is unwrapped, and $\eta_1 \ge 2 Q$---neither purity nor $K \ge 4$) gives $c \ge c_1$, contradiction, so $L \le 2$. At a common power ($b_1 = d_1 = 1$), writing $h_1 - B = (c_1 C + E) - B = (c_1 + 1) C - A$ in the same identity forces $a - 1 < x_A$, i.e.\ $a \le x_A$; substituting $a A + (c + 1) C = X_1 + \delta - w U - r V$ into $h_L = h_{L+1} - \delta$ then yields $h_L = (x_A - a) A + (x_C - c - 1) C + (x_U + \gamma_1 - w) U + (\eta_1 + s_V - r) V$, so again $u_L = x_U + \gamma_1 - w \ge x_U > \gamma_{L-2}$ (hence $u_{L-2} > \gamma_L$ for $L \ge 4$) and $v_L = \eta_1 + s_V - r$ (hence $\eta_L = v_1 + r - s_V$). For $L \ge 4$, $u_{L-2} > \gamma_L \implies v_{L-2} \le \eta_L$ gives $(L - 3) Q \le r - s_V < Q$, forcing $L \le 3$.

Finally, consider a triple run with two unmixed neighbors ($L \ge 4$), oriented so $h_0$ is an ordinary power, and extend it in $\mathcal{S}_{AB\mid CE}$ to $h_K$ ($K \ge L$).
\begin{itemize}
\item \emph{Direct run ($K = L$):} If either end is exterior-free, orient it at $h_0$: the two-power (\textup{BB}) arguments of Propositions~\ref{prop:g4s_comm_prop}--\ref{prop:g4s_single_bb} transfer directly in the common-power, proportional, and index-one cases (these two-power arguments use the walk only through $h_0$, $h_{K+1}$, the duals $X_i$, and unwrappedness, never through $F - h_i + U \in H$ or $F - h_i + V \in H$ with $1 \le i \le K$; the common-power argument needs no exterior-free end, and signed reversal $A \leftrightarrow B$, $C \leftrightarrow E$, $U \leftrightarrow V$, $P \leftrightarrow Q$ preserves $\delta = Q V - P U$). For two nonproportional single powers at $I \ge 2$ with $h_0$ exterior-free, recall from Proposition~\ref{prop:g4s_lattice}(2) and Proposition~\ref{prop:g4s_single_bb} (Cases~1--2) the class $j \in [1, I - 1]$, the same-pair $\bar{R}_0$-denominator $d_a \ge 2$, the normalized exterior sums $c_0 := w/P + r/Q$ and $c_1^* := r'/P + s/Q$, and the saturated lower-complement lifts ($t_U = j/I, f_U = -1/I$ on $F - h_0 + U$ and $t_V = (I - j)/I, f_V = 1/I$ on $F - h_0 + V$, with saturation equations~\eqref{eq:g4s_bb_sat}); let $-a_U, -a_V$ be the $\bar{R}_0$-coefficients of $F - h_0 + U$ and $F - h_0 + V$ normalized to $0 \le X < M$. For any triple index $1 \le i \le K$ (in particular $i = 1$), lowering $i$ times reaches the triple degree $h_i$, so both normalized valid factorizations satisfy $0 \le X_U, X_V < M$, $Y_U, Y_V \ge 0$, and $0 \le \xi_U, \xi_V \le i - 1 \le K - 1$. Summing the two normalized expressions (where $t_U + t_V = 1$, $f_U + f_V = 0$, $a_U + a_V \in \Z$) gives $\xi_U + \xi_V = (a_U + a_V) m + K + u \le 2 K - 2$ (forcing $a_U + a_V \le -1$, since $u \ge K$) and $X_U + X_V \le 2 M - 2$ (forcing $a_U + a_V \ge -1$, since $X_U + X_V = u - 1 - (a_U + a_V) M$ with $u \ge 4$ on opposite pairs, and $a_U, a_V \in (-1, 0)$ by $d_a \ge 2$ on same-pair powers), hence $a_U + a_V = -1$. On same-pair powers, $u \ge K + m$ then gives $\xi_U + \xi_V = K + u - m \ge 2 K > 2(i - 1)$, impossible. On opposite-pair powers, $X_U + X_V = u - 1 + M \le 2 M - 2$, $Y_U + Y_V = v - 1 - N \ge 0$, and $\xi_U + \xi_V = K + u - m \ge 0$ immediately force $u < M$, $v > N$, and $m \le K + u$. Writing the entirely ordinary degree $T := h_0 - B + (r + 1) V$ (with upper ordinary count $\xi$) via $-a \bar{R}_0 + t \bar{R}_1 - z \bar{R}_2$ ($I a, I t, z \in \Z$, $D' := c_1^* - c_0 \ne 0$, $\rho_{\mathrm{ext}} := (r + 1)/Q < 1/j$) gives $X = (1 - a) M - 1 + t(u + 1)$, $Y = a N - (t + z)(v + 1)$, $\xi = a m + \xi^*$, $\xi^* = -1 + t(K + u + 2) + z + f$, and $z(\mu - c_0) = -t D' - \rho_{\mathrm{ext}}$ with $f = (r + 1 + t(s - r) + z S_1)/Q = (-t(r' - w) - z G_1)/P$: at $z = 0$, $|t| \ge 1$ violates $\xi \ge 0$ (if $t < 0$, forcing $a < 1, \xi^* < -(K + u)$) or $X + Y - \xi \ge 0$ (if $t > 0$, forcing $a > 1, \xi^* > t(u + 1)$), while $0 < |t| = k/I < 1$ with shift character $\pm\nu/I$ ($1 \le \nu < I$, as in Proposition~\ref{prop:g4s_single_bb} Case~2) contradicts $k \equiv \pm\nu(I - j) \pmod I$ via~\eqref{eq:g4s_bb_sat}; at $z \ge 1$, $|t| > z$ gives the same $\xi < 0$ / $X + Y - \xi < 0$ failure; and at $z < 0$ (putting $n_1 := -z \ge 1$), $|D'| < 1/j + 1/(I - j)$ forces $t - n_1 \ge 1$ (if $D' > 0$, giving $a > 1, X + Y - \xi < 0$) or $-t \ge 1$ (if $D' < 0$, giving $a < 1, \xi < 0$).

When both ends carry exterior words (assuming a single power at the chosen end, as the common-power case is already handled above), $v_1 \ge Q$ and $u_1 \ge K P$. Consider the three five-coordinate rows $R_0 = (M, -N, 0, 0, -m)$, $R_C = (0, N, -u_1, -v_1, m + 1)$, and $R_2 = (0, v + 1, -(\gamma_1 - w), -(\eta_1 - r), -1)$ with projected rows $\bar{R}_0, \bar{R}_C, \bar{R}_2 \in \mathcal{L}$ (choosing an independent end, which exists since dependence at the lower end gives $\gamma_1 > \lambda u_1$ and $\eta_1 < \lambda v_1$ with $\lambda > 0$, whereas dependence at the upper end gives $\eta_K > \lambda' v_K$ and $\gamma_K < \lambda' u_K$, and $\gamma_K \ge \gamma_1, u_K \le u_1, \eta_1 \ge \eta_K, v_K \ge v_1$ would force both $\lambda < \lambda'$ and $\lambda' < \lambda$). We close this case in three steps:
\begin{enumerate}
\item[\textup{(i)}] \emph{Cyclicity of the quotient:} No nonzero class $-a \bar{R}_0 - s_C \bar{R}_C \in \mathcal{L}$ ($\theta = 0$) can occur: by primitivity of $\bar{R}_0$ (Proposition~\ref{prop:g4s_lattice}(1)), $s_C \notin \Z$, so scaling in the quotient puts $s_C \in [1/3, 2/3]$. If $a \in \Z$ (take $a = 0$), setting $\xi := \lceil s_C(m + 1) \rceil \in [s_C(m + 1) - s_C v_1/Q,\; s_C(m + 1) + s_C u_1/P]$ (since $s_C u_1/P \ge 4/3 > 1$) gives $(s_C N - \xi) C + \xi E = u' U + v' V$ ($u', v' \ge 0$, $u' + v' \ge 1$) with $s_C N - \xi = \lfloor s_C c_1 \rfloor < c_1$ and $\xi \le d_1$, mixing $h_1 = c_1 C + d_1 E$. If $a \in (0, 1)$, reflecting $(a, s_C) \mapsto (1 - a, 1 - s_C)$ if needed gives $0 < s_C \le a < 1$; setting $\tau_0 := (a - s_C) m - s_C$, the interval $[\tau_0 - s_C u_1/P,\; \tau_0 + s_C v_1/Q]$ has width $s_C(u_1/P + v_1/Q) \ge (K + 1)/3 > 1$, right endpoint $(a - s_C) m + s_C(v_1/Q - 1) \ge (a - s_C) m \ge 0$, and left endpoint $< (a - s_C) m \le (a - s_C) N$, so its intersection with $[0, (a - s_C) N]$ contains an integer $\xi$ (taking $\xi = 0$ if $a = s_C$), yielding $(a M) A = ((a - s_C) N - \xi) C + \xi E + u' U + v' V$ ($u', v' \ge 0$, $u' + v' \ge 1$) with $1 \le a M \le a_1$, which mixes $h_1$. Hence $\theta \bmod 1$ embeds the finite quotient $\mathcal{L}/(\Z \bar{R}_0 + \Z \bar{R}_C + \Z \bar{R}_2)$ injectively into $\mathbb{R}/\Z$, making it cyclic of order $q_\theta$.
\item[\textup{(ii)}] \emph{Integrality of the $\bar{R}_0$-coefficient:} Suppose the cyclic quotient contains a class $-a \bar{R}_0 - s_C \bar{R}_C - \theta \bar{R}_2 \in \mathcal{L}$ with nonintegral $a \in (0, 1)$ (so $\theta \notin \Z$, $q_\theta \ge 2$). If $q_\theta \ne 4$ (or if $q_\theta = 4$ and $2 a \notin \Z$), select a multiple with $a \in (0, 1)$ and $\theta \in [1/3, 2/3]$, reflecting $(a, s_C, \theta) \mapsto (1 - a, 1 - s_C, 1 - \theta)$ if $s_C > a$ so $0 \le s_C \le a < 1$. If $q_\theta = 4$ and $a = 1/2$, then $4 s_C \in \Z$: choose the generator with $\theta = 3/4$ if $s_C \in \{0, 1/2\}$ (keeping $0 \le s_C \le a = 1/2$), or the generator with $s_C = 1/4 < a = 1/2$ (having $\theta \in \{1/4, 3/4\}$). Adding $-a R_0 - s_C R_C - \theta R_2$ to $F_0$ yields nonnegative integers $X = (1 - a) M - 1$, $Y = (1 - \theta) v - \theta + (a - s_C) N$, shift $\sigma_* = -1 + (a - s_C) m - s_C + \theta$, and exterior counts $e_0 = (1 - \theta) w + s_C u_1 + \theta\gamma_1$, $f_0 = (1 - \theta) r + s_C v_1 + \theta\eta_1$. In every case the closed interval $[\sigma_* - e_0/P,\; \sigma_* + f_0/Q]$ satisfies
\begin{align*}
e_0/P + f_0/Q &\;\ge\; \theta(K - 1) + s_C(K + 1) \;\ge\; 1,\\
\sigma_* + f_0/Q &\;\ge\; -1 + (a - s_C) m + s_C(v_1/Q - 1) + \theta K \;>\; 0,
\end{align*}
(even at $q_\theta = 4, s_C = \theta = 1/4, a = 1/2, K = 4$, where $e_0/P + f_0/Q \ge 3/4 + 5/4 = 2$ and $(a - s_C) m \ge 1/4$ gives $\sigma_* + f_0/Q \ge 1/4 > 0$), while $X + Y - \sigma_* \ge (1 - a) M + (a - s_C)(N - m) + (1 - \theta) v - 2 > 0$ for $K \ge 4$. Picking an integer in $[\sigma_* - e_0/P,\; \sigma_* + f_0/Q] \cap [0, X + Y]$ yields $F \in H$, contradiction.
\item[\textup{(iii)}] \emph{Divisibility and closure:} Thus every integral relation has integral $\bar{R}_0$-coefficient and hence $A$-coordinate divisible by $M$ (as $R_0, R_C, R_2$ have $A$-coordinate in $M\Z$), forcing $M \mid \gcd(C, U, V)$. Finally, $F - \gamma_K U + V$ excludes $B$ and $E$ (since $\gamma_K U + B - V = A + (\gamma_K - P) U + (Q - 1) V \in H$ and symmetrically for $E$), forcing $F - \gamma_K U + V = (M - 1) A + R$ ($R \in H$) by residue modulo $M$, which gives $Z_{\mathrm{lo}} = R + (\gamma_K - P) U + (Q - 1) V$ with $U$-count $> w \le \gamma_1$, contradicting uniqueness of $Z_{\mathrm{lo}}$. Thus $L \le 3$.
\end{enumerate}
\item \emph{Extending run ($K \ge L + 1$):} At $h_{L+1}$, $h_{L+1} - U \notin H$. If $h_{K+1}$ is an exterior-free power, the direct-run argument gives $K \le 3 \implies L \le 2$. Otherwise $U$ returns at some first $h_{L+1+k}$ ($k \le 5$, or $k \le 4$ if $h_{L+1}$ is pure, since intervening degrees are pure and capped at $4$). Then $Y := F - h_{L+1} + U = a B + c E + t V$ ($t < Q, a + c \le k - 1$) yields an all-upper ordinary word $T := (a + 1) B + (c + 1) E$ of length $n \le k + 1$ with an exterior representation. When $h_{L+1}$ is pure, $T = Y + B + E - t V = X_L + U - t V = (\gamma_L + 1) U + (\eta_L - t) V$ has $\eta_L - t \ge Q - t \ge 1$, so $T - V \in H$. At the interior index $i = L - 1$, combining the $V$-reflection $X_{L-1} + V = \alpha' A + \beta' B + r' U$ ($\beta' \ge 1$, $\alpha' + \beta' \ge L + 1$) from the proof of~(2) with the $CE$-word of $h_{L-1}$ ($c_{L-1} \ge 3$, $d_{L-1} = d_1 + L - 2$, total upper count $\beta' + d_{L-1} \ge L + d_1 - 1$) allows subtracting $W + T$ (total upper count $n + 1$, shifting $\delta$ via $A + E = B + C$) from $F + W + V$ to make $T - V$ a gap whenever $n + 1 \le L + d_1 - 1$ and $n \le L + 1$; this forces $L \le n \le 5$ at a common lower power ($d_1 = 1$) and $L \le n - 1 \le 4$ at a single lower power ($d_1 \ge 2$). When $h_{L+1}$ has exterior singleton $V$, all three degrees $h_{L-1}, h_L, h_{L+1}$ contain $V$, so the reflection $X_L + V = \alpha' A + \beta' B + r' U$ ($\beta' \ge 1, \alpha' + \beta' \ge L + 1$) is available at $i = L$ itself; combining with the $CE$-word of $h_L$ makes $T - V$ a gap whenever $n \le L + 1$ (single lower power) or $n \le L$ (common lower power), again yielding $L \le 4$ and $L \le 5$ respectively. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general_4sum}]
Part~(1) combines Propositions~\ref{prop:g4s_dir}(4) (for \textup{C}-stops), \ref{prop:g4s_aa_kill}, \ref{prop:g4s_comm_prop}, \ref{prop:g4s_single_ba}, and~\ref{prop:g4s_single_bb} (if $h_0$ or $h_{K+1}$ is itself a pure wrapped degree in $\mathcal{S}_{AB\mid CE}$, then $|\mathcal{S}_{AB\mid CE}| \le 2$ by Proposition~\ref{prop:g4s_dir}(3), so $K \le 1$ automatically), and the pure-slot bound $\le 64$ of Part~(2) is Proposition~\ref{prop:g4s_64}. It remains to prove the full-slot bound ($\le 72$), two-pairing bound ($\le 91$), and three-pairing bound ($\le 92$).

Outside the two-degree alternatives of Proposition~\ref{prop:g4s_dir}(1),(3), every degree in $\mathcal{S}_{AB\mid CE}$ falls into one of three disjoint classes: \emph{pure} ($V_h = \{A, B, C, E\}$), \emph{triple} (exact partition $AB \mid CE \mid UV$), or an \emph{exterior singleton} ($AB \mid CE \mid \{U\}$ or $AB \mid CE \mid \{V\}$, at most one per exterior generator). (No degree has both $U$ and $V$ as singletons: it would equal $\operatorname{lcm}(U, V)$, excluded by the exterior binary boundary argument of Proposition~\ref{prop:g4s_triple}(1).) Let $c \le 3$ be the number of full occupied straight chains in $\mathcal{S}_{AB\mid CE}$, let $c_p \le c$ be the number of those chains containing at least one pure degree, and let $f \in [0, 2 c]$ be the number of the $2 c$ directed first full-chain positions that are pure. Write $R_p$ for the number of maximal pure runs, $N_p$ for the number of pure degrees, $N_t$ for the number of triple degrees, $k \in \{0, 1, 2\}$ for the number of exterior singletons, and $D_{\mathrm{run}} := \sum (L - 2)_+$ for the excess over all maximal triple runs. To bound $N_p + N_t + k$, we assign each run endpoint a \emph{tag} (a missing exterior generator $g \in \{U, V\}$, or a pair $(g, \tau)$ for an outside triple endpoint), count the resulting directed \emph{incidences} (endpoint--tag pairs, splitting into \emph{regular} incidences bounded per chain or globally, and \emph{exceptional} incidences attaining the global dual coordinate maximum on $U$ or $V$), and \emph{allocate} (charge) every degree to the endpoints of its run so that the intermediate cross-terms $2 f$ and $2 m$ cancel upon summing. In the summary table below (formalized in the next two paragraphs), $m$ counts inside ends of maximal triple runs, $e_m$ (resp.\ $e_t$) counts distinct exceptional degrees on the pure-plus-inside list (resp.\ outside triple tags), $I_m$ counts pure singletons exceptional in both directions, and $e_{\mathrm{tot}} := e_m + e_t$:
\begin{center}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Degree class} & \textbf{Counted by} & \textbf{General-case bound ($c \le 3$)} \\
\midrule
Pure degrees ($N_p$) & $4 R_p - 3 I_m$ via directed pure + inside tags & $\le 16 c + 2 f + 2 e_m - I_m - 2 m$ \\
Triple degrees ($N_t$) & $2$/inside end, $2$/non-pure chain end, $1$/outside tag & $\le 2 m + 2(2 c - f) + 8 + e_t$ \\
Exterior singletons ($k$) & at most $1$ each for $U, V$; disjoint from $e_{\mathrm{tot}}$ & $k \le 2 - e_{\mathrm{tot}}$ \\
\midrule
\textbf{Full slot $|\mathcal{S}_{AB\mid CE}|$} & $N_p + N_t + k$ ($2 f, 2 m$ cancel; $e_{\mathrm{tot}} = e_m + e_t$) & $\le 20 c + 8 + 2 e_{\mathrm{tot}} + k \le 72 - k \le 72$ \\
\bottomrule
\end{tabular}
\end{center}
\noindent By Proposition~\ref{prop:g4s_triple}(3), every triple run of length $L \ge 3$ consumes at least one of the four unique count-one ordinary markers ($b_1 = 1$, $d_1 = 1$, $a_L = 1$, or $c_L = 1$): a mixed-neighbor run has $L = 3$ (excess $1$), a direct two-power run has $L \le 3$ (excess $\le 1$ using two markers), a single-power extension has $L \le 4$ (excess $\le 2$ using one marker), and a common-power extension has $L \le 5$ (excess $\le 3$ using two markers). Allowing excess at most $2$ per marker yields $D_{\mathrm{run}} \le 8$.

If a common ordinary power occurs at a triple endpoint, then $b = d$ on all paired degrees and every degree lies on a single chain ($c = 1$, so $c_p \le 1$; indeed, $(a_1 + 1) A = (c_1 + 1) C$ forces $a' \le a_1, c' \le c_1$ on every paired degree by isolation, hence same orientation with $h_1$ and $b = d$ by Lemma~\ref{lem:walklock}); if a triple run has ordinary markers at both ends, then no paired degree can lie before or after it on its chain, so that chain contains zero pure degrees and $c_p \le c - 1 \le 2$. In either chain-saving case, let $e_p$ count the distinct exceptional pure degrees across both directions, let $I_p$ count those exceptional in both directions (pure singleton runs), and let $e_t$ count the distinct exceptional assigned triple degrees (disjoint from pure exceptions, so $e_{\mathrm{tot}} := e_p + e_t \le 2$). Counting pure runs ($2 R_p \le 8 c_p + f + e_p + I_p$, whence $N_p \le 4 R_p - 3 I_p \le 16 c_p + 2 f + 2 e_p - I_p$) and triple runs ($\le 2 c - f + 8 + e_t$, since by Proposition~\ref{prop:g4s_triple}(3) every maximal triple run has an outside end and the outside-end tag bound proved below gives $\le 8 + e_t$ non-free tags, whence $N_t \le 2(2 c - f + 8 + e_t) + D_{\mathrm{run}}$) separately and adding cancels $2 f$ and gives $N_p + N_t \le 16 c_p + 4 c + 16 + D_{\mathrm{run}} + 2 e_{\mathrm{tot}} \le 68 + 2 e_{\mathrm{tot}}$ (since $c_p \le 2$ gives $16 c_p + 4 c + 16 + D_{\mathrm{run}} \le 32 + 12 + 16 + 8 = 68$).

Assume henceforth that neither chain reduction occurs. Then every triple run of length $\ge 3$ has at most one \emph{inside} end (neighbor still in $\mathcal{S}_{AB\mid CE}$, by Proposition~\ref{prop:g4s_triple}(3)) and has $L \le 4$ with an ordinary marker at its outside end (which is necessarily the first full-chain position facing that end, since a count-one marker precludes any paired degree beyond it), while every triple run with two outside ends has $L \le 2$. Let $m$ count all inside ends of maximal triple runs. At each inside end, tag its neighbor $h \in \mathcal{S}_{AB\mid CE}$ in the direction entering $h$: if $h$ is pure, give it both tags $U, V$ (adding one extra incidence; at most one of the two tags can be exceptional because the adjacent triple degree in $\mathcal{S}_{AB\mid CE}$ strictly dominates the opposite exterior coordinate by Proposition~\ref{prop:g4s_dir}(2)); if $h$ has an exterior singleton, give it the tag of the missing exterior generator (both cannot be singletons by Proposition~\ref{prop:g4s_triple}(1)). Every added tag satisfies the witness bounds of Proposition~\ref{prop:g4s_64}, so the enlarged pure-plus-inside list still has at most $4 c$ regular incidences in each direction. Moreover, any exterior singleton $h$ tagged in both directions has $h - \delta, h, h + \delta \in \mathcal{S}_{AB\mid CE}$, so Proposition~\ref{prop:g4s_dir}(2) gives $\gamma_h \ge P, \eta_h \ge Q$, whereas $Y_h = F - h + g$ satisfies $Y_h - g, Y_h \pm \delta \notin H$, forcing $Y_h = s g'$ with $s < Q$ (if $g = U$) or $s < P$ (if $g = V$), hence $s \le \eta_h$ (resp.\ $\gamma_h$), so $h$ is automatically regular (non-exceptional). Writing $e_m$ for distinct exceptional degrees on this enlarged list and $I_m$ for those exceptional in both directions (pure singletons), we obtain
\[
2 R_p + m \;\le\; 8 c + f + e_m + I_m, \qquad N_p \;\le\; 4 R_p - 3 I_m \;\le\; 16 c + 2 f + 2 e_m - I_m - 2 m.
\]
For the triple degrees $N_t$, allocate $2$ terms to each of the $m$ inside ends. A triple run with an inside end needs additional terms only when its outside end is a single ordinary marker (length $L \le 4$), and that marker is one of the $2 c - f$ non-pure directed first full-chain positions; allocating up to $2$ terms to each of these $2 c - f$ free outside positions absorbs all such $L \le 4$ extensions (as well as any free $L \le 2$ run starting at a first full-chain position). Every remaining triple run has two outside ends and $L \le 2$, so we allocate $1$ term to each non-free outside end (picking one end for $L = 1$ to avoid double charging). At a non-free end there is a further degree of $\mathcal{S}_{AB\mid CE}$ beyond the neighbor on the same chain. The first argument in the proof of Proposition~\ref{prop:g4s_64} uses only that the two outer degrees carry both ordinary components, so the neighbor has no ordinary-only mixed factorization; since it lies outside $\mathcal{S}_{AB\mid CE}$, it mixes an exterior generator $g$ with an upper term $\tau \in \{B, E\}$ (in the chosen direction). Every non-free outside triple tag $(g, \tau)$ (where $h - g \in H$) uses the shifted witness $Y'_h := F - h + g + \tau \in H$, which excludes $g$ and the entire ordinary pair of $\tau$ (since $h - \tau \in H$ and $h - g \in H$), collapsing its ordinary part onto the single remaining upper axis ($d' E + s g'$ when $\tau = B$, or $b' B + s g'$ when $\tau = E$). Writing $X_h = \alpha g + \nu g'$, call the tag \emph{regular} if $s \le \nu$; otherwise $(\alpha + 1) g = C + d' E + (s - \nu) g'$ (if $\tau = B$) or $A + b' B + (s - \nu) g'$ (if $\tau = E$), so $h$ attains the global maximum of the $g$-coordinate. By strict incomparability of duals, at most $1$ regular incidence per $(g, \tau)$ per direction occurs globally across all chains (giving $8$ regular charges total) plus $e_t$ distinct exceptional triple degrees:
\[
N_t \;\le\; 2 m + 2(2 c - f) + 8 + e_t.
\]
Adding cancels both $2 m$ and $2 f$ and gives $N_p + N_t \le 20 c + 8 + 2 e_m + e_t \le 68 + 2 e_{\mathrm{tot}}$, where $e_{\mathrm{tot}} := e_m + e_t$ counts distinct global coordinate maxima across both lists.

Now let $k \in \{0, 1, 2\}$ be the number of exterior generators occurring as singleton components in $\mathcal{S}_{AB\mid CE}$ (each occurs at most once). If $g \in \{U, V\}$ is an exterior singleton at $h_* = n g$, then every dual $X_h$ has $g$-coordinate $\alpha < n$; an exceptional tag for $g$ expresses $(\alpha + 1) g$ using both an ordinary term and $g'$, which either connects $g$ to an ordinary vertex (if $\alpha + 1 < n$) or connects $g'$ to an ordinary vertex (if $\alpha + 1 = n$) at $h_*$, contradicting ordinary-pair isolation. Hence singletons and exceptional tags use disjoint exterior labels: $e_{\mathrm{tot}} \le 2 - k$, giving
\[
|\mathcal{S}_{AB\mid CE}| \;\le\; 68 + 2(2 - k) + k \;=\; 72 - k \;\le\; 72.
\]
Finally, compare $\mathcal{S}_1 := \mathcal{S}_{AB\mid CE}$ (step $\delta$) and $\mathcal{S}_2 := \mathcal{S}_{AC\mid BE}$ (step $\delta' := |C - A| = |E - B|$). If $G \nmid \delta$ or $G \nmid \delta'$ (or either pairing has an ordinary binary boundary), Proposition~\ref{prop:g4s_dir}(1),(3) bounds that pairing by $\le 2$ and the other by $\le 72$, giving $|\mathcal{S}_1 \cup \mathcal{S}_2| \le 74 \le 91$. Otherwise $G \mid \delta$ and $G \mid \delta'$. For any positive step $s$ divisible by $G = \gcd(U, V)$, let $m(s)$ denote the smaller positive $U$-packet coefficient in its two reduced exterior relations $s = \bar{P}_s U - \bar{Q}_s V = Q_s V - P_s U$ ($\bar{P}_s + P_s = V/G$). At every $h \in \mathcal{S}_1$, $X_h \pm \delta' \notin H$ (since for $C > A$, $X_h + \delta' = F - (h - C - E) \notin H$ and $X_h - \delta' = F - (h - A - B) \notin H$, with the two expressions swapped if $C < A$) forces $\gamma_h < m(\delta')$, whereas two consecutive degrees in $\mathcal{S}_1$ differ in $\gamma$ by at least $m(\delta)$; symmetrically for $\mathcal{S}_2$. Since $m(\delta) < m(\delta')$ and $m(\delta') < m(\delta)$ cannot both hold, one of $\mathcal{S}_1, \mathcal{S}_2$ (call it $\mathcal{S}'$) has no two consecutive degrees separated by its step, so every run in $\mathcal{S}'$ is a singleton. Let $c' \le 3$ be the number of occupied straight chains in $\mathcal{S}'$. Counting non-singleton-exterior degrees in one fixed direction on $\mathcal{S}'$ gives at most $c'$ first full-chain positions, at most $4 c'$ regular tagged pure starts (at most $2$ per tag $g \in \{U, V\}$ per chain by Proposition~\ref{prop:g4s_64}), at most $4$ regular tagged starts with the tagged exterior generator present (at most $1$ per pair $(g, \tau)$ with $g \in \{U, V\}$ and $\tau$ one of the two upper ordinary generators of $\mathcal{S}'$ in that single direction, by the one-axis collapse above), plus $e'_{\mathrm{tot}}$ exceptional starts: total $c' + 4 c' + 4 + e'_{\mathrm{tot}} \le 19 + e'_{\mathrm{tot}}$. Because both pairings $\mathcal{S}_1 = \mathcal{S}_{AB\mid CE}$ and $\mathcal{S}_2 = \mathcal{S}_{AC\mid BE}$ share the same four-sum $W = A + E = B + C$ and hence the same exterior dual $X_h = F - h + W$, global coordinate maxima are unique across the disjoint union $\mathcal{S}_1 \sqcup \mathcal{S}_2$ and exterior singletons eliminate their axes across both slots, so $e_{\mathrm{tot}} + e'_{\mathrm{tot}} \le 2 - k$. Restoring the $k$ exterior singletons once for both yields
\[
|\mathcal{S}_{AB\mid CE} \cup \mathcal{S}_{AC\mid BE}| \;\le\; 68 + 19 + 2 e_{\mathrm{tot}} + e'_{\mathrm{tot}} + k \;\le\; 87 + 2(2 - k) + k \;=\; 91 - k \;\le\; 91.
\]
Any degree $h \ne W$ (where $W = A + E = B + C$) with edge $AE$ or $BC$ has $h - W \in H \setminus \{0\}$, merging all four of $\{A, B, C, E\}$ into one component; hence $\mathcal{S}_{AE\mid BC}$ contains at most the single degree $W$, giving $|\mathcal{S}_{AB\mid CE} \cup \mathcal{S}_{AC\mid BE} \cup \mathcal{S}_{AE\mid BC}| \le 92$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:main} and~\ref{thm:divisor_red} settle Bresinsky's 1975 problem for the three-pair equal-step family and its divisor lifts in embedding dimension $e = 6$; Theorems~\ref{thm:lower_weighted} and~\ref{thm:upper_weighted} bound $\rho(H)$ linearly in the weight $D$ on the one-weighted-pair families (so $\rho(H)$ is bounded for each fixed $D$, while a bound independent of $D$ remains open); and Theorem~\ref{thm:general_4sum} establishes uniform paired-slot bounds under a single four-sum relation. In our companion papers~\cite[Theorem~1.1]{GoelFocused} and~\cite[Theorem~1.6]{GoelExp}, four equal-step generator pairs at $e = 8$ produce symmetric semigroups with arbitrarily long step-$\delta$ runs of Betti elements and $\rho(H_8(m)) = 10m + 9 \to \infty$, because the four odd-indexed generators $g_1, g_3, g_5, g_7$ admit a balanced two-against-two relation (vector $(-1, +1, +1, -1)$) linking arbitrarily many factorizations of $F - \delta$. At $e = 6$, every minimal relation among the three odd-indexed generators $g_1, g_3, g_5$ isolates one generator on one side (sign pattern $(-, +, +)$ or $(-, +, 0)$ up to order and sign). Even after deforming one pair by an arbitrary integer weight $D \ge 1$ on either its lower or upper generator, the three-pair count stays bounded by $8$, every two-pair walk stays bounded by $4$, and the entire minimal presentation cardinality stays bounded linearly in $D$; and under symmetry plus Bresinsky's single four-sum hypothesis $g_0 + g_3 = g_1 + g_2$ with completely arbitrary $g_4, g_5$, every straight, pure, unwrapped walk still stays bounded by $4$ and all three ordinary pairings combined contain at most $92$ degrees.

Within the constant-step $e = 6$ family itself, the largest examples we have found have $\rho(H) = 22$, leaving a wide gap to our proved ceiling $S_{\mathrm{CS}}(6) \le 249$; in both one-weighted-pair families, whether \textup{AA} walks, \textup{AB} walks in the lower-weighted family, or \textup{BA} walks in the upper-weighted family can attain length~$4$ remains open. Theorems~\ref{thm:lower_weighted} and~\ref{thm:upper_weighted} already bound the three-pair multiplicity ($\le 8$) and all two-pair walk lengths \mbox{($\le 4$)} independently of $D$, while the linear-in-$D$ dependence enters only through slice-by-slice census bounds, motivating the following conjecture.

\begin{conjecture}[Weight-independent finiteness for one-weighted-pair $e = 6$ families]\label{conj:weighted_uniform}
There exists an absolute constant $C$, independent of the integer $D \ge 1$, such that $\rho(H) \le C$ for every symmetric $6$-generated numerical semigroup $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle$ satisfying either
\[
g_1 - D g_0 = g_3 - g_2 = g_5 - g_4 > 0 \qquad\text{or}\qquad g_1 - g_0 = g_3 - g_2 = D g_5 - g_4 > 0.
\]
\end{conjecture}

Beyond paired slots, extending the paired-slot degree bounds of Theorem~\ref{thm:general_4sum} (at most $64$ pure degrees, $72$ total degrees in one pairing, $91$ across two pairings, and $92$ across all three pairings) to the remaining singleton-free Rosales-graph partitions under a single four-sum relation $g_0 + g_3 = g_1 + g_2$, and settling unrestricted $e = 6$ and $e = 7$ (where three equal-step pairs plus a seventh generator first reintroduce a $4$-generated submonoid on the upper generators, like $\langle g_1, g_3, g_5, g_7 \rangle$ at $e = 8$) stand as the central open challenges of Bresinsky's problem.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}